\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,needspace,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[titles]{tocloft}
\usepackage{tikz}
\definecolor{glowblue}{HTML}{24576C}
\definecolor{glowgold}{HTML}{BE771E}
\definecolor{sea}{HTML}{14847F}
\definecolor{violetink}{HTML}{674588}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=black,
    urlcolor=urlgreen,
    pdftitle={Hadamard magnetism V: Thermal reconstruction of spin interactions},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem*{theoremE}{Theorem E}
\newtheorem*{theoremF}{Theorem F}

\newtheorem*{theoremG}{Theorem G}
\newtheorem*{theoremH}{Theorem H}
\newtheorem*{theoremI}{Theorem I}
\newtheorem*{theoremJ}{Theorem J}
\newtheorem*{theoremK}{Theorem K}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{definition}[theorem]{Definition}

\begin{document}
\predisplaypenalty=10000
\postdisplaypenalty=10000

\begin{center}
{\LARGE Hadamard magnetism\\
V: Thermal reconstruction of spin interactions\par}
\bigskip
{\large T. Banica and S. Pineda Montoya\par}
\end{center}

\setlength{\skip\footins}{18pt plus 2pt minus 1pt}
\insert\footins{\hsize=\textwidth\footnotesize
\kern 3pt
\noindent\textit{2020 Mathematics Subject Classification.} Primary 82B20. Secondary 81P50, 05B20, 46L67, 94A12.\par
\noindent\textit{Key words and phrases.} Hadamard matrices, inverse Gibbs problem, spin correlations, exchange.\par}

\begin{abstract}
Can a thermal measurement distinguish a direct spin interaction from correlations transmitted by the rest of the sample? We recover the exchange at a known positive temperature from equal-time measurements in a Hadamard basis. For scalar Pauli exchange we bound the inverse independently of the number of sites, even for dense couplings and arbitrary known local fields. The coefficient of the exchange width in the exponent is sharp. We give related estimates for higher spin with an unknown axial quadrupole and for Heisenberg exchange on nested sets. For a real Hadamard matrix of order $N$ one setting suffices for $N-1$ couplings. We optimize backup masks for binary chains and determine the optimal $6$ polarizations after one scalar loss, including conjugate sectors. The joint polarization costs with unknown quadrupoles are $6,8,9$. In a spin-one model the loss of the constant reading leads to the tricritical temperature of the mean field Blume-Capel model, with a threshold correction of order $N^{-2/3}$.
\end{abstract}

\begingroup
\hypersetup{linkcolor=linkred}
\color{linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\linespread{1.015}\selectfont
\setlength{\parskip}{1.0pt plus 4pt}
\setlength{\abovedisplayskip}{8.5pt plus 10pt minus 4pt}
\setlength{\belowdisplayskip}{8.5pt plus 10pt minus 4pt}
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Two spins point in the same direction in $5$ out of $8$ observations. Are they coupled to one another? Even with exact probabilities the answer need not be unique. Place a third Ising spin between them. At inverse temperature $\beta$ let the energy be $-J(s_1s_2+s_2s_3)$. The bond signs are independent with mean $\tanh(\beta J)$, since each pair of bond signs comes from exactly $2$ configurations. Hence
$$E_\beta(s_1s_3)=\tanh^2(\beta J)$$
although there is no bond from $1$ to $3$. At $\tanh(\beta J)=1/2$ the probability of agreement is $5/8$. A single direct bond $K$ with $\tanh(\beta K)=1/4$ and a free middle spin gives exactly the same law at the ends.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,line width=1.6pt] (0,0) to (2.35,0);
\draw[glowblue,line width=1.6pt] (2.35,0) to (4.7,0);
\node[glowblue] at (1.175,0.37) {$J$};
\node[glowblue] at (3.525,0.37) {$J$};
\filldraw[draw=glowblue,fill=white,thick] (0,0) circle (0.235);
\node[] at (0,0) {$1$};
\filldraw[draw=glowblue,fill=white,thick] (2.35,0) circle (0.235);
\node[] at (2.35,0) {$2$};
\filldraw[draw=glowblue,fill=white,thick] (4.7,0) circle (0.235);
\node[] at (4.7,0) {$3$};
\node[] at (2.35,-0.67) {$C_{12}=C_{23}=1/2$};
\draw[glowgold,line width=1.5pt] (7.4,0) to[bend left=27] (12.1,0);
\node[glowgold] at (9.75,1.22) {$K$};
\filldraw[draw=glowblue,fill=white,thick] (7.4,0) circle (0.235);
\node[] at (7.4,0) {$1$};
\filldraw[draw=glowblue,fill=white,thick] (9.75,0) circle (0.235);
\node[] at (9.75,0) {$2$};
\filldraw[draw=glowblue,fill=white,thick] (12.1,0) circle (0.235);
\node[] at (12.1,0) {$3$};
\node[] at (9.75,-0.67) {$C_{12}=C_{23}=0$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 1.}} The end spins have correlation $1/4$ in both magnets. A measurement involving the middle spin separates them.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Let us put this example in the setting of Hadamard magnetism. In the design arrays of \cite{Designs} one prescribes the signs and strengths at the junctions and asks which spins line up when the array cools. In \cite{HM1}, $3$ inequivalent arrays of order $20$ had the same specific heat at every temperature. Four-spin correlations in one layer told them apart. Here we can use both ends of a bond, but we have to determine its strength, which can vary continuously. We allow all the other bonds of the model to vary at the same time.

Suppose that $s$ is a column of spin values and $q$ is a unit column specifying how a detector combines them. The mean intensity is
$$E_\beta(|q^*s|^2)=q^*Cq,\qquad C=E_\beta(ss^*)$$
with the means left in. We have $2$ inverse problems. Which combinations of entries of $C$ do we obtain from the intensities? If these combinations are known, how much do they tell us about the Hamiltonian? We use a known positive temperature throughout.

For bilinear spin Hamiltonians Murta and Fern\'andez-Rossier \cite{MF} proved that the full set of thermal correlations determines the couplings, subject to the exclusion of scalar ambiguities. At zero temperature Quintanilla \cite{Q} related equal static structure factors to a common ground state. Paul, Schuster and Alicea \cite{PSA} study reconstruction from dynamical structure factors. Our data are symmetrized equal-time correlations, measured in specified directions.

In the language of Hamiltonian learning, the thermal inverse comes from strict convexity of the logarithm of the partition function. See Anshu, Arunachalam, Kuwahara and Soleimanifar \cite{AAKS}. Chen, Anshu and Nguyen \cite{CAN} study efficient local learning under geometric or degree constraints. We allow dense interactions. We refine the full-data result of Murta and Fern\'andez-Rossier \cite{MF} by determining what one quotient basis measures, how stable the recovery is and which losses it tolerates. The spectral diameter of the Hamiltonian gives a general bound that can grow exponentially with the volume. A flat basis gives access to a different estimate involving the spectral width of the exchange.

A useful example has $16$ sites. An unrestricted scalar pair matrix has $120$ free off-diagonal entries. A symmetry coming from a switch in a Walsh table reduces this number to $4$.

In a Pauli model these $4$ couplings can be recovered with one labeled detector in each of $4$ settings. A $5$th setting can protect the measurements against the loss of any one setting. Keeping the $4$ direct readings, the best worst-case inverse norm in Euclidean class coordinates is $\sqrt3+\sqrt7$, attained using twelfth roots of unity. With fourth roots the best value is $3+\sqrt5$. The inverse susceptibility of the sample is a separate factor.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Sites} & \textcolor{glowblue}{All pairs} & \textcolor{glowblue}{Full Walsh} & \textcolor{glowblue}{Ordinary} & \textcolor{glowblue}{Switched}\\
\hline
$16$ & $120$ & $15$ & $6$ & $4$\\
\hline
$64$ & $2016$ & $63$ & $14$ & $8$\\
\hline
$256$ & $32640$ & $255$ & $30$ & $16$\\
\hline
$1024$ & $523776$ & $1023$ & $62$ & $32$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 1.}} Independent bond strengths when all pairs are allowed and under $3$ binary symmetries. Each doubling of the side multiplies the number of sites by $4$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Here is the measurement used in \cite{HM1}. If $H$ is a Hadamard matrix of order $N$, fix a column $\mu$. Multiplying the rows by the conjugate entries of this column gives the unit vectors
$$q_\lambda(x)=H_{x\lambda}\overline{H_{x\mu}}/\sqrt N$$
after normalization. The resulting basis is flat. In particular $q_\mu$ reads the mean square of the total spin divided by $N$. A constraint that the spin components add to zero, as in \cite{HM3}, would suppress this reading. In a thermal sample its size is itself a measurement. For the layered Fourier matrices \cite{formal} and the commuting Walsh matrices \cite{HB}, suitable site symmetries make the entire moment matrix diagonal in this basis.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[glowblue] (0.32,2.1) circle (0.123);
\filldraw[glowblue] (1.12,2.1) circle (0.123);
\filldraw[glowblue] (1.92,2.1) circle (0.123);
\filldraw[glowblue] (2.72,2.1) circle (0.123);
\fill[sea] (0.096,0) rectangle (0.704,1.44);
\fill[sea] (0.896,0) rectangle (1.504,0);
\fill[sea] (1.696,0) rectangle (2.304,0);
\fill[sea] (2.496,0) rectangle (3.104,0);
\draw[black!55] (0,0) to (3.2,0);
\node[] at (0.4,-0.33) {$4$};
\node[] at (1.2,-0.33) {$0$};
\node[] at (2,-0.33) {$0$};
\node[] at (2.8,-0.33) {$0$};
\filldraw[glowblue] (5.17,2.1) circle (0.123);
\filldraw[glowgold] (5.97,2.1) circle (0.123);
\filldraw[glowblue] (6.77,2.1) circle (0.123);
\filldraw[glowgold] (7.57,2.1) circle (0.123);
\fill[sea] (4.946,0) rectangle (5.554,0);
\fill[sea] (5.746,0) rectangle (6.354,1.44);
\fill[sea] (6.546,0) rectangle (7.154,0);
\fill[sea] (7.346,0) rectangle (7.954,0);
\draw[black!55] (4.85,0) to (8.05,0);
\node[] at (5.25,-0.33) {$0$};
\node[] at (6.05,-0.33) {$4$};
\node[] at (6.85,-0.33) {$0$};
\node[] at (7.65,-0.33) {$0$};
\filldraw[glowblue] (10.02,2.1) circle (0.123);
\filldraw[glowblue] (10.82,2.1) circle (0.123);
\filldraw[glowblue] (11.62,2.1) circle (0.123);
\filldraw[glowgold] (12.42,2.1) circle (0.123);
\fill[sea] (9.796,0) rectangle (10.404,0.36);
\fill[sea] (10.596,0) rectangle (11.204,0.36);
\fill[sea] (11.396,0) rectangle (12.004,0.36);
\fill[sea] (12.196,0) rectangle (12.804,0.36);
\draw[black!55] (9.7,0) to (12.9,0);
\node[] at (10.1,-0.33) {$1$};
\node[] at (10.9,-0.33) {$1$};
\node[] at (11.7,-0.33) {$1$};
\node[] at (12.5,-0.33) {$1$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 2.}} Three sign configurations and their intensities in the Walsh basis. The constant mode comes first. The total intensity stays equal to $4$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

There is a second reason for using a Hadamard matrix. Suppose the exchange is diagonal in the quotient basis, with the sole restriction that its site diagonal vanish. For a real Hadamard matrix this gives $N-1$ free parameters. Even if the thermal state has no site symmetries, the diagonal readings give all the derivatives of the pressure with respect to these parameters. This observation allows us to dispense with the group structure of the sites. For example, on $12$ sites we obtain a family with $11$ parameters in which all $66$ pair strengths can be different. No grouping of equal bonds explains the reduction in this example.

If just one detector is available, we can multiply the signal from site $x$ by a phase $z_x$ before combining the amplitudes. The diagonal part of $C$ always contributes $Tr(C)/N$. The off-diagonal entries acquire the relative phases $z_x\bar z_y$. This is how the finite masks of \cite{HM2} and the loss procedures of \cite{HM4} enter the thermal problem. We must know which detector fired.

For scalar exchange one complete quotient basis suffices. For several spin components we allow a separate polarization common to all the detectors of each setting. In particular we ask what happens when the same experiment must also identify a local anisotropy. Spin $1$ already gives $5$ independent quadrupole coefficients alongside the $3$ dipolar components. Their presence changes both the minimum number of polarizations and the consequences of losing a detector.

For a first calculation take just $2$ spins with interaction $-Js_1s_2$. The sum and difference channels normalized by $\sqrt2$ give $y_\pm=1\pm\tanh(\beta J)$. Their difference identifies $J$, but the error in the inverse is multiplied by $\cosh^2(\beta J)/\beta$ per unit error in $y_+$. At low temperature a good intensity measurement can be a poor measurement of a strong bond.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (9,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.6) to (9,0.6);
\node[anchor=east] at (-0.025,0.6) {$0.5$};
\draw[black!17] (0,1.2) to (9,1.2);
\node[anchor=east] at (-0.025,1.2) {$1$};
\draw[black!17] (0,1.8) to (9,1.8);
\node[anchor=east] at (-0.025,1.8) {$1.5$};
\draw[black!17] (0,2.4) to (9,2.4);
\node[anchor=east] at (-0.025,2.4) {$2$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$-3$};
\draw[black!55] (1.5,0) to (1.5,-0.065);
\node[anchor=north] at (1.5,-0.07) {$-2$};
\draw[black!55] (3,0) to (3,-0.065);
\node[anchor=north] at (3,-0.07) {$-1$};
\draw[black!55] (4.5,0) to (4.5,-0.065);
\node[anchor=north] at (4.5,-0.07) {$0$};
\draw[black!55] (6,0) to (6,-0.065);
\node[anchor=north] at (6,-0.07) {$1$};
\draw[black!55] (7.5,0) to (7.5,-0.065);
\node[anchor=north] at (7.5,-0.07) {$2$};
\draw[black!55] (9,0) to (9,-0.065);
\node[anchor=north] at (9,-0.07) {$3$};
\draw[black!55] (0,0) to (9,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (9.02,0) {$\beta J$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0.0059) (0.09,0.0067) (0.18,0.0075) (0.27,0.0085) (0.36,0.0096) (0.45,0.0108) (0.54,0.0122) (0.63,0.0137) (0.72,0.0154) (0.81,0.0174) (0.9,0.0196) (0.99,0.0221) (1.08,0.0248) (1.17,0.028) (1.26,0.0315) (1.35,0.0355) (1.44,0.0399) (1.53,0.0449) (1.62,0.0505) (1.71,0.0568) (1.8,0.0638) (1.89,0.0717) (1.98,0.0806) (2.07,0.0905) (2.16,0.1015) (2.25,0.1138) (2.34,0.1276) (2.43,0.1429) (2.52,0.1599) (2.61,0.1787) (2.7,0.1996) (2.79,0.2227) (2.88,0.2482) (2.97,0.2762) (3.06,0.3069) (3.15,0.3404) (3.24,0.377) (3.33,0.4168) (3.42,0.4597) (3.51,0.506) (3.6,0.5555) (3.69,0.6084) (3.78,0.6645) (3.87,0.7237) (3.96,0.7857) (4.05,0.8504) (4.14,0.9174) (4.23,0.9863) (4.32,1.0567) (4.41,1.1281) (4.5,1.2) (4.59,1.2719) (4.68,1.3433) (4.77,1.4137) (4.86,1.4826) (4.95,1.5496) (5.04,1.6143) (5.13,1.6763) (5.22,1.7355) (5.31,1.7916) (5.4,1.8445) (5.49,1.894) (5.58,1.9403) (5.67,1.9832) (5.76,2.023) (5.85,2.0596) (5.94,2.0931) (6.03,2.1238) (6.12,2.1518) (6.21,2.1773) (6.3,2.2004) (6.39,2.2213) (6.48,2.2401) (6.57,2.2571) (6.66,2.2724) (6.75,2.2862) (6.84,2.2985) (6.93,2.3095) (7.02,2.3194) (7.11,2.3283) (7.2,2.3362) (7.29,2.3432) (7.38,2.3495) (7.47,2.3551) (7.56,2.3601) (7.65,2.3645) (7.74,2.3685) (7.83,2.372) (7.92,2.3752) (8.01,2.3779) (8.1,2.3804) (8.19,2.3826) (8.28,2.3846) (8.37,2.3863) (8.46,2.3878) (8.55,2.3892) (8.64,2.3904) (8.73,2.3915) (8.82,2.3925) (8.91,2.3933) (9,2.3941)};
\draw[glowblue,line width=1.1pt] (9.65,1.59) to (10.32,1.59);
\node[anchor=west] at (10.45,1.59) {$y_+$};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,2.3941) (0.09,2.3933) (0.18,2.3925) (0.27,2.3915) (0.36,2.3904) (0.45,2.3892) (0.54,2.3878) (0.63,2.3863) (0.72,2.3846) (0.81,2.3826) (0.9,2.3804) (0.99,2.3779) (1.08,2.3752) (1.17,2.372) (1.26,2.3685) (1.35,2.3645) (1.44,2.3601) (1.53,2.3551) (1.62,2.3495) (1.71,2.3432) (1.8,2.3362) (1.89,2.3283) (1.98,2.3194) (2.07,2.3095) (2.16,2.2985) (2.25,2.2862) (2.34,2.2724) (2.43,2.2571) (2.52,2.2401) (2.61,2.2213) (2.7,2.2004) (2.79,2.1773) (2.88,2.1518) (2.97,2.1238) (3.06,2.0931) (3.15,2.0596) (3.24,2.023) (3.33,1.9832) (3.42,1.9403) (3.51,1.894) (3.6,1.8445) (3.69,1.7916) (3.78,1.7355) (3.87,1.6763) (3.96,1.6143) (4.05,1.5496) (4.14,1.4826) (4.23,1.4137) (4.32,1.3433) (4.41,1.2719) (4.5,1.2) (4.59,1.1281) (4.68,1.0567) (4.77,0.9863) (4.86,0.9174) (4.95,0.8504) (5.04,0.7857) (5.13,0.7237) (5.22,0.6645) (5.31,0.6084) (5.4,0.5555) (5.49,0.506) (5.58,0.4597) (5.67,0.4168) (5.76,0.377) (5.85,0.3404) (5.94,0.3069) (6.03,0.2762) (6.12,0.2482) (6.21,0.2227) (6.3,0.1996) (6.39,0.1787) (6.48,0.1599) (6.57,0.1429) (6.66,0.1276) (6.75,0.1138) (6.84,0.1015) (6.93,0.0905) (7.02,0.0806) (7.11,0.0717) (7.2,0.0638) (7.29,0.0568) (7.38,0.0505) (7.47,0.0449) (7.56,0.0399) (7.65,0.0355) (7.74,0.0315) (7.83,0.028) (7.92,0.0248) (8.01,0.0221) (8.1,0.0196) (8.19,0.0174) (8.28,0.0154) (8.37,0.0137) (8.46,0.0122) (8.55,0.0108) (8.64,0.0096) (8.73,0.0085) (8.82,0.0075) (8.91,0.0067) (9,0.0059)};
\draw[glowgold,line width=1.1pt] (9.65,1.05) to (10.32,1.05);
\node[anchor=west] at (10.45,1.05) {$y_-$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 3.}} Thermal readings for a single bond. The slope is largest at zero coupling and vanishes in the saturation limit.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Here is how flatness can also control the second inversion. Fix any flat orthonormal basis $(q_\lambda)$ on $N$ sites, so each entry has modulus $1/\sqrt N$. Consider real symmetric exchange matrices $J$ with diagonal zero for which
$$J=\sum_\lambda a_\lambda q_\lambda q_\lambda^*,\qquad \sum_\lambda a_\lambda=0$$
and take one spin $1/2$ per site. Use Pauli matrices $S,S'$ on perpendicular axes. Up to changes of basis preserving $S$ and irrelevant scalars, arbitrary known single-site terms give the Hamiltonian
$$H_J=-\sum_x(h_x S_x+g_x S'_x)-\sum_{x<y}J_{xy}S_xS_y,\qquad g_x\ge0$$
where the fields may vary from site to site. Write $\langle A\rangle=Tr(Ae^{-\beta H_J})/Tr(e^{-\beta H_J})$ at known inverse temperature $\beta>0$ and put
$$C_{xy}=\langle S_x S_y\rangle,\qquad y_\lambda=q_\lambda^*Cq_\lambda,\qquad \eta=\beta\sqrt{\frac1N\sum_x h_x^2},\qquad \gamma=\frac\beta N\sum_xg_x$$
with $y$ denoting the vector of all readings. The relevant spectral width is that of the $N$ by $N$ exchange matrix.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremA}[Stability independent of the number of sites]
Suppose the eigenvalues of each of $\beta J,\beta J'$ lie in an interval of length $b$, allowing different intervals. For the readings in the same flat basis we have
$$\|J-J'\|_F\le\frac{e^{4b+4\eta+2\gamma}}{\beta}\|y-y'\|_2$$
at every positive temperature. The coefficient $4$ of $b$ is optimal already for Walsh matrices with no local fields.
\end{theoremA}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

The point is that for every change $A$ in the exchange space the matrix $A^2$ has constant diagonal. Without flatness, even with zero fields, we construct commuting exchange matrices of bounded width for which the local inverse grows at least as $e^{2\sqrt{N-4}}/32$. For a real Hadamard basis with no fields and $b<1$ we also obtain a bound of order $M^{-1/2}$ for the root mean squared error per eigenvalue from $M$ independent configurations, uniformly in $N$. At higher spin we obtain a simultaneous estimate for scalar exchange and an unknown axial quadrupole, including a class of transverse fields.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|}\hline
\textcolor{glowblue}{Source} & \textcolor{glowblue}{Contribution to the exponent} & \textcolor{glowblue}{Origin}\\
\hline
Exchange & $4b$ & Spectral width\\
\hline
Longitudinal field & $4\eta$ & Root mean square\\
\hline
Transverse field & $2\gamma$ & Mean magnitude\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 2.}} How the three terms enter the inverse estimate. Doubling a sample with identical disconnected copies leaves all $3$ quantities unchanged.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

We now describe the role of site symmetries for more general spins. Take a finite abelian site group $X$ of order $N\ge2$ and a chain $0=K_0<K_1<\ldots<K_n=X$. At level $j$ the nonzero differences in each coset of $K_{j-1}$ in $K_j$ outside $K_{j-1}$ form one color. Zero is a separate color. The color algebra $\mathcal A$ consists of matrices whose entries depend only on the color of the site difference. In a common diagonalizing basis made of normalized column quotients of a Hadamard matrix, a full measurement gives the diagonal of the moment matrix. The layered Fourier and both Walsh families of \cite{HM1} give such bases.

On each site place the same finite-dimensional complex space of dimension $d_0$ and self-adjoint matrices $H_0,S$, where $Tr\, S=0$ and $\sigma^2=Tr(S^2)/d_0>0$. At known inverse temperature $\beta>0$ take
$$H_J=\sum_x H_{0,x}-\frac12\sum_{x,c}J_{xc}S_xS_c,\qquad C_{xc}(J)=\frac{Tr(S_xS_c e^{-\beta H_J})}{Tr(e^{-\beta H_J})}$$
The unknown $J\in\mathcal{A}$ is real symmetric with zero diagonal. All other inputs are known. The $N$ readings in one setting are $q_\lambda^*C(J)q_\lambda$, where $q_\lambda=N^{-1/2}H_{:,\lambda}\overline{H_{:,\mu}}$ for a fixed column $\mu$ and any matrix $H$ giving such a basis.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremB}[Exchange recovery]
One full setting in any such quotient basis determines $J$, with arbitrary $H_0$, including $[H_0,S]\ne0$. For $2$ admissible couplings and the corresponding vectors $y,y'$ of readings,
$$\|J-J'\|_F\le \frac{e^{\beta R}}{\beta\sigma^4}\|y-y'\|_2, \qquad R=\max(\operatorname{osc} H_J,\operatorname{osc} H_{J'})$$
where $\operatorname{osc}$ is spectral diameter. Suppose in addition $S^2=I$. For each $j$ form a sector for each inversion orbit $O$ of nontrivial characters of $K_j/K_{j-1}$, of size $n_{j,O}=|O|N/|K_j|$ in the output. Include the constant sector of size one. The data remain injective under erasure exactly when at most one sector is completely lost.

For an arbitrary real Hadamard matrix, take all zero-diagonal exchanges diagonal in its quotient basis and allow any known base Hamiltonian. The same estimate holds, and with $S^2=I$ any $N-1$ readings suffice and are necessary. If $N>4$ and $N=4\ (8)$, a generic such exchange has $N(N-1)/2$ distinct pair strengths. The same conclusion about pair strengths holds for all Paley matrices of order $q+1$ with $q\ge11$ and $q=3\ (4)$.
\end{theoremB}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\node[anchor=east] at (-0.2,0) {Ordinary};
\fill[glowblue] (0,-0.19) rectangle (0.622,0.19);
\fill[glowgold] (0.64,-0.19) rectangle (1.262,0.19);
\fill[sea] (1.28,-0.19) rectangle (1.902,0.19);
\fill[violetink] (1.92,-0.19) rectangle (2.542,0.19);
\fill[glowblue!45] (2.56,-0.19) rectangle (3.182,0.19);
\fill[glowblue!45] (3.2,-0.19) rectangle (3.822,0.19);
\fill[glowblue!45] (3.84,-0.19) rectangle (4.462,0.19);
\fill[glowblue!45] (4.48,-0.19) rectangle (5.102,0.19);
\fill[glowgold!48] (5.12,-0.19) rectangle (5.742,0.19);
\fill[glowgold!48] (5.76,-0.19) rectangle (6.382,0.19);
\fill[glowgold!48] (6.4,-0.19) rectangle (7.022,0.19);
\fill[glowgold!48] (7.04,-0.19) rectangle (7.662,0.19);
\fill[sea!43] (7.68,-0.19) rectangle (8.302,0.19);
\fill[sea!43] (8.32,-0.19) rectangle (8.942,0.19);
\fill[sea!43] (8.96,-0.19) rectangle (9.582,0.19);
\fill[sea!43] (9.6,-0.19) rectangle (10.222,0.19);
\node[anchor=east] at (-0.2,-0.68) {Switched};
\fill[glowblue] (0,-0.87) rectangle (0.622,-0.49);
\fill[glowgold] (0.64,-0.87) rectangle (1.262,-0.49);
\fill[sea] (1.28,-0.87) rectangle (1.902,-0.49);
\fill[sea] (1.92,-0.87) rectangle (2.542,-0.49);
\fill[violetink] (2.56,-0.87) rectangle (3.182,-0.49);
\fill[violetink] (3.2,-0.87) rectangle (3.822,-0.49);
\fill[violetink] (3.84,-0.87) rectangle (4.462,-0.49);
\fill[violetink] (4.48,-0.87) rectangle (5.102,-0.49);
\fill[glowblue!45] (5.12,-0.87) rectangle (5.742,-0.49);
\fill[glowblue!45] (5.76,-0.87) rectangle (6.382,-0.49);
\fill[glowblue!45] (6.4,-0.87) rectangle (7.022,-0.49);
\fill[glowblue!45] (7.04,-0.87) rectangle (7.662,-0.49);
\fill[glowblue!45] (7.68,-0.87) rectangle (8.302,-0.49);
\fill[glowblue!45] (8.32,-0.87) rectangle (8.942,-0.49);
\fill[glowblue!45] (8.96,-0.87) rectangle (9.582,-0.49);
\fill[glowblue!45] (9.6,-0.87) rectangle (10.222,-0.49);
\node[] at (0.32,0.53) {$0$};
\node[] at (0.96,0.53) {$1$};
\node[] at (1.6,0.53) {$2$};
\node[] at (2.24,0.53) {$3$};
\node[] at (2.88,0.53) {$4$};
\node[] at (3.52,0.53) {$5$};
\node[] at (4.16,0.53) {$6$};
\node[] at (4.8,0.53) {$7$};
\node[] at (5.44,0.53) {$8$};
\node[] at (6.08,0.53) {$9$};
\node[] at (6.72,0.53) {$10$};
\node[] at (7.36,0.53) {$11$};
\node[] at (8,0.53) {$12$};
\node[] at (8.64,0.53) {$13$};
\node[] at (9.28,0.53) {$14$};
\node[] at (9.92,0.53) {$15$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 4.}} The $16$ outputs grouped by equal readings. If $S^2=I$ one may lose all the entries of any one color and still restore its value from the sum.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

A different strategy uses several flat unitary matrices $U$ and only one known entry of $\operatorname{diag}(UCU^*)$ per matrix. Write $T=\beta^{-1}$ and now use $b$ for the number of unknown parameters.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremC}[Pair exchange on a real subspace]
Let $H=H_{\rm base}-\sum_{i<j}J_{ij}S_iS_j$ have a known base Hamiltonian, a known $T>0$ and a known traceless self-adjoint single-site matrix $S$ satisfying $S^2=I$. Let $J$ range over a $b$-dimensional real space $E$ of symmetric zero-diagonal matrices, $b\ge1$. Suppose site permutations preserving the model force the off-diagonal part of the uncentered pair moment $C$ into $E$. Given $L\ge b$ prescribed flat unitaries, one can mask their columns by roots of unity so that one known detector output from each of any $b$ settings identifies every coupling. Fewer fixed scalar intensities cannot suffice.
\end{theoremC}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

For a second application take binary sites with Pauli matrices $S^1,S^2,S^3$ and
$$H_W=-\sum_{x<y} W_{xy}\sum_{\nu=1}^3 S_x^\nu S_y^\nu,\qquad C^{\rm site}_{xy}=N^{-1}\sum_{\nu=1}^3\langle S_x^\nu S_y^\nu\rangle$$
at fixed $T>0$. The unknown $W$ is a real symmetric zero-diagonal matrix constant on the colors of the chosen chain. Full Walsh convolution uses $0<X$. For $X=G^2$, $G=\mathbb F_2^r$ of size $m\ge4$, $B=\{0\}\times G$ and $0\ne h\in G$, the ordinary and switched chains are
$$0<B<X,\qquad 0<\{0\}\times h^\perp<B<\langle h\rangle\times G<X$$
respectively. The detector now acts on the site matrix $C^{\rm site}$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremD}[One detector per retained setting]
In the finite Pauli model above, assume full Walsh convolution, the ordinary $2$-level Walsh space or its switched subspace. The respective dimensions are $b=N-1,2m-2,m$, with $N=m^2$ in the last $2$ cases. Explicit flat site programs with commuting relative transformations recover every coupling from any one known detector output in each of any $b$ distinct settings of the design. Fewer than $b$ fixed scalar intensities cannot suffice. For any $k\ge0$ one can use $b+k$ settings. The first $b$ can use just $4$ phases and give the $b$ common off-diagonal entries of $C^{\rm site}$ on the classes up to known signs after subtraction of $3/N$.
\end{theoremD}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

For a Heisenberg interaction there is a further distinction between identifiability and stability. Suppose $\mathcal B$ is a collection of sets of sites of size at least $2$, any $2$ disjoint or one contained in the other. Let
$$\beta W_{xy}=\sum_{B\in\mathcal B,\ x,y\in B}t_B\quad (x\ne y),\qquad t_B\ge0,\qquad l(W)=\frac1N\sum_{B\in\mathcal B}t_B|B|(|B|+1)$$
and allow a known common field, adding $\mathbf h\cdot\sum_x S_x$ to the exponent with $S_x=(S_x^1,S_x^2,S_x^3)$.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[black!4] (0,2.52) rectangle (0.3474,2.8674);
\fill[glowblue!28] (0.36,2.52) rectangle (0.7074,2.8674);
\fill[black!4] (0.72,2.52) rectangle (1.0674,2.8674);
\fill[black!4] (1.08,2.52) rectangle (1.4274,2.8674);
\fill[black!4] (1.44,2.52) rectangle (1.7874,2.8674);
\fill[black!4] (1.8,2.52) rectangle (2.1474,2.8674);
\fill[black!4] (2.16,2.52) rectangle (2.5074,2.8674);
\fill[black!4] (2.52,2.52) rectangle (2.8674,2.8674);
\fill[glowblue!28] (0,2.16) rectangle (0.3474,2.5074);
\fill[black!4] (0.36,2.16) rectangle (0.7074,2.5074);
\fill[black!4] (0.72,2.16) rectangle (1.0674,2.5074);
\fill[black!4] (1.08,2.16) rectangle (1.4274,2.5074);
\fill[black!4] (1.44,2.16) rectangle (1.7874,2.5074);
\fill[black!4] (1.8,2.16) rectangle (2.1474,2.5074);
\fill[black!4] (2.16,2.16) rectangle (2.5074,2.5074);
\fill[black!4] (2.52,2.16) rectangle (2.8674,2.5074);
\fill[black!4] (0,1.8) rectangle (0.3474,2.1474);
\fill[black!4] (0.36,1.8) rectangle (0.7074,2.1474);
\fill[black!4] (0.72,1.8) rectangle (1.0674,2.1474);
\fill[glowblue!28] (1.08,1.8) rectangle (1.4274,2.1474);
\fill[black!4] (1.44,1.8) rectangle (1.7874,2.1474);
\fill[black!4] (1.8,1.8) rectangle (2.1474,2.1474);
\fill[black!4] (2.16,1.8) rectangle (2.5074,2.1474);
\fill[black!4] (2.52,1.8) rectangle (2.8674,2.1474);
\fill[black!4] (0,1.44) rectangle (0.3474,1.7874);
\fill[black!4] (0.36,1.44) rectangle (0.7074,1.7874);
\fill[glowblue!28] (0.72,1.44) rectangle (1.0674,1.7874);
\fill[black!4] (1.08,1.44) rectangle (1.4274,1.7874);
\fill[black!4] (1.44,1.44) rectangle (1.7874,1.7874);
\fill[black!4] (1.8,1.44) rectangle (2.1474,1.7874);
\fill[black!4] (2.16,1.44) rectangle (2.5074,1.7874);
\fill[black!4] (2.52,1.44) rectangle (2.8674,1.7874);
\fill[black!4] (0,1.08) rectangle (0.3474,1.4274);
\fill[black!4] (0.36,1.08) rectangle (0.7074,1.4274);
\fill[black!4] (0.72,1.08) rectangle (1.0674,1.4274);
\fill[black!4] (1.08,1.08) rectangle (1.4274,1.4274);
\fill[black!4] (1.44,1.08) rectangle (1.7874,1.4274);
\fill[glowblue!28] (1.8,1.08) rectangle (2.1474,1.4274);
\fill[black!4] (2.16,1.08) rectangle (2.5074,1.4274);
\fill[black!4] (2.52,1.08) rectangle (2.8674,1.4274);
\fill[black!4] (0,0.72) rectangle (0.3474,1.0674);
\fill[black!4] (0.36,0.72) rectangle (0.7074,1.0674);
\fill[black!4] (0.72,0.72) rectangle (1.0674,1.0674);
\fill[black!4] (1.08,0.72) rectangle (1.4274,1.0674);
\fill[glowblue!28] (1.44,0.72) rectangle (1.7874,1.0674);
\fill[black!4] (1.8,0.72) rectangle (2.1474,1.0674);
\fill[black!4] (2.16,0.72) rectangle (2.5074,1.0674);
\fill[black!4] (2.52,0.72) rectangle (2.8674,1.0674);
\fill[black!4] (0,0.36) rectangle (0.3474,0.7074);
\fill[black!4] (0.36,0.36) rectangle (0.7074,0.7074);
\fill[black!4] (0.72,0.36) rectangle (1.0674,0.7074);
\fill[black!4] (1.08,0.36) rectangle (1.4274,0.7074);
\fill[black!4] (1.44,0.36) rectangle (1.7874,0.7074);
\fill[black!4] (1.8,0.36) rectangle (2.1474,0.7074);
\fill[black!4] (2.16,0.36) rectangle (2.5074,0.7074);
\fill[glowblue!28] (2.52,0.36) rectangle (2.8674,0.7074);
\fill[black!4] (0,0) rectangle (0.3474,0.3474);
\fill[black!4] (0.36,0) rectangle (0.7074,0.3474);
\fill[black!4] (0.72,0) rectangle (1.0674,0.3474);
\fill[black!4] (1.08,0) rectangle (1.4274,0.3474);
\fill[black!4] (1.44,0) rectangle (1.7874,0.3474);
\fill[black!4] (1.8,0) rectangle (2.1474,0.3474);
\fill[glowblue!28] (2.16,0) rectangle (2.5074,0.3474);
\fill[black!4] (2.52,0) rectangle (2.8674,0.3474);
\node[] at (1.44,-0.38) {Pairs};
\fill[black!4] (4.85,2.52) rectangle (5.1974,2.8674);
\fill[glowblue!28] (5.21,2.52) rectangle (5.5574,2.8674);
\fill[glowblue!28] (5.57,2.52) rectangle (5.9174,2.8674);
\fill[glowblue!28] (5.93,2.52) rectangle (6.2774,2.8674);
\fill[black!4] (6.29,2.52) rectangle (6.6374,2.8674);
\fill[black!4] (6.65,2.52) rectangle (6.9974,2.8674);
\fill[black!4] (7.01,2.52) rectangle (7.3574,2.8674);
\fill[black!4] (7.37,2.52) rectangle (7.7174,2.8674);
\fill[glowblue!28] (4.85,2.16) rectangle (5.1974,2.5074);
\fill[black!4] (5.21,2.16) rectangle (5.5574,2.5074);
\fill[glowblue!28] (5.57,2.16) rectangle (5.9174,2.5074);
\fill[glowblue!28] (5.93,2.16) rectangle (6.2774,2.5074);
\fill[black!4] (6.29,2.16) rectangle (6.6374,2.5074);
\fill[black!4] (6.65,2.16) rectangle (6.9974,2.5074);
\fill[black!4] (7.01,2.16) rectangle (7.3574,2.5074);
\fill[black!4] (7.37,2.16) rectangle (7.7174,2.5074);
\fill[glowblue!28] (4.85,1.8) rectangle (5.1974,2.1474);
\fill[glowblue!28] (5.21,1.8) rectangle (5.5574,2.1474);
\fill[black!4] (5.57,1.8) rectangle (5.9174,2.1474);
\fill[glowblue!28] (5.93,1.8) rectangle (6.2774,2.1474);
\fill[black!4] (6.29,1.8) rectangle (6.6374,2.1474);
\fill[black!4] (6.65,1.8) rectangle (6.9974,2.1474);
\fill[black!4] (7.01,1.8) rectangle (7.3574,2.1474);
\fill[black!4] (7.37,1.8) rectangle (7.7174,2.1474);
\fill[glowblue!28] (4.85,1.44) rectangle (5.1974,1.7874);
\fill[glowblue!28] (5.21,1.44) rectangle (5.5574,1.7874);
\fill[glowblue!28] (5.57,1.44) rectangle (5.9174,1.7874);
\fill[black!4] (5.93,1.44) rectangle (6.2774,1.7874);
\fill[black!4] (6.29,1.44) rectangle (6.6374,1.7874);
\fill[black!4] (6.65,1.44) rectangle (6.9974,1.7874);
\fill[black!4] (7.01,1.44) rectangle (7.3574,1.7874);
\fill[black!4] (7.37,1.44) rectangle (7.7174,1.7874);
\fill[black!4] (4.85,1.08) rectangle (5.1974,1.4274);
\fill[black!4] (5.21,1.08) rectangle (5.5574,1.4274);
\fill[black!4] (5.57,1.08) rectangle (5.9174,1.4274);
\fill[black!4] (5.93,1.08) rectangle (6.2774,1.4274);
\fill[black!4] (6.29,1.08) rectangle (6.6374,1.4274);
\fill[glowblue!28] (6.65,1.08) rectangle (6.9974,1.4274);
\fill[glowblue!28] (7.01,1.08) rectangle (7.3574,1.4274);
\fill[glowblue!28] (7.37,1.08) rectangle (7.7174,1.4274);
\fill[black!4] (4.85,0.72) rectangle (5.1974,1.0674);
\fill[black!4] (5.21,0.72) rectangle (5.5574,1.0674);
\fill[black!4] (5.57,0.72) rectangle (5.9174,1.0674);
\fill[black!4] (5.93,0.72) rectangle (6.2774,1.0674);
\fill[glowblue!28] (6.29,0.72) rectangle (6.6374,1.0674);
\fill[black!4] (6.65,0.72) rectangle (6.9974,1.0674);
\fill[glowblue!28] (7.01,0.72) rectangle (7.3574,1.0674);
\fill[glowblue!28] (7.37,0.72) rectangle (7.7174,1.0674);
\fill[black!4] (4.85,0.36) rectangle (5.1974,0.7074);
\fill[black!4] (5.21,0.36) rectangle (5.5574,0.7074);
\fill[black!4] (5.57,0.36) rectangle (5.9174,0.7074);
\fill[black!4] (5.93,0.36) rectangle (6.2774,0.7074);
\fill[glowblue!28] (6.29,0.36) rectangle (6.6374,0.7074);
\fill[glowblue!28] (6.65,0.36) rectangle (6.9974,0.7074);
\fill[black!4] (7.01,0.36) rectangle (7.3574,0.7074);
\fill[glowblue!28] (7.37,0.36) rectangle (7.7174,0.7074);
\fill[black!4] (4.85,0) rectangle (5.1974,0.3474);
\fill[black!4] (5.21,0) rectangle (5.5574,0.3474);
\fill[black!4] (5.57,0) rectangle (5.9174,0.3474);
\fill[black!4] (5.93,0) rectangle (6.2774,0.3474);
\fill[glowblue!28] (6.29,0) rectangle (6.6374,0.3474);
\fill[glowblue!28] (6.65,0) rectangle (6.9974,0.3474);
\fill[glowblue!28] (7.01,0) rectangle (7.3574,0.3474);
\fill[black!4] (7.37,0) rectangle (7.7174,0.3474);
\node[] at (6.29,-0.38) {Blocks of $4$};
\fill[black!4] (9.7,2.52) rectangle (10.0474,2.8674);
\fill[glowblue] (10.06,2.52) rectangle (10.4074,2.8674);
\fill[glowblue!62] (10.42,2.52) rectangle (10.7674,2.8674);
\fill[glowblue!62] (10.78,2.52) rectangle (11.1274,2.8674);
\fill[glowblue!28] (11.14,2.52) rectangle (11.4874,2.8674);
\fill[glowblue!28] (11.5,2.52) rectangle (11.8474,2.8674);
\fill[glowblue!28] (11.86,2.52) rectangle (12.2074,2.8674);
\fill[glowblue!28] (12.22,2.52) rectangle (12.5674,2.8674);
\fill[glowblue] (9.7,2.16) rectangle (10.0474,2.5074);
\fill[black!4] (10.06,2.16) rectangle (10.4074,2.5074);
\fill[glowblue!62] (10.42,2.16) rectangle (10.7674,2.5074);
\fill[glowblue!62] (10.78,2.16) rectangle (11.1274,2.5074);
\fill[glowblue!28] (11.14,2.16) rectangle (11.4874,2.5074);
\fill[glowblue!28] (11.5,2.16) rectangle (11.8474,2.5074);
\fill[glowblue!28] (11.86,2.16) rectangle (12.2074,2.5074);
\fill[glowblue!28] (12.22,2.16) rectangle (12.5674,2.5074);
\fill[glowblue!62] (9.7,1.8) rectangle (10.0474,2.1474);
\fill[glowblue!62] (10.06,1.8) rectangle (10.4074,2.1474);
\fill[black!4] (10.42,1.8) rectangle (10.7674,2.1474);
\fill[glowblue] (10.78,1.8) rectangle (11.1274,2.1474);
\fill[glowblue!28] (11.14,1.8) rectangle (11.4874,2.1474);
\fill[glowblue!28] (11.5,1.8) rectangle (11.8474,2.1474);
\fill[glowblue!28] (11.86,1.8) rectangle (12.2074,2.1474);
\fill[glowblue!28] (12.22,1.8) rectangle (12.5674,2.1474);
\fill[glowblue!62] (9.7,1.44) rectangle (10.0474,1.7874);
\fill[glowblue!62] (10.06,1.44) rectangle (10.4074,1.7874);
\fill[glowblue] (10.42,1.44) rectangle (10.7674,1.7874);
\fill[black!4] (10.78,1.44) rectangle (11.1274,1.7874);
\fill[glowblue!28] (11.14,1.44) rectangle (11.4874,1.7874);
\fill[glowblue!28] (11.5,1.44) rectangle (11.8474,1.7874);
\fill[glowblue!28] (11.86,1.44) rectangle (12.2074,1.7874);
\fill[glowblue!28] (12.22,1.44) rectangle (12.5674,1.7874);
\fill[glowblue!28] (9.7,1.08) rectangle (10.0474,1.4274);
\fill[glowblue!28] (10.06,1.08) rectangle (10.4074,1.4274);
\fill[glowblue!28] (10.42,1.08) rectangle (10.7674,1.4274);
\fill[glowblue!28] (10.78,1.08) rectangle (11.1274,1.4274);
\fill[black!4] (11.14,1.08) rectangle (11.4874,1.4274);
\fill[glowblue] (11.5,1.08) rectangle (11.8474,1.4274);
\fill[glowblue!62] (11.86,1.08) rectangle (12.2074,1.4274);
\fill[glowblue!62] (12.22,1.08) rectangle (12.5674,1.4274);
\fill[glowblue!28] (9.7,0.72) rectangle (10.0474,1.0674);
\fill[glowblue!28] (10.06,0.72) rectangle (10.4074,1.0674);
\fill[glowblue!28] (10.42,0.72) rectangle (10.7674,1.0674);
\fill[glowblue!28] (10.78,0.72) rectangle (11.1274,1.0674);
\fill[glowblue] (11.14,0.72) rectangle (11.4874,1.0674);
\fill[black!4] (11.5,0.72) rectangle (11.8474,1.0674);
\fill[glowblue!62] (11.86,0.72) rectangle (12.2074,1.0674);
\fill[glowblue!62] (12.22,0.72) rectangle (12.5674,1.0674);
\fill[glowblue!28] (9.7,0.36) rectangle (10.0474,0.7074);
\fill[glowblue!28] (10.06,0.36) rectangle (10.4074,0.7074);
\fill[glowblue!28] (10.42,0.36) rectangle (10.7674,0.7074);
\fill[glowblue!28] (10.78,0.36) rectangle (11.1274,0.7074);
\fill[glowblue!62] (11.14,0.36) rectangle (11.4874,0.7074);
\fill[glowblue!62] (11.5,0.36) rectangle (11.8474,0.7074);
\fill[black!4] (11.86,0.36) rectangle (12.2074,0.7074);
\fill[glowblue] (12.22,0.36) rectangle (12.5674,0.7074);
\fill[glowblue!28] (9.7,0) rectangle (10.0474,0.3474);
\fill[glowblue!28] (10.06,0) rectangle (10.4074,0.3474);
\fill[glowblue!28] (10.42,0) rectangle (10.7674,0.3474);
\fill[glowblue!28] (10.78,0) rectangle (11.1274,0.3474);
\fill[glowblue!62] (11.14,0) rectangle (11.4874,0.3474);
\fill[glowblue!62] (11.5,0) rectangle (11.8474,0.3474);
\fill[glowblue] (11.86,0) rectangle (12.2074,0.3474);
\fill[black!4] (12.22,0) rectangle (12.5674,0.3474);
\node[] at (11.14,-0.38) {All $3$ levels};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 5.}} Nested exchange on $8$ sites. Each pair, each group of $4$ and the entire sample contribute unit strength in the last array. Darker cells indicate stronger bonds.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremE}[Heisenberg exchange]
Take $W,W'$ on the same collection, diagonal in a common flat basis. With $z_\lambda=Nq_\lambda^* C^{\rm site} q_\lambda$ and $l_*=\max(l(W),l(W'))$ we have
$$\|W-W'\|_F\le\frac{\cosh^2|\mathbf h|}{\beta}e^{2l_*}\|z-z'\|_2$$
where the coefficient $2$ of $l_*$ is sharp even for subgroup chains. For all cosets of such a chain with equal weights at each level we have $l(W)\le3\operatorname{osc}(\beta W)/2$.
\end{theoremE}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

Here $\operatorname{osc}$ denotes spectral diameter. A separate estimate applies at zero field to negative combinations of a bounded number of flat modes with bounded coefficients after removal of the site diagonal. Whether the spectral width alone controls the inverse for arbitrary dense Heisenberg exchange remains open.

For oriented exchange on the original chain take $r\ge2$ traceless self-adjoint components $S^i$. First assume $\{S^i,S^j\}=2\delta_{ij}I$, where the braces denote the anticommutator. To the known uniform local term we add the pair Hamiltonian
$$-\frac12\sum_{x,c,i,j}J_{xc}^{ij}S_x^iS_c^j$$
with real zero-diagonal $J^{ij}\in\mathcal A$ and $J^{ji}=(J^{ij})^t$. In a quotient basis the symmetrized moments give the blocks
$$(Y_\lambda)_{ij}=q_\lambda^*C^{ij}q_\lambda,\qquad C_{xc}^{ij}=\frac12\langle\{S_x^i,S_c^j\}\rangle$$
and a unit polarization $v\in\mathbb C^r$ gives $v^*Y_\lambda v$ at each detector. Keep the character sectors separate, grouping inverse characters into orbits of size $1$ or $2$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremF}[Minimal component settings]
For this oriented exchange model with $r\ge2$ anticommuting spin components, the minimum number of common component settings in a single site quotient basis is $r(r+1)/2$. One choice consists of the coordinate vectors and $(e_i+e^{\mathrm i\pi/4}e_j)/\sqrt2$ for $i<j$. For this choice and erasures common to every setting, an orbit is incomplete if any one of its character sectors has no surviving output. Recovery holds exactly when at most one orbit is incomplete and no nonreal pair has lost both sectors.
\end{theoremF}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Components $r$} & \textcolor{glowblue}{Single axes} & \textcolor{glowblue}{Mixed axes} & \textcolor{glowblue}{Total}\\
\hline
$2$ & $2$ & $1$ & $3$\\
\hline
$3$ & $3$ & $3$ & $6$\\
\hline
$4$ & $4$ & $6$ & $10$\\
\hline
$5$ & $5$ & $10$ & $15$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 3.}} One mixed polarization per pair of components. Its relative phase $\pi/4$ is sensitive to both the real and imaginary parts.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

We can relax the anticommutation assumption to $\tau(S^iS^j)=\delta_{ij}$ for normalized trace $\tau$. Write $p=r(r+1)/2$, $a=r(r-1)/2$ and
$$B(M)=\frac12\sum_{ij}M_{ij}\{S^i,S^j\}-(Tr\,M)I,\qquad \mathcal U=(\ker B)^\perp$$
on the real symmetric coefficient matrices with Frobenius inner product. Add the unknown local term $-B(M)$ at each site with $M\in \mathcal U$ and set $u=\dim \mathcal U$. A $2$-sector orbit is one-sided if exactly one sector survives.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremG}[Exact polarization costs with local anisotropy]
For joint recovery of the pair and local coefficients, suppose erasures of whole sectors are common to all component settings. Recovery is impossible if an orbit loses both partners, if $2$ self-conjugate sectors are lost or if one self-conjugate sector is lost with $u>0$. Otherwise the minimum number of common polarizations in one quotient basis is
$$\begin{array}{|c|c|c|}\hline
\text{missing self-conjugate sectors}&\text{one-sided orbits}&\text{minimum}\\
 \hline
0&0&p\\
0&1&\max(p,u+a)\\
0&\ge2&r^2\\
1\ (u=0)&0&p\\
1\ (u=0)&\ge1&r^2\\
 \hline
\end{array}$$
For the irreducible spin $s\ge1$ normalize $S^i=J_i/\sqrt{s(s+1)/3}$. Then $u=5$, and the $3$ finite costs are $6,8,9$, respectively.
\end{theoremG}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

For example, with $3$ components, a complete conjugate pair lets us take the sum and difference of the readings to separate the real and imaginary parts. When only one member survives, the same scalar now has to probe both parts. In the spin case there are $5$ traceless symmetric and $3$ skew directions, accounting for the middle cost $5+3=8$.

If losses can depend on the polarization, we count how many individual scalar entries differ between observations from distinct thermal parameters.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremH}[Sharp distance for individual losses]
In the joint pair and local model take $L\ge p$ common polarizations. Let $w_o$ sum the detector multiplicities in orbit $o$, let $w_1\le w_2$ be the $2$ smallest such weights and $w_*$ the smallest weight of a $2$-sector orbit, or $+\infty$ if absent. The largest achievable minimum Hamming distance among labeled scalar observation vectors is
$$\begin{gathered}
d_{\rm opt}=\min\left\{d_{\rm loc},\ (w_1+w_2)(L-p+1),\ w_*(L-a+1)\right\}
\\
d_{\rm loc}=\begin{cases}L-u+1& u>0,\\+\infty&u=0\end{cases}
\end{gathered}$$
A generic polarization list attains this value. For every irreducible spin $s\ge1$ this gives $d_{\rm opt}=L-4$ in every site family above. In particular $L=6$ tolerates any one lost scalar, and $L=7$ corrects one scalar error of unknown location in exact arithmetic.
\end{theoremH}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\node[anchor=east] at (-0.23,0) {$L=6$};
\fill[black!36] (0,-0.22) rectangle (3.69,0.22);
\node[black] at (1.86,0) {$4$};
\fill[glowblue] (3.72,-0.22) rectangle (5.55,0.22);
\node[white] at (4.65,0) {$2$};
\node[anchor=east] at (-0.23,-0.6) {$L=7$};
\fill[black!36] (0,-0.82) rectangle (3.69,-0.38);
\node[black] at (1.86,-0.6) {$4$};
\fill[glowblue] (3.72,-0.82) rectangle (6.48,-0.38);
\node[white] at (5.115,-0.6) {$3$};
\node[anchor=east] at (-0.23,-1.2) {$L=8$};
\fill[black!36] (0,-1.42) rectangle (3.69,-0.98);
\node[black] at (1.86,-1.2) {$4$};
\fill[glowblue] (3.72,-1.42) rectangle (7.41,-0.98);
\node[white] at (5.58,-1.2) {$4$};
\node[anchor=east] at (-0.23,-1.8) {$L=9$};
\fill[black!36] (0,-2.02) rectangle (3.69,-1.58);
\node[black] at (1.86,-1.8) {$4$};
\fill[glowblue] (3.72,-2.02) rectangle (8.34,-1.58);
\node[white] at (6.045,-1.8) {$5$};
\node[anchor=east] at (-0.23,-2.4) {$L=10$};
\fill[black!36] (0,-2.62) rectangle (3.69,-2.18);
\node[black] at (1.86,-2.4) {$4$};
\fill[glowblue] (3.72,-2.62) rectangle (9.27,-2.18);
\node[white] at (6.51,-2.4) {$6$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 6.}} For spin $1$ the blue length is the optimal distance $L-4$. With $7$ polarizations, $3$ scalar differences suffice to correct one error of unknown location.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

To quantify the effect of small errors, define the squared gain as the minimum ratio of the squared Euclidean norm of the surviving data difference to the sum of squared Frobenius norms of the block differences over all $N$ detectors. This concerns the linear recovery of the moments. A distance $d$ is stable if the squared gain stays bounded away from zero after any $d-1$ losses, uniformly in $N$ for a fixed list.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremI}[Stable recovery]
For $L\ge p$ the optimal stable distance is $L-p+1$. Thus for spin $s\ge1$ one needs $7$ polarizations for stable recovery after one loss. For the joint spin model in a real Hadamard basis with $N$ singleton sectors and $6$ polarizations the best worst-case squared gain after one loss is the smaller root of
$$x^2-\left(\frac95+\frac1{3N}\right)x+\frac4{15N}=0$$
and is attained by the $6$ axes of an icosahedron.
\end{theoremI}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

For a list of $6$ polarizations with conjugate pairs present we also obtain the exact optimum after one loss. It depends only on $N$ and the least weight of a conjugate pair. The optimal squared gain is equivalent to $4/(27N)$ in both cases, although the lists maximizing it are different.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Sites $N$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$8$} & \textcolor{glowblue}{$16$} & \textcolor{glowblue}{$32$} & \textcolor{glowblue}{$64$}\\
\hline
Best squared gain & $0.03609$ & $0.01828$ & $0.00920$ & $0.00461$ & $0.00231$\\
\hline
$N$ times this gain & $0.14436$ & $0.14625$ & $0.14720$ & $0.14767$ & $0.14791$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 4.}} One missing scalar among $6$ polarizations in a real Hadamard basis. The gain squared decays as $1/N$ even for the best list.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The distinction between unknown and known local terms also matters. Suppose for instance that we know the coefficient $\Delta>0$ of $S^2$ on each of $3$ sites, where $S=\operatorname{diag}(1,0,-1)$. Take a common exchange $J$ with pair energy $-JS_xS_y$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremJ}[Loss of the constant sector]
The nonconstant Fourier readings determine $J$ on the whole real line exactly for
$$T\ge\frac{\Delta}{\log(1/q_c)},\qquad 768q_c^4+640q_c^3+96q_c^2=1,\quad q_c>0$$
whereas the constant reading alone suffices at every $T>0$. For quantum spin $1$ with a known axial anisotropy there are distinct exchanges giving identical complete nonconstant blocks at the same positive temperature.
\end{theoremJ}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

For the scalar model on $N\ge3$ sites with the same $\Delta$ and the same coupling $J$ on every pair, write $t=J/T$. In any quotient basis all nonconstant readings equal $y(t)=\frac12\langle(S_1-S_2)^2\rangle$. Let $T_c(N)$ be the supremum of temperatures for which these readings fail to identify $J$, with the convention $T_c(N)=0$ if there is no such temperature.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremK}[Tricritical temperature]
For each $N\ge3$ the bound $-y'(t)\ge y(t)^2$ for all $t\ge0$ holds exactly when $T\ge\Delta/\log4$. At these temperatures the nonconstant readings identify $J$ on the whole real line. Below this temperature they fail to do so even on the positive half-line for all sufficiently large $N$. More precisely,
$$e^{-\Delta/T_c(N)}=\frac14-\left(\frac34\right)^{5/3}N^{-2/3}+o(N^{-2/3})$$
so $T_c(N)$ approaches the tricritical temperature of the mean field Blume-Capel model from below.
\end{theoremK}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

The finite-order threshold for injectivity and the threshold for the differential inequality need not coincide. Already on the triangle their values are about $0.398\Delta$ and $0.721\Delta$. The second is also the sharp temperature threshold for the Griffiths-Hurst-Sherman inequality at a single site. We obtain a corresponding inverse estimate for a class of continuous spins, including the quartic single-site potentials.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (9,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.6) to (9,0.6);
\node[anchor=east] at (-0.025,0.6) {$0.1$};
\draw[black!17] (0,1.2) to (9,1.2);
\node[anchor=east] at (-0.025,1.2) {$0.2$};
\draw[black!17] (0,1.8) to (9,1.8);
\node[anchor=east] at (-0.025,1.8) {$0.3$};
\draw[black!17] (0,2.4) to (9,2.4);
\node[anchor=east] at (-0.025,2.4) {$0.4$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.25,0) to (2.25,-0.065);
\node[anchor=north] at (2.25,-0.07) {$1$};
\draw[black!55] (4.5,0) to (4.5,-0.065);
\node[anchor=north] at (4.5,-0.07) {$2$};
\draw[black!55] (6.75,0) to (6.75,-0.065);
\node[anchor=north] at (6.75,-0.07) {$3$};
\draw[black!55] (9,0) to (9,-0.065);
\node[anchor=north] at (9,-0.07) {$4$};
\draw[black!55] (0,0) to (9,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (9.02,0) {$J/T$};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,0.3996) (0.09,0.3986) (0.18,0.3976) (0.27,0.3967) (0.36,0.3959) (0.45,0.3951) (0.54,0.3945) (0.63,0.3939) (0.72,0.3933) (0.81,0.3928) (0.9,0.3924) (0.99,0.392) (1.08,0.3917) (1.17,0.3915) (1.26,0.3913) (1.35,0.3912) (1.44,0.3911) (1.53,0.3911) (1.62,0.3912) (1.71,0.3913) (1.8,0.3914) (1.89,0.3916) (1.98,0.3919) (2.07,0.3923) (2.16,0.3927) (2.25,0.3931) (2.34,0.3936) (2.43,0.3942) (2.52,0.3948) (2.61,0.3954) (2.7,0.3962) (2.79,0.3969) (2.88,0.3977) (2.97,0.3986) (3.06,0.3995) (3.15,0.4005) (3.24,0.4015) (3.33,0.4026) (3.42,0.4037) (3.51,0.4048) (3.6,0.406) (3.69,0.4072) (3.78,0.4085) (3.87,0.4097) (3.96,0.411) (4.05,0.4123) (4.14,0.4136) (4.23,0.4148) (4.32,0.4161) (4.41,0.4173) (4.5,0.4185) (4.59,0.4196) (4.68,0.4206) (4.77,0.4215) (4.86,0.4223) (4.95,0.423) (5.04,0.4234) (5.13,0.4237) (5.22,0.4237) (5.31,0.4235) (5.4,0.4229) (5.49,0.422) (5.58,0.4207) (5.67,0.419) (5.76,0.4168) (5.85,0.4141) (5.94,0.4108) (6.03,0.4069) (6.12,0.4023) (6.21,0.3971) (6.3,0.3912) (6.39,0.3845) (6.48,0.3771) (6.57,0.3689) (6.66,0.3601) (6.75,0.3505) (6.84,0.3402) (6.93,0.3293) (7.02,0.3178) (7.11,0.3058) (7.2,0.2934) (7.29,0.2807) (7.38,0.2677) (7.47,0.2546) (7.56,0.2415) (7.65,0.2283) (7.74,0.2153) (7.83,0.2026) (7.92,0.1901) (8.01,0.178) (8.1,0.1662) (8.19,0.155) (8.28,0.1442) (8.37,0.1339) (8.46,0.1242) (8.55,0.115) (8.64,0.1064) (8.73,0.0982) (8.82,0.0906) (8.91,0.0836) (9,0.077)};
\draw[glowgold,line width=1.1pt] (9.65,1.86) to (10.32,1.86);
\node[anchor=west] at (10.45,1.86) {$T/\Delta=0.3$};
\draw[sea,line width=1.1pt] plot coordinates {(0,0.8461) (0.09,0.8415) (0.18,0.8371) (0.27,0.833) (0.36,0.8291) (0.45,0.8255) (0.54,0.8222) (0.63,0.819) (0.72,0.8161) (0.81,0.8134) (0.9,0.811) (0.99,0.8087) (1.08,0.8066) (1.17,0.8048) (1.26,0.8031) (1.35,0.8016) (1.44,0.8003) (1.53,0.7991) (1.62,0.7981) (1.71,0.7973) (1.8,0.7965) (1.89,0.796) (1.98,0.7955) (2.07,0.7951) (2.16,0.7949) (2.25,0.7947) (2.34,0.7945) (2.43,0.7944) (2.52,0.7944) (2.61,0.7943) (2.7,0.7942) (2.79,0.794) (2.88,0.7938) (2.97,0.7934) (3.06,0.7929) (3.15,0.7922) (3.24,0.7913) (3.33,0.7901) (3.42,0.7885) (3.51,0.7866) (3.6,0.7842) (3.69,0.7813) (3.78,0.7779) (3.87,0.7738) (3.96,0.769) (4.05,0.7634) (4.14,0.757) (4.23,0.7497) (4.32,0.7414) (4.41,0.732) (4.5,0.7216) (4.59,0.7101) (4.68,0.6973) (4.77,0.6834) (4.86,0.6683) (4.95,0.6521) (5.04,0.6347) (5.13,0.6162) (5.22,0.5968) (5.31,0.5764) (5.4,0.5552) (5.49,0.5333) (5.58,0.5108) (5.67,0.488) (5.76,0.4649) (5.85,0.4417) (5.94,0.4186) (6.03,0.3956) (6.12,0.373) (6.21,0.3509) (6.3,0.3293) (6.39,0.3084) (6.48,0.2882) (6.57,0.2688) (6.66,0.2503) (6.75,0.2327) (6.84,0.216) (6.93,0.2002) (7.02,0.1854) (7.11,0.1714) (7.2,0.1583) (7.29,0.1461) (7.38,0.1348) (7.47,0.1242) (7.56,0.1144) (7.65,0.1052) (7.74,0.0968) (7.83,0.089) (7.92,0.0818) (8.01,0.0752) (8.1,0.0691) (8.19,0.0635) (8.28,0.0583) (8.37,0.0535) (8.46,0.0491) (8.55,0.0451) (8.64,0.0414) (8.73,0.038) (8.82,0.0349) (8.91,0.032) (9,0.0294)};
\draw[sea,line width=1.1pt] (9.65,1.32) to (10.32,1.32);
\node[anchor=west] at (10.45,1.32) {$T/\Delta=0.4$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.1857) (0.09,2.1541) (0.18,2.1233) (0.27,2.0931) (0.36,2.0634) (0.45,2.0343) (0.54,2.0057) (0.63,1.9775) (0.72,1.9497) (0.81,1.9221) (0.9,1.8948) (0.99,1.8677) (1.08,1.8407) (1.17,1.8136) (1.26,1.7865) (1.35,1.7592) (1.44,1.7316) (1.53,1.7036) (1.62,1.6751) (1.71,1.6461) (1.8,1.6165) (1.89,1.586) (1.98,1.5547) (2.07,1.5225) (2.16,1.4893) (2.25,1.455) (2.34,1.4197) (2.43,1.3831) (2.52,1.3455) (2.61,1.3067) (2.7,1.2668) (2.79,1.2259) (2.88,1.184) (2.97,1.1413) (3.06,1.0978) (3.15,1.0537) (3.24,1.0093) (3.33,0.9646) (3.42,0.9198) (3.51,0.8752) (3.6,0.8309) (3.69,0.7872) (3.78,0.7441) (3.87,0.702) (3.96,0.6609) (4.05,0.6211) (4.14,0.5825) (4.23,0.5454) (4.32,0.5098) (4.41,0.4758) (4.5,0.4433) (4.59,0.4125) (4.68,0.3834) (4.77,0.3559) (4.86,0.33) (4.95,0.3057) (5.04,0.2829) (5.13,0.2616) (5.22,0.2417) (5.31,0.2232) (5.4,0.206) (5.49,0.19) (5.58,0.1751) (5.67,0.1614) (5.76,0.1487) (5.85,0.1369) (5.94,0.126) (6.03,0.116) (6.12,0.1068) (6.21,0.0982) (6.3,0.0904) (6.39,0.0831) (6.48,0.0765) (6.57,0.0703) (6.66,0.0647) (6.75,0.0595) (6.84,0.0547) (6.93,0.0503) (7.02,0.0463) (7.11,0.0426) (7.2,0.0392) (7.29,0.036) (7.38,0.0331) (7.47,0.0305) (7.56,0.028) (7.65,0.0258) (7.74,0.0237) (7.83,0.0218) (7.92,0.0201) (8.01,0.0185) (8.1,0.017) (8.19,0.0157) (8.28,0.0144) (8.37,0.0133) (8.46,0.0122) (8.55,0.0113) (8.64,0.0104) (8.73,0.0095) (8.82,0.0088) (8.91,0.0081) (9,0.0075)};
\draw[glowblue,line width=1.1pt] (9.65,0.78) to (10.32,0.78);
\node[anchor=west] at (10.45,0.78) {$T/\Delta=0.8$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 7.}} Nonconstant reading on a triangle. At $T/\Delta=0.3$, the values for $J/T=0,0.65,2.3$ are about $0.06660,0.06518,0.07062$. Even this small dip makes the inverse ambiguous.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The paper is organized as follows. Sections 1-2 treat scalar exchange and stability in flat bases. Sections 3-5 concern Walsh measurements, Heisenberg interactions and backup masks. Sections 6-8 give the polarization costs and loss thresholds for oriented exchange and quadrupoles. Sections 9-10 study local response and the role of temperature. Section 11 optimizes the polarization lists and treats errors in pooled data. Section 12 gives the computational checks.

\medskip
\noindent\textit{Acknowledgments.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{Symmetry and exchange in a flat basis}\label{frame}

An unnormalized complex Hadamard matrix $H$ of order $N$ has entries of modulus one and satisfies $HH^*=NI$. Fix a column $\mu$ and form the orthonormal basis
$$q_\lambda=N^{-1/2} H_{:,\lambda}\overline{H_{:,\mu}}$$
with entrywise multiplication. A detector returns $q_\lambda^* Cq_\lambda$ for an uncentered moment matrix $C$. The anchor $\mu$ itself produces the constant vector. A full setting gives all $N$ detector values. Each value is an expectation and may require many repetitions.

For a scalar spin measurement the distinction between a connected correlation and the moment $C$ matters. A site with mean $m_x$ contributes to $q^*Cq$ through $|q^*m|^2$ as well as through the variance. In a field we must retain both terms. In particular, at the constant detector we obtain
$$q_\mu^*Cq_\mu=\frac1N\left\langle\left(\sum_x S_x\right)^2\right\rangle$$
whenever $C_{xy}=\langle S_x S_y\rangle$. This is the squared magnetization divided by the number of sites, averaged over the thermal state.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,2.1375) rectangle (0.6876,2.8251);
\fill[glowblue] (0.7125,2.1375) rectangle (1.4001,2.8251);
\fill[glowblue] (1.425,2.1375) rectangle (2.1126,2.8251);
\fill[glowblue] (2.1375,2.1375) rectangle (2.8251,2.8251);
\fill[glowblue] (0,1.425) rectangle (0.6876,2.1126);
\fill[glowgold] (0.7125,1.425) rectangle (1.4001,2.1126);
\fill[glowblue] (1.425,1.425) rectangle (2.1126,2.1126);
\fill[glowgold] (2.1375,1.425) rectangle (2.8251,2.1126);
\fill[glowblue] (0,0.7125) rectangle (0.6876,1.4001);
\fill[glowblue] (0.7125,0.7125) rectangle (1.4001,1.4001);
\fill[glowgold] (1.425,0.7125) rectangle (2.1126,1.4001);
\fill[glowgold] (2.1375,0.7125) rectangle (2.8251,1.4001);
\fill[glowblue] (0,0) rectangle (0.6876,0.6876);
\fill[glowgold] (0.7125,0) rectangle (1.4001,0.6876);
\fill[glowgold] (1.425,0) rectangle (2.1126,0.6876);
\fill[glowblue] (2.1375,0) rectangle (2.8251,0.6876);
\node[] at (1.425,-0.37) {Walsh table};
\fill[glowblue] (4.3333,2.1375) rectangle (5.0209,2.8251);
\fill[glowblue] (5.0458,2.1375) rectangle (5.7334,2.8251);
\fill[glowblue] (5.7583,2.1375) rectangle (6.4459,2.8251);
\fill[glowblue] (6.4708,2.1375) rectangle (7.1584,2.8251);
\fill[glowgold] (4.3333,1.425) rectangle (5.0209,2.1126);
\fill[glowblue] (5.0458,1.425) rectangle (5.7334,2.1126);
\fill[glowgold] (5.7583,1.425) rectangle (6.4459,2.1126);
\fill[glowblue] (6.4708,1.425) rectangle (7.1584,2.1126);
\fill[glowblue] (4.3333,0.7125) rectangle (5.0209,1.4001);
\fill[glowblue] (5.0458,0.7125) rectangle (5.7334,1.4001);
\fill[glowgold] (5.7583,0.7125) rectangle (6.4459,1.4001);
\fill[glowgold] (6.4708,0.7125) rectangle (7.1584,1.4001);
\fill[glowgold] (4.3333,0) rectangle (5.0209,0.6876);
\fill[glowblue] (5.0458,0) rectangle (5.7334,0.6876);
\fill[glowblue] (5.7583,0) rectangle (6.4459,0.6876);
\fill[glowgold] (6.4708,0) rectangle (7.1584,0.6876);
\node[] at (5.7583,-0.37) {Anchor $1$};
\fill[glowblue] (8.6667,2.1375) rectangle (9.3542,2.8251);
\fill[glowblue] (9.3792,2.1375) rectangle (10.0667,2.8251);
\fill[glowblue] (10.0917,2.1375) rectangle (10.7792,2.8251);
\fill[glowblue] (10.8042,2.1375) rectangle (11.4917,2.8251);
\fill[glowgold] (8.6667,1.425) rectangle (9.3542,2.1126);
\fill[glowblue] (9.3792,1.425) rectangle (10.0667,2.1126);
\fill[glowgold] (10.0917,1.425) rectangle (10.7792,2.1126);
\fill[glowblue] (10.8042,1.425) rectangle (11.4917,2.1126);
\fill[glowgold] (8.6667,0.7125) rectangle (9.3542,1.4001);
\fill[glowgold] (9.3792,0.7125) rectangle (10.0667,1.4001);
\fill[glowblue] (10.0917,0.7125) rectangle (10.7792,1.4001);
\fill[glowblue] (10.8042,0.7125) rectangle (11.4917,1.4001);
\fill[glowblue] (8.6667,0) rectangle (9.3542,0.6876);
\fill[glowgold] (9.3792,0) rectangle (10.0667,0.6876);
\fill[glowgold] (10.0917,0) rectangle (10.7792,0.6876);
\fill[glowblue] (10.8042,0) rectangle (11.4917,0.6876);
\node[] at (10.0917,-0.37) {Anchor $3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 8.}} Taking a quotient on $4$ sites. Blue is $+1$, gold is $-1$. In each new table the column used as anchor is constant after the change. Labels start at $0$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Let $X$ be a finite abelian group of order $N\ge2$ with a strict chain $0=K_0<K_1<\ldots<K_n=X$. Put $v(s)=\min\{j:s\in K_j\}$. The color of $s\ne0$ is $(k,s+K_{k-1})$ for $k=v(s)$, with zero a separate color. Write $\mathcal{A}$ for the matrices whose entries $A_{xc}$ depend only on the color of $x-c$. For columns $\lambda\in\widehat X$ use the layered Fourier family
$$H_{x\lambda}=\lambda(x)\prod_{j=1}^{n-1} t^j_{x+K_j,\lambda|_{K_j}}$$
The phases for distinct triples of indices are independent and uniform on the circle or on the $q$th roots of unity with $q\ge3$.

Take $G=\mathbb F_2^r$ with $m=2^r\ge4$, and label the $N=m^2$ sites by $X=G^2$. Put $w_u(a)=(-1)^{a\cdot u}$. For each unordered pair of elements of $G$, including a repeated element, choose a phase $z_{ij}=z_{ji}$. The ordinary Walsh matrix of \cite{HB} has blocks
$$(H_z)_{ij}=z_{ij}w_{i+j}w_{i+j}^t,\qquad (H_z)_{ia,jd}=(-1)^{(a+d)\cdot(i+j)}z_{ij}$$
Thus the $m(m+1)/2$ parameters multiply fixed blocks of rank one.

Fix distinct coordinate vectors $s,t$, set $h=s+t$, and let $p(a)=s$ if $a\cdot h=0$ and $p(a)=t$ otherwise. The switched matrix is
$$(H'_z)_{ia,jd}=(-1)^{(a+d)\cdot(i+j)}\begin{cases}
z_{0,p(a)} & i=0,\ j\in\{s,t\}\\
z_{0,p(d)} & j=0,\ i\in\{s,t\}\\
z_{ij} & \text{otherwise}
\end{cases}$$
For example, in the blocks $(0,s),(0,t)$ the ordinary phases are $z_{0s},z_{0t}$ on every row. After the switch the $2$ phases agree on each row, and their common value depends on its parity.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,1.8) rectangle (1.91,2.35);
\node[white] at (0.965,2.065) {$z_{0s}$};
\fill[glowgold] (1.98,1.8) rectangle (3.89,2.35);
\node[white] at (2.945,2.065) {$z_{0t}$};
\node[anchor=east] at (-0.24,2.065) {$00$};
\fill[glowblue] (0,1.19) rectangle (1.91,1.74);
\node[white] at (0.965,1.455) {$z_{0s}$};
\fill[glowgold] (1.98,1.19) rectangle (3.89,1.74);
\node[white] at (2.945,1.455) {$z_{0t}$};
\node[anchor=east] at (-0.24,1.455) {$01$};
\fill[glowblue] (0,0.58) rectangle (1.91,1.13);
\node[white] at (0.965,0.845) {$z_{0s}$};
\fill[glowgold] (1.98,0.58) rectangle (3.89,1.13);
\node[white] at (2.945,0.845) {$z_{0t}$};
\node[anchor=east] at (-0.24,0.845) {$10$};
\fill[glowblue] (0,-0.03) rectangle (1.91,0.52);
\node[white] at (0.965,0.235) {$z_{0s}$};
\fill[glowgold] (1.98,-0.03) rectangle (3.89,0.52);
\node[white] at (2.945,0.235) {$z_{0t}$};
\node[anchor=east] at (-0.24,0.235) {$11$};
\node[] at (1.94,-0.44) {Original};
\fill[glowblue] (6.6,1.8) rectangle (8.51,2.35);
\node[white] at (7.565,2.065) {$z_{0s}$};
\fill[glowblue] (8.58,1.8) rectangle (10.49,2.35);
\node[white] at (9.545,2.065) {$z_{0s}$};
\node[anchor=east] at (6.36,2.065) {$00$};
\fill[glowgold] (6.6,1.19) rectangle (8.51,1.74);
\node[white] at (7.565,1.455) {$z_{0t}$};
\fill[glowgold] (8.58,1.19) rectangle (10.49,1.74);
\node[white] at (9.545,1.455) {$z_{0t}$};
\node[anchor=east] at (6.36,1.455) {$01$};
\fill[glowgold] (6.6,0.58) rectangle (8.51,1.13);
\node[white] at (7.565,0.845) {$z_{0t}$};
\fill[glowgold] (8.58,0.58) rectangle (10.49,1.13);
\node[white] at (9.545,0.845) {$z_{0t}$};
\node[anchor=east] at (6.36,0.845) {$10$};
\fill[glowblue] (6.6,-0.03) rectangle (8.51,0.52);
\node[white] at (7.565,0.235) {$z_{0s}$};
\fill[glowblue] (8.58,-0.03) rectangle (10.49,0.52);
\node[white] at (9.545,0.235) {$z_{0s}$};
\node[anchor=east] at (6.36,0.235) {$11$};
\node[] at (8.54,-0.44) {Switched};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 9.}} The $2$ blocks of the top row that exchange phases. Here $s,t$ are the $2$ binary coordinate vectors. The odd rows select the gold phase.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

To see why these tables commute within each family, put $g_{ij}=m^{-1/2}e_i\otimes w_{i+j}$, with $e_i$ the coordinate vectors in $\mathbb C^G$. In this orthonormal basis $H_z/m$ sends $g_{ij}$ to $z_{ij}g_{ji}$. Thus the action on each pair is a phase times a fixed interchange. For $H'_z/m$ the same rule holds after replacing $g_{0s},g_{0t}$ by their normalized sum and difference, and doing the same for $g_{s0},g_{t0}$. Indeed $w_t(a)=(-1)^{a\cdot h}w_s(a)$, so the sum and difference select exactly the $2$ row parities.

Choose the phases independently and uniformly on the circle or on the $q$th roots of unity with $q\ge3$. The row signs $(-1)^{a\cdot i}$ cancel in each quotient. Removing the column signs $(-1)^{d\cdot j}$ only changes the sign of a basis vector. We can therefore use the simpler sign $(-1)^{a\cdot j+i\cdot d}$ for the measurements. With $B=\{0\}\times G$ the chains are
$$0<B<X,\qquad 0<\{0\}\times h^\perp<B<\langle h\rangle\times G<X$$
for the ordinary and switched tables, respectively.

For a matrix $A$, orthogonal projection in Hilbert-Schmidt norm onto the matrices diagonal in a chosen quotient basis is
$$\mathcal{D}_{H,\mu}(A)=\sum_\lambda(q_\lambda^*Aq_\lambda)q_\lambda q_\lambda^*$$
where the vector $q_\lambda$ is formed with anchor $\mu$.

This formula has a direct experimental meaning. We keep the individual intensities, erase the cross terms between distinct output amplitudes, and transform back. To see which information can survive, let $Q$ have columns $q_\lambda$. Then
$$\|A-\mathcal D_{H,\mu}(A)\|_F^2=\sum_{\lambda\ne\nu}|(Q^*AQ)_{\lambda\nu}|^2$$
by unitary invariance. A symmetry placing the unknown moment matrix in the common diagonal space therefore eliminates exactly the unobserved part of the measurement.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}
Every quotient basis in each of these families diagonalizes its color algebra $\mathcal A$. Besides the constant line, there is one common eigenspace of dimension $N/|K_j|$ for each nontrivial character of $K_j/K_{j-1}$ at each level $j$. For real symmetric matrices inverse characters have the same eigenvalue.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Write $\mathcal T$ for the average of $\mathcal D_{H,\mu}$ over the given phases and a uniform anchor. The fixed space calculation in \cite{HM1} says that $\mathcal T A=A$ precisely when $A_{xc}$ is constant on each color of $x-c$. To pass from this average to a single basis, use orthogonality of the projections to write
$$E\|A-\mathcal D_{H,\mu}A\|_F^2=\|A\|_F^2-\langle \mathcal T A,A\rangle$$
The right side vanishes for $A\in\mathcal A$.

By continuity every table in the support and every anchor diagonalize $A$ in the quotient basis.

A matrix in $\mathcal{A}$ is convolution by a function constant on the stated colors. The characters of $X$ diagonalize every such matrix. At a nonidentity character with first nontrivial restriction at $K_j$, the eigenvalue only uses its restriction to $K_j/K_{j-1}$. Indeed summing the character over a color of higher level gives zero, and all lower levels contribute their full masses. This gives one sector of multiplicity $N/|K_j|$ per nontrivial quotient character, in addition to the one-dimensional constant sector.

Every quotient character extends to $X$ by choosing roots successively when adjoining single elements. Counting the extensions gives the stated multiplicity. The number of sectors equals the number of colors, so all sector scalars are available independently by dimension.

Real symmetric matrices require real scalars equal on inverse characters. This merges exactly the inversion orbits. The diagonal of each such matrix is constant, and setting it to zero removes one real dimension.
\end{proof}

Every quotient basis diagonalizes $\mathcal{A}$, so each of its vectors belongs to an individual sector. Its sector can be determined in advance from the matrix. The counts are independent of the anchor or the chosen table.

For the independent layered family the label can also be read from $\lambda\mu^{-1}$. If its first nontrivial restriction is at $K_j$, only levels at least $j$ can contribute extra phases to $q_\lambda$. Those phases are constant on $K_j$ cosets and cannot change that restriction. The transfer spectra for small chains and the $2$ Walsh families are checked in \texttt{check\_X.py}.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\node[anchor=east] at (-0.23,0) {$K_j$ of order $2$};
\fill[glowblue] (0,-0.22) rectangle (8.69,0.22);
\node[white] at (4.36,0) {$8$};
\node[anchor=east] at (-0.23,-0.6) {$K_j$ of order $4$};
\fill[glowblue] (0,-0.82) rectangle (4.33,-0.38);
\node[white] at (2.18,-0.6) {$4$};
\node[anchor=east] at (-0.23,-1.2) {$K_j$ of order $8$};
\fill[glowblue] (0,-1.42) rectangle (2.15,-0.98);
\node[white] at (1.09,-1.2) {$2$};
\node[anchor=east] at (-0.23,-1.8) {$K_j$ of order $16$};
\fill[glowblue] (0,-2.02) rectangle (1.06,-1.58);
\node[white] at (0.545,-1.8) {$1$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 10.}} Each nontrivial character of a binary quotient occurs $16/|K_j|$ times. The $15$ columns accounted for here omit the constant column.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{Inverting thermal exchange.}

On each site place the same finite-dimensional complex space of dimension $d_0$ and self-adjoint matrices $H_0,S$, where $Tr\, S=0$ and $\sigma^2=Tr(S^2)/d_0>0$. At known inverse temperature $\beta>0$ take
$$H_J=\sum_x H_{0,x}-\frac12\sum_{x,c}J_{xc}S_xS_c,\qquad C_{xc}(J)=\frac{Tr(S_xS_c e^{-\beta H_J})}{Tr(e^{-\beta H_J})}$$
The unknown $J\in\mathcal{A}$ is real symmetric with zero diagonal. All other inputs are known. The $N$ readings in one setting are $q_\lambda^*C(J)q_\lambda$, where $q_\lambda=N^{-1/2}H_{:,\lambda}\overline{H_{:,\mu}}$ for a fixed column $\mu$ and any matrix $H$ in the relevant family.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Exchange recovery]\label{c}
One such setting determines $J$ for any of the families above, with arbitrary $H_0$, including $[H_0,S]\ne0$. For $2$ admissible couplings and the corresponding vectors $y,y'$ of readings,
$$\|J-J'\|_F\le \frac{e^{\beta R}}{\beta\sigma^4}\|y-y'\|_2, \qquad R=\max(\operatorname{osc} H_J,\operatorname{osc} H_{J'})$$
where $\operatorname{osc}$ is spectral diameter. Suppose in addition $S^2=I$. For each $j$ form a sector for each inversion orbit $O$ of nontrivial characters of $K_j/K_{j-1}$, of size $n_{j,O}=|O|N/|K_j|$ in the output. Include the constant sector of size one. The data remain injective under erasure exactly when at most one sector is completely lost.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Translations of $X$ and independent translations inside individual cosets of every $K_i$ preserve all pair colors. A difference with endpoints in distinct cosets of $K_i$ has level above $i$ and its color is unchanged by adding an element of $K_i$. These permutations are transitive on each pair color. First match the initial points by a translation. For a nonzero difference of level $j$, match the remaining point by a translation in its own $K_{j-1}$ coset, which excludes the initial point. Consequently any matrix invariant under these permutations belongs to $\mathcal{A}$.

These site permutations act by ordinary tensor-factor permutations in the scalar Hamiltonian of this section. They preserve $H_J$ and hence the Gibbs state. It follows that $C(J)\in\mathcal{A}$. This argument uses classical transitivity on each color. It avoids assuming that the full noncommutative permutation symmetry automatically acts on the local spin tensor product. Since the quotient basis diagonalizes these matrices, we have
$$C(J)=\sum_\lambda y_\lambda q_\lambda q_\lambda^*,\qquad \|C(J)-C(J')\|_F=\|y-y'\|_2$$
by orthonormality of the basis.

For a real symmetric zero-diagonal $A$ let $B_A=\frac12\sum A_{xc}S_xS_c$ and $F(J)=\beta^{-1}\log Tr\, e^{-\beta H_J}$. With $\rho$ the Gibbs density matrix and $B^\circ=B_A-Tr(\rho B_A)I$,
$$DF(J)[A]=\frac12\langle A,C(J)\rangle_F,\quad D^2 F(J)[A,A]=\beta\int_0^1Tr(\rho^u B^\circ \rho^{1-u} B^\circ)\,du$$
These identities follow by differentiating the trace and using
$$D e^M[L]=\int_0^1 e^{uM}L e^{(1-u)M}\,du$$
which follows by expansion in powers of $M$.

In a basis diagonalizing $\rho$, each squared absolute entry of $B^\circ$ in the integral has weight at least $\lambda_{\min}(\rho)$. On the segment joining $J,J'$ this is at least $d_0^{-N}e^{-\beta R}$ by convexity of spectral diameter. The normalized trace of $B_A$ is zero, so centering in the thermal state cannot lower its unweighted squared norm. Moreover
$$d_0^{-N}Tr\, B_A^2=\frac12\sigma^4\|A\|_F^2$$
This follows by expanding over unordered pairs. Different pairs leave at least one trace of $S$.

Integrate the Hessian lower bound with $A=J'-J$ along the segment and apply Cauchy-Schwarz to the derivative difference. This gives the claimed estimate. For exact admissible data the coupling is equivalently the unique minimizer on the exchange space of $F(K)-\frac12\langle K,C(J)\rangle_F$.

If $S^2=I$, the sector readings $y_a$ obey $\sum_a n_a y_a=N$. Here $a$ labels the merged sectors and $n_a$ their multiplicities. Knowing all sectors except one therefore suffices.

Conversely the map from exchange coefficients to sector readings has everywhere injective derivative by the positive Hessian. Its domain has dimension one less than the number of merged sectors and its range lies in the indicated affine hyperplane of the same dimension. By the inverse function theorem its image is relatively open. If $2$ sectors are missing, opposite variations of their weighted values preserve the data and can be made arbitrarily small within this image. This proves failure of even local identification.
\end{proof}

For the ordinary Walsh table there are $m$ sectors of size one and $m-1$ of size $m$. For the switched table the sizes and their counts are
$$\begin{array}{|c|cccc|}\hline
\text{size}&1&m/2&m&2m\\
 \hline
\text{count}&m/2&1&1&m/2-1\\
 \hline
\end{array}$$
Thus the numbers of independent real couplings are $2m-2$ and $m$. Repeating a setting in different quotient bases does not change the multiset of sector multiplicities. With $L$ complete settings the smallest number of erased scalar readings causing failure is $L$ times the sum of the 2 smallest sector sizes, in particular $2L$ for either Walsh table. This statement assumes known output labels.

Consider the switched array of order $16$. The $5$ common values occur with multiplicities $1,1,2,4,8$. Losing the $8$ outputs in the last sector leaves only half the apparatus working, but the trace still supplies the missing value when $S^2=I$. Losing just the $2$ singleton outputs is worse. Their sum survives, while their difference is undetermined.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,-0) rectangle (0.52,0.45);
\fill[glowgold] (0.59,-0) rectangle (1.11,0.45);
\fill[sea] (1.18,-0) rectangle (1.7,0.45);
\fill[sea] (1.77,-0) rectangle (2.29,0.45);
\fill[violetink] (2.36,-0) rectangle (2.88,0.45);
\fill[violetink] (2.95,-0) rectangle (3.47,0.45);
\fill[violetink] (3.54,-0) rectangle (4.06,0.45);
\fill[violetink] (4.13,-0) rectangle (4.65,0.45);
\fill[black!8] (4.72,-0) rectangle (5.24,0.45);
\node[black!65] at (4.98,0.225) {$\times$};
\fill[black!8] (5.31,-0) rectangle (5.83,0.45);
\node[black!65] at (5.57,0.225) {$\times$};
\fill[black!8] (5.9,-0) rectangle (6.42,0.45);
\node[black!65] at (6.16,0.225) {$\times$};
\fill[black!8] (6.49,-0) rectangle (7.01,0.45);
\node[black!65] at (6.75,0.225) {$\times$};
\fill[black!8] (7.08,-0) rectangle (7.6,0.45);
\node[black!65] at (7.34,0.225) {$\times$};
\fill[black!8] (7.67,-0) rectangle (8.19,0.45);
\node[black!65] at (7.93,0.225) {$\times$};
\fill[black!8] (8.26,-0) rectangle (8.78,0.45);
\node[black!65] at (8.52,0.225) {$\times$};
\fill[black!8] (8.85,-0) rectangle (9.37,0.45);
\node[black!65] at (9.11,0.225) {$\times$};
\node[anchor=west] at (9.8,0.22) {Unique};
\fill[black!8] (0,-0.64) rectangle (0.52,-0.19);
\node[black!65] at (0.26,-0.415) {$\times$};
\fill[black!8] (0.59,-0.64) rectangle (1.11,-0.19);
\node[black!65] at (0.85,-0.415) {$\times$};
\fill[sea] (1.18,-0.64) rectangle (1.7,-0.19);
\fill[sea] (1.77,-0.64) rectangle (2.29,-0.19);
\fill[violetink] (2.36,-0.64) rectangle (2.88,-0.19);
\fill[violetink] (2.95,-0.64) rectangle (3.47,-0.19);
\fill[violetink] (3.54,-0.64) rectangle (4.06,-0.19);
\fill[violetink] (4.13,-0.64) rectangle (4.65,-0.19);
\fill[glowblue!45] (4.72,-0.64) rectangle (5.24,-0.19);
\fill[glowblue!45] (5.31,-0.64) rectangle (5.83,-0.19);
\fill[glowblue!45] (5.9,-0.64) rectangle (6.42,-0.19);
\fill[glowblue!45] (6.49,-0.64) rectangle (7.01,-0.19);
\fill[glowblue!45] (7.08,-0.64) rectangle (7.6,-0.19);
\fill[glowblue!45] (7.67,-0.64) rectangle (8.19,-0.19);
\fill[glowblue!45] (8.26,-0.64) rectangle (8.78,-0.19);
\fill[glowblue!45] (8.85,-0.64) rectangle (9.37,-0.19);
\node[anchor=west] at (9.8,-0.42) {Ambiguous};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 11.}} The location of the dead detectors matters more than their number. Crosses denote missing outputs, in sector order.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

For general $S$ one still has injectivity when every sector survives, but one cannot impose the trace equation without further information. The program \texttt{check\_X.py} treats the single-output losses with a noncommuting local field. For finite spin examples and thermal derivatives we also use \texttt{check\_IX.py}.

We next remove the group assumption. For a fixed quotient basis of an arbitrary complex Hadamard matrix of order $N$, join $j$ and $k$ when $q_j^tq_k\ne0$. Let $\mathcal D$ be the set of connected components of this graph. The constant vector is always isolated from the other vectors.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Exchange in a Hadamard basis]\label{quot}
The real symmetric zero-diagonal matrices diagonalized by this basis are exactly
$$J=\sum_{D\in\mathcal D}a_D E_D,\qquad E_D=\sum_{j\in D}q_jq_j^*,\qquad \sum_D |D|a_D=0$$
with real $a_D$. For any known base Hamiltonian and scalar exchange in this space, the sums $s_D=\sum_{j\in D}q_j^*C(J)q_j$ determine $J$. The estimate of Theorem~\ref{c} holds with data norm
$$\left(\sum_D |s_D-s'_D|^2/|D|\right)^{1/2}$$
and for $S^2=I$ the sums tolerate the loss of any one component, but never $2$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
A self-adjoint matrix with eigenvectors $q_j$ and eigenvalues $a_j$ is real precisely when it takes $\bar q_k$ to $a_k\bar q_k$ for every $k$. Expansion in the original basis makes this equivalent to $a_j=a_k$ whenever $q_j^*\bar q_k\ne0$. Thus the eigenvalues are constant on the components and the $E_D$ are real. Flatness gives $(E_D)_{xx}=|D|/N$, proving the diagonal condition.

The difference $A=J'-J$ has squared Frobenius norm $\sum_D |D|(a'_D-a_D)^2$. Differentiating the pressure gives
$$2(DF(J')-DF(J))[A]=\sum_D(a'_D-a_D)(s'_D-s_D)$$
even when $C(J)$ has off-diagonal entries in the quotient basis. The Hessian bound of Theorem~\ref{c} uses only the spectral diameter and the trace of the squared perturbation. Apply it here and use weighted Cauchy-Schwarz on the right.

For $S^2=I$ the sums add up to $N$. The derivative is injective by the bound just proved, and the domain has dimension $\#\mathcal D-1$. Relative openness in this hyperplane gives the assertion about $2$ losses.
\end{proof}

For a real Hadamard matrix all components are singletons. This gives $N-1$ independent exchange coefficients for every choice of anchor. For a Fourier matrix the components are the orbits of inversion on characters, after division by the anchor. In the general case one must distinguish the loss of a sum from the loss of one of its summands.

For instance, take the first column as anchor in the Hadamard matrix
$$H(z)=\begin{pmatrix}
1&1&1&1\\
1&1&-1&-1\\
1&-1&z&-z\\
1&-1&-z&z
\end{pmatrix},\qquad |z|=1$$
and number columns from $1$. The last $2$ quotient vectors satisfy $q_3^tq_4=(1-z^2)/2$. The first $2$ are real and orthogonal to the others. Thus there are $3$ free parameters at $z=\pm1$ and only $2$ at every other phase. There the exchange space itself stays fixed, since $E_{\{3,4\}}=I-q_1q_1^t-q_2q_2^t$.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (9,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,1.2) to (9,1.2);
\node[anchor=east] at (-0.025,1.2) {$0.5$};
\draw[black!17] (0,2.4) to (9,2.4);
\node[anchor=east] at (-0.025,2.4) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.25,0) to (2.25,-0.065);
\node[anchor=north] at (2.25,-0.07) {$0.5$};
\draw[black!55] (4.5,0) to (4.5,-0.065);
\node[anchor=north] at (4.5,-0.07) {$1$};
\draw[black!55] (6.75,0) to (6.75,-0.065);
\node[anchor=north] at (6.75,-0.07) {$1.5$};
\draw[black!55] (9,0) to (9,-0.065);
\node[anchor=north] at (9,-0.07) {$2$};
\draw[black!55] (0,0) to (9,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (9.02,0) {$\theta/\pi$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0) (0.09,0.0095) (0.18,0.0377) (0.27,0.0843) (0.36,0.1484) (0.45,0.2292) (0.54,0.3252) (0.63,0.4351) (0.72,0.557) (0.81,0.6891) (0.9,0.8292) (0.99,0.9751) (1.08,1.1247) (1.17,1.2753) (1.26,1.4249) (1.35,1.5708) (1.44,1.7109) (1.53,1.843) (1.62,1.9649) (1.71,2.0748) (1.8,2.1708) (1.89,2.2516) (1.98,2.3157) (2.07,2.3623) (2.16,2.3905) (2.25,2.4) (2.34,2.3905) (2.43,2.3623) (2.52,2.3157) (2.61,2.2516) (2.7,2.1708) (2.79,2.0748) (2.88,1.9649) (2.97,1.843) (3.06,1.7109) (3.15,1.5708) (3.24,1.4249) (3.33,1.2753) (3.42,1.1247) (3.51,0.9751) (3.6,0.8292) (3.69,0.6891) (3.78,0.557) (3.87,0.4351) (3.96,0.3252) (4.05,0.2292) (4.14,0.1484) (4.23,0.0843) (4.32,0.0377) (4.41,0.0095) (4.5,0) (4.59,0.0095) (4.68,0.0377) (4.77,0.0843) (4.86,0.1484) (4.95,0.2292) (5.04,0.3252) (5.13,0.4351) (5.22,0.557) (5.31,0.6891) (5.4,0.8292) (5.49,0.9751) (5.58,1.1247) (5.67,1.2753) (5.76,1.4249) (5.85,1.5708) (5.94,1.7109) (6.03,1.843) (6.12,1.9649) (6.21,2.0748) (6.3,2.1708) (6.39,2.2516) (6.48,2.3157) (6.57,2.3623) (6.66,2.3905) (6.75,2.4) (6.84,2.3905) (6.93,2.3623) (7.02,2.3157) (7.11,2.2516) (7.2,2.1708) (7.29,2.0748) (7.38,1.9649) (7.47,1.843) (7.56,1.7109) (7.65,1.5708) (7.74,1.4249) (7.83,1.2753) (7.92,1.1247) (8.01,0.9751) (8.1,0.8292) (8.19,0.6891) (8.28,0.557) (8.37,0.4351) (8.46,0.3252) (8.55,0.2292) (8.64,0.1484) (8.73,0.0843) (8.82,0.0377) (8.91,0.0095) (9,0)};
\draw[glowblue,line width=1.1pt] (9.65,1.32) to (10.32,1.32);
\node[anchor=west] at (10.45,1.32) {$|q_3^tq_4|^2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 12.}} For $z=e^{\mathrm i\theta}$ the last $2$ columns become linked as soon as the squared overlap is positive. They decouple again at $\theta=\pi$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

For a real matrix the number $N-1$ of parameters is the same as for the Walsh table. The relations between the bonds can be very different.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Distinct bonds]
Take a real Hadamard matrix of order $N>4$ with $N=4\ (8)$. In the exchange space of Theorem~\ref{quot} a generic choice of the $N-1$ coefficients gives $N(N-1)/2$ different off-diagonal entries on unordered pairs.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Write $h_x$ for the rows of the sign matrix $\sqrt N(q_1,\ldots,q_N)$. In the eigenvalue coordinates $a$ the bond $J_{xy}$ is the linear form
$$J_{xy}=\frac1N\sum_j a_j h_x(j)h_y(j),\qquad \sum_j a_j=0$$
whose coefficient vector has sum zero for $x\ne y$. Thus $2$ forms agree identically only when the corresponding entrywise row products coincide. Pairs with one endpoint in common must then be identical.

Suppose $4$ distinct rows give such an equality. Multiply each column by its entry in the first of these rows. The $4$ rows become $\mathbf1,u,v,uv$. By orthogonality the $4$ sign patterns of $(u,v)$ occur $N/4$ times each. A further row is orthogonal to $\mathbf1,u,v,uv$, so its sum within each pattern vanishes by inversion of the Walsh table of order $4$. This is impossible since $N/4$ is odd. Avoiding the finitely many proper hyperplanes of accidental equality proves the claim.
\end{proof}

For an explicit matrix of order $12$ take $D=\{1,3,4,5,9\}\subset\mathbb Z_{11}$. Border the $11$ by $11$ sign matrix
$$H_{xy}=2\,1_D(y-x)-1,\qquad x,y\in\mathbb Z_{11}$$
by a first row and column of ones. Each nonzero difference occurs twice among ordered pairs from $D$, by listing the $20$ differences. $2$ distinct translates therefore meet in $2$ points. Their signs differ in $6$ positions, and each unbordered row sums to $-1$. This proves orthogonality after bordering. For a concrete exchange number the columns from $0$ to $11$ and take $a_j=2^j-(2^{12}-1)/12$. The shift enforces the trace condition and drops out on each bond. Distinct sign patterns give distinct signed sums of powers of $2$, since the largest differing power dominates the smaller ones. Thus all $66$ bonds differ, yet with $S^2=I$ any $11$ readings determine the exchange.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,2.7958) rectangle (0.2453,3.0411);
\fill[glowblue] (0.2542,2.7958) rectangle (0.4994,3.0411);
\fill[glowblue] (0.5083,2.7958) rectangle (0.7536,3.0411);
\fill[glowblue] (0.7625,2.7958) rectangle (1.0078,3.0411);
\fill[glowblue] (1.0167,2.7958) rectangle (1.2619,3.0411);
\fill[glowblue] (1.2708,2.7958) rectangle (1.5161,3.0411);
\fill[glowblue] (1.525,2.7958) rectangle (1.7703,3.0411);
\fill[glowblue] (1.7792,2.7958) rectangle (2.0244,3.0411);
\fill[glowblue] (2.0333,2.7958) rectangle (2.2786,3.0411);
\fill[glowblue] (2.2875,2.7958) rectangle (2.5328,3.0411);
\fill[glowblue] (2.5417,2.7958) rectangle (2.7869,3.0411);
\fill[glowblue] (2.7958,2.7958) rectangle (3.0411,3.0411);
\fill[glowblue] (0,2.5417) rectangle (0.2453,2.7869);
\fill[glowgold] (0.2542,2.5417) rectangle (0.4994,2.7869);
\fill[glowblue] (0.5083,2.5417) rectangle (0.7536,2.7869);
\fill[glowgold] (0.7625,2.5417) rectangle (1.0078,2.7869);
\fill[glowblue] (1.0167,2.5417) rectangle (1.2619,2.7869);
\fill[glowblue] (1.2708,2.5417) rectangle (1.5161,2.7869);
\fill[glowblue] (1.525,2.5417) rectangle (1.7703,2.7869);
\fill[glowgold] (1.7792,2.5417) rectangle (2.0244,2.7869);
\fill[glowgold] (2.0333,2.5417) rectangle (2.2786,2.7869);
\fill[glowgold] (2.2875,2.5417) rectangle (2.5328,2.7869);
\fill[glowblue] (2.5417,2.5417) rectangle (2.7869,2.7869);
\fill[glowgold] (2.7958,2.5417) rectangle (3.0411,2.7869);
\fill[glowblue] (0,2.2875) rectangle (0.2453,2.5328);
\fill[glowgold] (0.2542,2.2875) rectangle (0.4994,2.5328);
\fill[glowgold] (0.5083,2.2875) rectangle (0.7536,2.5328);
\fill[glowblue] (0.7625,2.2875) rectangle (1.0078,2.5328);
\fill[glowgold] (1.0167,2.2875) rectangle (1.2619,2.5328);
\fill[glowblue] (1.2708,2.2875) rectangle (1.5161,2.5328);
\fill[glowblue] (1.525,2.2875) rectangle (1.7703,2.5328);
\fill[glowblue] (1.7792,2.2875) rectangle (2.0244,2.5328);
\fill[glowgold] (2.0333,2.2875) rectangle (2.2786,2.5328);
\fill[glowgold] (2.2875,2.2875) rectangle (2.5328,2.5328);
\fill[glowgold] (2.5417,2.2875) rectangle (2.7869,2.5328);
\fill[glowblue] (2.7958,2.2875) rectangle (3.0411,2.5328);
\fill[glowblue] (0,2.0333) rectangle (0.2453,2.2786);
\fill[glowblue] (0.2542,2.0333) rectangle (0.4994,2.2786);
\fill[glowgold] (0.5083,2.0333) rectangle (0.7536,2.2786);
\fill[glowgold] (0.7625,2.0333) rectangle (1.0078,2.2786);
\fill[glowblue] (1.0167,2.0333) rectangle (1.2619,2.2786);
\fill[glowgold] (1.2708,2.0333) rectangle (1.5161,2.2786);
\fill[glowblue] (1.525,2.0333) rectangle (1.7703,2.2786);
\fill[glowblue] (1.7792,2.0333) rectangle (2.0244,2.2786);
\fill[glowblue] (2.0333,2.0333) rectangle (2.2786,2.2786);
\fill[glowgold] (2.2875,2.0333) rectangle (2.5328,2.2786);
\fill[glowgold] (2.5417,2.0333) rectangle (2.7869,2.2786);
\fill[glowgold] (2.7958,2.0333) rectangle (3.0411,2.2786);
\fill[glowblue] (0,1.7792) rectangle (0.2453,2.0244);
\fill[glowgold] (0.2542,1.7792) rectangle (0.4994,2.0244);
\fill[glowblue] (0.5083,1.7792) rectangle (0.7536,2.0244);
\fill[glowgold] (0.7625,1.7792) rectangle (1.0078,2.0244);
\fill[glowgold] (1.0167,1.7792) rectangle (1.2619,2.0244);
\fill[glowblue] (1.2708,1.7792) rectangle (1.5161,2.0244);
\fill[glowgold] (1.525,1.7792) rectangle (1.7703,2.0244);
\fill[glowblue] (1.7792,1.7792) rectangle (2.0244,2.0244);
\fill[glowblue] (2.0333,1.7792) rectangle (2.2786,2.0244);
\fill[glowblue] (2.2875,1.7792) rectangle (2.5328,2.0244);
\fill[glowgold] (2.5417,1.7792) rectangle (2.7869,2.0244);
\fill[glowgold] (2.7958,1.7792) rectangle (3.0411,2.0244);
\fill[glowblue] (0,1.525) rectangle (0.2453,1.7703);
\fill[glowgold] (0.2542,1.525) rectangle (0.4994,1.7703);
\fill[glowgold] (0.5083,1.525) rectangle (0.7536,1.7703);
\fill[glowblue] (0.7625,1.525) rectangle (1.0078,1.7703);
\fill[glowgold] (1.0167,1.525) rectangle (1.2619,1.7703);
\fill[glowgold] (1.2708,1.525) rectangle (1.5161,1.7703);
\fill[glowblue] (1.525,1.525) rectangle (1.7703,1.7703);
\fill[glowgold] (1.7792,1.525) rectangle (2.0244,1.7703);
\fill[glowblue] (2.0333,1.525) rectangle (2.2786,1.7703);
\fill[glowblue] (2.2875,1.525) rectangle (2.5328,1.7703);
\fill[glowblue] (2.5417,1.525) rectangle (2.7869,1.7703);
\fill[glowgold] (2.7958,1.525) rectangle (3.0411,1.7703);
\fill[glowblue] (0,1.2708) rectangle (0.2453,1.5161);
\fill[glowgold] (0.2542,1.2708) rectangle (0.4994,1.5161);
\fill[glowgold] (0.5083,1.2708) rectangle (0.7536,1.5161);
\fill[glowgold] (0.7625,1.2708) rectangle (1.0078,1.5161);
\fill[glowblue] (1.0167,1.2708) rectangle (1.2619,1.5161);
\fill[glowgold] (1.2708,1.2708) rectangle (1.5161,1.5161);
\fill[glowgold] (1.525,1.2708) rectangle (1.7703,1.5161);
\fill[glowblue] (1.7792,1.2708) rectangle (2.0244,1.5161);
\fill[glowgold] (2.0333,1.2708) rectangle (2.2786,1.5161);
\fill[glowblue] (2.2875,1.2708) rectangle (2.5328,1.5161);
\fill[glowblue] (2.5417,1.2708) rectangle (2.7869,1.5161);
\fill[glowblue] (2.7958,1.2708) rectangle (3.0411,1.5161);
\fill[glowblue] (0,1.0167) rectangle (0.2453,1.2619);
\fill[glowblue] (0.2542,1.0167) rectangle (0.4994,1.2619);
\fill[glowgold] (0.5083,1.0167) rectangle (0.7536,1.2619);
\fill[glowgold] (0.7625,1.0167) rectangle (1.0078,1.2619);
\fill[glowgold] (1.0167,1.0167) rectangle (1.2619,1.2619);
\fill[glowblue] (1.2708,1.0167) rectangle (1.5161,1.2619);
\fill[glowgold] (1.525,1.0167) rectangle (1.7703,1.2619);
\fill[glowgold] (1.7792,1.0167) rectangle (2.0244,1.2619);
\fill[glowblue] (2.0333,1.0167) rectangle (2.2786,1.2619);
\fill[glowgold] (2.2875,1.0167) rectangle (2.5328,1.2619);
\fill[glowblue] (2.5417,1.0167) rectangle (2.7869,1.2619);
\fill[glowblue] (2.7958,1.0167) rectangle (3.0411,1.2619);
\fill[glowblue] (0,0.7625) rectangle (0.2453,1.0078);
\fill[glowblue] (0.2542,0.7625) rectangle (0.4994,1.0078);
\fill[glowblue] (0.5083,0.7625) rectangle (0.7536,1.0078);
\fill[glowgold] (0.7625,0.7625) rectangle (1.0078,1.0078);
\fill[glowgold] (1.0167,0.7625) rectangle (1.2619,1.0078);
\fill[glowgold] (1.2708,0.7625) rectangle (1.5161,1.0078);
\fill[glowblue] (1.525,0.7625) rectangle (1.7703,1.0078);
\fill[glowgold] (1.7792,0.7625) rectangle (2.0244,1.0078);
\fill[glowgold] (2.0333,0.7625) rectangle (2.2786,1.0078);
\fill[glowblue] (2.2875,0.7625) rectangle (2.5328,1.0078);
\fill[glowgold] (2.5417,0.7625) rectangle (2.7869,1.0078);
\fill[glowblue] (2.7958,0.7625) rectangle (3.0411,1.0078);
\fill[glowblue] (0,0.5083) rectangle (0.2453,0.7536);
\fill[glowblue] (0.2542,0.5083) rectangle (0.4994,0.7536);
\fill[glowblue] (0.5083,0.5083) rectangle (0.7536,0.7536);
\fill[glowblue] (0.7625,0.5083) rectangle (1.0078,0.7536);
\fill[glowgold] (1.0167,0.5083) rectangle (1.2619,0.7536);
\fill[glowgold] (1.2708,0.5083) rectangle (1.5161,0.7536);
\fill[glowgold] (1.525,0.5083) rectangle (1.7703,0.7536);
\fill[glowblue] (1.7792,0.5083) rectangle (2.0244,0.7536);
\fill[glowgold] (2.0333,0.5083) rectangle (2.2786,0.7536);
\fill[glowgold] (2.2875,0.5083) rectangle (2.5328,0.7536);
\fill[glowblue] (2.5417,0.5083) rectangle (2.7869,0.7536);
\fill[glowgold] (2.7958,0.5083) rectangle (3.0411,0.7536);
\fill[glowblue] (0,0.2542) rectangle (0.2453,0.4994);
\fill[glowgold] (0.2542,0.2542) rectangle (0.4994,0.4994);
\fill[glowblue] (0.5083,0.2542) rectangle (0.7536,0.4994);
\fill[glowblue] (0.7625,0.2542) rectangle (1.0078,0.4994);
\fill[glowblue] (1.0167,0.2542) rectangle (1.2619,0.4994);
\fill[glowgold] (1.2708,0.2542) rectangle (1.5161,0.4994);
\fill[glowgold] (1.525,0.2542) rectangle (1.7703,0.4994);
\fill[glowgold] (1.7792,0.2542) rectangle (2.0244,0.4994);
\fill[glowblue] (2.0333,0.2542) rectangle (2.2786,0.4994);
\fill[glowgold] (2.2875,0.2542) rectangle (2.5328,0.4994);
\fill[glowgold] (2.5417,0.2542) rectangle (2.7869,0.4994);
\fill[glowblue] (2.7958,0.2542) rectangle (3.0411,0.4994);
\fill[glowblue] (0,0) rectangle (0.2453,0.2453);
\fill[glowblue] (0.2542,0) rectangle (0.4994,0.2453);
\fill[glowgold] (0.5083,0) rectangle (0.7536,0.2453);
\fill[glowblue] (0.7625,0) rectangle (1.0078,0.2453);
\fill[glowblue] (1.0167,0) rectangle (1.2619,0.2453);
\fill[glowblue] (1.2708,0) rectangle (1.5161,0.2453);
\fill[glowgold] (1.525,0) rectangle (1.7703,0.2453);
\fill[glowgold] (1.7792,0) rectangle (2.0244,0.2453);
\fill[glowgold] (2.0333,0) rectangle (2.2786,0.2453);
\fill[glowblue] (2.2875,0) rectangle (2.5328,0.2453);
\fill[glowgold] (2.5417,0) rectangle (2.7869,0.2453);
\fill[glowgold] (2.7958,0) rectangle (3.0411,0.2453);
\node[] at (1.525,-0.37) {Paley};
\fill[glowblue] (3.4651,0) rectangle (3.4977,2.7);
\fill[glowblue] (3.508,0) rectangle (3.5406,2.7);
\fill[glowblue] (3.5509,0) rectangle (3.5835,2.7);
\fill[glowblue] (3.5938,0) rectangle (3.6264,2.7);
\fill[glowblue] (3.6367,0) rectangle (3.6692,2.7);
\fill[glowblue] (3.6795,0) rectangle (3.7121,2.7);
\fill[glowblue] (3.7224,0) rectangle (3.755,2.7);
\fill[glowblue] (3.7653,0) rectangle (3.7979,2.7);
\fill[glowblue] (3.8082,0) rectangle (3.8408,2.7);
\fill[glowblue] (3.8511,0) rectangle (3.8836,2.7);
\fill[glowblue] (3.8939,0) rectangle (3.9265,2.7);
\fill[glowblue] (3.9368,0) rectangle (3.9694,2.7);
\fill[glowblue] (3.9797,0) rectangle (4.0123,2.7);
\fill[glowblue] (4.0226,0) rectangle (4.0552,2.7);
\fill[glowblue] (4.0654,0) rectangle (4.098,2.7);
\fill[glowblue] (4.1083,0) rectangle (4.1409,2.7);
\fill[glowblue] (4.1512,0) rectangle (4.1838,2.7);
\fill[glowblue] (4.1941,0) rectangle (4.2267,2.7);
\fill[glowblue] (4.237,0) rectangle (4.2696,2.7);
\fill[glowblue] (4.2798,0) rectangle (4.3124,2.7);
\fill[glowblue] (4.3227,0) rectangle (4.3553,2.7);
\fill[glowblue] (4.3656,0) rectangle (4.3982,2.7);
\fill[glowblue] (4.4085,0) rectangle (4.4411,2.7);
\fill[glowblue] (4.4514,0) rectangle (4.4839,2.7);
\fill[glowblue] (4.4942,0) rectangle (4.5268,2.7);
\fill[glowblue] (4.5371,0) rectangle (4.5697,2.7);
\fill[glowblue] (4.58,0) rectangle (4.6126,2.7);
\fill[glowblue] (4.6229,0) rectangle (4.6555,2.7);
\fill[glowblue] (4.6658,0) rectangle (4.6983,2.7);
\fill[glowblue] (4.7086,0) rectangle (4.7412,2.7);
\fill[glowblue] (4.7515,0) rectangle (4.7841,2.7);
\fill[glowblue] (4.7944,0) rectangle (4.827,2.7);
\fill[glowblue] (4.8373,0) rectangle (4.8699,2.7);
\fill[glowblue] (4.8801,0) rectangle (4.9127,2.7);
\fill[glowblue] (4.923,0) rectangle (4.9556,2.7);
\fill[glowblue] (4.9659,0) rectangle (4.9985,2.7);
\fill[glowblue] (5.0088,0) rectangle (5.0414,2.7);
\fill[glowblue] (5.0517,0) rectangle (5.0842,2.7);
\fill[glowblue] (5.0945,0) rectangle (5.1271,2.7);
\fill[glowblue] (5.1374,0) rectangle (5.17,2.7);
\fill[glowblue] (5.1803,0) rectangle (5.2129,2.7);
\fill[glowblue] (5.2232,0) rectangle (5.2558,2.7);
\fill[glowblue] (5.2661,0) rectangle (5.2986,2.7);
\fill[glowblue] (5.3089,0) rectangle (5.3415,2.7);
\fill[glowblue] (5.3518,0) rectangle (5.3844,2.7);
\fill[glowblue] (5.3947,0) rectangle (5.4273,2.7);
\fill[glowblue] (5.4376,0) rectangle (5.4702,2.7);
\fill[glowblue] (5.4804,0) rectangle (5.513,2.7);
\fill[glowblue] (5.5233,0) rectangle (5.5559,2.7);
\fill[glowblue] (5.5662,0) rectangle (5.5988,2.7);
\fill[glowblue] (5.6091,0) rectangle (5.6417,2.7);
\fill[glowblue] (5.652,0) rectangle (5.6846,2.7);
\fill[glowblue] (5.6948,0) rectangle (5.7274,2.7);
\fill[glowblue] (5.7377,0) rectangle (5.7703,2.7);
\fill[glowblue] (5.7806,0) rectangle (5.8132,2.7);
\fill[glowblue] (5.8235,0) rectangle (5.8561,2.7);
\fill[glowblue] (5.8664,0) rectangle (5.8989,2.7);
\fill[glowblue] (5.9092,0) rectangle (5.9418,2.7);
\fill[glowblue] (5.9521,0) rectangle (5.9847,2.7);
\fill[glowblue] (5.995,0) rectangle (6.0276,2.7);
\fill[glowblue] (6.0379,0) rectangle (6.0705,2.7);
\fill[glowblue] (6.0808,0) rectangle (6.1133,2.7);
\fill[glowblue] (6.1236,0) rectangle (6.1562,2.7);
\fill[glowblue] (6.1665,0) rectangle (6.1991,2.7);
\fill[glowblue] (6.2094,0) rectangle (6.242,2.7);
\fill[glowblue] (6.2523,0) rectangle (6.2849,2.7);
\draw[black!55] (3.46,0) to (6.29,0);
\node[] at (4.87,-0.37) {$66\times1$};
\fill[glowblue] (6.88,2.6687) rectangle (7.2479,3.0367);
\fill[glowblue] (7.2612,2.6687) rectangle (7.6292,3.0367);
\fill[glowblue] (7.6425,2.6687) rectangle (8.0104,3.0367);
\fill[glowblue] (8.0237,2.6687) rectangle (8.3917,3.0367);
\fill[glowblue] (8.405,2.6687) rectangle (8.7729,3.0367);
\fill[glowblue] (8.7862,2.6687) rectangle (9.1542,3.0367);
\fill[glowblue] (9.1675,2.6687) rectangle (9.5354,3.0367);
\fill[glowblue] (9.5488,2.6687) rectangle (9.9167,3.0367);
\fill[glowblue] (6.88,2.2875) rectangle (7.2479,2.6554);
\fill[glowgold] (7.2612,2.2875) rectangle (7.6292,2.6554);
\fill[glowblue] (7.6425,2.2875) rectangle (8.0104,2.6554);
\fill[glowgold] (8.0237,2.2875) rectangle (8.3917,2.6554);
\fill[glowblue] (8.405,2.2875) rectangle (8.7729,2.6554);
\fill[glowgold] (8.7862,2.2875) rectangle (9.1542,2.6554);
\fill[glowblue] (9.1675,2.2875) rectangle (9.5354,2.6554);
\fill[glowgold] (9.5488,2.2875) rectangle (9.9167,2.6554);
\fill[glowblue] (6.88,1.9062) rectangle (7.2479,2.2742);
\fill[glowblue] (7.2612,1.9062) rectangle (7.6292,2.2742);
\fill[glowgold] (7.6425,1.9062) rectangle (8.0104,2.2742);
\fill[glowgold] (8.0237,1.9062) rectangle (8.3917,2.2742);
\fill[glowblue] (8.405,1.9062) rectangle (8.7729,2.2742);
\fill[glowblue] (8.7862,1.9062) rectangle (9.1542,2.2742);
\fill[glowgold] (9.1675,1.9062) rectangle (9.5354,2.2742);
\fill[glowgold] (9.5488,1.9062) rectangle (9.9167,2.2742);
\fill[glowblue] (6.88,1.525) rectangle (7.2479,1.8929);
\fill[glowgold] (7.2612,1.525) rectangle (7.6292,1.8929);
\fill[glowgold] (7.6425,1.525) rectangle (8.0104,1.8929);
\fill[glowblue] (8.0237,1.525) rectangle (8.3917,1.8929);
\fill[glowblue] (8.405,1.525) rectangle (8.7729,1.8929);
\fill[glowgold] (8.7862,1.525) rectangle (9.1542,1.8929);
\fill[glowgold] (9.1675,1.525) rectangle (9.5354,1.8929);
\fill[glowblue] (9.5488,1.525) rectangle (9.9167,1.8929);
\fill[glowblue] (6.88,1.1437) rectangle (7.2479,1.5117);
\fill[glowblue] (7.2612,1.1437) rectangle (7.6292,1.5117);
\fill[glowblue] (7.6425,1.1437) rectangle (8.0104,1.5117);
\fill[glowblue] (8.0237,1.1437) rectangle (8.3917,1.5117);
\fill[glowgold] (8.405,1.1437) rectangle (8.7729,1.5117);
\fill[glowgold] (8.7862,1.1437) rectangle (9.1542,1.5117);
\fill[glowgold] (9.1675,1.1437) rectangle (9.5354,1.5117);
\fill[glowgold] (9.5488,1.1437) rectangle (9.9167,1.5117);
\fill[glowblue] (6.88,0.7625) rectangle (7.2479,1.1304);
\fill[glowgold] (7.2612,0.7625) rectangle (7.6292,1.1304);
\fill[glowblue] (7.6425,0.7625) rectangle (8.0104,1.1304);
\fill[glowgold] (8.0237,0.7625) rectangle (8.3917,1.1304);
\fill[glowgold] (8.405,0.7625) rectangle (8.7729,1.1304);
\fill[glowblue] (8.7862,0.7625) rectangle (9.1542,1.1304);
\fill[glowgold] (9.1675,0.7625) rectangle (9.5354,1.1304);
\fill[glowblue] (9.5488,0.7625) rectangle (9.9167,1.1304);
\fill[glowblue] (6.88,0.3812) rectangle (7.2479,0.7492);
\fill[glowblue] (7.2612,0.3812) rectangle (7.6292,0.7492);
\fill[glowgold] (7.6425,0.3812) rectangle (8.0104,0.7492);
\fill[glowgold] (8.0237,0.3812) rectangle (8.3917,0.7492);
\fill[glowgold] (8.405,0.3812) rectangle (8.7729,0.7492);
\fill[glowgold] (8.7862,0.3812) rectangle (9.1542,0.7492);
\fill[glowblue] (9.1675,0.3812) rectangle (9.5354,0.7492);
\fill[glowblue] (9.5488,0.3812) rectangle (9.9167,0.7492);
\fill[glowblue] (6.88,0) rectangle (7.2479,0.3679);
\fill[glowgold] (7.2612,0) rectangle (7.6292,0.3679);
\fill[glowgold] (7.6425,0) rectangle (8.0104,0.3679);
\fill[glowblue] (8.0237,0) rectangle (8.3917,0.3679);
\fill[glowgold] (8.405,0) rectangle (8.7729,0.3679);
\fill[glowblue] (8.7862,0) rectangle (9.1542,0.3679);
\fill[glowblue] (9.1675,0) rectangle (9.5354,0.3679);
\fill[glowgold] (9.5488,0) rectangle (9.9167,0.3679);
\node[] at (8.405,-0.37) {Walsh};
\fill[glowblue] (10.3885,0) rectangle (10.6958,2.7);
\fill[glowblue] (10.7928,0) rectangle (11.1001,2.7);
\fill[glowblue] (11.1971,0) rectangle (11.5043,2.7);
\fill[glowblue] (11.6014,0) rectangle (11.9086,2.7);
\fill[glowblue] (12.0057,0) rectangle (12.3129,2.7);
\fill[glowblue] (12.4099,0) rectangle (12.7172,2.7);
\fill[glowblue] (12.8142,0) rectangle (13.1215,2.7);
\draw[black!55] (10.34,0) to (13.17,0);
\node[] at (11.75,-0.37) {$7\times4$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 13.}} The coupling tables and the multiplicities of the distinct bond forms. A Paley table of order $12$ has $66$ forms, each occurring once. The Walsh table of order $8$ has just $7$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The same separation occurs in infinitely many orders divisible by $8$. The obstruction in terms of $4$ rows is related to the closed quadruples studied by Orrick \cite{Orrick}. For coincidence of bonds the sign of the product has to be positive.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Paley matrices]
For the Paley matrix of order $N=q+1$, where $q\ge11$ is a prime power with $q=3\ (4)$, the generic exchange of Theorem~\ref{quot} has $N(N-1)/2$ distinct bonds.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
With $\chi$ the quadratic character of $\mathbb F_q$ extended by zero, put $\chi'(0)=-1$ and $\chi'(u)=\chi(u)$ otherwise. Border $(\chi'(y-x))_{x,y}$ by a first row and column of ones. Orthogonality follows from $\chi(-1)=-1$ and the correlation $\sum_y\chi(y-x)\chi(y-z)=-1$ for $x\ne z$, by summing the character of $(y-x)/(y-z)$ over $y\ne z$. Dividing by a column preserves whether the product of $4$ rows is constant.

For $q=11$ use the preceding proposition. For $q\ge19$ consider first $4$ distinct finite row indices $x_i$. If their product is constant, it equals one before division by a column, by the border. Summing and applying the Weil bound for the quadratic character of a square-free polynomial \cite{LN} gives
$$q+1\le 1+4+\left|\sum_y\chi\left(\prod_i(y-x_i)\right)\right|\le 5+3\sqrt q$$
since extending the character differently changes the product only at the $4$ roots. This would give $q\le16$. If the first row is used the same argument gives $q+1\le4+2\sqrt q$, forcing $q\le9$. Thus all the bond forms are distinct by the row product argument.
\end{proof}

For instance $q=7^{2j+1}$ with $j\ge1$ gives orders divisible by $8$. At $q=7$ there are only $7$ distinct forms. The program \texttt{bonds.py} counts the forms directly for Paley and Walsh tables.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Order} & \textcolor{glowblue}{$8$} & \textcolor{glowblue}{$12$} & \textcolor{glowblue}{$20$} & \textcolor{glowblue}{$24$} & \textcolor{glowblue}{$32$}\\
\hline
Paley bond forms & $7$ & $66$ & $190$ & $276$ & $496$\\
\hline
All pairs & $28$ & $66$ & $190$ & $276$ & $496$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 5.}} At the small order $8$ several pairs have identical bond strengths for every exchange in the family. For $q=11,19,23,31$ every bond can have a distinct strength.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\section{Stability for dense scalar exchange}

For a dense exchange matrix of bounded spectral width the energy of the whole sample can have oscillation of order $N$. Is the exponential in Theorem~\ref{quot} then necessary? Let $Q=(q_1,\ldots,q_N)$ be any flat unitary, including a quotient basis. Write $\mathcal J$ for the real symmetric matrices of zero diagonal diagonalized by $Q$. Every direction $A\in\mathcal J$ has the following property, by taking the diagonal of $A^2$,
$$\sum_y A_{xy}^2=\frac1N\|A\|_F^2,\qquad 1\le x\le N$$
so exchange perturbations give equal weight to all sites, including those where the local field is weakest.

One can see the effect already in an array of independent Ising dimers. With identical coupling $J$ the $2$ channels on each dimer have intensities $1\pm\tanh(\beta J)$. Mixing the dimers by a real Hadamard matrix on their labels keeps these intensities unchanged and gives a flat basis on all sites. The spectral width of the exchange is $2|J|$. For $m$ dimers, the energy range of the sample is $2m|J|$. The sample grows, whereas the inverse problem in these channels remains the same.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (9,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.6) to (9,0.6);
\node[anchor=east] at (-0.025,0.6) {$4$};
\draw[black!17] (0,1.2) to (9,1.2);
\node[anchor=east] at (-0.025,1.2) {$8$};
\draw[black!17] (0,1.8) to (9,1.8);
\node[anchor=east] at (-0.025,1.8) {$12$};
\draw[black!17] (0,2.4) to (9,2.4);
\node[anchor=east] at (-0.025,2.4) {$16$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$1$};
\draw[black!55] (1.2857,0) to (1.2857,-0.065);
\node[anchor=north] at (1.2857,-0.07) {$2$};
\draw[black!55] (3.8571,0) to (3.8571,-0.065);
\node[anchor=north] at (3.8571,-0.07) {$4$};
\draw[black!55] (6.4286,0) to (6.4286,-0.065);
\node[anchor=north] at (6.4286,-0.07) {$6$};
\draw[black!55] (9,0) to (9,-0.065);
\node[anchor=north] at (9,-0.07) {$8$};
\draw[black!55] (0,0) to (9,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (9.02,0) {$m$};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,0.3) (1.2857,0.6) (2.5714,0.9) (3.8571,1.2) (5.1429,1.5) (6.4286,1.8) (7.7143,2.1) (9,2.4)};
\draw[glowgold,line width=1.1pt] (9.65,1.59) to (10.32,1.59);
\node[anchor=west] at (10.45,1.59) {$\operatorname{osc}H_J$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0.3) (1.2857,0.3) (2.5714,0.3) (3.8571,0.3) (5.1429,0.3) (6.4286,0.3) (7.7143,0.3) (9,0.3)};
\draw[glowblue,line width=1.1pt] (9.65,1.05) to (10.32,1.05);
\node[anchor=west] at (10.45,1.05) {$\operatorname{osc}J_{\rm matrix}$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 14.}} Identical dimers at unit coupling. The flat mixing construction applies whenever a real Hadamard matrix on the $m$ dimers is available.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

We take spins $1/2$ and a Pauli matrix $S$. By local unitary conjugations and scalar shifts write the known local terms as $-h_xS_x-g_x S'_x$ where $S'$ is a Pauli matrix anticommuting with $S$ and $g_x\ge0$. Indeed in an eigenbasis of $S$ we can choose the phase of the second vector independently at each site to make the off-diagonal entry real and negative or zero. Put
$$K=\beta J,\qquad \theta_x=\beta h_x,\qquad \gamma_x=\beta g_x,\qquad \eta=\frac{\|\theta\|_2}{\sqrt N},\qquad \gamma=\frac1N\sum_x\gamma_x$$
and use the dimensionless pressure
$$P(K)=\log Tr\,\exp\left(\frac12\sum_{x,y}K_{xy}S_xS_y+\sum_x(\theta_x S_x+\gamma_x S'_x)\right)$$
with the fields kept fixed. Write $y_\lambda=q_\lambda^*C(J)q_\lambda$ as before.

We first estimate the logarithmic growth of the total mass of a positive vector in a Gaussian field.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{gauss5}
Let $p_j$ be probabilities, $\xi_j$ vectors in a real Euclidean ball of radius $R$ centered at zero, $f$ a fixed vector and $g$ a standard Gaussian vector in the same space. For $c>0$ with $0\le\delta\le c$ and $s\ge0$ we have
$$E\log\sum_j p_j\exp\langle \xi_j,sf+\sqrt{\delta s}\,g\rangle \le\frac s2\left(cR^2+\frac{\|f\|^2}c\right)$$
uniformly in the probabilities.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Write $L(z)=\log\sum_j p_j e^{\langle \xi_j,z\rangle}$. Its gradient $v$ is the mean in the tilted law and its Laplacian is the trace of the covariance, at most $R^2-\|v\|^2$. Differentiate the expectation in $s>0$ and integrate by parts in the Gaussian variable. The integrand in the derivative becomes
$$\langle f,v\rangle+\frac\delta2\Delta L\le \langle f,v\rangle+\frac c2(R^2-\|v\|^2)\le\frac12(cR^2+\|f\|^2/c)$$
by completing the square. The derivatives of $L$ are bounded at orders $1,2$. Integrate from zero, where $L(0)=0$.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (9,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.48) to (9,0.48);
\node[anchor=east] at (-0.025,0.48) {$1$};
\draw[black!17] (0,0.96) to (9,0.96);
\node[anchor=east] at (-0.025,0.96) {$2$};
\draw[black!17] (0,1.44) to (9,1.44);
\node[anchor=east] at (-0.025,1.44) {$3$};
\draw[black!17] (0,1.92) to (9,1.92);
\node[anchor=east] at (-0.025,1.92) {$4$};
\draw[black!17] (0,2.4) to (9,2.4);
\node[anchor=east] at (-0.025,2.4) {$5$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$-3$};
\draw[black!55] (1.5,0) to (1.5,-0.065);
\node[anchor=north] at (1.5,-0.07) {$-2$};
\draw[black!55] (3,0) to (3,-0.065);
\node[anchor=north] at (3,-0.07) {$-1$};
\draw[black!55] (4.5,0) to (4.5,-0.065);
\node[anchor=north] at (4.5,-0.07) {$0$};
\draw[black!55] (6,0) to (6,-0.065);
\node[anchor=north] at (6,-0.07) {$1$};
\draw[black!55] (7.5,0) to (7.5,-0.065);
\node[anchor=north] at (7.5,-0.07) {$2$};
\draw[black!55] (9,0) to (9,-0.065);
\node[anchor=north] at (9,-0.07) {$3$};
\draw[black!55] (0,0) to (9,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (9.02,0) {$z$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,1.1085) (0.09,1.0798) (0.18,1.0512) (0.27,1.0226) (0.36,0.994) (0.45,0.9655) (0.54,0.9369) (0.63,0.9084) (0.72,0.88) (0.81,0.8516) (0.9,0.8232) (0.99,0.7949) (1.08,0.7667) (1.17,0.7385) (1.26,0.7104) (1.35,0.6824) (1.44,0.6545) (1.53,0.6268) (1.62,0.5991) (1.71,0.5716) (1.8,0.5442) (1.89,0.5171) (1.98,0.4901) (2.07,0.4633) (2.16,0.4368) (2.25,0.4106) (2.34,0.3847) (2.43,0.3591) (2.52,0.334) (2.61,0.3092) (2.7,0.285) (2.79,0.2612) (2.88,0.2381) (2.97,0.2156) (3.06,0.1938) (3.15,0.1727) (3.24,0.1525) (3.33,0.1332) (3.42,0.115) (3.51,0.0977) (3.6,0.0817) (3.69,0.0668) (3.78,0.0533) (3.87,0.0411) (3.96,0.0305) (4.05,0.0213) (4.14,0.0137) (4.23,0.0077) (4.32,0.0034) (4.41,0.0009) (4.5,0) (4.59,0.0009) (4.68,0.0034) (4.77,0.0077) (4.86,0.0137) (4.95,0.0213) (5.04,0.0305) (5.13,0.0411) (5.22,0.0533) (5.31,0.0668) (5.4,0.0817) (5.49,0.0977) (5.58,0.115) (5.67,0.1332) (5.76,0.1525) (5.85,0.1727) (5.94,0.1938) (6.03,0.2156) (6.12,0.2381) (6.21,0.2612) (6.3,0.285) (6.39,0.3092) (6.48,0.334) (6.57,0.3591) (6.66,0.3847) (6.75,0.4106) (6.84,0.4368) (6.93,0.4633) (7.02,0.4901) (7.11,0.5171) (7.2,0.5442) (7.29,0.5716) (7.38,0.5991) (7.47,0.6268) (7.56,0.6545) (7.65,0.6824) (7.74,0.7104) (7.83,0.7385) (7.92,0.7667) (8.01,0.7949) (8.1,0.8232) (8.19,0.8516) (8.28,0.88) (8.37,0.9084) (8.46,0.9369) (8.55,0.9655) (8.64,0.994) (8.73,1.0226) (8.82,1.0512) (8.91,1.0798) (9,1.1085)};
\draw[glowblue,line width=1.1pt] (9.65,1.59) to (10.32,1.59);
\node[anchor=west] at (10.45,1.59) {$\log\cosh z$};
\draw[glowgold,dashed,line width=1.1pt] plot coordinates {(0,2.16) (0.09,2.0745) (0.18,1.9907) (0.27,1.9086) (0.36,1.8282) (0.45,1.7496) (0.54,1.6727) (0.63,1.5975) (0.72,1.5241) (0.81,1.4524) (0.9,1.3824) (0.99,1.3141) (1.08,1.2476) (1.17,1.1828) (1.26,1.1197) (1.35,1.0584) (1.44,0.9988) (1.53,0.9409) (1.62,0.8847) (1.71,0.8303) (1.8,0.7776) (1.89,0.7266) (1.98,0.6774) (2.07,0.6299) (2.16,0.5841) (2.25,0.54) (2.34,0.4977) (2.43,0.4571) (2.52,0.4182) (2.61,0.381) (2.7,0.3456) (2.79,0.3119) (2.88,0.2799) (2.97,0.2497) (3.06,0.2212) (3.15,0.1944) (3.24,0.1693) (3.33,0.146) (3.42,0.1244) (3.51,0.1045) (3.6,0.0864) (3.69,0.07) (3.78,0.0553) (3.87,0.0423) (3.96,0.0311) (4.05,0.0216) (4.14,0.0138) (4.23,0.0078) (4.32,0.0035) (4.41,0.0009) (4.5,0) (4.59,0.0009) (4.68,0.0035) (4.77,0.0078) (4.86,0.0138) (4.95,0.0216) (5.04,0.0311) (5.13,0.0423) (5.22,0.0553) (5.31,0.07) (5.4,0.0864) (5.49,0.1045) (5.58,0.1244) (5.67,0.146) (5.76,0.1693) (5.85,0.1944) (5.94,0.2212) (6.03,0.2497) (6.12,0.2799) (6.21,0.3119) (6.3,0.3456) (6.39,0.381) (6.48,0.4182) (6.57,0.4571) (6.66,0.4977) (6.75,0.54) (6.84,0.5841) (6.93,0.6299) (7.02,0.6774) (7.11,0.7266) (7.2,0.7776) (7.29,0.8303) (7.38,0.8847) (7.47,0.9409) (7.56,0.9988) (7.65,1.0584) (7.74,1.1197) (7.83,1.1828) (7.92,1.2476) (8.01,1.3141) (8.1,1.3824) (8.19,1.4524) (8.28,1.5241) (8.37,1.5975) (8.46,1.6727) (8.55,1.7496) (8.64,1.8282) (8.73,1.9086) (8.82,1.9907) (8.91,2.0745) (9,2.16)};
\draw[glowgold,dashed,line width=1.1pt] (9.65,1.05) to (10.32,1.05);
\node[anchor=west] at (10.45,1.05) {$z^2/2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 15.}} The $2$-point law $\xi=\pm1$ with equal weights. The curvature of its logarithmic moment generating function is $1/\cosh^2 z$, maximal at zero.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

We can now control the inverse by the spectral width of the exchange. The coefficient of this width in the exponent stays the same when passing from longitudinal to arbitrary local fields.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Uniform stability for a flat basis]\label{pauli5}
Let $J,J'\in\mathcal J$ and $b=\max(\operatorname{osc}(\beta J),\operatorname{osc}(\beta J'))$. At every positive temperature we have
$$\|J-J'\|_F\le\frac{\exp(4b+4\eta+2\gamma)}{\beta}\|y-y'\|_2$$
with the same constant for the weighted norm of the component sums of Theorem~\ref{quot}. If $\gamma=0$ the exponent can be taken to be $\min(4b+4\eta,2b+2(b+\eta)^2)$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Take $K$ on the scaled segment and let $\delta=-\lambda_{\min}(K)$ and $B=K+\delta I$. Then $0\le\delta\le b$ and $0\le B\le bI$ by the zero trace and convexity of spectral width. The Gaussian representation therefore applies even at a singular endpoint. Write $A$ for any direction in $\mathcal J$ and $f_A(\sigma)=\frac12\sigma^tA\sigma$ on the sign vectors. We seek a lower bound for $D^2P(K)[A,A]$.

First let the fields be along $S$. We have the ordinary variance of $f_A$ under the law with weights $\exp(\sigma^tK\sigma/2+\theta^t\sigma)$. For $g$ standard Gaussian independent of $\sigma$ put
$$\varphi=B\sigma+B^{1/2}g$$
so that given $\varphi$ the signs are independent with fields $\varphi_x+\theta_x$. Indeed the conditional law of $\varphi$ given $\sigma$ is the centered Gaussian of covariance $B$ tilted by $\exp(\sigma^t\varphi-\sigma^tB\sigma/2)$. The correction $\delta I$ contributes a constant to the exponent. This is the Hubbard-Stratonovich representation.

Expand $f_A$ in the conditionally centered signs, writing $p_x=\cosh^{-2}(\varphi_x+\theta_x)$. The products on distinct unordered pairs are orthogonal to each other and to the constant and linear terms. By conditional variance and Jensen's inequality we obtain
$$D^2P(K)[A,A]\ge\frac12\sum_{x,y}A_{xy}^2E(p_xp_y) \ge\frac12\|A\|_F^2\exp\left(\frac2N\sum_x E\log p_x\right)$$
since the weights $A_{xy}^2/\|A\|_F^2$ have both marginals uniform for $A\ne0$. Apply Lemma~\ref{gauss5} with the $2$ signs equally likely, $s=R=1$, $f=(B\sigma)_x+\theta_x$ and $c=b+\eta$, using $B_{xx}=\delta$. Since $\|B\sigma+\theta\|_2\le\sqrt N c$ the mean of $E\log\cosh(\varphi_x+\theta_x)$ over $x$ is at most $c$. At $c=0$ the bound follows directly. Alternatively $\log\cosh u\le u^2/2$ bounds this average by $(\delta+c^2)/2$. This proves the claimed Hessian bound for longitudinal fields.

For general fields apply the product formula for the exponential with $n$ time slices. In the sign basis the approximating partition function is the sum over periodic configurations $\sigma(i)$ of
$$\prod_{i=1}^n\exp\left(\frac{\sigma(i)^tK\sigma(i)}{2n}+\frac{\theta^t\sigma(i)}n\right) \prod_{x,i}t_x(\sigma_x(i),\sigma_x(i+1))$$
where $t_x$ is the matrix $\exp(\gamma_x S'/n)$ in coordinates with $S'$ the exchange of the $2$ signs. Its entries are $\cosh(\gamma_x/n),\sinh(\gamma_x/n)$. The product formula converges locally uniformly also for complex perturbations of $K$, by the one-step error $O(n^{-2})$ and telescoping. Thus the derivatives of the partition function converge by the Cauchy formula and those of its logarithm converge at the real point. Before taking limits the second derivative is the variance of $n^{-1}\sum_i f_A(\sigma(i))$.

With independent standard Gaussians $g_i$ put
$$\varphi(i)=B\sigma(i)+\sqrt n B^{1/2}g_i,\qquad u_x(i)=\varphi_x(i)+\theta_x$$
and condition on these fields. The paths at the individual sites become independent. At site $x$ the weight of the path $s=(s_i)$ is
$$\prod_i e^{s_i u_x(i)/n}t_x(s_i,s_{i+1})$$
with sum $Z_x$. Let $C_x$ be its covariance matrix. The $2$ constant paths have total weight $2\cosh(\bar u_x)\cosh(\gamma_x/n)^n$, with $\bar u_x=n^{-1}\sum_i u_x(i)$. Their conditional sign variance is $\cosh^{-2}(\bar u_x)$. Keeping only this term in the variance decomposition gives
$$C_x\ge \nu_x\mathbf1\mathbf1^t,\qquad \nu_x=\frac{2\cosh(\gamma_x/n)^n}{Z_x\cosh(\bar u_x)}$$
in positive matrix order. For the centered interaction on $x,y$ the conditional variance is $n^{-2}\sum_{i,j}C_x(i,j)C_y(i,j)\ge\nu_x\nu_y$ by positivity of the trace of a product of positive matrices. Distinct centered pairs are orthogonal exactly as before. We can therefore use $\nu_x$ in place of $p_x$.

It remains to estimate $E\log(Z_x/2)$. Keep the signs fixed while averaging the Gaussians, and bound the trace of the product of matrices with entries at least zero by the sum of all its entries. Starting from the uniform probability row, multiply alternately by the diagonal weights and by $t_x$. At each diagonal step normalize the preceding row to probabilities. The expected logarithmic increase in its mass, conditionally on all earlier Gaussian increments, is at most
$$\frac1{2n}\left(c+\frac{|(B\sigma(i))_x+\theta_x|^2}c\right)$$
by Lemma~\ref{gauss5}. Each transition adds $\gamma_x/n$ to the logarithm by its row sums. Summing and averaging over sites gives $N^{-1}\sum_xE\log(Z_x/2)\le c+\gamma$. Taking identity transitions in the same calculation bounds the mean of $E\log\cosh(\bar u_x)$ by $c$. Again use continuity at $c=0$. Hence
$$\frac2N\sum_x E\log\nu_x\ge-4c-2\gamma$$
uniformly in $n$. This proves the Hessian bound upon passing to the limit.

Finally for $A=K'-K$ we have $DP(K)[A]=\langle A,C(J)\rangle_F/2$. If $\alpha_\lambda$ are the eigenvalues of $A$ in the given basis, then
$$2(DP(K')-DP(K))[A]=\sum_\lambda\alpha_\lambda(y'_\lambda-y_\lambda)$$
by linearity. Integrate the Hessian estimate along the segment and apply Cauchy-Schwarz, grouping the equal coefficients on each component if desired. Division by $\beta$ gives the result.
\end{proof}

For a single Pauli spin the difference between the $2$ field directions is visible before integrating over the auxiliary fields. A longitudinal source $u$ in a field $x$ gives the log partition function $\log(2\cosh(x+u))$. For a perpendicular source it gives $\log(2\cosh\sqrt{x^2+u^2})$, by squaring the exponent. The curvatures at $u=0$ are $\cosh^{-2}x$ and $\tanh(x)/x$, respectively, in dimensionless units.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.6,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.6) to (8.6,0.6);
\node[anchor=east] at (-0.025,0.6) {$0.25$};
\draw[black!17] (0,1.2) to (8.6,1.2);
\node[anchor=east] at (-0.025,1.2) {$0.5$};
\draw[black!17] (0,1.8) to (8.6,1.8);
\node[anchor=east] at (-0.025,1.8) {$0.75$};
\draw[black!17] (0,2.4) to (8.6,2.4);
\node[anchor=east] at (-0.025,2.4) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.8667,0) to (2.8667,-0.065);
\node[anchor=north] at (2.8667,-0.07) {$1$};
\draw[black!55] (5.7333,0) to (5.7333,-0.065);
\node[anchor=north] at (5.7333,-0.07) {$2$};
\draw[black!55] (8.6,0) to (8.6,-0.065);
\node[anchor=north] at (8.6,-0.07) {$3$};
\draw[black!55] (0,0) to (8.6,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (8.62,0) {$x$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.4) (0.086,2.3978) (0.172,2.3914) (0.258,2.3807) (0.344,2.3658) (0.43,2.3468) (0.516,2.3239) (0.602,2.2972) (0.688,2.2669) (0.774,2.2332) (0.86,2.1963) (0.946,2.1565) (1.032,2.114) (1.118,2.069) (1.204,2.0219) (1.29,1.9728) (1.376,1.9221) (1.462,1.87) (1.548,1.8167) (1.634,1.7626) (1.72,1.7078) (1.806,1.6526) (1.892,1.5972) (1.978,1.5418) (2.064,1.4866) (2.15,1.4318) (2.236,1.3775) (2.322,1.324) (2.408,1.2712) (2.494,1.2194) (2.58,1.1686) (2.666,1.119) (2.752,1.0705) (2.838,1.0234) (2.924,0.9775) (3.01,0.9331) (3.096,0.89) (3.182,0.8484) (3.268,0.8082) (3.354,0.7694) (3.44,0.732) (3.526,0.6961) (3.612,0.6617) (3.698,0.6286) (3.784,0.5968) (3.87,0.5665) (3.956,0.5374) (4.042,0.5096) (4.128,0.4831) (4.214,0.4578) (4.3,0.4337) (4.386,0.4107) (4.472,0.3888) (4.558,0.368) (4.644,0.3482) (4.73,0.3293) (4.816,0.3114) (4.902,0.2945) (4.988,0.2783) (5.074,0.263) (5.16,0.2485) (5.246,0.2348) (5.332,0.2218) (5.418,0.2094) (5.504,0.1977) (5.59,0.1867) (5.676,0.1762) (5.762,0.1663) (5.848,0.157) (5.934,0.1481) (6.02,0.1397) (6.106,0.1318) (6.192,0.1243) (6.278,0.1173) (6.364,0.1106) (6.45,0.1043) (6.536,0.0984) (6.622,0.0928) (6.708,0.0874) (6.794,0.0824) (6.88,0.0777) (6.966,0.0733) (7.052,0.0691) (7.138,0.0651) (7.224,0.0614) (7.31,0.0578) (7.396,0.0545) (7.482,0.0514) (7.568,0.0484) (7.654,0.0456) (7.74,0.043) (7.826,0.0405) (7.912,0.0381) (7.998,0.0359) (8.084,0.0339) (8.17,0.0319) (8.256,0.0301) (8.342,0.0283) (8.428,0.0267) (8.514,0.0251) (8.6,0.0237)};
\draw[glowblue,line width=1.1pt] (9.25,1.59) to (9.92,1.59);
\node[anchor=west] at (10.05,1.59) {Longitudinal};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,2.4) (0.086,2.3993) (0.172,2.3971) (0.258,2.3935) (0.344,2.3885) (0.43,2.3822) (0.516,2.3744) (0.602,2.3653) (0.688,2.355) (0.774,2.3433) (0.86,2.3305) (0.946,2.3165) (1.032,2.3014) (1.118,2.2853) (1.204,2.2682) (1.29,2.2501) (1.376,2.2312) (1.462,2.2115) (1.548,2.1911) (1.634,2.1699) (1.72,2.1482) (1.806,2.1259) (1.892,2.1031) (1.978,2.0799) (2.064,2.0564) (2.15,2.0325) (2.236,2.0083) (2.322,1.984) (2.408,1.9595) (2.494,1.9348) (2.58,1.9101) (2.666,1.8854) (2.752,1.8607) (2.838,1.836) (2.924,1.8115) (3.01,1.787) (3.096,1.7627) (3.182,1.7385) (3.268,1.7146) (3.354,1.6908) (3.44,1.6673) (3.526,1.6441) (3.612,1.6211) (3.698,1.5984) (3.784,1.576) (3.87,1.5539) (3.956,1.5321) (4.042,1.5106) (4.128,1.4895) (4.214,1.4687) (4.3,1.4482) (4.386,1.4281) (4.472,1.4083) (4.558,1.3889) (4.644,1.3698) (4.73,1.3511) (4.816,1.3327) (4.902,1.3146) (4.988,1.2969) (5.074,1.2795) (5.16,1.2624) (5.246,1.2457) (5.332,1.2293) (5.418,1.2132) (5.504,1.1974) (5.59,1.1819) (5.676,1.1668) (5.762,1.1519) (5.848,1.1373) (5.934,1.1231) (6.02,1.1091) (6.106,1.0954) (6.192,1.0819) (6.278,1.0688) (6.364,1.0559) (6.45,1.0432) (6.536,1.0308) (6.622,1.0187) (6.708,1.0068) (6.794,0.9951) (6.88,0.9837) (6.966,0.9725) (7.052,0.9615) (7.138,0.9507) (7.224,0.9401) (7.31,0.9298) (7.396,0.9196) (7.482,0.9096) (7.568,0.8999) (7.654,0.8903) (7.74,0.8809) (7.826,0.8717) (7.912,0.8626) (7.998,0.8537) (8.084,0.845) (8.17,0.8365) (8.256,0.8281) (8.342,0.8199) (8.428,0.8118) (8.514,0.8038) (8.6,0.796)};
\draw[glowgold,line width=1.1pt] (9.25,1.05) to (9.92,1.05);
\node[anchor=west] at (10.05,1.05) {Transverse};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 16.}} Susceptibilities parallel and perpendicular to the field, in units of $\beta$. The limits at zero agree.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The proof uses the flat basis through its control of the $2$ marginals of the squared perturbation. For example, the same Hessian bound holds on a space of symmetric zero-diagonal matrices invariant pointwise under a transitive permutation group, since each squared matrix has constant diagonal. In the flat model one lost scalar reading can be restored by summation when $S^2=I$. This costs a factor at most $\sqrt N$ in Euclidean norm and the factor is attained to first order at zero exchange and zero fields for every real Hadamard basis. Indeed $dy_\lambda=\beta\,da_\lambda$ on the hyperplane of eigenvalue variations of sum zero, and equality occurs when the surviving variations are all equal.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Outputs $N$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$16$} & \textcolor{glowblue}{$64$} & \textcolor{glowblue}{$256$}\\
\hline
Surviving variations & $3$ & $15$ & $63$ & $255$\\
\hline
Norm amplification & $2$ & $4$ & $8$ & $16$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 6.}} Restoring one lost intensity by summation when the errors on all the surviving intensities are equal. The ratio is $\sqrt N$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

For longitudinal fields a local bound can also use the observed data. Write $k_\lambda$ for the eigenvalues of $B$ and put
$$w_y=\delta+\left(\sqrt{\frac1N\sum_\lambda k_\lambda^2 y_\lambda}+\eta\right)^2$$
so that $\delta+N^{-1}E\|B\sigma+\theta\|^2\le w_y$ by Cauchy-Schwarz and $C=E\sigma\sigma^t$. The local Hessian exponent can therefore be taken to be $\min(4b+4\eta,2w_y)$. A bound for a finite segment requires control along that segment.

How much of this estimate would survive for general orthogonal bases? It is tempting to replace flatness by simultaneous diagonalization, since the eigenvalue coordinates still give all the pressure derivatives. In fact the inverse can then become ill-conditioned even at fixed spectral width and with no local terms.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[A commuting family without flatness]
At $\beta=1$ and zero fields there are $2$-dimensional spaces of commuting real exchange matrices on $N=n+4$ sites with the following property. At a point of bounded spectral width the norm of the local inverse in a common eigenbasis is at least $e^{2\sqrt n}/32$ for large $n$. The same lower bound holds with the full correlation matrix in Frobenius norm.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Use $4$ distinguished sites and $n$ further sites. At the point $K$ put $4/n$ on all pairs of further sites and $1/\sqrt n$ between each distinguished site and each further site. Set all other entries to zero. Then $\|K\|\le4+2$ by the norms of the $2$ parts. Put
$$u=e_1-e_2,\qquad v=e_3-e_4,\qquad A=uv^t+vu^t$$
using the distinguished sites. We have $KA=AK=0$, so the span of $K,A$ has a common real eigenbasis and $K+sA$ has bounded width for $|s|\le1$. The nonconstant diagonal of $A^2$ rules out any common flat basis.

Given the spins on the further sites, with sum $M$, the $4$ distinguished signs are independent with mean $m=\tanh(M/\sqrt n)$. The derivative observable is $(\sigma_1-\sigma_2)(\sigma_3-\sigma_4)$. Its conditional mean is zero, and multiplication by any pair of signs gives conditional mean zero unless the pair joins the first $2$ sites to the next $2$. There the result is $\pm(1-m^2)^2$ with sign given by $A$. Hence
$$DC(K)[A]=A E(1-m^2)^2=\frac{A}{E_0\cosh^4(M/\sqrt n)}$$
where $E_0$ uses just the further sites with weights $e^{2M^2/n}$. Indeed summing the $4$ distinguished signs multiplies these weights by $16\cosh^4(M/\sqrt n)$. Under $E_0$ the probability of $|M|<n/2$ is at most $2^n e^{n/2-2n}$ by comparison with the all-positive configuration. Thus the denominator is at least $e^{2\sqrt n}/32$ for large $n$. Diagonalizing the derivative in the common basis preserves its Frobenius norm. This proves both assertions.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[black!6] (0,2.75) rectangle (0.2412,2.9912);
\fill[black!6] (0.25,2.75) rectangle (0.4912,2.9912);
\fill[black!6] (0.5,2.75) rectangle (0.7412,2.9912);
\fill[black!6] (0.75,2.75) rectangle (0.9912,2.9912);
\fill[glowblue!40] (1,2.75) rectangle (1.2412,2.9912);
\fill[glowblue!40] (1.25,2.75) rectangle (1.4912,2.9912);
\fill[glowblue!40] (1.5,2.75) rectangle (1.7412,2.9912);
\fill[glowblue!40] (1.75,2.75) rectangle (1.9912,2.9912);
\fill[glowblue!40] (2,2.75) rectangle (2.2412,2.9912);
\fill[glowblue!40] (2.25,2.75) rectangle (2.4912,2.9912);
\fill[glowblue!40] (2.5,2.75) rectangle (2.7412,2.9912);
\fill[glowblue!40] (2.75,2.75) rectangle (2.9912,2.9912);
\fill[black!6] (0,2.5) rectangle (0.2412,2.7412);
\fill[black!6] (0.25,2.5) rectangle (0.4912,2.7412);
\fill[black!6] (0.5,2.5) rectangle (0.7412,2.7412);
\fill[black!6] (0.75,2.5) rectangle (0.9912,2.7412);
\fill[glowblue!40] (1,2.5) rectangle (1.2412,2.7412);
\fill[glowblue!40] (1.25,2.5) rectangle (1.4912,2.7412);
\fill[glowblue!40] (1.5,2.5) rectangle (1.7412,2.7412);
\fill[glowblue!40] (1.75,2.5) rectangle (1.9912,2.7412);
\fill[glowblue!40] (2,2.5) rectangle (2.2412,2.7412);
\fill[glowblue!40] (2.25,2.5) rectangle (2.4912,2.7412);
\fill[glowblue!40] (2.5,2.5) rectangle (2.7412,2.7412);
\fill[glowblue!40] (2.75,2.5) rectangle (2.9912,2.7412);
\fill[black!6] (0,2.25) rectangle (0.2412,2.4912);
\fill[black!6] (0.25,2.25) rectangle (0.4912,2.4912);
\fill[black!6] (0.5,2.25) rectangle (0.7412,2.4912);
\fill[black!6] (0.75,2.25) rectangle (0.9912,2.4912);
\fill[glowblue!40] (1,2.25) rectangle (1.2412,2.4912);
\fill[glowblue!40] (1.25,2.25) rectangle (1.4912,2.4912);
\fill[glowblue!40] (1.5,2.25) rectangle (1.7412,2.4912);
\fill[glowblue!40] (1.75,2.25) rectangle (1.9912,2.4912);
\fill[glowblue!40] (2,2.25) rectangle (2.2412,2.4912);
\fill[glowblue!40] (2.25,2.25) rectangle (2.4912,2.4912);
\fill[glowblue!40] (2.5,2.25) rectangle (2.7412,2.4912);
\fill[glowblue!40] (2.75,2.25) rectangle (2.9912,2.4912);
\fill[black!6] (0,2) rectangle (0.2412,2.2412);
\fill[black!6] (0.25,2) rectangle (0.4912,2.2412);
\fill[black!6] (0.5,2) rectangle (0.7412,2.2412);
\fill[black!6] (0.75,2) rectangle (0.9912,2.2412);
\fill[glowblue!40] (1,2) rectangle (1.2412,2.2412);
\fill[glowblue!40] (1.25,2) rectangle (1.4912,2.2412);
\fill[glowblue!40] (1.5,2) rectangle (1.7412,2.2412);
\fill[glowblue!40] (1.75,2) rectangle (1.9912,2.2412);
\fill[glowblue!40] (2,2) rectangle (2.2412,2.2412);
\fill[glowblue!40] (2.25,2) rectangle (2.4912,2.2412);
\fill[glowblue!40] (2.5,2) rectangle (2.7412,2.2412);
\fill[glowblue!40] (2.75,2) rectangle (2.9912,2.2412);
\fill[glowblue!40] (0,1.75) rectangle (0.2412,1.9912);
\fill[glowblue!40] (0.25,1.75) rectangle (0.4912,1.9912);
\fill[glowblue!40] (0.5,1.75) rectangle (0.7412,1.9912);
\fill[glowblue!40] (0.75,1.75) rectangle (0.9912,1.9912);
\fill[black!6] (1,1.75) rectangle (1.2412,1.9912);
\fill[glowblue] (1.25,1.75) rectangle (1.4912,1.9912);
\fill[glowblue] (1.5,1.75) rectangle (1.7412,1.9912);
\fill[glowblue] (1.75,1.75) rectangle (1.9912,1.9912);
\fill[glowblue] (2,1.75) rectangle (2.2412,1.9912);
\fill[glowblue] (2.25,1.75) rectangle (2.4912,1.9912);
\fill[glowblue] (2.5,1.75) rectangle (2.7412,1.9912);
\fill[glowblue] (2.75,1.75) rectangle (2.9912,1.9912);
\fill[glowblue!40] (0,1.5) rectangle (0.2412,1.7412);
\fill[glowblue!40] (0.25,1.5) rectangle (0.4912,1.7412);
\fill[glowblue!40] (0.5,1.5) rectangle (0.7412,1.7412);
\fill[glowblue!40] (0.75,1.5) rectangle (0.9912,1.7412);
\fill[glowblue] (1,1.5) rectangle (1.2412,1.7412);
\fill[black!6] (1.25,1.5) rectangle (1.4912,1.7412);
\fill[glowblue] (1.5,1.5) rectangle (1.7412,1.7412);
\fill[glowblue] (1.75,1.5) rectangle (1.9912,1.7412);
\fill[glowblue] (2,1.5) rectangle (2.2412,1.7412);
\fill[glowblue] (2.25,1.5) rectangle (2.4912,1.7412);
\fill[glowblue] (2.5,1.5) rectangle (2.7412,1.7412);
\fill[glowblue] (2.75,1.5) rectangle (2.9912,1.7412);
\fill[glowblue!40] (0,1.25) rectangle (0.2412,1.4912);
\fill[glowblue!40] (0.25,1.25) rectangle (0.4912,1.4912);
\fill[glowblue!40] (0.5,1.25) rectangle (0.7412,1.4912);
\fill[glowblue!40] (0.75,1.25) rectangle (0.9912,1.4912);
\fill[glowblue] (1,1.25) rectangle (1.2412,1.4912);
\fill[glowblue] (1.25,1.25) rectangle (1.4912,1.4912);
\fill[black!6] (1.5,1.25) rectangle (1.7412,1.4912);
\fill[glowblue] (1.75,1.25) rectangle (1.9912,1.4912);
\fill[glowblue] (2,1.25) rectangle (2.2412,1.4912);
\fill[glowblue] (2.25,1.25) rectangle (2.4912,1.4912);
\fill[glowblue] (2.5,1.25) rectangle (2.7412,1.4912);
\fill[glowblue] (2.75,1.25) rectangle (2.9912,1.4912);
\fill[glowblue!40] (0,1) rectangle (0.2412,1.2412);
\fill[glowblue!40] (0.25,1) rectangle (0.4912,1.2412);
\fill[glowblue!40] (0.5,1) rectangle (0.7412,1.2412);
\fill[glowblue!40] (0.75,1) rectangle (0.9912,1.2412);
\fill[glowblue] (1,1) rectangle (1.2412,1.2412);
\fill[glowblue] (1.25,1) rectangle (1.4912,1.2412);
\fill[glowblue] (1.5,1) rectangle (1.7412,1.2412);
\fill[black!6] (1.75,1) rectangle (1.9912,1.2412);
\fill[glowblue] (2,1) rectangle (2.2412,1.2412);
\fill[glowblue] (2.25,1) rectangle (2.4912,1.2412);
\fill[glowblue] (2.5,1) rectangle (2.7412,1.2412);
\fill[glowblue] (2.75,1) rectangle (2.9912,1.2412);
\fill[glowblue!40] (0,0.75) rectangle (0.2412,0.9912);
\fill[glowblue!40] (0.25,0.75) rectangle (0.4912,0.9912);
\fill[glowblue!40] (0.5,0.75) rectangle (0.7412,0.9912);
\fill[glowblue!40] (0.75,0.75) rectangle (0.9912,0.9912);
\fill[glowblue] (1,0.75) rectangle (1.2412,0.9912);
\fill[glowblue] (1.25,0.75) rectangle (1.4912,0.9912);
\fill[glowblue] (1.5,0.75) rectangle (1.7412,0.9912);
\fill[glowblue] (1.75,0.75) rectangle (1.9912,0.9912);
\fill[black!6] (2,0.75) rectangle (2.2412,0.9912);
\fill[glowblue] (2.25,0.75) rectangle (2.4912,0.9912);
\fill[glowblue] (2.5,0.75) rectangle (2.7412,0.9912);
\fill[glowblue] (2.75,0.75) rectangle (2.9912,0.9912);
\fill[glowblue!40] (0,0.5) rectangle (0.2412,0.7412);
\fill[glowblue!40] (0.25,0.5) rectangle (0.4912,0.7412);
\fill[glowblue!40] (0.5,0.5) rectangle (0.7412,0.7412);
\fill[glowblue!40] (0.75,0.5) rectangle (0.9912,0.7412);
\fill[glowblue] (1,0.5) rectangle (1.2412,0.7412);
\fill[glowblue] (1.25,0.5) rectangle (1.4912,0.7412);
\fill[glowblue] (1.5,0.5) rectangle (1.7412,0.7412);
\fill[glowblue] (1.75,0.5) rectangle (1.9912,0.7412);
\fill[glowblue] (2,0.5) rectangle (2.2412,0.7412);
\fill[black!6] (2.25,0.5) rectangle (2.4912,0.7412);
\fill[glowblue] (2.5,0.5) rectangle (2.7412,0.7412);
\fill[glowblue] (2.75,0.5) rectangle (2.9912,0.7412);
\fill[glowblue!40] (0,0.25) rectangle (0.2412,0.4912);
\fill[glowblue!40] (0.25,0.25) rectangle (0.4912,0.4912);
\fill[glowblue!40] (0.5,0.25) rectangle (0.7412,0.4912);
\fill[glowblue!40] (0.75,0.25) rectangle (0.9912,0.4912);
\fill[glowblue] (1,0.25) rectangle (1.2412,0.4912);
\fill[glowblue] (1.25,0.25) rectangle (1.4912,0.4912);
\fill[glowblue] (1.5,0.25) rectangle (1.7412,0.4912);
\fill[glowblue] (1.75,0.25) rectangle (1.9912,0.4912);
\fill[glowblue] (2,0.25) rectangle (2.2412,0.4912);
\fill[glowblue] (2.25,0.25) rectangle (2.4912,0.4912);
\fill[black!6] (2.5,0.25) rectangle (2.7412,0.4912);
\fill[glowblue] (2.75,0.25) rectangle (2.9912,0.4912);
\fill[glowblue!40] (0,0) rectangle (0.2412,0.2412);
\fill[glowblue!40] (0.25,0) rectangle (0.4912,0.2412);
\fill[glowblue!40] (0.5,0) rectangle (0.7412,0.2412);
\fill[glowblue!40] (0.75,0) rectangle (0.9912,0.2412);
\fill[glowblue] (1,0) rectangle (1.2412,0.2412);
\fill[glowblue] (1.25,0) rectangle (1.4912,0.2412);
\fill[glowblue] (1.5,0) rectangle (1.7412,0.2412);
\fill[glowblue] (1.75,0) rectangle (1.9912,0.2412);
\fill[glowblue] (2,0) rectangle (2.2412,0.2412);
\fill[glowblue] (2.25,0) rectangle (2.4912,0.2412);
\fill[glowblue] (2.5,0) rectangle (2.7412,0.2412);
\fill[black!6] (2.75,0) rectangle (2.9912,0.2412);
\node[] at (1.5,-0.35) {$K$};
\fill[black!6] (4.85,2.75) rectangle (5.0912,2.9912);
\fill[black!6] (5.1,2.75) rectangle (5.3412,2.9912);
\fill[glowblue] (5.35,2.75) rectangle (5.5912,2.9912);
\fill[glowgold] (5.6,2.75) rectangle (5.8412,2.9912);
\fill[black!6] (5.85,2.75) rectangle (6.0912,2.9912);
\fill[black!6] (6.1,2.75) rectangle (6.3412,2.9912);
\fill[black!6] (6.35,2.75) rectangle (6.5912,2.9912);
\fill[black!6] (6.6,2.75) rectangle (6.8412,2.9912);
\fill[black!6] (6.85,2.75) rectangle (7.0912,2.9912);
\fill[black!6] (7.1,2.75) rectangle (7.3412,2.9912);
\fill[black!6] (7.35,2.75) rectangle (7.5912,2.9912);
\fill[black!6] (7.6,2.75) rectangle (7.8412,2.9912);
\fill[black!6] (4.85,2.5) rectangle (5.0912,2.7412);
\fill[black!6] (5.1,2.5) rectangle (5.3412,2.7412);
\fill[glowgold] (5.35,2.5) rectangle (5.5912,2.7412);
\fill[glowblue] (5.6,2.5) rectangle (5.8412,2.7412);
\fill[black!6] (5.85,2.5) rectangle (6.0912,2.7412);
\fill[black!6] (6.1,2.5) rectangle (6.3412,2.7412);
\fill[black!6] (6.35,2.5) rectangle (6.5912,2.7412);
\fill[black!6] (6.6,2.5) rectangle (6.8412,2.7412);
\fill[black!6] (6.85,2.5) rectangle (7.0912,2.7412);
\fill[black!6] (7.1,2.5) rectangle (7.3412,2.7412);
\fill[black!6] (7.35,2.5) rectangle (7.5912,2.7412);
\fill[black!6] (7.6,2.5) rectangle (7.8412,2.7412);
\fill[glowblue] (4.85,2.25) rectangle (5.0912,2.4912);
\fill[glowgold] (5.1,2.25) rectangle (5.3412,2.4912);
\fill[black!6] (5.35,2.25) rectangle (5.5912,2.4912);
\fill[black!6] (5.6,2.25) rectangle (5.8412,2.4912);
\fill[black!6] (5.85,2.25) rectangle (6.0912,2.4912);
\fill[black!6] (6.1,2.25) rectangle (6.3412,2.4912);
\fill[black!6] (6.35,2.25) rectangle (6.5912,2.4912);
\fill[black!6] (6.6,2.25) rectangle (6.8412,2.4912);
\fill[black!6] (6.85,2.25) rectangle (7.0912,2.4912);
\fill[black!6] (7.1,2.25) rectangle (7.3412,2.4912);
\fill[black!6] (7.35,2.25) rectangle (7.5912,2.4912);
\fill[black!6] (7.6,2.25) rectangle (7.8412,2.4912);
\fill[glowgold] (4.85,2) rectangle (5.0912,2.2412);
\fill[glowblue] (5.1,2) rectangle (5.3412,2.2412);
\fill[black!6] (5.35,2) rectangle (5.5912,2.2412);
\fill[black!6] (5.6,2) rectangle (5.8412,2.2412);
\fill[black!6] (5.85,2) rectangle (6.0912,2.2412);
\fill[black!6] (6.1,2) rectangle (6.3412,2.2412);
\fill[black!6] (6.35,2) rectangle (6.5912,2.2412);
\fill[black!6] (6.6,2) rectangle (6.8412,2.2412);
\fill[black!6] (6.85,2) rectangle (7.0912,2.2412);
\fill[black!6] (7.1,2) rectangle (7.3412,2.2412);
\fill[black!6] (7.35,2) rectangle (7.5912,2.2412);
\fill[black!6] (7.6,2) rectangle (7.8412,2.2412);
\fill[black!6] (4.85,1.75) rectangle (5.0912,1.9912);
\fill[black!6] (5.1,1.75) rectangle (5.3412,1.9912);
\fill[black!6] (5.35,1.75) rectangle (5.5912,1.9912);
\fill[black!6] (5.6,1.75) rectangle (5.8412,1.9912);
\fill[black!6] (5.85,1.75) rectangle (6.0912,1.9912);
\fill[black!6] (6.1,1.75) rectangle (6.3412,1.9912);
\fill[black!6] (6.35,1.75) rectangle (6.5912,1.9912);
\fill[black!6] (6.6,1.75) rectangle (6.8412,1.9912);
\fill[black!6] (6.85,1.75) rectangle (7.0912,1.9912);
\fill[black!6] (7.1,1.75) rectangle (7.3412,1.9912);
\fill[black!6] (7.35,1.75) rectangle (7.5912,1.9912);
\fill[black!6] (7.6,1.75) rectangle (7.8412,1.9912);
\fill[black!6] (4.85,1.5) rectangle (5.0912,1.7412);
\fill[black!6] (5.1,1.5) rectangle (5.3412,1.7412);
\fill[black!6] (5.35,1.5) rectangle (5.5912,1.7412);
\fill[black!6] (5.6,1.5) rectangle (5.8412,1.7412);
\fill[black!6] (5.85,1.5) rectangle (6.0912,1.7412);
\fill[black!6] (6.1,1.5) rectangle (6.3412,1.7412);
\fill[black!6] (6.35,1.5) rectangle (6.5912,1.7412);
\fill[black!6] (6.6,1.5) rectangle (6.8412,1.7412);
\fill[black!6] (6.85,1.5) rectangle (7.0912,1.7412);
\fill[black!6] (7.1,1.5) rectangle (7.3412,1.7412);
\fill[black!6] (7.35,1.5) rectangle (7.5912,1.7412);
\fill[black!6] (7.6,1.5) rectangle (7.8412,1.7412);
\fill[black!6] (4.85,1.25) rectangle (5.0912,1.4912);
\fill[black!6] (5.1,1.25) rectangle (5.3412,1.4912);
\fill[black!6] (5.35,1.25) rectangle (5.5912,1.4912);
\fill[black!6] (5.6,1.25) rectangle (5.8412,1.4912);
\fill[black!6] (5.85,1.25) rectangle (6.0912,1.4912);
\fill[black!6] (6.1,1.25) rectangle (6.3412,1.4912);
\fill[black!6] (6.35,1.25) rectangle (6.5912,1.4912);
\fill[black!6] (6.6,1.25) rectangle (6.8412,1.4912);
\fill[black!6] (6.85,1.25) rectangle (7.0912,1.4912);
\fill[black!6] (7.1,1.25) rectangle (7.3412,1.4912);
\fill[black!6] (7.35,1.25) rectangle (7.5912,1.4912);
\fill[black!6] (7.6,1.25) rectangle (7.8412,1.4912);
\fill[black!6] (4.85,1) rectangle (5.0912,1.2412);
\fill[black!6] (5.1,1) rectangle (5.3412,1.2412);
\fill[black!6] (5.35,1) rectangle (5.5912,1.2412);
\fill[black!6] (5.6,1) rectangle (5.8412,1.2412);
\fill[black!6] (5.85,1) rectangle (6.0912,1.2412);
\fill[black!6] (6.1,1) rectangle (6.3412,1.2412);
\fill[black!6] (6.35,1) rectangle (6.5912,1.2412);
\fill[black!6] (6.6,1) rectangle (6.8412,1.2412);
\fill[black!6] (6.85,1) rectangle (7.0912,1.2412);
\fill[black!6] (7.1,1) rectangle (7.3412,1.2412);
\fill[black!6] (7.35,1) rectangle (7.5912,1.2412);
\fill[black!6] (7.6,1) rectangle (7.8412,1.2412);
\fill[black!6] (4.85,0.75) rectangle (5.0912,0.9912);
\fill[black!6] (5.1,0.75) rectangle (5.3412,0.9912);
\fill[black!6] (5.35,0.75) rectangle (5.5912,0.9912);
\fill[black!6] (5.6,0.75) rectangle (5.8412,0.9912);
\fill[black!6] (5.85,0.75) rectangle (6.0912,0.9912);
\fill[black!6] (6.1,0.75) rectangle (6.3412,0.9912);
\fill[black!6] (6.35,0.75) rectangle (6.5912,0.9912);
\fill[black!6] (6.6,0.75) rectangle (6.8412,0.9912);
\fill[black!6] (6.85,0.75) rectangle (7.0912,0.9912);
\fill[black!6] (7.1,0.75) rectangle (7.3412,0.9912);
\fill[black!6] (7.35,0.75) rectangle (7.5912,0.9912);
\fill[black!6] (7.6,0.75) rectangle (7.8412,0.9912);
\fill[black!6] (4.85,0.5) rectangle (5.0912,0.7412);
\fill[black!6] (5.1,0.5) rectangle (5.3412,0.7412);
\fill[black!6] (5.35,0.5) rectangle (5.5912,0.7412);
\fill[black!6] (5.6,0.5) rectangle (5.8412,0.7412);
\fill[black!6] (5.85,0.5) rectangle (6.0912,0.7412);
\fill[black!6] (6.1,0.5) rectangle (6.3412,0.7412);
\fill[black!6] (6.35,0.5) rectangle (6.5912,0.7412);
\fill[black!6] (6.6,0.5) rectangle (6.8412,0.7412);
\fill[black!6] (6.85,0.5) rectangle (7.0912,0.7412);
\fill[black!6] (7.1,0.5) rectangle (7.3412,0.7412);
\fill[black!6] (7.35,0.5) rectangle (7.5912,0.7412);
\fill[black!6] (7.6,0.5) rectangle (7.8412,0.7412);
\fill[black!6] (4.85,0.25) rectangle (5.0912,0.4912);
\fill[black!6] (5.1,0.25) rectangle (5.3412,0.4912);
\fill[black!6] (5.35,0.25) rectangle (5.5912,0.4912);
\fill[black!6] (5.6,0.25) rectangle (5.8412,0.4912);
\fill[black!6] (5.85,0.25) rectangle (6.0912,0.4912);
\fill[black!6] (6.1,0.25) rectangle (6.3412,0.4912);
\fill[black!6] (6.35,0.25) rectangle (6.5912,0.4912);
\fill[black!6] (6.6,0.25) rectangle (6.8412,0.4912);
\fill[black!6] (6.85,0.25) rectangle (7.0912,0.4912);
\fill[black!6] (7.1,0.25) rectangle (7.3412,0.4912);
\fill[black!6] (7.35,0.25) rectangle (7.5912,0.4912);
\fill[black!6] (7.6,0.25) rectangle (7.8412,0.4912);
\fill[black!6] (4.85,0) rectangle (5.0912,0.2412);
\fill[black!6] (5.1,0) rectangle (5.3412,0.2412);
\fill[black!6] (5.35,0) rectangle (5.5912,0.2412);
\fill[black!6] (5.6,0) rectangle (5.8412,0.2412);
\fill[black!6] (5.85,0) rectangle (6.0912,0.2412);
\fill[black!6] (6.1,0) rectangle (6.3412,0.2412);
\fill[black!6] (6.35,0) rectangle (6.5912,0.2412);
\fill[black!6] (6.6,0) rectangle (6.8412,0.2412);
\fill[black!6] (6.85,0) rectangle (7.0912,0.2412);
\fill[black!6] (7.1,0) rectangle (7.3412,0.2412);
\fill[black!6] (7.35,0) rectangle (7.5912,0.2412);
\fill[black!6] (7.6,0) rectangle (7.8412,0.2412);
\node[] at (6.35,-0.35) {$A$};
\fill[glowblue] (9.7,2.75) rectangle (9.9413,2.9912);
\fill[glowgold] (9.95,2.75) rectangle (10.1913,2.9912);
\fill[black!6] (10.2,2.75) rectangle (10.4413,2.9912);
\fill[black!6] (10.45,2.75) rectangle (10.6913,2.9912);
\fill[black!6] (10.7,2.75) rectangle (10.9413,2.9912);
\fill[black!6] (10.95,2.75) rectangle (11.1913,2.9912);
\fill[black!6] (11.2,2.75) rectangle (11.4413,2.9912);
\fill[black!6] (11.45,2.75) rectangle (11.6913,2.9912);
\fill[black!6] (11.7,2.75) rectangle (11.9413,2.9912);
\fill[black!6] (11.95,2.75) rectangle (12.1913,2.9912);
\fill[black!6] (12.2,2.75) rectangle (12.4413,2.9912);
\fill[black!6] (12.45,2.75) rectangle (12.6913,2.9912);
\fill[glowgold] (9.7,2.5) rectangle (9.9413,2.7412);
\fill[glowblue] (9.95,2.5) rectangle (10.1913,2.7412);
\fill[black!6] (10.2,2.5) rectangle (10.4413,2.7412);
\fill[black!6] (10.45,2.5) rectangle (10.6913,2.7412);
\fill[black!6] (10.7,2.5) rectangle (10.9413,2.7412);
\fill[black!6] (10.95,2.5) rectangle (11.1913,2.7412);
\fill[black!6] (11.2,2.5) rectangle (11.4413,2.7412);
\fill[black!6] (11.45,2.5) rectangle (11.6913,2.7412);
\fill[black!6] (11.7,2.5) rectangle (11.9413,2.7412);
\fill[black!6] (11.95,2.5) rectangle (12.1913,2.7412);
\fill[black!6] (12.2,2.5) rectangle (12.4413,2.7412);
\fill[black!6] (12.45,2.5) rectangle (12.6913,2.7412);
\fill[black!6] (9.7,2.25) rectangle (9.9413,2.4912);
\fill[black!6] (9.95,2.25) rectangle (10.1913,2.4912);
\fill[glowblue] (10.2,2.25) rectangle (10.4413,2.4912);
\fill[glowgold] (10.45,2.25) rectangle (10.6913,2.4912);
\fill[black!6] (10.7,2.25) rectangle (10.9413,2.4912);
\fill[black!6] (10.95,2.25) rectangle (11.1913,2.4912);
\fill[black!6] (11.2,2.25) rectangle (11.4413,2.4912);
\fill[black!6] (11.45,2.25) rectangle (11.6913,2.4912);
\fill[black!6] (11.7,2.25) rectangle (11.9413,2.4912);
\fill[black!6] (11.95,2.25) rectangle (12.1913,2.4912);
\fill[black!6] (12.2,2.25) rectangle (12.4413,2.4912);
\fill[black!6] (12.45,2.25) rectangle (12.6913,2.4912);
\fill[black!6] (9.7,2) rectangle (9.9413,2.2412);
\fill[black!6] (9.95,2) rectangle (10.1913,2.2412);
\fill[glowgold] (10.2,2) rectangle (10.4413,2.2412);
\fill[glowblue] (10.45,2) rectangle (10.6913,2.2412);
\fill[black!6] (10.7,2) rectangle (10.9413,2.2412);
\fill[black!6] (10.95,2) rectangle (11.1913,2.2412);
\fill[black!6] (11.2,2) rectangle (11.4413,2.2412);
\fill[black!6] (11.45,2) rectangle (11.6913,2.2412);
\fill[black!6] (11.7,2) rectangle (11.9413,2.2412);
\fill[black!6] (11.95,2) rectangle (12.1913,2.2412);
\fill[black!6] (12.2,2) rectangle (12.4413,2.2412);
\fill[black!6] (12.45,2) rectangle (12.6913,2.2412);
\fill[black!6] (9.7,1.75) rectangle (9.9413,1.9912);
\fill[black!6] (9.95,1.75) rectangle (10.1913,1.9912);
\fill[black!6] (10.2,1.75) rectangle (10.4413,1.9912);
\fill[black!6] (10.45,1.75) rectangle (10.6913,1.9912);
\fill[black!6] (10.7,1.75) rectangle (10.9413,1.9912);
\fill[black!6] (10.95,1.75) rectangle (11.1913,1.9912);
\fill[black!6] (11.2,1.75) rectangle (11.4413,1.9912);
\fill[black!6] (11.45,1.75) rectangle (11.6913,1.9912);
\fill[black!6] (11.7,1.75) rectangle (11.9413,1.9912);
\fill[black!6] (11.95,1.75) rectangle (12.1913,1.9912);
\fill[black!6] (12.2,1.75) rectangle (12.4413,1.9912);
\fill[black!6] (12.45,1.75) rectangle (12.6913,1.9912);
\fill[black!6] (9.7,1.5) rectangle (9.9413,1.7412);
\fill[black!6] (9.95,1.5) rectangle (10.1913,1.7412);
\fill[black!6] (10.2,1.5) rectangle (10.4413,1.7412);
\fill[black!6] (10.45,1.5) rectangle (10.6913,1.7412);
\fill[black!6] (10.7,1.5) rectangle (10.9413,1.7412);
\fill[black!6] (10.95,1.5) rectangle (11.1913,1.7412);
\fill[black!6] (11.2,1.5) rectangle (11.4413,1.7412);
\fill[black!6] (11.45,1.5) rectangle (11.6913,1.7412);
\fill[black!6] (11.7,1.5) rectangle (11.9413,1.7412);
\fill[black!6] (11.95,1.5) rectangle (12.1913,1.7412);
\fill[black!6] (12.2,1.5) rectangle (12.4413,1.7412);
\fill[black!6] (12.45,1.5) rectangle (12.6913,1.7412);
\fill[black!6] (9.7,1.25) rectangle (9.9413,1.4912);
\fill[black!6] (9.95,1.25) rectangle (10.1913,1.4912);
\fill[black!6] (10.2,1.25) rectangle (10.4413,1.4912);
\fill[black!6] (10.45,1.25) rectangle (10.6913,1.4912);
\fill[black!6] (10.7,1.25) rectangle (10.9413,1.4912);
\fill[black!6] (10.95,1.25) rectangle (11.1913,1.4912);
\fill[black!6] (11.2,1.25) rectangle (11.4413,1.4912);
\fill[black!6] (11.45,1.25) rectangle (11.6913,1.4912);
\fill[black!6] (11.7,1.25) rectangle (11.9413,1.4912);
\fill[black!6] (11.95,1.25) rectangle (12.1913,1.4912);
\fill[black!6] (12.2,1.25) rectangle (12.4413,1.4912);
\fill[black!6] (12.45,1.25) rectangle (12.6913,1.4912);
\fill[black!6] (9.7,1) rectangle (9.9413,1.2412);
\fill[black!6] (9.95,1) rectangle (10.1913,1.2412);
\fill[black!6] (10.2,1) rectangle (10.4413,1.2412);
\fill[black!6] (10.45,1) rectangle (10.6913,1.2412);
\fill[black!6] (10.7,1) rectangle (10.9413,1.2412);
\fill[black!6] (10.95,1) rectangle (11.1913,1.2412);
\fill[black!6] (11.2,1) rectangle (11.4413,1.2412);
\fill[black!6] (11.45,1) rectangle (11.6913,1.2412);
\fill[black!6] (11.7,1) rectangle (11.9413,1.2412);
\fill[black!6] (11.95,1) rectangle (12.1913,1.2412);
\fill[black!6] (12.2,1) rectangle (12.4413,1.2412);
\fill[black!6] (12.45,1) rectangle (12.6913,1.2412);
\fill[black!6] (9.7,0.75) rectangle (9.9413,0.9912);
\fill[black!6] (9.95,0.75) rectangle (10.1913,0.9912);
\fill[black!6] (10.2,0.75) rectangle (10.4413,0.9912);
\fill[black!6] (10.45,0.75) rectangle (10.6913,0.9912);
\fill[black!6] (10.7,0.75) rectangle (10.9413,0.9912);
\fill[black!6] (10.95,0.75) rectangle (11.1913,0.9912);
\fill[black!6] (11.2,0.75) rectangle (11.4413,0.9912);
\fill[black!6] (11.45,0.75) rectangle (11.6913,0.9912);
\fill[black!6] (11.7,0.75) rectangle (11.9413,0.9912);
\fill[black!6] (11.95,0.75) rectangle (12.1913,0.9912);
\fill[black!6] (12.2,0.75) rectangle (12.4413,0.9912);
\fill[black!6] (12.45,0.75) rectangle (12.6913,0.9912);
\fill[black!6] (9.7,0.5) rectangle (9.9413,0.7412);
\fill[black!6] (9.95,0.5) rectangle (10.1913,0.7412);
\fill[black!6] (10.2,0.5) rectangle (10.4413,0.7412);
\fill[black!6] (10.45,0.5) rectangle (10.6913,0.7412);
\fill[black!6] (10.7,0.5) rectangle (10.9413,0.7412);
\fill[black!6] (10.95,0.5) rectangle (11.1913,0.7412);
\fill[black!6] (11.2,0.5) rectangle (11.4413,0.7412);
\fill[black!6] (11.45,0.5) rectangle (11.6913,0.7412);
\fill[black!6] (11.7,0.5) rectangle (11.9413,0.7412);
\fill[black!6] (11.95,0.5) rectangle (12.1913,0.7412);
\fill[black!6] (12.2,0.5) rectangle (12.4413,0.7412);
\fill[black!6] (12.45,0.5) rectangle (12.6913,0.7412);
\fill[black!6] (9.7,0.25) rectangle (9.9413,0.4912);
\fill[black!6] (9.95,0.25) rectangle (10.1913,0.4912);
\fill[black!6] (10.2,0.25) rectangle (10.4413,0.4912);
\fill[black!6] (10.45,0.25) rectangle (10.6913,0.4912);
\fill[black!6] (10.7,0.25) rectangle (10.9413,0.4912);
\fill[black!6] (10.95,0.25) rectangle (11.1913,0.4912);
\fill[black!6] (11.2,0.25) rectangle (11.4413,0.4912);
\fill[black!6] (11.45,0.25) rectangle (11.6913,0.4912);
\fill[black!6] (11.7,0.25) rectangle (11.9413,0.4912);
\fill[black!6] (11.95,0.25) rectangle (12.1913,0.4912);
\fill[black!6] (12.2,0.25) rectangle (12.4413,0.4912);
\fill[black!6] (12.45,0.25) rectangle (12.6913,0.4912);
\fill[black!6] (9.7,0) rectangle (9.9413,0.2412);
\fill[black!6] (9.95,0) rectangle (10.1913,0.2412);
\fill[black!6] (10.2,0) rectangle (10.4413,0.2412);
\fill[black!6] (10.45,0) rectangle (10.6913,0.2412);
\fill[black!6] (10.7,0) rectangle (10.9413,0.2412);
\fill[black!6] (10.95,0) rectangle (11.1913,0.2412);
\fill[black!6] (11.2,0) rectangle (11.4413,0.2412);
\fill[black!6] (11.45,0) rectangle (11.6913,0.2412);
\fill[black!6] (11.7,0) rectangle (11.9413,0.2412);
\fill[black!6] (11.95,0) rectangle (12.1913,0.2412);
\fill[black!6] (12.2,0) rectangle (12.4413,0.2412);
\fill[black!6] (12.45,0) rectangle (12.6913,0.2412);
\node[] at (11.2,-0.35) {$A^2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 17.}} The $4$ distinguished sites come first, with $8$ other sites. Blue and gold indicate opposite signs. The diagonal of $A^2$ concentrates on the first $4$ sites.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Optimal rate]\label{sharp4}
No uniform estimate of Theorem~\ref{pauli5} at zero fields can replace $4b$ by $ab$ with $a<4$, even allowing a fixed multiplicative constant and restricting to Walsh bases.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Take $K=b(\mathbf1\mathbf1^t-I)/N$ with $b>1$ and choose a nonzero Walsh direction $A$ with trace and row sums zero, for example the difference of $2$ nonconstant character projections. In the Gaussian representation $B=b\mathbf1\mathbf1^t/N$ so all signs are conditionally independent with common mean $m=\tanh r$, with
$$r\sim \exp\left[N\left(\log\cosh r-\frac{r^2}{2b}\right)\right]\,dr$$
up to normalization. In $f_A$ both the constant and the linear terms in the centered signs vanish by the row sums. Taking its conditional covariance with $\sigma_x\sigma_y$ therefore gives $(1-m^2)^2A_{xy}$ for $x\ne y$, and the conditional mean of $f_A$ is zero. Consequently
$$DC(K)[A]=E(1-m^2)^2 A$$
where the derivative is in the scaled exchange. This identity controls the norm of the entire data derivative.

The weight concentrates at the $2$ maxima $\pm r_b$, where $r_b=b\tanh r_b>0$. Indeed $\tanh r/r$ decreases strictly for $r>0$ from one to zero, and away from any neighborhoods of the maxima the exponent has a strict gap on compact sets and a quadratic bound at infinity. Thus the multiplier tends to $\cosh^{-4} r_b$ as $N$ tends to infinity through powers of $2$. For large $b$ we have $r_b>b/2$ and $0<b-r_b\le 2b e^{-2r_b}$, so this limit is equivalent to $16e^{-4b}$. Apply the proposed estimate first to $K$ and $K+sA$ with $s\to0$, then let $N$ and finally $b$ tend to infinity. This forces $a\ge4$.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (9,0);
\node[anchor=east] at (-0.025,0) {$-2.5$};
\draw[black!17] (0,0.4) to (9,0.4);
\node[anchor=east] at (-0.025,0.4) {$-2$};
\draw[black!17] (0,1.2) to (9,1.2);
\node[anchor=east] at (-0.025,1.2) {$-1$};
\draw[black!17] (0,2) to (9,2);
\node[anchor=east] at (-0.025,2) {$0$};
\draw[black!17] (0,2.4) to (9,2.4);
\node[anchor=east] at (-0.025,2.4) {$0.5$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$-3$};
\draw[black!55] (1.5,0) to (1.5,-0.065);
\node[anchor=north] at (1.5,-0.07) {$-2$};
\draw[black!55] (3,0) to (3,-0.065);
\node[anchor=north] at (3,-0.07) {$-1$};
\draw[black!55] (4.5,0) to (4.5,-0.065);
\node[anchor=north] at (4.5,-0.07) {$0$};
\draw[black!55] (6,0) to (6,-0.065);
\node[anchor=north] at (6,-0.07) {$1$};
\draw[black!55] (7.5,0) to (7.5,-0.065);
\node[anchor=north] at (7.5,-0.07) {$2$};
\draw[black!55] (9,0) to (9,-0.065);
\node[anchor=north] at (9,-0.07) {$3$};
\draw[black!55] (0,0) to (9,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (9.02,0) {$r$};
\draw[black!55] (0,2) to (9,2);
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0.2475) (0.09,0.3423) (0.18,0.4342) (0.27,0.5234) (0.36,0.6096) (0.45,0.6931) (0.54,0.7737) (0.63,0.8515) (0.72,0.9265) (0.81,0.9987) (0.9,1.068) (0.99,1.1346) (1.08,1.1984) (1.17,1.2595) (1.26,1.3178) (1.35,1.3734) (1.44,1.4263) (1.53,1.4764) (1.62,1.5239) (1.71,1.5688) (1.8,1.611) (1.89,1.6507) (1.98,1.6878) (2.07,1.7225) (2.16,1.7546) (2.25,1.7844) (2.34,1.8117) (2.43,1.8368) (2.52,1.8597) (2.61,1.8804) (2.7,1.899) (2.79,1.9155) (2.88,1.9302) (2.97,1.9431) (3.06,1.9543) (3.15,1.9639) (3.24,1.972) (3.33,1.9787) (3.42,1.9842) (3.51,1.9886) (3.6,1.9921) (3.69,1.9947) (3.78,1.9967) (3.87,1.998) (3.96,1.9989) (4.05,1.9995) (4.14,1.9998) (4.23,1.9999) (4.32,2) (4.41,2) (4.5,2) (4.59,2) (4.68,2) (4.77,1.9999) (4.86,1.9998) (4.95,1.9995) (5.04,1.9989) (5.13,1.998) (5.22,1.9967) (5.31,1.9947) (5.4,1.9921) (5.49,1.9886) (5.58,1.9842) (5.67,1.9787) (5.76,1.972) (5.85,1.9639) (5.94,1.9543) (6.03,1.9431) (6.12,1.9302) (6.21,1.9155) (6.3,1.899) (6.39,1.8804) (6.48,1.8597) (6.57,1.8368) (6.66,1.8117) (6.75,1.7844) (6.84,1.7546) (6.93,1.7225) (7.02,1.6878) (7.11,1.6507) (7.2,1.611) (7.29,1.5688) (7.38,1.5239) (7.47,1.4764) (7.56,1.4263) (7.65,1.3734) (7.74,1.3178) (7.83,1.2595) (7.92,1.1984) (8.01,1.1346) (8.1,1.068) (8.19,0.9987) (8.28,0.9265) (8.37,0.8515) (8.46,0.7737) (8.55,0.6931) (8.64,0.6096) (8.73,0.5234) (8.82,0.4342) (8.91,0.3423) (9,0.2475)};
\draw[glowblue,line width=1.1pt] (9.65,1.86) to (10.32,1.86);
\node[anchor=west] at (10.45,1.86) {$b=1$};
\draw[sea,line width=1.1pt] plot coordinates {(0,1.4475) (0.09,1.4948) (0.18,1.5402) (0.27,1.5837) (0.36,1.6253) (0.45,1.6651) (0.54,1.703) (0.63,1.739) (0.72,1.7732) (0.81,1.8055) (0.9,1.836) (0.99,1.8647) (1.08,1.8916) (1.17,1.9166) (1.26,1.9399) (1.35,1.9614) (1.44,1.9811) (1.53,1.9991) (1.62,2.0155) (1.71,2.0301) (1.8,2.043) (1.89,2.0544) (1.98,2.0642) (2.07,2.0724) (2.16,2.0791) (2.25,2.0844) (2.34,2.0882) (2.43,2.0907) (2.52,2.092) (2.61,2.092) (2.7,2.091) (2.79,2.0888) (2.88,2.0858) (2.97,2.0818) (3.06,2.0772) (3.15,2.0719) (3.24,2.066) (3.33,2.0598) (3.42,2.0533) (3.51,2.0467) (3.6,2.0401) (3.69,2.0336) (3.78,2.0274) (3.87,2.0215) (3.96,2.0162) (4.05,2.0115) (4.14,2.0075) (4.23,2.0043) (4.32,2.0019) (4.41,2.0005) (4.5,2) (4.59,2.0005) (4.68,2.0019) (4.77,2.0043) (4.86,2.0075) (4.95,2.0115) (5.04,2.0162) (5.13,2.0215) (5.22,2.0274) (5.31,2.0336) (5.4,2.0401) (5.49,2.0467) (5.58,2.0533) (5.67,2.0598) (5.76,2.066) (5.85,2.0719) (5.94,2.0772) (6.03,2.0818) (6.12,2.0858) (6.21,2.0888) (6.3,2.091) (6.39,2.092) (6.48,2.092) (6.57,2.0907) (6.66,2.0882) (6.75,2.0844) (6.84,2.0791) (6.93,2.0724) (7.02,2.0642) (7.11,2.0544) (7.2,2.043) (7.29,2.0301) (7.38,2.0155) (7.47,1.9991) (7.56,1.9811) (7.65,1.9614) (7.74,1.9399) (7.83,1.9166) (7.92,1.8916) (8.01,1.8647) (8.1,1.836) (8.19,1.8055) (8.28,1.7732) (8.37,1.739) (8.46,1.703) (8.55,1.6651) (8.64,1.6253) (8.73,1.5837) (8.82,1.5402) (8.91,1.4948) (9,1.4475)};
\draw[sea,line width=1.1pt] (9.65,1.32) to (10.32,1.32);
\node[anchor=west] at (10.45,1.32) {$b=1.5$};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,2.0475) (0.09,2.071) (0.18,2.0931) (0.27,2.1138) (0.36,2.1332) (0.45,2.1511) (0.54,2.1676) (0.63,2.1828) (0.72,2.1966) (0.81,2.209) (0.9,2.22) (0.99,2.2298) (1.08,2.2381) (1.17,2.2452) (1.26,2.2509) (1.35,2.2554) (1.44,2.2586) (1.53,2.2605) (1.62,2.2612) (1.71,2.2607) (1.8,2.259) (1.89,2.2562) (1.98,2.2523) (2.07,2.2473) (2.16,2.2413) (2.25,2.2344) (2.34,2.2265) (2.43,2.2177) (2.52,2.2081) (2.61,2.1979) (2.7,2.187) (2.79,2.1755) (2.88,2.1635) (2.97,2.1512) (3.06,2.1386) (3.15,2.1259) (3.24,2.1131) (3.33,2.1004) (3.42,2.0879) (3.51,2.0758) (3.6,2.0641) (3.69,2.0531) (3.78,2.0427) (3.87,2.0333) (3.96,2.0248) (4.05,2.0175) (4.14,2.0113) (4.23,2.0064) (4.32,2.0029) (4.41,2.0007) (4.5,2) (4.59,2.0007) (4.68,2.0029) (4.77,2.0064) (4.86,2.0113) (4.95,2.0175) (5.04,2.0248) (5.13,2.0333) (5.22,2.0427) (5.31,2.0531) (5.4,2.0641) (5.49,2.0758) (5.58,2.0879) (5.67,2.1004) (5.76,2.1131) (5.85,2.1259) (5.94,2.1386) (6.03,2.1512) (6.12,2.1635) (6.21,2.1755) (6.3,2.187) (6.39,2.1979) (6.48,2.2081) (6.57,2.2177) (6.66,2.2265) (6.75,2.2344) (6.84,2.2413) (6.93,2.2473) (7.02,2.2523) (7.11,2.2562) (7.2,2.259) (7.29,2.2607) (7.38,2.2612) (7.47,2.2605) (7.56,2.2586) (7.65,2.2554) (7.74,2.2509) (7.83,2.2452) (7.92,2.2381) (8.01,2.2298) (8.1,2.22) (8.19,2.209) (8.28,2.1966) (8.37,2.1828) (8.46,2.1676) (8.55,2.1511) (8.64,2.1332) (8.73,2.1138) (8.82,2.0931) (8.91,2.071) (9,2.0475)};
\draw[glowgold,line width=1.1pt] (9.65,0.78) to (10.32,0.78);
\node[anchor=west] at (10.45,0.78) {$b=2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 18.}} Exponent $\log\cosh r-r^2/(2b)$ in the field integral. For $b>1$ the mass concentrates near $2$ nonzero maximizers.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The program \texttt{volume.py} compares the Hessian with the bounds at nonzero fields and tests this rate at $N=400$. For longitudinal fields one run returning the signs gives all $N$ samples $|q_\lambda^*\sigma|^2$ simultaneously. We can therefore go from an error in the data to a bound in terms of the number of independent preparations.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Independent samples]
Use a real Hadamard basis and zero fields. Let $0<b<1$ and $\operatorname{osc}(\beta J)\le b$. For the maximum likelihood estimator $\widehat J$ from $M$ independent configurations under this same constraint in $\mathcal J$ we have
$$\left(E\frac{\|\widehat J-J\|_F^2}N\right)^{1/2}\le \frac{4e^{2(b+b^2)}}{\beta(1-b)\sqrt M}$$
so the estimate per exchange eigenvalue is independent of the order.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
First add an arbitrary linear field $\theta$. In the Gaussian representation we can shift $B$ by a further scalar to make it invertible with norm less than one, and pass to the limit at the end. The density of $\varphi$ is proportional to
$$\exp\left(-\frac12\varphi^t B^{-1}\varphi+\sum_x\log\cosh(\varphi_x+\theta_x)\right)$$
and the Hessian of its negative logarithm is at least $B^{-1}-I$. The variance inequality of Brascamp and Lieb \cite{BL} for linear functions bounds its covariance above by $(B^{-1}-I)^{-1}$. Since this covariance equals $B+B\operatorname{Cov}(\sigma)B$, we obtain $\operatorname{Cov}(\sigma)\le(I-B)^{-1}$. Removing the shift gives a bound $(1-b)^{-1}I$ uniform in the field.

For any real unit vector $q$ integrate the estimate twice along $\theta=sq$. At zero field the first derivative vanishes by symmetry, so $E e^{s q^t\sigma}\le e^{s^2/(2(1-b))}$ in the original law. The resulting $2$-sided tail bound $2e^{-(1-b)t^2/2}$ gives fourth moment at most $16/(1-b)^2$ by integration against $4t^3\,dt$. Thus the empirical readings satisfy $E\|\widehat y-y\|_2^2\le16N/[M(1-b)^2]$.

The feasible set in the scaled parameter is convex and compact by the trace constraint. The estimate minimizes $P(K)-\frac12\sum_\lambda(q_\lambda^*Kq_\lambda)\widehat y_\lambda$ there. Write $a_\lambda$ for the eigenvalues of $\widehat K-K=\beta(\widehat J-J)$ in the given basis. The derivative at $\widehat K$ toward $K$ is $\ge0$, so
$$\sum_\lambda a_\lambda(y_\lambda(\widehat J)-y_\lambda(J))\le\sum_\lambda a_\lambda(\widehat y_\lambda-y_\lambda(J))$$
where $\widehat y$ denotes the empirical readings. By the Hessian estimate in the proof of Theorem~\ref{pauli5} the left side is at least $e^{-2(b+b^2)}\|a\|_2^2$. Apply Cauchy-Schwarz on the right and use $\|a\|_2=\beta\|\widehat J-J\|_F$. The mean square bound on the readings gives the result.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Samples $M$} & \textcolor{glowblue}{$16$} & \textcolor{glowblue}{$64$} & \textcolor{glowblue}{$256$} & \textcolor{glowblue}{$1024$}\\
\hline
$1/\sqrt M$ & $1/4$ & $1/8$ & $1/16$ & $1/32$\\
\hline
Per-mode bound & $2.491$ & $1.245$ & $0.623$ & $0.311$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 7.}} The error estimate for $\beta=1$ and $b=1/4$. The bound is the same at every array size, and a factor $4$ in samples halves it.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Daskalakis, Kandiros and Yao \cite{DKY} use the Gaussian representation to bound the variance of linear forms in Ising spins from below. Here the perturbation of the exchange is quadratic in the spins. Its conditional variance must still see every bond, even when the fields at the two ends are large. Dagan, Daskalakis, Dikkala and Kandiros \cite{DDDK} study inference even from one configuration, under hypotheses on the interaction class. Our sample bound uses independent configurations and measures the error per eigenvalue. The restriction $b<1$ enters the estimate of the fluctuations of the empirical readings. It is absent from the deterministic inverse.

\smallskip
\noindent\textit{An unknown quadrupole.} At a higher spin the diagonal of the moment matrix is itself informative. Take the spin component $S$ along the third axis, with eigenvalues $s_j=j/\sqrt{s(s+1)/3}$ for $-s\le j\le s$ in unit steps, where $s\ge1$. For normalized trace $\tau$ on $d=2s+1$ levels put
$$R=\max_j|s_j|,\qquad v^2=\tau((S^2-I)^2),\qquad U=(S^2-I)/v$$
so $v>0$ and $I,S,U$ are orthonormal. The local term $-u U$ is unknown and common to all sites. Use the same scalar pair interaction as before. In the exponent $-\beta H$ allow known local terms $\theta_x S+G_x$, where each $G_x$ is real symmetric with zero diagonal and entries at least zero. The case $G_x=0$ is the commuting model. Transverse fields along the first axis are included after choosing the signs of the local basis vectors.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowgold] (0.142,0) rectangle (1.0413,-1.0165);
\fill[glowblue] (1.3253,0) rectangle (2.2247,0);
\fill[glowblue] (2.5087,0) rectangle (3.408,1.0165);
\draw[black!55] (0,0) to (3.55,0);
\node[] at (1.775,1.35) {$S$};
\node[] at (0.59,-1.47) {$-1$};
\node[] at (1.7733,-1.47) {$0$};
\node[] at (2.9567,-1.47) {$1$};
\fill[glowblue] (4.942,0) rectangle (5.8413,0.415);
\fill[glowgold] (6.1253,0) rectangle (7.0247,-0.83);
\fill[glowblue] (7.3087,0) rectangle (8.208,0.415);
\draw[black!55] (4.8,0) to (8.35,0);
\node[] at (6.575,1.35) {$S^2-I$};
\node[] at (5.39,-1.47) {$-1$};
\node[] at (6.5733,-1.47) {$0$};
\node[] at (7.7567,-1.47) {$1$};
\fill[glowblue] (9.742,0) rectangle (10.6413,0.5869);
\fill[glowgold] (10.9253,0) rectangle (11.8247,-1.1738);
\fill[glowblue] (12.1087,0) rectangle (13.008,0.5869);
\draw[black!55] (9.6,0) to (13.15,0);
\node[] at (11.375,1.35) {$U$};
\node[] at (10.19,-1.47) {$-1$};
\node[] at (11.3733,-1.47) {$0$};
\node[] at (12.5567,-1.47) {$1$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 19.}} The $3$ levels of a spin of length one. The axial quadrupole distinguishes the middle level from the outer $2$ even if the mean spin vanishes.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Pair exchange and axial anisotropy]\label{axis5}
Let $J,J'\in\mathcal J$ with scaled widths at most $b$ and $|\beta u|,|\beta u'|\le a$. Write $\eta=\|\theta\|_2/\sqrt N$ and put
$$c=bR+\eta,\qquad D=a\operatorname{osc}U+\frac b2\operatorname{osc}(S^2) +\frac1N\sum_x\max_i\sum_j (G_x)_{ij}+R\left(c+\sqrt{c^2+b}\right)$$
using the spectral oscillations. For the $N$ readings of $S_x S_y$ in the given flat basis we have
$$\left(\frac12\|J-J'\|_F^2+N|u-u'|^2\right)^{1/2} \le\frac{e^{2D}}{\beta} \left(\frac12\|\Pi(y-y')\|_2^2+\frac{N}{v^2}|\bar y-\bar y'|^2\right)^{1/2}$$
where $\bar y=N^{-1}\sum_\lambda y_\lambda$ and $\Pi$ subtracts this mean. Thus one setting also gives the local coefficient.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Use $K=\beta J$, $w=\beta u$ and $B=K+\delta I$ as in Theorem~\ref{pauli5}. Consider a direction $(A,z)$ in these scaled variables. In the product formula with $n$ slices write $s_x(i)$ for the level value at site $x$ and time $i$. Conditional on the Gaussian fields $\varphi(i)=Bs(i)+\sqrt n B^{1/2}g_i$ the sites are independent. The diagonal exponents at site $x$ before division by $n$ are
$$V_j+s_j f_x(i),\qquad V_j=wU_{jj}-\delta s_j^2/2,\qquad f_x(i)=\theta_x+\varphi_x(i)$$
and the transition matrix is $e^{G_x/n}$. The correction to $V_j$ cancels the diagonal added to the exchange. This operation now depends on the level. It is used in the distribution only, after computing the directional derivatives in the original variables.

Let $Z_x$ be the sum of the periodic path weights at site $x$. Each constant path has probability at least $p_x/d$, with
$$p_x=\frac{\exp(\min_j V_j-R|\bar f_x|)}{Z_x/d},\qquad \bar f_x=\frac1n\sum_i f_x(i)$$
since the transition has diagonal entries at least one. Thus $0<p_x\le1$. The same row normalization as in Theorem~\ref{pauli5} bounds the mean logarithm of $Z_x/d$. The diagonal potential costs at most $\max_j V_j$ over all steps. Writing $g_x$ for the maximum row sum of $G_x$, the power series bounds every row sum of $e^{G_x/n}$ by $e^{g_x/n}$. In Lemma~\ref{gauss5} use the levels $s_j$, the deterministic field $(Bs(i))_x+\theta_x$ and the parameter $c/R\ge\delta$, by continuity if zero. The spatial mean of the squared deterministic field is at most $c^2$. Thus the mean Gaussian contribution is at most $Rc$.

Conditioning first on the configurations gives $N^{-1}\sum_x E|\bar f_x|\le\sqrt{c^2+\delta}$ after Gaussian averaging. We obtain
$$-\frac1N\sum_x E\log p_x\le D$$
uniformly on the segment.

To check the effect of the local unknown, expand the derivative observable in the independent site paths about their conditional means. Its pure pair part for $x<y$ is
$$\frac{A_{xy}}n\sum_i (s_x(i)-E_\varphi s_x(i))(s_y(i)-E_\varphi s_y(i))$$
where $E_\varphi$ denotes conditional expectation. The squared norm is at least $p_xp_y A_{xy}^2$. Indeed keep only the constant paths at both sites and use the uniform trace there. As a function of their $2$ levels the displayed expression has coefficient $A_{xy}$ on $S\otimes S$, orthogonal to the remaining terms. The single-site part at $x$ restricted to constant paths has the form $zU_{jj}+\alpha s_j+\alpha'$ for some real numbers $\alpha,\alpha'$. Its squared norm is at least $p_x z^2$ by the same argument. The single-site and pair parts are mutually orthogonal in the conditional law because every centered factor has mean zero at its own site. Consequently the second derivative of the pressure is at least
$$\frac12 e^{-2D}\|A\|_F^2+Ne^{-D}z^2$$
by Jensen's inequality, flatness and passage to the limit.

Finally the mean reading is $1+vN^{-1}\sum_x\langle U_x\rangle$, while the perturbation eigenvalues sum to zero. Pair the gradient difference with the parameter difference and apply Cauchy-Schwarz separately on the constant and orthogonal coordinates. This gives the claimed dual weights since the exchange term in the derivative carries a factor $1/2$ and the local term pairs with $N(\bar y-1)/v$.
\end{proof}

For a real Hadamard basis there are $N-1$ exchange parameters and one local parameter. Even one scalar loss then prevents identification on an open set by the inverse function theorem. The complete mean reading supplies the missing local coordinate without any assumption of site permutation symmetry. The program \texttt{axial.py} checks the simultaneous Hessian estimate with and without a transverse term.

\section{Single detectors and Walsh measurements}

A second acquisition scheme retains one reading from each of several site bases. The detector can vary with the setting. We need its location only at reconstruction.

Write $T=\beta^{-1}$. For this acquisition scheme $b$ denotes the dimension of an unknown real vector space, independent of the length of any site chain.

A setting and a reading are different resources. To see the distinction, take $4$ sites with Walsh signs. Suppose the signal has arbitrary covariances on the pairs $12,34$. If we retain just the constant output, the $2$ masks $(1,1,1,1)$ and $(1,1,1,-1)$ give, after removal of the known diagonal,
$$\frac{C_{12}+C_{34}}2,\qquad \frac{C_{12}-C_{34}}2$$
when the other correlations vanish. If a surviving detector is known only after the setting is chosen, it contributes its own signs to the mask. We want the measurements to work for every possible surviving label.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,1.1) rectangle (1.0615,2.1615);
\fill[glowblue] (1.1,1.1) rectangle (2.1615,2.1615);
\fill[glowblue] (2.2,1.1) rectangle (3.2615,2.1615);
\fill[glowblue] (3.3,1.1) rectangle (4.3615,2.1615);
\fill[glowblue] (0,0) rectangle (1.0615,1.0615);
\fill[glowblue] (1.1,0) rectangle (2.1615,1.0615);
\fill[glowblue] (2.2,0) rectangle (3.2615,1.0615);
\fill[glowgold] (3.3,0) rectangle (4.3615,1.0615);
\node[] at (2.2,-0.37) {Site signs};
\fill[glowblue] (6.5,1.425) rectangle (7.8751,2.8001);
\fill[glowblue] (7.925,1.425) rectangle (9.3001,2.8001);
\fill[glowblue] (6.5,0) rectangle (7.8751,1.3751);
\fill[glowgold] (7.925,0) rectangle (9.3001,1.3751);
\node[] at (7.925,-0.37) {Bond signs};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 20.}} Two settings of one detector. Reversing the fourth spin changes the sign of the second bond. Blue denotes $+1$ and gold $-1$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Pair exchange on a real subspace]
Let $H=H_{\rm base}-\sum_{i<j}J_{ij}S_iS_j$ have a known base Hamiltonian, a known $T>0$ and a known traceless self-adjoint single-site matrix $S$ satisfying $S^2=I$. Let $J$ range over a $b$-dimensional real space $E$ of symmetric zero-diagonal matrices, $b\ge1$. Suppose site permutations preserving the model force the off-diagonal part of the uncentered pair moment $C$ into $E$. Given $L\ge b$ prescribed flat unitaries, one can mask their columns by roots of unity so that one known detector output from each of any $b$ settings identifies every coupling. Fewer fixed scalar intensities cannot suffice.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Write $C_{ij}=\langle S_iS_j\rangle$ and use unordered coordinates on the pairs. The diagonal is known. In these coordinates the gradient on $E$ of $T\log Tr\,\exp(-H/T)$ is the off-diagonal pair moment, since this vector already lies in $E$. The Hessian calculation in Section~\ref{frame} applies to the present base term. In particular for $v\in E$ the centered operator is
$$B^\circ=\sum_{i<j}v_{ij}(S_iS_j-C_{ij}I)$$
Distinct pair operators are orthogonal and traceless in normalized trace, so $B^\circ$ is nonzero for every nonzero $v$. The Gibbs state is faithful and the Hessian is positive definite. Consequently the moment map is injective with open image in $E$, by integration on segments and the inverse function theorem. Linear readings of rank below $b$ have a nontrivial kernel and fail to separate points in that image.

For the converse fix the tables $H_t$ and apply the finite design of \cite{HM2} to $E$. Each reading of $C$ includes the known contribution $1$ from the diagonal. After subtracting it we need only the intensity determinants in that construction. We give the bound explicitly. At detector $r$ the row acting on $A\in E$ is
$$L_{rz}(A)=\sum_{j\ne k}(H_t)_{rj}\overline{(H_t)_{rk}}\,A_{jk}z_j/z_k$$
as the mask $z$ varies. Only $A=0$ makes this vanish identically, since the characters $z_j/z_k$ are distinct and all table entries are nonzero. Thus these rows span $E^*$ for each detector separately. For any $b$ distinct settings with prescribed labels, successive choices give independent rows. Their determinant in a real basis of $E$ is a nonzero Laurent polynomial.

Take the product over all these determinants. Each variable occurs in at most $N^b\binom{L-1}{b-1}$ factors, with exponents between $-1$ and $1$ in each. Clearing negative powers therefore gives a nonzero polynomial of degree less than $Q$ in every variable whenever
$$Q>2N^b\binom{L-1}{b-1}$$
By interpolation in one variable at a time this polynomial is nonzero at some point of the grid of $Q$th roots of unity. The corresponding masks work simultaneously for all choices of settings and detector labels. The recovered moment determines $J$ by injectivity.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Sites $N$} & \textcolor{glowblue}{Dimension $b$} & \textcolor{glowblue}{Settings $L$} & \textcolor{glowblue}{Sufficient level $Q$}\\
\hline
$4$ & $2$ & $2$ & $33$\\
\hline
$4$ & $2$ & $4$ & $97$\\
\hline
$8$ & $3$ & $4$ & $3073$\\
\hline
$16$ & $4$ & $5$ & $524289$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 8.}} Grid sizes from the determinant argument. These bounds protect against arbitrary surviving labels. They need not be optimal.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

When $E$ has an algebraic basis and all $H_t$ are algebraic, the construction of \cite{HM4} gives an explicit alternative. Number the settings from $0$ to $L-1$ and take
$$\rho_0=2^{1/(NL)},\qquad U_t=H_t\operatorname{diag}\big(\exp(\mathrm{i} \rho_0^{Nt+j})\big)_{j=0}^{N-1}$$
The $NL$ powers of $\rho_0$ used in these masks are rationally independent by Eisenstein's criterion applied to $x^{NL}-2$. The distinct monomials of each determinant therefore give exponentials of distinct algebraic numbers. Since the coefficients are now algebraic, the Lindemann-Weierstrass theorem gives nonvanishing for this explicit choice.

For example, take any permutation group on the sites, a base Hamiltonian invariant under the group and one independent coupling on each orbit of unordered pairs. The orbit indicator matrices give an integral basis. The Gibbs state is invariant under the group, so the off-diagonal moment lies in this very space. No translation assumption is needed.

For a fixed $H_t=H$, the relative products $U_t U_{t'}^*$ commute because the phase masks are diagonal in common coordinates. Individual $U_t$ may fail to commute. This distinction matters for one-detector measurements. For the unrestricted self-adjoint off-diagonal problem, commuting flat settings fail when $N\ge3$ \cite{HM4}. Indeed, take traceless self-adjoint matrices diagonal in a common eigenbasis of the settings. Removing their site diagonals leaves a space of dimension $N-1$, since a site diagonal commuting with a flat matrix is scalar. The removed part contributes zero by flatness. A fixed detector therefore reads the same diagonal entry of the original matrix at every setting and cannot separate this space. The program \texttt{check\_XI.py} examines finite instances of the underlying linear sampling problem.

\smallskip
\noindent\textit{The thermal Walsh spectrum.}

Take the sites to be a binary vector space $X$, $N=|X|\ge2$, and write $F_{sx}=N^{-1/2}(-1)^{s\cdot x}$ for the real Walsh transform. Each spin is a copy of $\mathbb{C}^2$ with the 3 Pauli matrices $S^1,S^2,S^3$. For a real symmetric zero-diagonal matrix $W$ the exchange Hamiltonian and normalized site moment are
$$H_W=-\sum_{x<y} W_{xy}\sum_{\nu=1}^3 S_x^\nu S_y^\nu, \qquad C^{\rm site}_{xy}=\frac1N\sum_{\nu=1}^3\langle S_x^\nu S_y^\nu\rangle$$
Thus $C^{\rm site}_{xx}=3/N$. This is a different normalization from the scalar model of Section~\ref{frame}. There is no on-site field, and $T>0$ is fixed and known.

For instance, take a single bond $W$ on $2$ sites. The Pauli dot product is twice the exchange of tensor factors minus the identity, by direct multiplication. Its triplet and singlet energies are $-W,3W$. The mean dot product is therefore
$$\frac{3e^{W/T}-3e^{-3W/T}}{3e^{W/T}+e^{-3W/T}}$$
which varies from $-3$ to $1$. In the site convention we divide this number by $2$.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\node[] at (0,1.75) {$x$};
\draw[glowblue,line width=1.6pt,->,>=stealth] (-0.405,0.27) to (-0.405,1.27);
\filldraw[glowblue] (-0.405,0.77) circle (0.081);
\draw[glowblue,line width=1.6pt,->,>=stealth] (0.405,0.27) to (0.405,1.27);
\filldraw[glowblue] (0.405,0.77) circle (0.081);
\node[] at (2.2,1.75) {$y$};
\draw[glowblue,line width=1.6pt,->,>=stealth] (1.795,0.27) to (1.795,1.27);
\filldraw[glowblue] (1.795,0.77) circle (0.081);
\draw[glowblue,line width=1.6pt,->,>=stealth] (2.605,0.27) to (2.605,1.27);
\filldraw[glowblue] (2.605,0.77) circle (0.081);
\node[] at (4.4,1.75) {$z$};
\draw[glowblue,line width=1.6pt,->,>=stealth] (3.995,0.27) to (3.995,1.27);
\filldraw[glowblue] (3.995,0.77) circle (0.081);
\draw[glowblue,line width=1.6pt,->,>=stealth] (4.805,0.27) to (4.805,1.27);
\filldraw[glowblue] (4.805,0.77) circle (0.081);
\node[] at (2.2,-0.18) {$C^{\rm site}_{12}=1/2$};
\node[] at (7,1.75) {$x$};
\draw[glowgold,line width=1.6pt,->,>=stealth] (6.595,0.27) to (6.595,1.27);
\filldraw[glowgold] (6.595,0.77) circle (0.081);
\draw[glowgold,line width=1.6pt,->,>=stealth] (7.405,1.27) to (7.405,0.27);
\filldraw[glowgold] (7.405,0.77) circle (0.081);
\node[] at (9.2,1.75) {$y$};
\draw[glowgold,line width=1.6pt,->,>=stealth] (8.795,0.27) to (8.795,1.27);
\filldraw[glowgold] (8.795,0.77) circle (0.081);
\draw[glowgold,line width=1.6pt,->,>=stealth] (9.605,1.27) to (9.605,0.27);
\filldraw[glowgold] (9.605,0.77) circle (0.081);
\node[] at (11.4,1.75) {$z$};
\draw[glowgold,line width=1.6pt,->,>=stealth] (10.995,0.27) to (10.995,1.27);
\filldraw[glowgold] (10.995,0.77) circle (0.081);
\draw[glowgold,line width=1.6pt,->,>=stealth] (11.805,1.27) to (11.805,0.27);
\filldraw[glowgold] (11.805,0.77) circle (0.081);
\node[] at (9.2,-0.18) {$C^{\rm site}_{12}=-3/2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 21.}} For $2$ sites the dot product has eigenvalues $1$ on the triplet and $-3$ on the singlet. Arrows mark the positive and negative correlations of the equally mixed triplet and the singlet, measured on separate copies.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Let $\mathcal L$ be a space of real symmetric zero-diagonal Walsh convolution matrices. Its eigenvalue vectors form $E\subset\mathbf{1}^\perp$, where $\mathbf{1}$ is the constant vector. Assume for the moment that $C^{\rm site}\in3I/N+\mathcal L$ whenever $W\in\mathcal L$. In spectral coordinates,
$$W=F\operatorname{diag}(\lambda)F^t,\qquad C^{\rm site}=F\operatorname{diag}(c)F^t,\quad c\in (3/N)\mathbf{1}+E$$
where $b=\dim E$ counts independent exchange parameters.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{walshthermal}
The thermal map sending $\lambda$ to $c$ is injective with relatively open image in $(3/N)\mathbf 1+E$. It satisfies
$$\|\lambda-\lambda'\|\le \frac{NT}{3}e^{3NK_0/T}\|c-c'\|$$
whenever $\|\lambda\|_\infty,\|\lambda'\|_\infty\le K_0$. Thus at least $b$ fixed scalar intensities are necessary.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Put $A_\lambda=-H_W$ and $f_N(\lambda)=(T/N)\log Tr\, e^{A_\lambda/T}$. Write $\rho$ for the Gibbs state of $H_W$, proportional to $e^{A_\lambda/T}$. The differentiation formula of Section~\ref{frame} gives, for $v\in E$,
$$D f_N[v]=\frac12 v^tc,\qquad D^2f_N[v,v]=\frac1{NT}\int_0^1Tr(\rho^t B\rho^{1-t} B)\,\mathrm dt, \quad B=A_v-Tr(\rho A_v)I$$
If $\|\lambda\|_\infty\le K_0$, then $\|A_\lambda\|\le3NK_0/2$ by quadratic form order. Indeed $-K_0 I\le W\le K_0 I$, and summing squares of linear combinations of each Pauli component preserves this order. In an eigenbasis of $\rho$ each squared entry of $B$ in the integrand has weight at least $2^{-N}e^{-3NK_0/T}$. For $W_v=F\operatorname{diag}(v)F^t$ the generator is
$$A_v=\sum_{x<y}(W_v)_{xy}\sum_a S_x^a S_y^a$$
The Pauli strings are traceless and orthogonal in normalized trace, so that
$$2^{-N}Tr\, B^2\ge 3\sum_{x<y}(W_v)_{xy}^2=\frac32\|v\|^2$$
Integrating along a segment in the box gives
$$\|\lambda-\lambda'\|\le \frac{NT}{3}e^{3NK_0/T}\|c-c'\|$$
This proves injectivity. The inverse function theorem on $E$ gives an open image in $(3/N)\mathbf{1}+E$. With the exact moment, the unique minimum over $\xi\in E$ of $f_N(\xi)-\xi^tc/2$ gives the couplings. Consequently $b$ fixed scalar intensities are necessary for injectivity, since a linear map of rank below $b$ cannot be injective on an open set of moments.
\end{proof}

Both the cost of evaluating $f_N$ and the exponential bound can be unfavorable.

For full Walsh convolution, $b=N-1$ and the moment property follows by translation symmetry. For the smaller spaces take $G=\mathbb F_2^r$, $m=|G|\ge4$, $N=m^2$ and sites $(i,a)\in G^2$. A pair with differences $\delta=i+i',e=a+a'$ is assigned weight $A(e)$ for $\delta=0$ and $B(\delta)$ otherwise, with $A(0)=0$. The ordinary dimension is $2m-2$. The switched space motivated by \cite{HB,HM1} further requires, for fixed $h_0\ne0$,
$$A\text{ constant on }\{e:e\cdot h_0=1\},\qquad B(\delta)=B(\delta+h_0)\quad(\delta\notin\{0,h_0\})$$
Each function now contributes $m/2$ parameters, giving $b=m$.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,line width=1.3pt] (0,2.385) to (0.7955,2.0555);
\draw[glowblue,line width=1.3pt] (1.125,1.26) to (0.7955,0.4645);
\draw[glowblue,line width=1.3pt] (0,0.135) to (-0.7955,0.4645);
\draw[glowblue,line width=1.3pt] (-1.125,1.26) to (-0.7955,2.0555);
\filldraw[draw=black!50,fill=white] (0,2.385) circle (0.131);
\node[] at (0,2.385) {$0$};
\filldraw[draw=black!50,fill=white] (0.7955,2.0555) circle (0.131);
\node[] at (0.7955,2.0555) {$1$};
\filldraw[draw=black!50,fill=white] (1.125,1.26) circle (0.131);
\node[] at (1.125,1.26) {$2$};
\filldraw[draw=black!50,fill=white] (0.7955,0.4645) circle (0.131);
\node[] at (0.7955,0.4645) {$3$};
\filldraw[draw=black!50,fill=white] (0,0.135) circle (0.131);
\node[] at (0,0.135) {$4$};
\filldraw[draw=black!50,fill=white] (-0.7955,0.4645) circle (0.131);
\node[] at (-0.7955,0.4645) {$5$};
\filldraw[draw=black!50,fill=white] (-1.125,1.26) circle (0.131);
\node[] at (-1.125,1.26) {$6$};
\filldraw[draw=black!50,fill=white] (-0.7955,2.0555) circle (0.131);
\node[] at (-0.7955,2.0555) {$7$};
\node[] at (0,-0.34) {$d=1$};
\draw[glowgold,line width=1.3pt] (4.86,2.385) to (5.985,1.26);
\draw[glowgold,line width=1.3pt] (5.6555,2.0555) to (5.6555,0.4645);
\draw[glowgold,line width=1.3pt] (4.86,0.135) to (3.735,1.26);
\draw[glowgold,line width=1.3pt] (4.0645,0.4645) to (4.0645,2.0555);
\filldraw[draw=black!50,fill=white] (4.86,2.385) circle (0.131);
\node[] at (4.86,2.385) {$0$};
\filldraw[draw=black!50,fill=white] (5.6555,2.0555) circle (0.131);
\node[] at (5.6555,2.0555) {$1$};
\filldraw[draw=black!50,fill=white] (5.985,1.26) circle (0.131);
\node[] at (5.985,1.26) {$2$};
\filldraw[draw=black!50,fill=white] (5.6555,0.4645) circle (0.131);
\node[] at (5.6555,0.4645) {$3$};
\filldraw[draw=black!50,fill=white] (4.86,0.135) circle (0.131);
\node[] at (4.86,0.135) {$4$};
\filldraw[draw=black!50,fill=white] (4.0645,0.4645) circle (0.131);
\node[] at (4.0645,0.4645) {$5$};
\filldraw[draw=black!50,fill=white] (3.735,1.26) circle (0.131);
\node[] at (3.735,1.26) {$6$};
\filldraw[draw=black!50,fill=white] (4.0645,2.0555) circle (0.131);
\node[] at (4.0645,2.0555) {$7$};
\node[] at (4.86,-0.34) {$d=2$};
\draw[sea,line width=1.3pt] (9.72,2.385) to (9.72,0.135);
\draw[sea,line width=1.3pt] (10.5155,2.0555) to (8.9245,0.4645);
\draw[sea,line width=1.3pt] (10.845,1.26) to (8.595,1.26);
\draw[sea,line width=1.3pt] (10.5155,0.4645) to (8.9245,2.0555);
\filldraw[draw=black!50,fill=white] (9.72,2.385) circle (0.131);
\node[] at (9.72,2.385) {$0$};
\filldraw[draw=black!50,fill=white] (10.5155,2.0555) circle (0.131);
\node[] at (10.5155,2.0555) {$1$};
\filldraw[draw=black!50,fill=white] (10.845,1.26) circle (0.131);
\node[] at (10.845,1.26) {$2$};
\filldraw[draw=black!50,fill=white] (10.5155,0.4645) circle (0.131);
\node[] at (10.5155,0.4645) {$3$};
\filldraw[draw=black!50,fill=white] (9.72,0.135) circle (0.131);
\node[] at (9.72,0.135) {$4$};
\filldraw[draw=black!50,fill=white] (8.9245,0.4645) circle (0.131);
\node[] at (8.9245,0.4645) {$5$};
\filldraw[draw=black!50,fill=white] (8.595,1.26) circle (0.131);
\node[] at (8.595,1.26) {$6$};
\filldraw[draw=black!50,fill=white] (8.9245,2.0555) circle (0.131);
\node[] at (8.9245,2.0555) {$7$};
\node[] at (9.72,-0.34) {$d=4$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 22.}} On $8$ binary sites each nonzero displacement $d$ pairs the sites into $4$ disjoint bonds. Here $x+d$ means bitwise addition.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Every site symmetry of the exchange preserves the Gibbs state by permutation of tensor factors. Global translations preserve both spaces, and translations of $a$ independently within individual first indices force the inter-group moment to depend only on $\delta$.

In the switched case, translating just the odd half of $a$ inside one first index by any vector orthogonal to $h_0$ preserves the weights. Thus all odd within-group differences have identical moments. Swapping $2$ entire groups $i,i+h_0$ preserves the weights and forces the paired inter-group moments to be equal. The diagonal is $3/N$. This proves the required inclusion.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[One detector per retained setting]
In the finite Pauli model above, assume full Walsh convolution, the ordinary $2$-level Walsh space or its switched subspace. The respective dimensions are $b=N-1,2m-2,m$, with $N=m^2$ in the last $2$ cases. Explicit flat site programs with commuting relative transformations recover every coupling from any one known detector output in each of any $b$ distinct settings of the design. Fewer than $b$ fixed scalar intensities cannot suffice. For any $k\ge0$ one can use $b+k$ settings. The first $b$ can use just $4$ phases and give the $b$ common off-diagonal entries of $C^{\rm site}$ on the classes up to known signs after subtraction of $3/N$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Lemma~\ref{walshthermal} gives the lower bound. For the upper bound we give the finite construction of \cite{HM2}, which supplies the entire linear part of this result. Write $\theta_{a(d)}=C^{\rm site}_{x,x+d}$ for the moment in the class of a nonzero lag $d$. For phases $z(x)$ let $U_z=F\operatorname{diag}(z)$, so that the relative transformations commute. Grouping by lags gives
$$\begin{aligned}
(U_z C^{\rm site}U_z^*)_{rr}-3/N&=\sum_{d\ne0}(-1)^{r\cdot d}R_z(d)\theta_{a(d)},\\
R_z(d)&=\frac1N\sum_x z(x+d)\overline{z(x)}
\end{aligned}$$
where $r$ is the observed detector. For each class choose a lag $d$ and binary coordinates in which $d$ is the first coordinate vector. Take $z(x)=\mathrm i^{\sum_{j>1}x_j}$. Then $R_z(d)=1$. Any other nonzero lag flips at least one of the remaining bits, whose average gives $(\mathrm i-\mathrm i)/2=0$. Thus the $b$ direct readings form a signed identity.

For $k$ backups use the ordinary binary integer labels $x=0,\ldots,N-1$ and put
$$z_j(x)=\omega^{jx},\qquad 1\le j\le k,\qquad \omega=e^{2\pi\mathrm i/Q}$$
with $Q$ a power of $2$ greater than $2(N-1)k(k+1)$. To see why these suffice, replace $\omega$ by an indeterminate $X$ and complex conjugation by inversion. Each flipped bit $i$, counted from $0$, contributes a factor $(X^{j2^i}+X^{-j2^i})/2$ to the correlation. In class $a$ the greatest exponent is $jm_a$, with $m_a$ the largest integer lag of this class. Its coefficient is nonzero whatever the detector sign.

In any square minor of the backup rows the highest power is obtained just once, by matching the increasing $j$ with the increasing $m_a$. Swapping an inverted pair strictly increases the sum of exponents. Clearing negative powers therefore gives a nonzero rational polynomial of degree at most $(N-1)k(k+1)$. The minimal polynomial of $\omega$ has degree $Q/2$ by Eisenstein applied to $(X+1)^{Q/2}+1$. Hence every such minor survives. Expansion on the surviving direct rows proves the assertion for any $b$ readings. The recovered class moments give $c$ and then $W$ by the lemma.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[draw=black!40,fill=white] (0,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (0,2) to (0.185,2);
\node[] at (0,-0.31) {$0$};
\filldraw[draw=black!40,fill=white] (0.48,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (0.48,2) to (0.665,2);
\node[] at (0.48,-0.31) {$1$};
\filldraw[draw=black!40,fill=white] (0.96,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (0.96,2) to (0.96,2.185);
\node[] at (0.96,-0.31) {$2$};
\filldraw[draw=black!40,fill=white] (1.44,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (1.44,2) to (1.44,2.185);
\node[] at (1.44,-0.31) {$3$};
\filldraw[draw=black!40,fill=white] (1.92,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (1.92,2) to (1.92,2.185);
\node[] at (1.92,-0.31) {$4$};
\filldraw[draw=black!40,fill=white] (2.4,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (2.4,2) to (2.4,2.185);
\node[] at (2.4,-0.31) {$5$};
\filldraw[draw=black!40,fill=white] (2.88,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (2.88,2) to (2.695,2);
\node[] at (2.88,-0.31) {$6$};
\filldraw[draw=black!40,fill=white] (3.36,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (3.36,2) to (3.175,2);
\node[] at (3.36,-0.31) {$7$};
\fill[glowgold] (-0.1824,0) rectangle (0.1824,1.16);
\fill[glowgold] (0.2976,0) rectangle (0.6624,1.16);
\fill[glowgold] (0.7776,0) rectangle (1.1424,0);
\fill[glowgold] (1.2576,0) rectangle (1.6224,0);
\fill[glowgold] (1.7376,0) rectangle (2.1024,0);
\fill[glowgold] (2.2176,0) rectangle (2.5824,0);
\fill[glowgold] (2.6976,0) rectangle (3.0624,0);
\fill[glowgold] (3.1776,0) rectangle (3.5424,0);
\draw[black!55] (-0.24,0) to (3.6,0);
\node[] at (1.68,2.52) {$d=1$};
\filldraw[draw=black!40,fill=white] (4.76,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (4.76,2) to (4.945,2);
\node[] at (4.76,-0.31) {$0$};
\filldraw[draw=black!40,fill=white] (5.24,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (5.24,2) to (5.24,2.185);
\node[] at (5.24,-0.31) {$1$};
\filldraw[draw=black!40,fill=white] (5.72,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (5.72,2) to (5.905,2);
\node[] at (5.72,-0.31) {$2$};
\filldraw[draw=black!40,fill=white] (6.2,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (6.2,2) to (6.2,2.185);
\node[] at (6.2,-0.31) {$3$};
\filldraw[draw=black!40,fill=white] (6.68,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (6.68,2) to (6.68,2.185);
\node[] at (6.68,-0.31) {$4$};
\filldraw[draw=black!40,fill=white] (7.16,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (7.16,2) to (6.975,2);
\node[] at (7.16,-0.31) {$5$};
\filldraw[draw=black!40,fill=white] (7.64,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (7.64,2) to (7.64,2.185);
\node[] at (7.64,-0.31) {$6$};
\filldraw[draw=black!40,fill=white] (8.12,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (8.12,2) to (7.935,2);
\node[] at (8.12,-0.31) {$7$};
\fill[glowgold] (4.5776,0) rectangle (4.9424,1.16);
\fill[glowgold] (5.0576,0) rectangle (5.4224,0);
\fill[glowgold] (5.5376,0) rectangle (5.9024,1.16);
\fill[glowgold] (6.0176,0) rectangle (6.3824,0);
\fill[glowgold] (6.4976,0) rectangle (6.8624,0);
\fill[glowgold] (6.9776,0) rectangle (7.3424,0);
\fill[glowgold] (7.4576,0) rectangle (7.8224,0);
\fill[glowgold] (7.9376,0) rectangle (8.3024,0);
\draw[black!55] (4.52,0) to (8.36,0);
\node[] at (6.44,2.52) {$d=2$};
\filldraw[draw=black!40,fill=white] (9.52,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (9.52,2) to (9.705,2);
\node[] at (9.52,-0.31) {$0$};
\filldraw[draw=black!40,fill=white] (10,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (10,2) to (10,2.185);
\node[] at (10,-0.31) {$1$};
\filldraw[draw=black!40,fill=white] (10.48,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (10.48,2) to (10.48,2.185);
\node[] at (10.48,-0.31) {$2$};
\filldraw[draw=black!40,fill=white] (10.96,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (10.96,2) to (10.775,2);
\node[] at (10.96,-0.31) {$3$};
\filldraw[draw=black!40,fill=white] (11.44,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (11.44,2) to (11.625,2);
\node[] at (11.44,-0.31) {$4$};
\filldraw[draw=black!40,fill=white] (11.92,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (11.92,2) to (11.92,2.185);
\node[] at (11.92,-0.31) {$5$};
\filldraw[draw=black!40,fill=white] (12.4,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (12.4,2) to (12.4,2.185);
\node[] at (12.4,-0.31) {$6$};
\filldraw[draw=black!40,fill=white] (12.88,2) circle (0.195);
\draw[glowblue,thick,->,>=stealth] (12.88,2) to (12.695,2);
\node[] at (12.88,-0.31) {$7$};
\fill[glowgold] (9.3376,0) rectangle (9.7024,1.16);
\fill[glowgold] (9.8176,0) rectangle (10.1824,0);
\fill[glowgold] (10.2976,0) rectangle (10.6624,0);
\fill[glowgold] (10.7776,0) rectangle (11.1424,0);
\fill[glowgold] (11.2576,0) rectangle (11.6224,1.16);
\fill[glowgold] (11.7376,0) rectangle (12.1024,0);
\fill[glowgold] (12.2176,0) rectangle (12.5824,0);
\fill[glowgold] (12.6976,0) rectangle (13.0624,0);
\draw[black!55] (9.28,0) to (13.12,0);
\node[] at (11.2,2.52) {$d=4$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 23.}} Direct masks and their lag responses on $8$ sites. The first bar is the known diagonal. The only other bar selects the required displacement.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}
For $L\ge b$ settings of this construction and one known detector label per setting, the observation words of the thermal model have minimum Hamming distance $L-b+1$. In particular $e$ erased settings and $s_0$ unknown scalar corruptions are uniquely correctable when $2s_0+e\le L-b$.
\end{corollary}

\begin{proof}
Injectivity on every $b$ settings gives the lower bound. For equality perturb an interior point of the moment image by a small nonzero vector in $E$ killing $b-1$ chosen rows. Openness ensures that both words are realized by actual Gibbs states. The correction guarantee follows by the triangle inequality for Hamming distance.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

The continuous controls of \cite{HM2} give another construction when only one phase parameter can be varied. With integer labels $j(x)$ from $0$ to $N-1$ put
$$n_x=2N^2j(x)+j(x)^2,\qquad U(t)=F\operatorname{diag}(e^{\mathrm i n_xt})$$
and take positive algebraic times linearly independent over the rationals. A positive difference $n_x-n_y$ determines $j(x)-j(y)$ by division by $2N^2$, and the remainder then determines their sum. Thus all nonzero ordered differences are distinct. At any detector the coefficient at frequency $n_x-n_y$ reads the corresponding off-diagonal entry up to a known nonzero factor. The rows span the class dual as $t$ varies. For any $b$ labels the determinant with independent times is therefore a nonzero trigonometric polynomial. Rational independence separates its frequencies after evaluation, and Lindemann-Weierstrass gives a nonzero determinant as in the single-detector argument.

The direct masks have inverse norm $1$ in the class coordinates regardless of the labels. The inverse problem for the interaction itself also involves the response of the sample.

\section{Heisenberg exchange in a flat basis}

Can one keep a bound independent of the number of sites when all $3$ Pauli components interact? We prove such a bound for a family containing dense interactions at arbitrarily many scales. Write $\sigma_x=(\sigma_x^1,\sigma_x^2,\sigma_x^3)$ for the Pauli matrices at $x$. The dimensionless exponent, pressure and data are
$$\begin{aligned}
P(K)&=\log Tr\,\exp\left(\mathbf h\cdot\sum_x\sigma_x+\sum_{x<y}K_{xy}\sigma_x\cdot\sigma_y\right),\qquad K=\beta J,\qquad h=|\mathbf h|,\\
 C_{xy}&=\langle\sigma_x\cdot\sigma_y\rangle,\qquad z_\lambda=q_\lambda^*Cq_\lambda
\end{aligned}$$
where the common field is known and the data are the sums of the $3$ component readings. In particular $C_{xx}=3$. The individual exchange terms at intersecting pairs need not commute.

Thus one must add the $3$ intensities before interpreting the reading as a dot product. The common spin rotation leaves this sum unchanged. For example, on a single bond with no field the $2$ Walsh modes carry the signals $3\pm\langle \sigma_1\cdot\sigma_2\rangle$. Their sum checks the normalization and their difference measures the relative occupation of the triplet and singlet.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (9,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.8) to (9,0.8);
\node[anchor=east] at (-0.025,0.8) {$2$};
\draw[black!17] (0,1.6) to (9,1.6);
\node[anchor=east] at (-0.025,1.6) {$4$};
\draw[black!17] (0,2.4) to (9,2.4);
\node[anchor=east] at (-0.025,2.4) {$6$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$-2$};
\draw[black!55] (2.25,0) to (2.25,-0.065);
\node[anchor=north] at (2.25,-0.07) {$-1$};
\draw[black!55] (4.5,0) to (4.5,-0.065);
\node[anchor=north] at (4.5,-0.07) {$0$};
\draw[black!55] (6.75,0) to (6.75,-0.065);
\node[anchor=north] at (6.75,-0.07) {$1$};
\draw[black!55] (9,0) to (9,-0.065);
\node[anchor=north] at (9,-0.07) {$2$};
\draw[black!55] (0,0) to (9,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (9.02,0) {$K_{12}$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0.0016) (0.09,0.0019) (0.18,0.0022) (0.27,0.0026) (0.36,0.003) (0.45,0.0036) (0.54,0.0042) (0.63,0.0049) (0.72,0.0058) (0.81,0.0068) (0.9,0.0079) (0.99,0.0093) (1.08,0.0109) (1.17,0.0128) (1.26,0.015) (1.35,0.0176) (1.44,0.0206) (1.53,0.0241) (1.62,0.0282) (1.71,0.033) (1.8,0.0386) (1.89,0.0451) (1.98,0.0526) (2.07,0.0614) (2.16,0.0716) (2.25,0.0833) (2.34,0.0969) (2.43,0.1126) (2.52,0.1305) (2.61,0.151) (2.7,0.1743) (2.79,0.2008) (2.88,0.2306) (2.97,0.264) (3.06,0.3012) (3.15,0.3423) (3.24,0.3873) (3.33,0.4362) (3.42,0.4888) (3.51,0.5447) (3.6,0.6035) (3.69,0.6648) (3.78,0.7276) (3.87,0.7914) (3.96,0.8554) (4.05,0.9186) (4.14,0.9803) (4.23,1.0398) (4.32,1.0966) (4.41,1.1501) (4.5,1.2) (4.59,1.2461) (4.68,1.2882) (4.77,1.3264) (4.86,1.3608) (4.95,1.3916) (5.04,1.4189) (5.13,1.4431) (5.22,1.4643) (5.31,1.4829) (5.4,1.4991) (5.49,1.5132) (5.58,1.5255) (5.67,1.536) (5.76,1.5452) (5.85,1.553) (5.94,1.5598) (6.03,1.5656) (6.12,1.5706) (6.21,1.5749) (6.3,1.5786) (6.39,1.5817) (6.48,1.5844) (6.57,1.5867) (6.66,1.5886) (6.75,1.5903) (6.84,1.5917) (6.93,1.5929) (7.02,1.594) (7.11,1.5949) (7.2,1.5956) (7.29,1.5963) (7.38,1.5968) (7.47,1.5973) (7.56,1.5977) (7.65,1.598) (7.74,1.5983) (7.83,1.5986) (7.92,1.5988) (8.01,1.599) (8.1,1.5991) (8.19,1.5992) (8.28,1.5994) (8.37,1.5995) (8.46,1.5995) (8.55,1.5996) (8.64,1.5997) (8.73,1.5997) (8.82,1.5998) (8.91,1.5998) (9,1.5998)};
\draw[glowblue,line width=1.1pt] (9.65,1.59) to (10.32,1.59);
\node[anchor=west] at (10.45,1.59) {$z_+$};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,2.3984) (0.09,2.3981) (0.18,2.3978) (0.27,2.3974) (0.36,2.397) (0.45,2.3964) (0.54,2.3958) (0.63,2.3951) (0.72,2.3942) (0.81,2.3932) (0.9,2.3921) (0.99,2.3907) (1.08,2.3891) (1.17,2.3872) (1.26,2.385) (1.35,2.3824) (1.44,2.3794) (1.53,2.3759) (1.62,2.3718) (1.71,2.367) (1.8,2.3614) (1.89,2.3549) (1.98,2.3474) (2.07,2.3386) (2.16,2.3284) (2.25,2.3167) (2.34,2.3031) (2.43,2.2874) (2.52,2.2695) (2.61,2.249) (2.7,2.2257) (2.79,2.1992) (2.88,2.1694) (2.97,2.136) (3.06,2.0988) (3.15,2.0577) (3.24,2.0127) (3.33,1.9638) (3.42,1.9112) (3.51,1.8553) (3.6,1.7965) (3.69,1.7352) (3.78,1.6724) (3.87,1.6086) (3.96,1.5446) (4.05,1.4814) (4.14,1.4197) (4.23,1.3602) (4.32,1.3034) (4.41,1.2499) (4.5,1.2) (4.59,1.1539) (4.68,1.1118) (4.77,1.0736) (4.86,1.0392) (4.95,1.0084) (5.04,0.9811) (5.13,0.9569) (5.22,0.9357) (5.31,0.9171) (5.4,0.9009) (5.49,0.8868) (5.58,0.8745) (5.67,0.864) (5.76,0.8548) (5.85,0.847) (5.94,0.8402) (6.03,0.8344) (6.12,0.8294) (6.21,0.8251) (6.3,0.8214) (6.39,0.8183) (6.48,0.8156) (6.57,0.8133) (6.66,0.8114) (6.75,0.8097) (6.84,0.8083) (6.93,0.8071) (7.02,0.806) (7.11,0.8051) (7.2,0.8044) (7.29,0.8037) (7.38,0.8032) (7.47,0.8027) (7.56,0.8023) (7.65,0.802) (7.74,0.8017) (7.83,0.8014) (7.92,0.8012) (8.01,0.801) (8.1,0.8009) (8.19,0.8008) (8.28,0.8006) (8.37,0.8005) (8.46,0.8005) (8.55,0.8004) (8.64,0.8003) (8.73,0.8003) (8.82,0.8002) (8.91,0.8002) (9,0.8002)};
\draw[glowgold,line width=1.1pt] (9.65,1.05) to (10.32,1.05);
\node[anchor=west] at (10.45,1.05) {$z_-$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 24.}} Readings of a Heisenberg pair in zero field. On the antiferromagnetic side the singlet pushes the difference mode toward $6$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Take a family $\mathcal B$ of subsets of the sites, each of size $m_B\ge2$, any $2$ of them disjoint or one contained in the other. We consider the couplings
$$K_{xy}=\sum_{B\supset\{x,y\}}t_B\quad(x\ne y),\qquad t_B\ge0,\qquad K_{xx}=0$$
where the sum includes equality. Put
$$l_x=\sum_{B\ni x}t_B(m_B+1),\qquad l=\frac1N\sum_x l_x,\qquad b=\lambda_{\max}(K)-\lambda_{\min}(K)$$
so $l\le3b$. Indeed $m_B+1\le3(m_B-1)$ and the mean row sum of $K$ is at most $b$ by the Rayleigh quotient and zero trace.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,0) rectangle (2.1,0.45);
\filldraw[white] (0.49,0.225) circle (0.101);
\filldraw[white] (1.61,0.225) circle (0.101);
\fill[glowblue] (2.24,0) rectangle (4.34,0.45);
\filldraw[white] (2.73,0.225) circle (0.101);
\filldraw[white] (3.85,0.225) circle (0.101);
\fill[glowblue] (4.48,0) rectangle (6.58,0.45);
\filldraw[white] (4.97,0.225) circle (0.101);
\filldraw[white] (6.09,0.225) circle (0.101);
\fill[glowblue] (6.72,0) rectangle (8.82,0.45);
\filldraw[white] (7.21,0.225) circle (0.101);
\filldraw[white] (8.33,0.225) circle (0.101);
\node[anchor=west] at (9.18,0.225) {$t_B=0.5$};
\fill[sea] (0,-0.64) rectangle (4.34,-0.19);
\filldraw[white] (0.49,-0.415) circle (0.101);
\filldraw[white] (1.61,-0.415) circle (0.101);
\filldraw[white] (2.73,-0.415) circle (0.101);
\filldraw[white] (3.85,-0.415) circle (0.101);
\fill[sea] (4.48,-0.64) rectangle (8.82,-0.19);
\filldraw[white] (4.97,-0.415) circle (0.101);
\filldraw[white] (6.09,-0.415) circle (0.101);
\filldraw[white] (7.21,-0.415) circle (0.101);
\filldraw[white] (8.33,-0.415) circle (0.101);
\node[anchor=west] at (9.18,-0.415) {$t_B=0.25$};
\fill[glowgold] (0,-1.28) rectangle (8.82,-0.83);
\filldraw[white] (0.49,-1.055) circle (0.101);
\filldraw[white] (1.61,-1.055) circle (0.101);
\filldraw[white] (2.73,-1.055) circle (0.101);
\filldraw[white] (3.85,-1.055) circle (0.101);
\filldraw[white] (4.97,-1.055) circle (0.101);
\filldraw[white] (6.09,-1.055) circle (0.101);
\filldraw[white] (7.21,-1.055) circle (0.101);
\filldraw[white] (8.33,-1.055) circle (0.101);
\node[anchor=west] at (9.18,-1.055) {$t_B=0.125$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 25.}} Nested blocks and a choice of positive weights. Each site belongs to one block of each size and has $l_x=31/8$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

We start with a representation of the state. Throughout the argument $Tr$ is the ordinary trace. For a single spin write $\tau=Tr/2$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Product state representation]\label{heismix}
The Gibbs state is an average of product states $\bigotimes_x g_x/(Tr\,g_x)$, where $g_x$ are positive $2$ by $2$ matrices of determinant one. One can choose the average so that, with $Z_x=\tau(g_x)$,
$$E\log Z_x\le\log\cosh h+l_x+\varepsilon$$
for any prescribed $\varepsilon>0$ at every site.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Put $T_B=\sum_{x\in B}\sigma_x$ and $T_B^2=\sum_a(T_B^a)^2$. Up to a scalar the exponent of the state is $\mathbf h\cdot\sum_x\sigma_x+\sum_B t_B T_B^2/2$. The terms commute, since $T_B^2$ commutes with the components of $T_B$ and hence with those of every containing set.

For $u>0$ let $dG_u$ be centered Gaussian measure of covariance $uI_3$. With $r=|v|$ one has the positive integral
$$e^{uT_B^2/2}=\int e^{v\cdot T_B}\,d\nu_u(v),\qquad d\nu_u(v)=e^{-u/2}\frac{\sinh r}{r}\,dG_u(v)$$
Indeed on each spin $j$ summand of the tensor product, $T_B^2=4j(j+1)I$ and $T_B^3$ has eigenvalues $2k$ for $-j\le k\le j$ in steps of one. These are the usual spin identities for $T_B/2$. They follow by starting at a highest weight and applying the lowering operator successively, with squared factors $(j+k)(j-k+1)$, then repeating on the orthogonal complement. The angular average is scalar there by rotation invariance. Its normalized trace is $\sinh((2j+1)r)/[(2j+1)\sinh r]$ by summing the exponentials. The remaining Gaussian integral uses
$$\int\frac{\sinh(ar)}{ar}\,dG_u(v)=e^{a^2u/2}$$
obtained by averaging $e^{av_3}$ over directions. This proves the integral and gives total mass one at $a=1$ for $d\nu_u$.

Split each $t_B$ into $M$ equal increments and process the blocks from larger to smaller. Start at $g_x=e^{\mathbf h\cdot\sigma}$ at all sites. Before an increment $u=t_B/M$ the factors on $B$ are all the same $g$. Skip zero increments. At the sites in $B$ replace $g$ by
$$g^{1/2}e^{v\cdot\sigma}g^{1/2}$$
leaving the other factors unchanged. Averaging this tensor product against $d\nu_u$ inserts precisely $e^{uT_B^2/2}$, since $g^{\otimes m_B}$ commutes with the square of the total spin. Each still unprocessed block also has identical current factors on all its sites. Thus at every stage the remaining exponentials commute with the current product. Integrating out the increments in reverse order gives the unnormalized Gibbs operator up to a scalar. All determinants stay one. Normalization weights the joint distribution of the increments by $\prod_x Z_x$ divided by its mean.

We estimate the logarithms under this weighted law. Given the increments already used, let $G=\bigotimes_xg_x$ be the current product and $W$ the product of exponentials still to come after the present increment. Both $G$ and $W$ are positive and commute. Moreover $W$ commutes with each component of $T_B$ since its blocks meeting $B$ lie inside $B$. Integrating the future increments shows that the conditional law of $v$ is proportional to
$$\omega(e^{v\cdot T_B})\,d\nu_u(v),\qquad \omega(Y)=\frac{Tr(WGY)}{Tr(WG)}$$
where $\omega$ is a state. Put $p=Tr(g\sigma)/Tr\,g$ so $|p|\le1$. The change of $\log Z_x$ for $x\in B$ is
$$\log\left(\cosh r+\frac{p\cdot v}{r}\sinh r\right) =p\cdot v+\frac12(r^2-(p\cdot v)^2)+O(r^3)$$
near the origin. Multiplying by $1+v\cdot\omega(T_B)+O_{m_B}(r^2)$ and averaging gives the conditional mean increment
$$u\left(\frac{3-|p|^2}{2}+p\cdot\omega(T_B)\right)+O_{m_B}(u^{3/2}) \le u(m_B+1)+O_{m_B}(u^{3/2})$$
since $|\omega(T_B)|\le m_B$. The error is uniform in the past. Indeed the factor converting the Gaussian to $d\nu_u$ is $1+O(u+r^2)$ near zero, the denominator is $1+O_{m_B}(u)$ and the logarithm has absolute value at most $r$. Outside the unit ball the Gaussian tail dominates $r e^{(m_B+1)r}$. Summing at fixed $N$ and taking $M$ large proves the lemma.
\end{proof}

We pass from this representation to curvature. For a state $\rho$ and a self-adjoint observable $D$ write $\mathcal V_\rho(D)$ for the second derivative of $\log Tr\,e^{\log\rho+sD}$ at $s=0$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Pair perturbations]\label{heishessian}
At the preceding state let $D=\sum_{x<y}\sum_{a,c=1}^3 A_{xy}^{ac}\sigma_x^a\sigma_y^c$ with arbitrary real $3$ by $3$ matrices $A_{xy}$. Then
$$\mathcal V_\rho(D)\ge\frac1{\cosh^4 h}\sum_{x<y}e^{-2(l_x+l_y)}\|A_{xy}\|_F^2$$
For $A_{xy}=a_{xy}I_3$ we have the stronger estimate
$$\mathcal V_\rho(D)\ge\frac1{\cosh^2 h}\sum_{x<y}e^{-(l_x+l_y)}a_{xy}^2$$
which only needs isotropy of the perturbation.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
The logarithmic mean of $2$ positive numbers dominates their geometric mean by Jensen's inequality. Diagonalizing $\rho$ in the second derivative formula thus gives
$$\mathcal V_\rho(D)\ge\min_{c\in\mathbb R} Tr\big(\rho^{1/2}(D-cI)\rho^{1/2}(D-cI)\big)$$
The quadratic form on the right before minimization is concave in $\rho$. To see this, let $L,R$ be left and right multiplication by $\rho$ on Hilbert-Schmidt space. For positive scalars $a,b$ we have
$$\sqrt{ab}=\frac1\pi\int_0^\infty\frac{ab}{a+tb}\frac{dt}{\sqrt t}$$
by substitution. For the commuting operators $L,R$ the integrand $LR/(L+tR)$ evaluated as a quadratic form at $Y$ is the infimum over $U+V=Y$ of
$$\langle U,RU\rangle+\frac1t\langle V,LV\rangle$$
by minimizing in their common eigenbasis. Each expression is linear in $\rho$, proving concavity. We can therefore lower bound the right side by the average of the separately minimized forms on the product states of Lemma~\ref{heismix}.

For each product state center the Pauli matrices at their local means. Distinct centered pair terms are orthogonal for this quadratic form, and orthogonal to the scalar and one-site terms, by factorization. At site $x$ the Gram matrix $D_x$ of the $3$ centered matrices has eigenvalues
$$Z_x^{-1},\qquad Z_x^{-1},\qquad Z_x^{-2}$$
with the first $2$ directions perpendicular to the local mean. Indeed in axes diagonalizing the local density with eigenvalues $p_+,p_-$ the first $2$ entries are $2\sqrt{p_+p_-}$ and the last is $4p_+p_-$. The centered pair contributes at least $\|A_{xy}\|_F^2/(Z_xZ_y)^2$. For the isotropic pair its contribution is $a_{xy}^2Tr(D_xD_y)$. The planes of the first $2$ directions at the sites have a common unit vector, so the trace is at least $1/(Z_xZ_y)$. Average, apply Jensen's inequality to the exponential of the sum of the negative logarithms and let $\varepsilon$ decrease to zero.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.1,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.6) to (8.1,0.6);
\node[anchor=east] at (-0.025,0.6) {$0.25$};
\draw[black!17] (0,1.2) to (8.1,1.2);
\node[anchor=east] at (-0.025,1.2) {$0.5$};
\draw[black!17] (0,1.8) to (8.1,1.8);
\node[anchor=east] at (-0.025,1.8) {$0.75$};
\draw[black!17] (0,2.4) to (8.1,2.4);
\node[anchor=east] at (-0.025,2.4) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$1$};
\draw[black!55] (2.025,0) to (2.025,-0.065);
\node[anchor=north] at (2.025,-0.07) {$2$};
\draw[black!55] (4.05,0) to (4.05,-0.065);
\node[anchor=north] at (4.05,-0.07) {$3$};
\draw[black!55] (6.075,0) to (6.075,-0.065);
\node[anchor=north] at (6.075,-0.07) {$4$};
\draw[black!55] (8.1,0) to (8.1,-0.065);
\node[anchor=north] at (8.1,-0.07) {$5$};
\draw[black!55] (0,0) to (8.1,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (8.12,0) {$Z_x$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.4) (0.081,2.3077) (0.162,2.2222) (0.243,2.1429) (0.324,2.069) (0.405,2) (0.486,1.9355) (0.567,1.875) (0.648,1.8182) (0.729,1.7647) (0.81,1.7143) (0.891,1.6667) (0.972,1.6216) (1.053,1.5789) (1.134,1.5385) (1.215,1.5) (1.296,1.4634) (1.377,1.4286) (1.458,1.3953) (1.539,1.3636) (1.62,1.3333) (1.701,1.3043) (1.782,1.2766) (1.863,1.25) (1.944,1.2245) (2.025,1.2) (2.106,1.1765) (2.187,1.1538) (2.268,1.1321) (2.349,1.1111) (2.43,1.0909) (2.511,1.0714) (2.592,1.0526) (2.673,1.0345) (2.754,1.0169) (2.835,1) (2.916,0.9836) (2.997,0.9677) (3.078,0.9524) (3.159,0.9375) (3.24,0.9231) (3.321,0.9091) (3.402,0.8955) (3.483,0.8824) (3.564,0.8696) (3.645,0.8571) (3.726,0.8451) (3.807,0.8333) (3.888,0.8219) (3.969,0.8108) (4.05,0.8) (4.131,0.7895) (4.212,0.7792) (4.293,0.7692) (4.374,0.7595) (4.455,0.75) (4.536,0.7407) (4.617,0.7317) (4.698,0.7229) (4.779,0.7143) (4.86,0.7059) (4.941,0.6977) (5.022,0.6897) (5.103,0.6818) (5.184,0.6742) (5.265,0.6667) (5.346,0.6593) (5.427,0.6522) (5.508,0.6452) (5.589,0.6383) (5.67,0.6316) (5.751,0.625) (5.832,0.6186) (5.913,0.6122) (5.994,0.6061) (6.075,0.6) (6.156,0.5941) (6.237,0.5882) (6.318,0.5825) (6.399,0.5769) (6.48,0.5714) (6.561,0.566) (6.642,0.5607) (6.723,0.5556) (6.804,0.5505) (6.885,0.5455) (6.966,0.5405) (7.047,0.5357) (7.128,0.531) (7.209,0.5263) (7.29,0.5217) (7.371,0.5172) (7.452,0.5128) (7.533,0.5085) (7.614,0.5042) (7.695,0.5) (7.776,0.4959) (7.857,0.4918) (7.938,0.4878) (8.019,0.4839) (8.1,0.48)};
\draw[glowblue,line width=1.1pt] (8.75,1.59) to (9.42,1.59);
\node[anchor=west] at (9.55,1.59) {Perpendicular};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,2.4) (0.081,2.2189) (0.162,2.0576) (0.243,1.9133) (0.324,1.7836) (0.405,1.6667) (0.486,1.5609) (0.567,1.4648) (0.648,1.3774) (0.729,1.2976) (0.81,1.2245) (0.891,1.1574) (0.972,1.0957) (1.053,1.0388) (1.134,0.9862) (1.215,0.9375) (1.296,0.8923) (1.377,0.8503) (1.458,0.8112) (1.539,0.7748) (1.62,0.7407) (1.701,0.7089) (1.782,0.679) (1.863,0.651) (1.944,0.6247) (2.025,0.6) (2.106,0.5767) (2.187,0.5547) (2.268,0.534) (2.349,0.5144) (2.43,0.4959) (2.511,0.4783) (2.592,0.4617) (2.673,0.4459) (2.754,0.4309) (2.835,0.4167) (2.916,0.4031) (2.997,0.3902) (3.078,0.3779) (3.159,0.3662) (3.24,0.355) (3.321,0.3444) (3.402,0.3342) (3.483,0.3244) (3.564,0.3151) (3.645,0.3061) (3.726,0.2976) (3.807,0.2894) (3.888,0.2815) (3.969,0.2739) (4.05,0.2667) (4.131,0.2597) (4.212,0.253) (4.293,0.2465) (4.374,0.2403) (4.455,0.2344) (4.536,0.2286) (4.617,0.2231) (4.698,0.2177) (4.779,0.2126) (4.86,0.2076) (4.941,0.2028) (5.022,0.1982) (5.103,0.1937) (5.184,0.1894) (5.265,0.1852) (5.346,0.1811) (5.427,0.1772) (5.508,0.1734) (5.589,0.1698) (5.67,0.1662) (5.751,0.1628) (5.832,0.1594) (5.913,0.1562) (5.994,0.153) (6.075,0.15) (6.156,0.147) (6.237,0.1442) (6.318,0.1414) (6.399,0.1387) (6.48,0.1361) (6.561,0.1335) (6.642,0.131) (6.723,0.1286) (6.804,0.1263) (6.885,0.124) (6.966,0.1217) (7.047,0.1196) (7.128,0.1175) (7.209,0.1154) (7.29,0.1134) (7.371,0.1115) (7.452,0.1096) (7.533,0.1077) (7.614,0.1059) (7.695,0.1042) (7.776,0.1025) (7.857,0.1008) (7.938,0.0991) (8.019,0.0976) (8.1,0.096)};
\draw[glowgold,line width=1.1pt] (8.75,1.05) to (9.42,1.05);
\node[anchor=west] at (9.55,1.05) {Parallel};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 26.}} Weights of the centered Pauli directions in one product state. The longitudinal weight is the square of either transverse weight.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

For the inverse problem one needs only isotropic perturbations. Flatness allows us to average the exponents in Lemma~\ref{heishessian} over sites.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Nested Heisenberg exchange]\label{heisinverse}
Take $K,K'$ on the same family, diagonal in the same flat orthonormal basis, and let $l_*$ be the larger value of $l$. At every positive temperature we have
$$\|J-J'\|_F\le \frac{\cosh^2 h}{\beta}e^{2l_*}\|z-z'\|_2$$
For all the cosets of a chain of subgroups, with equal weights on cosets at each level, one has $l\le3b/2$. The coefficient $2$ of $l_*$ in the exponent cannot be decreased even with zero field in this class, allowing any fixed multiplicative constant.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Use the isotropic bound for $A=K'-K=(a_{xy})$. By flatness the diagonal of $A^2$ is constant. Thus the average of $l_x+l_y$ with weights $a_{xy}^2$ on the pairs equals $2l$ when $A\ne0$. Another application of Jensen's inequality gives
$$D^2P(K)[A,A]\ge\frac12\|A\|_F^2 e^{-2l}/\cosh^2 h$$
The segment stays in the same cone of couplings and $l$ is affine there. Also $2DP(K)[A]=\sum_\lambda(q_\lambda^*Aq_\lambda)z_\lambda$. Integration and Cauchy-Schwarz give the inverse estimate.

For a chain of subgroups, write $t_j$ for the weight and $m_j$ for the size at level $j$, omitting the singleton level. The matrices summing within cosets are $m_j$ times nested orthogonal projections. They have a common top eigenvector and a common kernel containing the vectors of sum zero on every smallest coset. Removing the diagonal subtracts a scalar. Thus $b=\sum_jm_jt_j$ and $l=\sum_j(m_j+1)t_j$. Since $m_j\ge2$ we have $m_j+1\le3m_j/2$, giving $l\le3b/2$. The quotient bases of Section~\ref{frame} diagonalize these couplings.

To see sharpness take even $N$ tending to infinity and $K_{xy}=b/N$ off the diagonal, with zero field. Then $l=b(1+1/N)$. Partition the sites into pairs and take $a_{xy}=1$ on these pairs minus $1/(N-1)$ on every unordered pair, so $A$ has zero row sums. Taking powers of $2$ and the cosets of a subgroup of size $2$ gives Walsh examples. For small $s>0$ the coupling $K+sA$ belongs to the same cone.

The perturbation commutes with the total spin square. The Hessian is therefore the ordinary variance. Use the integral of Lemma~\ref{heismix} in a single step on the full set. Given $v$, all sites have the same mean vector of length $m=\tanh r$. The conditional mean of the perturbation vanishes by the row sums. For the dot products the individual variance is $3-2m^2-m^4$, by $(\sigma_x\cdot\sigma_y)^2=3I-2\sigma_x\cdot\sigma_y$. Distinct pairs sharing a site have symmetrized covariance $m^2-m^4$ by Pauli anticommutation, and disjoint pairs have zero covariance. Consequently
$$D^2P(K)[A,A]=\frac{\|A\|_F^2}2E[(1-m^2)(3-m^2)]$$
since the sum of the coefficients at pairs meeting a given pair $xy$ in one site is $-2a_{xy}$. The same calculation with one fixed pair shows $DC(K)[A]=E[(1-m^2)(3-m^2)]A$.

The density of $r>0$ is proportional to
$$r\sinh r\exp\left[N\left(\log\cosh r-\frac{r^2}{2b}\right)\right]$$
For fixed $b>1$ it concentrates at the unique positive solution $r_b=b\tanh r_b$. Indeed $\tanh r/r$ decreases strictly and the exponent has a quadratic tail. As $b$ tends to infinity, $r_b>b/2$ eventually and $b-r_b\le2be^{-2r_b}$ tends to zero. Thus the limiting multiplier of $A$ in the derivative is asymptotic to $8e^{-2b}$. Taking first $s$ down to zero, then $N$ to infinity, then $b$ to infinity proves sharpness.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Block size $m_B$} & \textcolor{glowblue}{$2$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$8$} & \textcolor{glowblue}{$16$} & \textcolor{glowblue}{$32$}\\
\hline
$l/t_B$ & $3$ & $5$ & $9$ & $17$ & $33$\\
\hline
$b/t_B$ & $2$ & $4$ & $8$ & $16$ & $32$\\
\hline
$l/b$ & $3/2$ & $5/4$ & $9/8$ & $17/16$ & $33/32$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 9.}} One level of disjoint equal blocks covering the sites, each with positive weight $t_B$. The width is the separation of the block eigenvalues.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The program \texttt{heis.py} compares the curvature bounds and derivative formulas with finite spin matrices. The product representation uses both the nesting and the sign of the couplings. The argument for the Hessian allows arbitrary anisotropic directions at such a background, but integrating it requires control along the whole segment.

\smallskip
\noindent\textit{Antiferromagnetic modes.} There is a complementary argument for couplings of the opposite sign. We can now dispense with the hierarchy. Take zero field and write
$$p(K)=P(K)-N\log2,\qquad d(K)=p(K)+b+\sqrt{b^2+3\|K\|_F^2/2}$$
for the excess pressure and the quantity controlling the inverse. Both are convex in $K$, since the square root is a Euclidean norm of convex positive quantities. For an upper bound on the pressure we can use the actual readings, since
$$p(K)\le DP(K)[K]=\frac12\sum_\lambda(q_\lambda^*Kq_\lambda)z_\lambda$$
by convexity when the chosen basis diagonalizes $K$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Signed Heisenberg exchange]
Take any real symmetric zero-diagonal $K,K'$ diagonalized by the same basis. With $d_*$ the maximum of $d(K),d(K')$, we have
$$\|J-J'\|_F\le\frac{e^{d_*}}{3\beta}\|z-z'\|_2,\qquad d(K)\le\left(\frac52+\sqrt{\frac52}\right)N\lambda_{\max}(K)$$
In particular if $K$ is obtained by suppressing the diagonal in $-\sum_j u_j q_jq_j^*$ with $u_j\ge0$ and $q_j$ flat, one may replace $N\lambda_{\max}(K)$ by $\sum_j u_j$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Write $\tau_N$ for normalized trace on all the sites and $D_A=\sum_{x<y}A_{xy}\sigma_x\cdot\sigma_y$ for real symmetric zero-diagonal $A$. Put $Y=D_A-cI$ with $c=\langle D_A\rangle$. In an eigenbasis of $D_K$ with eigenvalues $s_i$, the logarithmic mean in the Hessian is bounded below by the geometric mean. Apply Jensen's inequality to $e^{(s_i+s_j)/2}$ with weights proportional to $|Y_{ij}|^2$. For $A\ne0$ this gives
$$D^2P(K)[A,A]\ge\tau_N(Y^2)\exp\left(-p(K)+\frac{\tau_N(D_K Y^2)}{\tau_N(Y^2)}\right)$$
The required traces are
$$\begin{aligned}
 \tau_N(Y^2)&=3\|A\|_F^2/2+c^2,\\
 \tau_N(D_KY^2)&=3\left(Tr(KA^2)-\sum_{x,y}K_{xy}A_{xy}^2-c Tr(KA)\right)
\end{aligned}$$
Indeed in a product of $3$ dot products only a repeated edge or a triangle survives. The respective normalized traces are $-6$ from the square identity and $3$ by matching the Pauli labels at the vertices.

Put $t=\lambda_{\max}(K)$ and $a=-\lambda_{\min}(K)$. Every $K_{xy}\le t$ by testing on $e_x+e_y$ for $x\ne y$. Thus the first $2$ terms inside parentheses give at least $-(a+t)\|A\|_F^2$. In coordinates $\sqrt{3/2}\|A\|_F,|c|$ the negative of the trace ratio is at most the largest eigenvalue of
$$\begin{pmatrix}2b&\sqrt{3/2}\|K\|_F\\
 \sqrt{3/2}\|K\|_F&0\end{pmatrix}$$
by Cauchy-Schwarz, where $b=a+t$. This yields curvature at least $3e^{-d(K)}\|A\|_F^2/2$. Integrate as in Theorem~\ref{heisinverse}.

For each Pauli axis the spin matrices commute across sites, so its contribution to $D_K$ is at most $Nt/2$ by the Rayleigh quotient on signs. Thus $p(K)\le3Nt/2$. Zero trace gives $a\le(N-1)t$ and $\|K\|_F^2\le Nat$ by summing $(s+a)(t-s)\ge0$ over the eigenvalues $s$ of $K$. This gives the stated bound. For the last assertion suppressing the diagonal adds $(\sum_j u_j)I/N$ by flatness.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,line width=1.15pt] (0,0) to[bend left=-38] (2.55,0);
\draw[glowgold,line width=1.15pt] (0,0) to[bend left=0] (2.55,0);
\draw[sea,line width=1.15pt] (0,0) to[bend left=38] (2.55,0);
\filldraw[black] (0,0) circle (0.118);
\filldraw[black] (2.55,0) circle (0.118);
\node[] at (1.325,-0.79) {$-6$};
\draw[glowblue,line width=1.15pt] (4.7,0) to[bend left=0] (7.25,0);
\draw[glowgold,line width=1.15pt] (7.25,0) to[bend left=0] (5.975,1.75);
\draw[sea,line width=1.15pt] (5.975,1.75) to[bend left=0] (4.7,0);
\filldraw[black] (4.7,0) circle (0.118);
\filldraw[black] (7.25,0) circle (0.118);
\filldraw[black] (5.975,1.75) circle (0.118);
\node[] at (6.025,-0.79) {$3$};
\draw[glowblue,line width=1.15pt] (9.4,0) to[bend left=0] (11.95,0);
\draw[glowgold,line width=1.15pt] (11.95,0) to[bend left=0] (10.675,1.75);
\draw[sea,line width=1.15pt] (10.675,1.75) to[bend left=0] (12.5,1.75);
\filldraw[black] (9.4,0) circle (0.118);
\filldraw[black] (11.95,0) circle (0.118);
\filldraw[black] (10.675,1.75) circle (0.118);
\filldraw[black] (12.5,1.75) circle (0.118);
\node[] at (10.725,-0.79) {$0$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 27.}} Normalized trace of a product of $3$ Pauli dot products. At the ends of the open path a single Pauli matrix has trace zero.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

For instance take any fixed number of columns of a real Hadamard matrix with bounded weights $u_j$. The resulting dense interactions have an inverse bound at every positive temperature independent of the order, even if the columns do not come from a group. For general signed couplings the excess pressure can be extensive, so this argument does not give a bound in terms of the spectral width alone.

\section{Backup masks on binary groups}

Use again the Walsh settings with one labeled detector per mask. We measure the off-diagonal class moments of the normalized site matrix $C^{\rm site}$. We use integer labels for binary vectors, with addition modulo $2$ in each coordinate.

Take an arbitrary chain $0=K_0<K_1<\ldots<K_n=X$. At level $j$ the classes are the nonzero cosets of $K_{j-1}$ in $K_j$. The number of parameters is
$$b=\sum_{j=1}^n(|K_j/K_{j-1}|-1)$$
and the Walsh detector $s$ gives the row $v(s)$ on these parameters with entries
$$v_a(s)=\sum_{d\in a}(-1)^{s\cdot d}R_z(d)$$
after the diagonal has been removed. In the ordinary model the intermediate subgroup is $\{0\}\times G$. In the switched model the intermediate subgroups in increasing order are
$$\{0\}\times h_0^\perp,\qquad \{0\}\times G,\qquad \langle h_0\rangle\times G$$
so the lengths $n$ for the full, ordinary and switched problems are $1,2,4$, respectively.

Fix the $b$ direct masks and add a mask $z$. Denote by $K(z)$ the largest inverse norm in Euclidean class coordinates over all losses of one setting and all detector labels. We set $K(z)=\infty$ if any such restriction is singular. Recovering a coupling from these readings also involves the thermal inverse.

One backup must serve several purposes. If the direct measurement of a class disappears, we must divide by its coefficient in the backup after subtracting the other classes. An almost vanishing coefficient amplifies even a very small error. On the other hand, making several coefficients large can amplify errors from the entries we subtract. This explains the use of the whole inverse norm.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[One additional mask]\label{chainprice}
For every chain and every phase mask we have
$$K(z)\ge\frac{\sqrt{(n+1)^2+b-1}+\sqrt{(n-1)^2+b-1}}2$$
with equality if and only if $|v_a(s)|=1/n$ for every class $a$ and every $s$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Put $\chi_s(d)=(-1)^{s\cdot d}$. The Walsh transform of the autocorrelation is
$$W(s)=\sum_d\chi_s(d)R_z(d)=\frac1N\left|\sum_x\chi_s(x)z(x)\right|^2\ge0$$
and its average $W_j(s)$ on $s+K_j^\perp$ is the same sum restricted to $d\in K_j$. Thus $W_0=1$ and $W_n=W$. On a given coset of $K_{j-1}^\perp$ the magnitudes of all entries at level $j$ are fixed, since a translation of the detector in $K_{j-1}^\perp$ acts by a common sign on all lags of such a class. As we pass to the cosets of $K_j^\perp$ inside this coset, the signs for the different classes vary according to distinct nontrivial characters of $K_{j-1}^\perp/K_j^\perp$.

Indeed fix an initial detector $s$ in the given coset. For $r\in K_{j-1}^\perp/K_j^\perp$ write $\chi_r(a)=\chi_r(d)$ for any $d\in a$. We have
$$W_j(s+r)=W_{j-1}(s)+\sum_{a\text{ at level }j}v_a(s)\chi_r(a)$$
where representatives can be chosen arbitrarily. Let $\mu$ be the least value of the left hand side. Orthogonality gives
$$|v_a(s)|=\left|E_r\big[(W_j(s+r)-\mu)\chi_r(a)\big]\right|\le W_{j-1}(s)-\mu$$
for each class at level $j$. Choose a minimizing subcoset at each step from $1$ to $n$. At the final detector $s$ we have
$$\sum_{j=1}^n\max_{a\text{ at level }j}|v_a(s)|\le 1-W(s)\le1$$
because the magnitudes at earlier levels are preserved. In particular $x=\min_a|v_a(s)|\le1/n$.

If $x=0$ we lose the corresponding direct row. Otherwise the least squared singular value after losing this row is the smaller root of
$$X^2-(1+\|v(s)\|^2)X+x^2=0$$
by restricting $I-e_ae_a^t+v(s)v(s)^t$ to the span of $e_a,v(s)$. For $b=1$ this gives $x^2$ since $x\le1$. For $b>1$ the smaller root decreases strictly with the sum of the roots at fixed product. Replacing $\|v(s)\|^2$ by $bx^2$ can only increase the smaller root. The resulting root is strictly increasing with $x^2$, by implicit differentiation since the polynomial at $1/b$ is negative. At $x=1/n$ its inverse square root is the stated expression.

Equality requires every magnitude at this detector to be $1/n$. All magnitudes at the first level are independent of the detector since the classes there are singletons. Thus at every other detector there is an entry of modulus $1/n$. A smaller minimum would worsen the bound, and with this minimum any larger entry would increase the sum of the roots strictly. This proves necessity. Conversely equal magnitudes give the stated inverse norm for each direct loss, while loss of the added mask costs only one.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{$m$} & \textcolor{glowblue}{Full} & \textcolor{glowblue}{Ordinary} & \textcolor{glowblue}{Switched}\\
\hline
$4$ & $3.9921$ & $3.0956$ & $4.3778$\\
\hline
$8$ & $7.9990$ & $4.2160$ & $4.8284$\\
\hline
$16$ & $15.9999$ & $5.8208$ & $5.6118$\\
\hline
$32$ & $32.0000$ & $8.1203$ & $6.9039$\\
\hline
$64$ & $64.0000$ & $11.4004$ & $8.9331$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 10.}} Lower bounds for the worst inverse norm at $N=m^2$. These are bounds from the chain lengths, before imposing a limit on the phase alphabet.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Full and ordinary Walsh classes]
For the full Walsh space the optimum is
$$\frac{\sqrt{N+2}+\sqrt{N-2}}2$$
and the optimal masks are the Walsh characters times a phase. For the ordinary space with $m$ a power of $4$ the bound of Theorem~\ref{chainprice} is attained with fourth roots.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
For singleton classes, equality requires $|R_z(d)|=1$ at every lag. Thus $z(x+d)/z(x)$ is independent of $x$ by equality in the triangle inequality. This is equivalent to $z/z(0)$ being a character. In the ordinary model use real signs $u,w$ on $G$ with zero autocorrelation at every nonzero lag, for instance the bent sign
$$u(x)=(-1)^{x_1x_2+\ldots+x_{r-1}x_r}$$
where the exponent sums the products within successive pairs of bits. Any nonzero translation adds a nonconstant affine function to this exponent. The mask
$$z(x,y)=\frac{u(x)+i w(y)}{1+i}$$
takes fourth roots as values. Its autocorrelation is the mean of the individual autocorrelations since the imaginary cross terms cancel. At nonzero lags this gives $1/2$ when precisely one component is zero and $0$ otherwise. Every class contains exactly one lag of the first kind.
\end{proof}

For the coarser spaces a constant mask can fail. The sign sum on the class with first difference $h_0$ and arbitrary second difference vanishes whenever the detector is nontrivial on the second factor. The program \texttt{ranks.py} checks the full and switched examples on $16$ sites. The program \texttt{backup.py} checks the ordinary construction at $16$ and $256$ sites.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\node[anchor=east] at (-0.23,0) {Full};
\fill[glowblue] (0,-0.22) rectangle (0.61,0.22);
\node[white] at (0.32,0) {$1$};
\fill[glowgold] (0.64,-0.22) rectangle (1.25,0.22);
\node[white] at (0.96,0) {$1$};
\fill[glowblue] (1.28,-0.22) rectangle (1.89,0.22);
\node[white] at (1.6,0) {$1$};
\fill[glowgold] (1.92,-0.22) rectangle (2.53,0.22);
\node[white] at (2.24,0) {$1$};
\fill[glowblue] (2.56,-0.22) rectangle (3.17,0.22);
\node[white] at (2.88,0) {$1$};
\fill[glowgold] (3.2,-0.22) rectangle (3.81,0.22);
\node[white] at (3.52,0) {$1$};
\fill[glowblue] (3.84,-0.22) rectangle (4.45,0.22);
\node[white] at (4.16,0) {$1$};
\fill[glowgold] (4.48,-0.22) rectangle (5.09,0.22);
\node[white] at (4.8,0) {$1$};
\fill[glowblue] (5.12,-0.22) rectangle (5.73,0.22);
\node[white] at (5.44,0) {$1$};
\fill[glowgold] (5.76,-0.22) rectangle (6.37,0.22);
\node[white] at (6.08,0) {$1$};
\fill[glowblue] (6.4,-0.22) rectangle (7.01,0.22);
\node[white] at (6.72,0) {$1$};
\fill[glowgold] (7.04,-0.22) rectangle (7.65,0.22);
\node[white] at (7.36,0) {$1$};
\fill[glowblue] (7.68,-0.22) rectangle (8.29,0.22);
\node[white] at (8,0) {$1$};
\fill[glowgold] (8.32,-0.22) rectangle (8.93,0.22);
\node[white] at (8.64,0) {$1$};
\fill[glowblue] (8.96,-0.22) rectangle (9.57,0.22);
\node[white] at (9.28,0) {$1$};
\node[anchor=east] at (-0.23,-0.6) {Ordinary};
\fill[glowblue] (0,-0.82) rectangle (0.61,-0.38);
\node[white] at (0.32,-0.6) {$1$};
\fill[glowgold] (0.64,-0.82) rectangle (1.25,-0.38);
\node[white] at (0.96,-0.6) {$1$};
\fill[sea] (1.28,-0.82) rectangle (1.89,-0.38);
\node[white] at (1.6,-0.6) {$1$};
\fill[violetink] (1.92,-0.82) rectangle (4.45,-0.38);
\node[white] at (3.2,-0.6) {$4$};
\fill[glowblue] (4.48,-0.82) rectangle (7.01,-0.38);
\node[white] at (5.76,-0.6) {$4$};
\fill[glowgold] (7.04,-0.82) rectangle (9.57,-0.38);
\node[white] at (8.32,-0.6) {$4$};
\node[anchor=east] at (-0.23,-1.2) {Switched};
\fill[glowblue] (0,-1.42) rectangle (0.61,-0.98);
\node[white] at (0.32,-1.2) {$1$};
\fill[glowgold] (0.64,-1.42) rectangle (1.89,-0.98);
\node[white] at (1.28,-1.2) {$2$};
\fill[sea] (1.92,-1.42) rectangle (4.45,-0.98);
\node[white] at (3.2,-1.2) {$4$};
\fill[violetink] (4.48,-1.42) rectangle (9.57,-0.98);
\node[white] at (7.04,-1.2) {$8$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 28.}} Class sizes at order $16$. The order of the classes is immaterial. A backup must probe every class, including the ones containing many lags.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{Larger switched spaces.} The switched chain has $b=m$ classes, but each last-level class contains $2m$ lags. It is important to control the sum of all the contributions in such a class simultaneously at every detector.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Size of the switched optimum]\label{swbackup}
Let $K_m$ be the infimum of $K(z)$ for the switched model with $m^2$ sites and $m=2^r\ge8$. Then
$$\sqrt m\le K_m\le 12\sqrt m$$
and when $r$ is odd one has $K_m=\sqrt m+O(1)$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
The lower bound follows from Theorem~\ref{chainprice}, with $b=m$ and $n=4$. Take coordinates $(x,t,y)$ adapted to the subgroup chain, with $x,y$ each ranging over a binary space of order $p=m/2$ and $t\in\mathbb F_2^2$. The first level changes $x$ alone. The next $2$ levels add in turn the bits labeled $1,2$ of $t$. The last level adds $y$.

Take real signs $u,v$ on the first factor and a phase $w$ on the last one. Write $U,V$ for the normalized Walsh transforms of $u,v$ at the first part of the detector and require
$$R_w(d)=0\quad(d\ne0),\qquad E_y w(y)=h,\qquad |h|=1/\sqrt p$$
where $h$ is real, positive except at $r=4,5$ when we take it negative. Put $d=1/2$ for odd $r$, $d=2/3$ for even $r$, $c=\sqrt{1-d^2}$ and take $a,b_0\ge0$ with $a^2+b_0^2=1$. In the following formula $u,v$ are evaluated at $x$ and $w$ at $y$. Choose the mask by
$$z_0=i a u+b_0 v w,\qquad z_1=z_3=i u w,\qquad z_2=(c+i d u)w$$
where the subscript specifies $t$. For $b_0>0$ we take $w$ real and $v$ of mean zero. These conditions give modulus one in all cases.

We compute the row magnitudes. Write $\varepsilon,\tau$ for the detector signs on the $2$ middle bits, and put $L=\varepsilon+d\tau+\varepsilon\tau$. At the first level, for a lag $l\ne0$, the magnitude is
$$\frac14\left|c^2+(a^2+2+d^2)R_u(l)+b_0^2R_v(l)\right|$$
by averaging the $4$ individual autocorrelations. To compute the other levels, take the normalized Walsh transform of the mask in $x,t$ only. The resulting function of $y$ is
$$g(y)=\frac12\left[i a U+ (b_0 V+c\tau\sqrt p\,\delta_0+i U L)w(y)\right]$$
with $\delta_0$ the indicator that the first part of the detector is zero. At a last-level lag $l\ne0$ the class coefficient up to sign is $E_y g(y+l)\overline{g(y)}$, by expanding the transform and summing all the lower lags. Its magnitude is
$$\frac{U^2}4|a^2+2a hL|$$
since $R_w(l)=0$. At lag zero this same expectation is the partial sum $W_3$. We have
$$4W_3=a^2 U^2+b_0^2 V^2+c^2 p\delta_0+U^2(L^2+2a hL)$$
since $b_0 V\delta_0=0$. Extracting the coefficient of $\varepsilon$ and then the terms containing $\tau$ gives the $2$ middle magnitudes
$$\frac{U^2}2|d+a h|,\qquad \frac{U^2}2|1+a hd+\varepsilon(d+a h)|$$
respectively. This computes all $2p$ entries.

When $r$ is odd, take real bent signs $u,w$ with means $1/\sqrt p$ and $h$, respectively. Thus $U^2=1$. Set $a=c$ and $b_0=d$. To produce $v$, reverse $\sqrt p/2$ positive signs of $u$. This makes the mean zero, with $|R_v(l)|\le2/\sqrt p$ for every $l\ne0$ since at most $\sqrt p$ products change. The first and last magnitudes are therefore $3/16+O(p^{-1/2})$ uniformly. The $2$ middle magnitudes stay bounded and are at least $1/4-O(p^{-1/2})$. In particular
$$\min_j|v_j(s)|\ge3/16-O(p^{-1/2}),\qquad \|v(s)\|^2=9m/256+O(\sqrt m)$$
where $v(s)$ denotes the row of class coefficients. The inverse norm for any direct loss is at most $\sqrt{1+\|v(s)\|^2}/\min_j|v_j(s)|$, by the product and sum of the $2$ roots in Theorem~\ref{chainprice}. This proves the claimed asymptotic upper bound.

For even $r$ we have $p=8\cdot4^k$. Set $a=1,b_0=0$. Take for $u$ the tensor product of the sign on $8$ elements equal to $-1$ only at zero and a bent sign on $4^k$ elements, with the constant sign for $k=0$. Thus $U^2$ takes the values $1/2,9/2$ and $R_u(l)\ge0$. Take $w(y)=i^{\sum_j y_j}$ times a constant phase so that its mean is $h$. Its autocorrelation vanishes off zero by factoring over the bits.

For completeness all the magnitudes lie between $1/16$ and $9/2$. The first is at least $(c^2-d^2)/4$ for odd $r$ and $c^2/4$ for even $r$. For the other levels divide by $U^2$. The $2$ middle values become $(d+ah)/2$ and $(1\pm d)(1\pm ah)/2$ with matching signs. In the last expression for the final level we have $L\in\{-d,d-2,d+2\}$. For even $r$ one has $h=-1/\sqrt8$ or $0<h\le1/\sqrt{32}$. Thus the middle values after division are between $1/8$ and $1$. For the last value the lower bound is $(8/(3\sqrt8)-1/2)/2$ at $h=-1/\sqrt8$ if $L=8/3$, and at least $(1-8/(3\sqrt{32}))/4$ in the positive range. For negative $L$ and negative $h$ it is at least $1/4$. The upper bound after division is one. For odd $r$ one has $U^2=1$ and $h=1/2,-1/4$ or $0<h\le1/8$. The middle values are between $1/8$ and $2$. The last value is at least
$$\frac14\min\left(\frac34-\frac{\sqrt3}4,\frac{3\sqrt3}4-\frac34,\frac{5\sqrt3}8-\frac34,\frac34-\frac{3\sqrt3}{16}\right)>\frac1{16}$$
by substitution, and is at most one. This proves the claimed interval.

For the inverse norm we must keep track of how often the large entries occur. Fix the detector $s$ and put $A=1+\|v(s)\|^2$ and $x=\min_j|v_j(s)|$. By the root estimate above it suffices to prove $A\le144mx^2$. For odd $r$ the first and last levels have $p-1$ entries each, of magnitude at most $1/4$ and $3/4$ respectively, by the formulas and $|h|\le1/2$. The middle entries are at most $1/2$ and $9/8$. Thus
$$A\le1+(p-1)\frac{10}{16}+\frac14+\frac{81}{64}\le\frac9{16}m$$
since $p\ge4$. This suffices because $x\ge1/16$.

For even $r$ the autocorrelation $R_u(l)$ equals $1/2$ on the $7$ nonzero lags of the first factor of order $8$ and vanishes on all other nonzero lags. Indeed the sign on this factor changes at exactly $2$ points under a nonzero translation, and the bent factor has zero autocorrelation off zero. Hence the first level has $7$ entries of magnitude $41/72$ and $p-8$ of magnitude $5/36$. When $U^2=1/2$ all entries are bounded by $3/5$, so $A\le1+9m/25\le9m/16$. When $U^2=9/2$ and $p=8$ every entry is at least $1/2$ in magnitude by the same formulas. Thus $A\le1+81m/4\le36m$, as required.

It remains to consider $U^2=9/2$ and $p\ge32$. Now $0<h\le1/\sqrt{32}$. The middle entries are bounded by $2$ and $9/2$, and the last ones by $9(1+16/(3\sqrt{32}))/8<35/16$. On these three levels the lower bounds after division by $U^2$ are at least $1/8$, so $x=5/36$. Consequently
$$A\le 1+7\left(\frac35\right)^2+(p-8)\left(\frac5{36}\right)^2+4+\frac{81}4+(p-1)\left(\frac{35}{16}\right)^2\le\frac{25}9 m$$
by comparing the values at $p=32$ and the slopes in $p$. Since $25/9=144(5/36)^2$, this completes the proof.
\end{proof}

The program \texttt{switched.py} compares the formulas with direct class sums and computes the inverse norms. At $m=64$ the ratio $K(z)/\sqrt m$ is about $11.90$. Thus the factor $12$ leaves little room for improvement with these particular masks. The question of the best mask for even $r$ remains open.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{$r$} & \textcolor{glowblue}{$3$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$5$} & \textcolor{glowblue}{$6$} & \textcolor{glowblue}{$7$}\\
\hline
$m=2^r$ & $8$ & $16$ & $32$ & $64$ & $128$\\
\hline
Switched lower bound & $4.828$ & $5.612$ & $6.904$ & $8.933$ & $11.995$\\
\hline
$\sqrt m$ & $2.828$ & $4.000$ & $5.657$ & $8.000$ & $11.314$\\
\hline
Constructed $K(z)/\sqrt m$ & $7.03$ & $6.14$ & $2.99$ & $11.90$ & $1.67$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 11.}} Growth on the switched chain. The two lower bounds have ratio tending to one. The last row gives the cost of the construction in units of $\sqrt m$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{Exchange classes on 16 sites.}

The switched Pauli model on $G^2$ for $G=\mathbb F_2^2$ makes the role of the 2 inversions explicit. Use the 2 high bits of a site label for its first index and choose $h_0$ with binary label $1$. A difference means bitwise addition. Equal first indices give differences $1,2,3$ with the odd labels paired. The first-index difference $1$ gives one further class and the differences $2,3$ are paired.

The resulting classes are
$$\{1,3\},\qquad \{2\},\qquad \{4,5,6,7\},\qquad \{8,\ldots,15\}$$
The symmetry assumption is essential. An unrestricted scalar pair model on 16 sites has $120$ parameters.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,line width=.88pt] (0,2.8) to (0.5204,2.6965);
\draw[glowblue,line width=.88pt] (0,2.8) to (1.2565,1.9604);
\draw[glowblue,line width=.88pt] (0.5204,2.6965) to (0.9617,2.4017);
\draw[glowblue,line width=.88pt] (0.9617,2.4017) to (1.2565,1.9604);
\draw[glowblue,line width=.88pt] (1.36,1.44) to (1.2565,0.9196);
\draw[glowblue,line width=.88pt] (1.36,1.44) to (0.5204,0.1835);
\draw[glowblue,line width=.88pt] (1.2565,0.9196) to (0.9617,0.4783);
\draw[glowblue,line width=.88pt] (0.9617,0.4783) to (0.5204,0.1835);
\draw[glowblue,line width=.88pt] (0,0.08) to (-0.5204,0.1835);
\draw[glowblue,line width=.88pt] (0,0.08) to (-1.2565,0.9196);
\draw[glowblue,line width=.88pt] (-0.5204,0.1835) to (-0.9617,0.4783);
\draw[glowblue,line width=.88pt] (-0.9617,0.4783) to (-1.2565,0.9196);
\draw[glowblue,line width=.88pt] (-1.36,1.44) to (-1.2565,1.9604);
\draw[glowblue,line width=.88pt] (-1.36,1.44) to (-0.5204,2.6965);
\draw[glowblue,line width=.88pt] (-1.2565,1.9604) to (-0.9617,2.4017);
\draw[glowblue,line width=.88pt] (-0.9617,2.4017) to (-0.5204,2.6965);
\filldraw[black] (0,2.8) circle (0.076);
\filldraw[black] (0.5204,2.6965) circle (0.076);
\filldraw[black] (0.9617,2.4017) circle (0.076);
\filldraw[black] (1.2565,1.9604) circle (0.076);
\filldraw[black] (1.36,1.44) circle (0.076);
\filldraw[black] (1.2565,0.9196) circle (0.076);
\filldraw[black] (0.9617,0.4783) circle (0.076);
\filldraw[black] (0.5204,0.1835) circle (0.076);
\filldraw[black] (0,0.08) circle (0.076);
\filldraw[black] (-0.5204,0.1835) circle (0.076);
\filldraw[black] (-0.9617,0.4783) circle (0.076);
\filldraw[black] (-1.2565,0.9196) circle (0.076);
\filldraw[black] (-1.36,1.44) circle (0.076);
\filldraw[black] (-1.2565,1.9604) circle (0.076);
\filldraw[black] (-0.9617,2.4017) circle (0.076);
\filldraw[black] (-0.5204,2.6965) circle (0.076);
\node[] at (0,-0.34) {$16$ bonds};
\draw[glowgold,line width=.88pt] (3.69,2.8) to (4.6517,2.4017);
\draw[glowgold,line width=.88pt] (4.2104,2.6965) to (4.9465,1.9604);
\draw[glowgold,line width=.88pt] (5.05,1.44) to (4.6517,0.4783);
\draw[glowgold,line width=.88pt] (4.9465,0.9196) to (4.2104,0.1835);
\draw[glowgold,line width=.88pt] (3.69,0.08) to (2.7283,0.4783);
\draw[glowgold,line width=.88pt] (3.1696,0.1835) to (2.4335,0.9196);
\draw[glowgold,line width=.88pt] (2.33,1.44) to (2.7283,2.4017);
\draw[glowgold,line width=.88pt] (2.4335,1.9604) to (3.1696,2.6965);
\filldraw[black] (3.69,2.8) circle (0.076);
\filldraw[black] (4.2104,2.6965) circle (0.076);
\filldraw[black] (4.6517,2.4017) circle (0.076);
\filldraw[black] (4.9465,1.9604) circle (0.076);
\filldraw[black] (5.05,1.44) circle (0.076);
\filldraw[black] (4.9465,0.9196) circle (0.076);
\filldraw[black] (4.6517,0.4783) circle (0.076);
\filldraw[black] (4.2104,0.1835) circle (0.076);
\filldraw[black] (3.69,0.08) circle (0.076);
\filldraw[black] (3.1696,0.1835) circle (0.076);
\filldraw[black] (2.7283,0.4783) circle (0.076);
\filldraw[black] (2.4335,0.9196) circle (0.076);
\filldraw[black] (2.33,1.44) circle (0.076);
\filldraw[black] (2.4335,1.9604) circle (0.076);
\filldraw[black] (2.7283,2.4017) circle (0.076);
\filldraw[black] (3.1696,2.6965) circle (0.076);
\node[] at (3.69,-0.34) {$8$ bonds};
\draw[sea,line width=.42pt] (7.38,2.8) to (8.74,1.44);
\draw[sea,line width=.42pt] (7.38,2.8) to (8.6365,0.9196);
\draw[sea,line width=.42pt] (7.38,2.8) to (8.3417,0.4783);
\draw[sea,line width=.42pt] (7.38,2.8) to (7.9004,0.1835);
\draw[sea,line width=.42pt] (7.9004,2.6965) to (8.6365,0.9196);
\draw[sea,line width=.42pt] (7.9004,2.6965) to (8.74,1.44);
\draw[sea,line width=.42pt] (7.9004,2.6965) to (7.9004,0.1835);
\draw[sea,line width=.42pt] (7.9004,2.6965) to (8.3417,0.4783);
\draw[sea,line width=.42pt] (8.3417,2.4017) to (8.3417,0.4783);
\draw[sea,line width=.42pt] (8.3417,2.4017) to (7.9004,0.1835);
\draw[sea,line width=.42pt] (8.3417,2.4017) to (8.74,1.44);
\draw[sea,line width=.42pt] (8.3417,2.4017) to (8.6365,0.9196);
\draw[sea,line width=.42pt] (8.6365,1.9604) to (7.9004,0.1835);
\draw[sea,line width=.42pt] (8.6365,1.9604) to (8.3417,0.4783);
\draw[sea,line width=.42pt] (8.6365,1.9604) to (8.6365,0.9196);
\draw[sea,line width=.42pt] (8.6365,1.9604) to (8.74,1.44);
\draw[sea,line width=.42pt] (7.38,0.08) to (6.02,1.44);
\draw[sea,line width=.42pt] (7.38,0.08) to (6.1235,1.9604);
\draw[sea,line width=.42pt] (7.38,0.08) to (6.4183,2.4017);
\draw[sea,line width=.42pt] (7.38,0.08) to (6.8596,2.6965);
\draw[sea,line width=.42pt] (6.8596,0.1835) to (6.1235,1.9604);
\draw[sea,line width=.42pt] (6.8596,0.1835) to (6.02,1.44);
\draw[sea,line width=.42pt] (6.8596,0.1835) to (6.8596,2.6965);
\draw[sea,line width=.42pt] (6.8596,0.1835) to (6.4183,2.4017);
\draw[sea,line width=.42pt] (6.4183,0.4783) to (6.4183,2.4017);
\draw[sea,line width=.42pt] (6.4183,0.4783) to (6.8596,2.6965);
\draw[sea,line width=.42pt] (6.4183,0.4783) to (6.02,1.44);
\draw[sea,line width=.42pt] (6.4183,0.4783) to (6.1235,1.9604);
\draw[sea,line width=.42pt] (6.1235,0.9196) to (6.8596,2.6965);
\draw[sea,line width=.42pt] (6.1235,0.9196) to (6.4183,2.4017);
\draw[sea,line width=.42pt] (6.1235,0.9196) to (6.1235,1.9604);
\draw[sea,line width=.42pt] (6.1235,0.9196) to (6.02,1.44);
\filldraw[black] (7.38,2.8) circle (0.076);
\filldraw[black] (7.9004,2.6965) circle (0.076);
\filldraw[black] (8.3417,2.4017) circle (0.076);
\filldraw[black] (8.6365,1.9604) circle (0.076);
\filldraw[black] (8.74,1.44) circle (0.076);
\filldraw[black] (8.6365,0.9196) circle (0.076);
\filldraw[black] (8.3417,0.4783) circle (0.076);
\filldraw[black] (7.9004,0.1835) circle (0.076);
\filldraw[black] (7.38,0.08) circle (0.076);
\filldraw[black] (6.8596,0.1835) circle (0.076);
\filldraw[black] (6.4183,0.4783) circle (0.076);
\filldraw[black] (6.1235,0.9196) circle (0.076);
\filldraw[black] (6.02,1.44) circle (0.076);
\filldraw[black] (6.1235,1.9604) circle (0.076);
\filldraw[black] (6.4183,2.4017) circle (0.076);
\filldraw[black] (6.8596,2.6965) circle (0.076);
\node[] at (7.38,-0.34) {$32$ bonds};
\draw[violetink,line width=.42pt] (11.07,2.8) to (11.07,0.08);
\draw[violetink,line width=.42pt] (11.07,2.8) to (10.5496,0.1835);
\draw[violetink,line width=.42pt] (11.07,2.8) to (10.1083,0.4783);
\draw[violetink,line width=.42pt] (11.07,2.8) to (9.8135,0.9196);
\draw[violetink,line width=.42pt] (11.07,2.8) to (9.71,1.44);
\draw[violetink,line width=.42pt] (11.07,2.8) to (9.8135,1.9604);
\draw[violetink,line width=.42pt] (11.07,2.8) to (10.1083,2.4017);
\draw[violetink,line width=.42pt] (11.07,2.8) to (10.5496,2.6965);
\draw[violetink,line width=.42pt] (11.5904,2.6965) to (10.5496,0.1835);
\draw[violetink,line width=.42pt] (11.5904,2.6965) to (11.07,0.08);
\draw[violetink,line width=.42pt] (11.5904,2.6965) to (9.8135,0.9196);
\draw[violetink,line width=.42pt] (11.5904,2.6965) to (10.1083,0.4783);
\draw[violetink,line width=.42pt] (11.5904,2.6965) to (9.8135,1.9604);
\draw[violetink,line width=.42pt] (11.5904,2.6965) to (9.71,1.44);
\draw[violetink,line width=.42pt] (11.5904,2.6965) to (10.5496,2.6965);
\draw[violetink,line width=.42pt] (11.5904,2.6965) to (10.1083,2.4017);
\draw[violetink,line width=.42pt] (12.0317,2.4017) to (10.1083,0.4783);
\draw[violetink,line width=.42pt] (12.0317,2.4017) to (9.8135,0.9196);
\draw[violetink,line width=.42pt] (12.0317,2.4017) to (11.07,0.08);
\draw[violetink,line width=.42pt] (12.0317,2.4017) to (10.5496,0.1835);
\draw[violetink,line width=.42pt] (12.0317,2.4017) to (10.1083,2.4017);
\draw[violetink,line width=.42pt] (12.0317,2.4017) to (10.5496,2.6965);
\draw[violetink,line width=.42pt] (12.0317,2.4017) to (9.71,1.44);
\draw[violetink,line width=.42pt] (12.0317,2.4017) to (9.8135,1.9604);
\draw[violetink,line width=.42pt] (12.3265,1.9604) to (9.8135,0.9196);
\draw[violetink,line width=.42pt] (12.3265,1.9604) to (10.1083,0.4783);
\draw[violetink,line width=.42pt] (12.3265,1.9604) to (10.5496,0.1835);
\draw[violetink,line width=.42pt] (12.3265,1.9604) to (11.07,0.08);
\draw[violetink,line width=.42pt] (12.3265,1.9604) to (10.5496,2.6965);
\draw[violetink,line width=.42pt] (12.3265,1.9604) to (10.1083,2.4017);
\draw[violetink,line width=.42pt] (12.3265,1.9604) to (9.8135,1.9604);
\draw[violetink,line width=.42pt] (12.3265,1.9604) to (9.71,1.44);
\draw[violetink,line width=.42pt] (12.43,1.44) to (9.71,1.44);
\draw[violetink,line width=.42pt] (12.43,1.44) to (9.8135,1.9604);
\draw[violetink,line width=.42pt] (12.43,1.44) to (10.1083,2.4017);
\draw[violetink,line width=.42pt] (12.43,1.44) to (10.5496,2.6965);
\draw[violetink,line width=.42pt] (12.43,1.44) to (11.07,0.08);
\draw[violetink,line width=.42pt] (12.43,1.44) to (10.5496,0.1835);
\draw[violetink,line width=.42pt] (12.43,1.44) to (10.1083,0.4783);
\draw[violetink,line width=.42pt] (12.43,1.44) to (9.8135,0.9196);
\draw[violetink,line width=.42pt] (12.3265,0.9196) to (9.8135,1.9604);
\draw[violetink,line width=.42pt] (12.3265,0.9196) to (9.71,1.44);
\draw[violetink,line width=.42pt] (12.3265,0.9196) to (10.5496,2.6965);
\draw[violetink,line width=.42pt] (12.3265,0.9196) to (10.1083,2.4017);
\draw[violetink,line width=.42pt] (12.3265,0.9196) to (10.5496,0.1835);
\draw[violetink,line width=.42pt] (12.3265,0.9196) to (11.07,0.08);
\draw[violetink,line width=.42pt] (12.3265,0.9196) to (9.8135,0.9196);
\draw[violetink,line width=.42pt] (12.3265,0.9196) to (10.1083,0.4783);
\draw[violetink,line width=.42pt] (12.0317,0.4783) to (10.1083,2.4017);
\draw[violetink,line width=.42pt] (12.0317,0.4783) to (10.5496,2.6965);
\draw[violetink,line width=.42pt] (12.0317,0.4783) to (9.71,1.44);
\draw[violetink,line width=.42pt] (12.0317,0.4783) to (9.8135,1.9604);
\draw[violetink,line width=.42pt] (12.0317,0.4783) to (10.1083,0.4783);
\draw[violetink,line width=.42pt] (12.0317,0.4783) to (9.8135,0.9196);
\draw[violetink,line width=.42pt] (12.0317,0.4783) to (11.07,0.08);
\draw[violetink,line width=.42pt] (12.0317,0.4783) to (10.5496,0.1835);
\draw[violetink,line width=.42pt] (11.5904,0.1835) to (10.5496,2.6965);
\draw[violetink,line width=.42pt] (11.5904,0.1835) to (10.1083,2.4017);
\draw[violetink,line width=.42pt] (11.5904,0.1835) to (9.8135,1.9604);
\draw[violetink,line width=.42pt] (11.5904,0.1835) to (9.71,1.44);
\draw[violetink,line width=.42pt] (11.5904,0.1835) to (9.8135,0.9196);
\draw[violetink,line width=.42pt] (11.5904,0.1835) to (10.1083,0.4783);
\draw[violetink,line width=.42pt] (11.5904,0.1835) to (10.5496,0.1835);
\draw[violetink,line width=.42pt] (11.5904,0.1835) to (11.07,0.08);
\filldraw[black] (11.07,2.8) circle (0.076);
\filldraw[black] (11.5904,2.6965) circle (0.076);
\filldraw[black] (12.0317,2.4017) circle (0.076);
\filldraw[black] (12.3265,1.9604) circle (0.076);
\filldraw[black] (12.43,1.44) circle (0.076);
\filldraw[black] (12.3265,0.9196) circle (0.076);
\filldraw[black] (12.0317,0.4783) circle (0.076);
\filldraw[black] (11.5904,0.1835) circle (0.076);
\filldraw[black] (11.07,0.08) circle (0.076);
\filldraw[black] (10.5496,0.1835) circle (0.076);
\filldraw[black] (10.1083,0.4783) circle (0.076);
\filldraw[black] (9.8135,0.9196) circle (0.076);
\filldraw[black] (9.71,1.44) circle (0.076);
\filldraw[black] (9.8135,1.9604) circle (0.076);
\filldraw[black] (10.1083,2.4017) circle (0.076);
\filldraw[black] (10.5496,2.6965) circle (0.076);
\node[] at (11.07,-0.34) {$64$ bonds};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 29.}} The $4$ classes of the switched exchange. Site $0$ is at the top and the binary labels increase clockwise. The $120$ pairs split as $16+8+32+64$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

We may allow a known base term and consider $H=H_0-\sum_a J_a B_a$, where $B_a$ sums $\sum_{\nu=1}^3\sigma_x^\nu\sigma_y^\nu$ over unordered site pairs in class $a$. Here the $\sigma^\nu$ are Pauli matrices and $H_0$ is invariant under a site group transitive on each pair class and preserving all classes.

In the example, global translations and independent within-block translations give transitivity for fixed differences between blocks. Swapping the first labels $2,3$ exchanges the $2$ paired inter-block differences. Within a block adding $2$ just to the odd labels interchanges differences $1,3$. These operations preserve all classes. Taking $H_0=0$ is sufficient.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}
The $4$ class moments $\theta_a=C^{\rm site}_{xy}$ for $x+y$ in class $a$ determine the couplings. At least $4$ fixed scalar readings are necessary, and one known output in each of any $4$ settings of a $5$-setting design using fourth roots suffices. The largest inverse norm for the linear recovery of $\theta$ in this design is $3+\sqrt5$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
For $x+y$ in class $a$ let $\theta_a=C^{\rm site}_{xy}$. If $n_a$ denotes the number of unordered pairs in that class, then
$$\frac{\partial}{\partial J_a}\Big(T\log Tr\, e^{-H/T}\Big) =\langle B_a\rangle=Nn_a\theta_a, \qquad (n_1,n_2,n_3,n_4)=(16,8,32,64)$$
Each nonzero binary lag accounts for 8 unordered pairs. For $v\ne0$, the operator $\sum_a v_a B_a$ is nonscalar by orthogonality of Pauli strings. Its centered version has strictly positive thermal variance in the integral of Section~\ref{frame}. This proves identifiability of $J$ from the 4 class moments. The positive definite Hessian gives an open moment image, so all 4 local directions have to be measured.

Apply the lag formula to the masks of \cite{HM2}.

Take the representatives $1,2,4,8$ in turn. Write $u_1$ for the chosen bit and $u_2,u_3,u_4$ for the others. The mask $\mathrm{i}^{u_2+u_3+u_4}$ gives $R_z=1$ at the chosen lag. Every other nonzero lag flips at least one of the last $3$ bits, whose average contributes $(\mathrm{i}-\mathrm{i})/2=0$. Thus we measure one class moment up to a known sign.

For the $5$th mask put $z(x)=\mathrm{i}^{a_x}$ in integer order from $0$ to $15$, with
$$a=(0,1,2,3,3,2,0,2,3,3,0,1,3,1,1,1)$$
Summing the products gives
$$16R_z=(16,0,-4,-4,0,0,0,-4,-4,-4,4,0,4,-4,0,0)$$
The resulting row $v^t$ on the $4$ classes has absolute entries $1/4$ in the first $3$ positions and $1/4$ or $3/4$ in the last. Indeed the signs at $8,9$ agree only if the low bit of $r$ is zero, while those at $12,13$ agree only if it is one. Thus the $5$ terms in the last class cannot all agree. Detector $1$ gives $|v_4|=3/4$.

If the $5$th row is lost the other $4$ give a signed identity. If row $h$ of that identity is lost, the Gram matrix is $I-e_he_h^t+vv^t$. On the plane spanned by $e_h,v$ its eigenvalues have sum $1+\|v\|^2\le7/4$ and product $v_h^2\ge1/16$. The smaller root is least when the sum is largest and the product smallest, attained together for $r=1$ and $h=1$. The minimum singular value over all choices is therefore $(3-\sqrt5)/4$, with reciprocal $3+\sqrt5$.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[draw=black!35,fill=white] (0,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (0,1.64) to (0.273,1.64);
\node[] at (0,-0.69) {$0$};
\filldraw[draw=black!35,fill=white] (0.832,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (0.832,1.64) to (0.832,1.913);
\node[] at (0.832,-0.69) {$1$};
\filldraw[draw=black!35,fill=white] (1.664,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (1.664,1.64) to (1.391,1.64);
\node[] at (1.664,-0.69) {$2$};
\filldraw[draw=black!35,fill=white] (2.496,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (2.496,1.64) to (2.496,1.367);
\node[] at (2.496,-0.69) {$3$};
\filldraw[draw=black!35,fill=white] (3.328,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (3.328,1.64) to (3.328,1.367);
\node[] at (3.328,-0.69) {$4$};
\filldraw[draw=black!35,fill=white] (4.16,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (4.16,1.64) to (3.887,1.64);
\node[] at (4.16,-0.69) {$5$};
\filldraw[draw=black!35,fill=white] (4.992,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (4.992,1.64) to (5.265,1.64);
\node[] at (4.992,-0.69) {$6$};
\filldraw[draw=black!35,fill=white] (5.824,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (5.824,1.64) to (5.551,1.64);
\node[] at (5.824,-0.69) {$7$};
\filldraw[draw=black!35,fill=white] (6.656,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (6.656,1.64) to (6.656,1.367);
\node[] at (6.656,-0.69) {$8$};
\filldraw[draw=black!35,fill=white] (7.488,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (7.488,1.64) to (7.488,1.367);
\node[] at (7.488,-0.69) {$9$};
\filldraw[draw=black!35,fill=white] (8.32,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (8.32,1.64) to (8.593,1.64);
\node[] at (8.32,-0.69) {$10$};
\filldraw[draw=black!35,fill=white] (9.152,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (9.152,1.64) to (9.152,1.913);
\node[] at (9.152,-0.69) {$11$};
\filldraw[draw=black!35,fill=white] (9.984,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (9.984,1.64) to (9.984,1.367);
\node[] at (9.984,-0.69) {$12$};
\filldraw[draw=black!35,fill=white] (10.816,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (10.816,1.64) to (10.816,1.913);
\node[] at (10.816,-0.69) {$13$};
\filldraw[draw=black!35,fill=white] (11.648,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (11.648,1.64) to (11.648,1.913);
\node[] at (11.648,-0.69) {$14$};
\filldraw[draw=black!35,fill=white] (12.48,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (12.48,1.64) to (12.48,1.913);
\node[] at (12.48,-0.69) {$15$};
\fill[glowblue] (-0.3162,0) rectangle (0.3162,1);
\fill[glowblue] (0.5158,0) rectangle (1.1482,0);
\fill[glowgold] (1.3478,0) rectangle (1.9802,-0.25);
\fill[glowgold] (2.1798,0) rectangle (2.8122,-0.25);
\fill[glowblue] (3.0118,0) rectangle (3.6442,0);
\fill[glowgold] (3.8438,0) rectangle (4.4762,-0);
\fill[glowblue] (4.6758,0) rectangle (5.3082,0);
\fill[glowgold] (5.5078,0) rectangle (6.1402,-0.25);
\fill[glowgold] (6.3398,0) rectangle (6.9722,-0.25);
\fill[glowgold] (7.1718,0) rectangle (7.8042,-0.25);
\fill[glowblue] (8.0038,0) rectangle (8.6362,0.25);
\fill[glowblue] (8.8358,0) rectangle (9.4682,0);
\fill[glowblue] (9.6678,0) rectangle (10.3002,0.25);
\fill[glowgold] (10.4998,0) rectangle (11.1322,-0.25);
\fill[glowgold] (11.3318,0) rectangle (11.9642,-0);
\fill[glowblue] (12.1638,0) rectangle (12.7962,0);
\draw[black!55] (-0.416,0) to (12.896,0);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 30.}} A backup with $4$ phases. Top, the site phases in binary order. Bottom, the lag responses, blue for positive and gold for negative. The bar at $0$ has height one.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Can one improve this inverse norm by changing the fifth mask? The answer depends on the phase alphabet.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[The optimal backup on $16$ sites]\label{optbackup}
For the $4$ direct readings above, the best worst inverse norm after one loss is $\sqrt3+\sqrt7$. It is attained at level $12$. At level $4$ the optimum is $3+\sqrt5$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Theorem~\ref{chainprice} with $b=n=4$ gives the first lower bound. Take $z(x)=e^{2\pi i c_x/12}$ with
$$c=(0,7,2,7,10,1,11,0,4,3,2,10,5,11,0,8)$$
in integer order. Summing the cosines over the $8$ unordered pairs at each lag gives
$$R_z(2)=R_z(11)=1/4,\qquad R_z(1)=R_z(6)=-1/4$$
with zero at all other nonzero lags. Each class contains just one of these $4$ lags. Thus every detector gives absolute entries $1/4$, as required.

For fourth roots we give an integer enumeration. Write $z=(f+i g)/(1+i)$ with $f,g$ real sign vectors. Then $R_z=(R_f+R_g)/2$. Negating either sign vector preserves this formula, so take both final signs positive. For each of the $2^{15}$ possible vectors $f$ form the integer vector
$$p_f(d)=\frac14\sum_x f(x)f(x+d)$$
whose entries are integral because the products at nonzero lags occur in pairs with $8$ pairs in total. Keep one copy of each distinct vector. There are $2261$ such vectors, hence $2557191$ unordered pairs with repetition.

For each pair and each detector let $u=8v(s)$, obtained by taking the signed class sums of $p_f+p_g$. Put $t=(7-3\sqrt5)/8$, the squared gain of the fourth-root example. Since $t<1/2$, the smaller root in Theorem~\ref{chainprice} is at least $t$ if and only if
$$(48-\|u\|^2)t+\min_j u_j^2-4\ge0$$
by substituting $t^2=7t/4-1/16$. The strict test uses the strict inequality. One needs just the detectors $0,\ldots,7$ because changing the high bit only changes the final sign. The program \texttt{backup4.py} counts $6144$ pairs passing every weak test and none passing every strict test. Each comparison uses integer arithmetic by separating the coefficients of $1,\sqrt5$ and comparing squares when the signs disagree. This proves the restricted optimum.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[draw=black!35,fill=white] (0,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (0,1.64) to (0.273,1.64);
\node[] at (0,-0.69) {$0$};
\filldraw[draw=black!35,fill=white] (0.832,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (0.832,1.64) to (0.5956,1.5035);
\node[] at (0.832,-0.69) {$1$};
\filldraw[draw=black!35,fill=white] (1.664,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (1.664,1.64) to (1.8005,1.8764);
\node[] at (1.664,-0.69) {$2$};
\filldraw[draw=black!35,fill=white] (2.496,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (2.496,1.64) to (2.2596,1.5035);
\node[] at (2.496,-0.69) {$3$};
\filldraw[draw=black!35,fill=white] (3.328,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (3.328,1.64) to (3.4645,1.4036);
\node[] at (3.328,-0.69) {$4$};
\filldraw[draw=black!35,fill=white] (4.16,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (4.16,1.64) to (4.3964,1.7765);
\node[] at (4.16,-0.69) {$5$};
\filldraw[draw=black!35,fill=white] (4.992,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (4.992,1.64) to (5.2284,1.5035);
\node[] at (4.992,-0.69) {$6$};
\filldraw[draw=black!35,fill=white] (5.824,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (5.824,1.64) to (6.097,1.64);
\node[] at (5.824,-0.69) {$7$};
\filldraw[draw=black!35,fill=white] (6.656,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (6.656,1.64) to (6.5195,1.8764);
\node[] at (6.656,-0.69) {$8$};
\filldraw[draw=black!35,fill=white] (7.488,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (7.488,1.64) to (7.488,1.913);
\node[] at (7.488,-0.69) {$9$};
\filldraw[draw=black!35,fill=white] (8.32,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (8.32,1.64) to (8.4565,1.8764);
\node[] at (8.32,-0.69) {$10$};
\filldraw[draw=black!35,fill=white] (9.152,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (9.152,1.64) to (9.2885,1.4036);
\node[] at (9.152,-0.69) {$11$};
\filldraw[draw=black!35,fill=white] (9.984,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (9.984,1.64) to (9.7476,1.7765);
\node[] at (9.984,-0.69) {$12$};
\filldraw[draw=black!35,fill=white] (10.816,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (10.816,1.64) to (11.0524,1.5035);
\node[] at (10.816,-0.69) {$13$};
\filldraw[draw=black!35,fill=white] (11.648,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (11.648,1.64) to (11.921,1.64);
\node[] at (11.648,-0.69) {$14$};
\filldraw[draw=black!35,fill=white] (12.48,1.64) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (12.48,1.64) to (12.3435,1.4036);
\node[] at (12.48,-0.69) {$15$};
\fill[glowblue] (-0.3162,0) rectangle (0.3162,1);
\fill[glowgold] (0.5158,0) rectangle (1.1482,-0.25);
\fill[glowblue] (1.3478,0) rectangle (1.9802,0.25);
\fill[glowgold] (2.1798,0) rectangle (2.8122,-0);
\fill[glowgold] (3.0118,0) rectangle (3.6442,-0);
\fill[glowblue] (3.8438,0) rectangle (4.4762,0);
\fill[glowgold] (4.6758,0) rectangle (5.3082,-0.25);
\fill[glowblue] (5.5078,0) rectangle (6.1402,0);
\fill[glowgold] (6.3398,0) rectangle (6.9722,-0);
\fill[glowblue] (7.1718,0) rectangle (7.8042,0);
\fill[glowgold] (8.0038,0) rectangle (8.6362,-0);
\fill[glowblue] (8.8358,0) rectangle (9.4682,0.25);
\fill[glowgold] (9.6678,0) rectangle (10.3002,-0);
\fill[glowgold] (10.4998,0) rectangle (11.1322,-0);
\fill[glowgold] (11.3318,0) rectangle (11.9642,-0);
\fill[glowgold] (12.1638,0) rectangle (12.7962,-0);
\draw[black!55] (-0.416,0) to (12.896,0);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 31.}} The optimal backup with $12$ phases. Besides zero, just $4$ lags remain, one per class, with common magnitude $1/4$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

A difficulty with $2$ backups is that one cannot simply optimize the masks separately. When $b\ge3$, any $2$ masks attaining equality in Theorem~\ref{chainprice} give a singular restriction. At any pair of detectors the ratios of the corresponding entries are signs, so $2$ columns have the same ratio. Losing the direct readings at those columns prevents recovery.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Keeping the best first backup]\label{twobackup}
Suppose a first backup attains equality in Theorem~\ref{chainprice}. A second mask corrects every pair of losses with it if and only if at each detector the absolute entries of its row are nonzero and pairwise distinct. On the switched $16$ sites one can keep the level $12$ optimum and add a second mask of the same level with a worst inverse norm in $[26.431251,26.431252)$ over all pairs of losses.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
A zero prevents recovery if one also loses the first backup. For distinct classes the sign ratio on the first backup takes both signs as its detector varies. Indeed the rows in these $2$ coordinates as functions of the detector are orthogonal, by disjoint Walsh supports, and have constant nonzero modulus. Hence equal magnitudes on the second row allow a singular pair of columns by a choice of the first detector. Conversely distinct magnitudes make every such minor nonzero. Expansion along the remaining direct rows proves sufficiency.

Keep $c$ from Theorem~\ref{optbackup} and take the additional exponents
$$(0,8,9,2,9,11,5,5,9,4,1,11,6,4,6,3)$$
modulo $12$. Here is a finite test of the bound, also in \texttt{backup4.py}. Form $16$ times each class coefficient by summing $2\cos(k\pi/6)$ over the unordered pairs for each nonzero lag, with $k$ the difference of the exponents and the sign supplied by the detector. Stack these $2$ rows below $16I_4$ and select any $4$ rows, obtaining $D$. The retained matrix is $D/16$ up to direct row signs. Its inverse has norm less than $a/10^6$ for $a>0$ exactly when
$$a^2 D^tD-256\cdot10^{12} I_4$$
is positive definite. For $a=26431252$ all $4$ leading principal minors are positive in all $16^2\binom64=3840$ choices. For $a=26431251$ exactly $4$ choices fail this test. For instance keep the first and third direct rows and use backup detectors $1$ and $8$, numbered from $0$. The two backup rows of $D$ are then
$$(4,4,-4,-4),\qquad (4-\sqrt3,-4,3-6\sqrt3,9-2\sqrt3)$$
so the entire test uses only arithmetic in $\mathbb Z[\sqrt3]$. This proves the interval.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,0) rectangle (0.16,0.3125);
\fill[glowgold] (0.167,0) rectangle (0.327,0.3125);
\fill[sea] (0.334,0) rectangle (0.494,0.3125);
\fill[violetink] (0.501,0) rectangle (0.661,0.3125);
\fill[glowblue] (0.816,0) rectangle (0.976,0.3125);
\fill[glowgold] (0.983,0) rectangle (1.143,0.3125);
\fill[sea] (1.15,0) rectangle (1.31,0.3125);
\fill[violetink] (1.317,0) rectangle (1.477,0.3125);
\fill[glowblue] (1.632,0) rectangle (1.792,0.3125);
\fill[glowgold] (1.799,0) rectangle (1.959,0.3125);
\fill[sea] (1.966,0) rectangle (2.126,0.3125);
\fill[violetink] (2.133,0) rectangle (2.293,0.3125);
\fill[glowblue] (2.448,0) rectangle (2.608,0.3125);
\fill[glowgold] (2.615,0) rectangle (2.775,0.3125);
\fill[sea] (2.782,0) rectangle (2.942,0.3125);
\fill[violetink] (2.949,0) rectangle (3.109,0.3125);
\fill[glowblue] (3.264,0) rectangle (3.424,0.3125);
\fill[glowgold] (3.431,0) rectangle (3.591,0.3125);
\fill[sea] (3.598,0) rectangle (3.758,0.3125);
\fill[violetink] (3.765,0) rectangle (3.925,0.3125);
\fill[glowblue] (4.08,0) rectangle (4.24,0.3125);
\fill[glowgold] (4.247,0) rectangle (4.407,0.3125);
\fill[sea] (4.414,0) rectangle (4.574,0.3125);
\fill[violetink] (4.581,0) rectangle (4.741,0.3125);
\fill[glowblue] (4.896,0) rectangle (5.056,0.3125);
\fill[glowgold] (5.063,0) rectangle (5.223,0.3125);
\fill[sea] (5.23,0) rectangle (5.39,0.3125);
\fill[violetink] (5.397,0) rectangle (5.557,0.3125);
\fill[glowblue] (5.712,0) rectangle (5.872,0.3125);
\fill[glowgold] (5.879,0) rectangle (6.039,0.3125);
\fill[sea] (6.046,0) rectangle (6.206,0.3125);
\fill[violetink] (6.213,0) rectangle (6.373,0.3125);
\fill[glowblue] (6.528,0) rectangle (6.688,0.3125);
\fill[glowgold] (6.695,0) rectangle (6.855,0.3125);
\fill[sea] (6.862,0) rectangle (7.022,0.3125);
\fill[violetink] (7.029,0) rectangle (7.189,0.3125);
\fill[glowblue] (7.344,0) rectangle (7.504,0.3125);
\fill[glowgold] (7.511,0) rectangle (7.671,0.3125);
\fill[sea] (7.678,0) rectangle (7.838,0.3125);
\fill[violetink] (7.845,0) rectangle (8.005,0.3125);
\fill[glowblue] (8.16,0) rectangle (8.32,0.3125);
\fill[glowgold] (8.327,0) rectangle (8.487,0.3125);
\fill[sea] (8.494,0) rectangle (8.654,0.3125);
\fill[violetink] (8.661,0) rectangle (8.821,0.3125);
\fill[glowblue] (8.976,0) rectangle (9.136,0.3125);
\fill[glowgold] (9.143,0) rectangle (9.303,0.3125);
\fill[sea] (9.31,0) rectangle (9.47,0.3125);
\fill[violetink] (9.477,0) rectangle (9.637,0.3125);
\fill[glowblue] (9.792,0) rectangle (9.952,0.3125);
\fill[glowgold] (9.959,0) rectangle (10.119,0.3125);
\fill[sea] (10.126,0) rectangle (10.286,0.3125);
\fill[violetink] (10.293,0) rectangle (10.453,0.3125);
\fill[glowblue] (10.608,0) rectangle (10.768,0.3125);
\fill[glowgold] (10.775,0) rectangle (10.935,0.3125);
\fill[sea] (10.942,0) rectangle (11.102,0.3125);
\fill[violetink] (11.109,0) rectangle (11.269,0.3125);
\fill[glowblue] (11.424,0) rectangle (11.584,0.3125);
\fill[glowgold] (11.591,0) rectangle (11.751,0.3125);
\fill[sea] (11.758,0) rectangle (11.918,0.3125);
\fill[violetink] (11.925,0) rectangle (12.085,0.3125);
\fill[glowblue] (12.24,0) rectangle (12.4,0.3125);
\fill[glowgold] (12.407,0) rectangle (12.567,0.3125);
\fill[sea] (12.574,0) rectangle (12.734,0.3125);
\fill[violetink] (12.741,0) rectangle (12.901,0.3125);
\draw[black!55] (0,0) to (13,0);
\fill[glowblue] (0,-2.08) rectangle (0.16,-1.9028);
\fill[glowgold] (0.167,-2.08) rectangle (0.327,-1.7675);
\fill[sea] (0.334,-2.08) rectangle (0.494,-1.5025);
\fill[violetink] (0.501,-2.08) rectangle (0.661,-1.6475);
\node[] at (0.324,-2.42) {$0$};
\fill[glowblue] (0.816,-2.08) rectangle (0.976,-1.9028);
\fill[glowgold] (0.983,-2.08) rectangle (1.143,-1.7675);
\fill[sea] (1.15,-2.08) rectangle (1.31,-2.0019);
\fill[violetink] (1.317,-2.08) rectangle (1.477,-1.4606);
\node[] at (1.14,-2.42) {$1$};
\fill[glowblue] (1.632,-2.08) rectangle (1.792,-1.9866);
\fill[glowgold] (1.799,-2.08) rectangle (1.959,-1.7675);
\fill[sea] (1.966,-2.08) rectangle (2.126,-1.6169);
\fill[violetink] (2.133,-2.08) rectangle (2.293,-1.1062);
\node[] at (1.956,-2.42) {$2$};
\fill[glowblue] (2.448,-2.08) rectangle (2.608,-1.9866);
\fill[glowgold] (2.615,-2.08) rectangle (2.775,-1.7675);
\fill[sea] (2.782,-2.08) rectangle (2.942,-1.575);
\fill[violetink] (2.949,-2.08) rectangle (3.109,-1.3044);
\node[] at (2.772,-2.42) {$3$};
\fill[glowblue] (3.264,-2.08) rectangle (3.424,-1.9028);
\fill[glowgold] (3.431,-2.08) rectangle (3.591,-1.7675);
\fill[sea] (3.598,-2.08) rectangle (3.758,-1.5025);
\fill[violetink] (3.765,-2.08) rectangle (3.925,-0.8356);
\node[] at (3.588,-2.42) {$4$};
\fill[glowblue] (4.08,-2.08) rectangle (4.24,-1.9028);
\fill[glowgold] (4.247,-2.08) rectangle (4.407,-1.7675);
\fill[sea] (4.414,-2.08) rectangle (4.574,-2.0019);
\fill[violetink] (4.581,-2.08) rectangle (4.741,-1.575);
\node[] at (4.404,-2.42) {$5$};
\fill[glowblue] (4.896,-2.08) rectangle (5.056,-1.9866);
\fill[glowgold] (5.063,-2.08) rectangle (5.223,-1.7675);
\fill[sea] (5.23,-2.08) rectangle (5.39,-1.6169);
\fill[violetink] (5.397,-2.08) rectangle (5.557,-1.3769);
\node[] at (5.22,-2.42) {$6$};
\fill[glowblue] (5.712,-2.08) rectangle (5.872,-1.9866);
\fill[glowgold] (5.879,-2.08) rectangle (6.039,-1.7675);
\fill[sea] (6.046,-2.08) rectangle (6.206,-1.575);
\fill[violetink] (6.213,-2.08) rectangle (6.373,-0.565);
\node[] at (6.036,-2.42) {$7$};
\fill[glowblue] (6.528,-2.08) rectangle (6.688,-1.9028);
\fill[glowgold] (6.695,-2.08) rectangle (6.855,-1.7675);
\fill[sea] (6.862,-2.08) rectangle (7.022,-1.5025);
\fill[violetink] (7.029,-2.08) rectangle (7.189,-1.6475);
\node[] at (6.852,-2.42) {$8$};
\fill[glowblue] (7.344,-2.08) rectangle (7.504,-1.9028);
\fill[glowgold] (7.511,-2.08) rectangle (7.671,-1.7675);
\fill[sea] (7.678,-2.08) rectangle (7.838,-2.0019);
\fill[violetink] (7.845,-2.08) rectangle (8.005,-1.4606);
\node[] at (7.668,-2.42) {$9$};
\fill[glowblue] (8.16,-2.08) rectangle (8.32,-1.9866);
\fill[glowgold] (8.327,-2.08) rectangle (8.487,-1.7675);
\fill[sea] (8.494,-2.08) rectangle (8.654,-1.6169);
\fill[violetink] (8.661,-2.08) rectangle (8.821,-1.1062);
\node[] at (8.484,-2.42) {$10$};
\fill[glowblue] (8.976,-2.08) rectangle (9.136,-1.9866);
\fill[glowgold] (9.143,-2.08) rectangle (9.303,-1.7675);
\fill[sea] (9.31,-2.08) rectangle (9.47,-1.575);
\fill[violetink] (9.477,-2.08) rectangle (9.637,-1.3044);
\node[] at (9.3,-2.42) {$11$};
\fill[glowblue] (9.792,-2.08) rectangle (9.952,-1.9028);
\fill[glowgold] (9.959,-2.08) rectangle (10.119,-1.7675);
\fill[sea] (10.126,-2.08) rectangle (10.286,-1.5025);
\fill[violetink] (10.293,-2.08) rectangle (10.453,-0.8356);
\node[] at (10.116,-2.42) {$12$};
\fill[glowblue] (10.608,-2.08) rectangle (10.768,-1.9028);
\fill[glowgold] (10.775,-2.08) rectangle (10.935,-1.7675);
\fill[sea] (10.942,-2.08) rectangle (11.102,-2.0019);
\fill[violetink] (11.109,-2.08) rectangle (11.269,-1.575);
\node[] at (10.932,-2.42) {$13$};
\fill[glowblue] (11.424,-2.08) rectangle (11.584,-1.9866);
\fill[glowgold] (11.591,-2.08) rectangle (11.751,-1.7675);
\fill[sea] (11.758,-2.08) rectangle (11.918,-1.6169);
\fill[violetink] (11.925,-2.08) rectangle (12.085,-1.3769);
\node[] at (11.748,-2.42) {$14$};
\fill[glowblue] (12.24,-2.08) rectangle (12.4,-1.9866);
\fill[glowgold] (12.407,-2.08) rectangle (12.567,-1.7675);
\fill[sea] (12.574,-2.08) rectangle (12.734,-1.575);
\fill[violetink] (12.741,-2.08) rectangle (12.901,-0.565);
\node[] at (12.564,-2.42) {$15$};
\draw[black!55] (0,-2.08) to (13,-2.08);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 32.}} Absolute coefficients at the $16$ detectors with the $2$ backups of level $12$, on the same scale. The $4$ values at every detector agree for the first mask and are distinct for the second.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

With the same $4$ signed unit-gain readings, the smallest cyclic phase alphabet allowing $2$ backups consists of the $8$th roots of unity \cite{HM2}. If we allow the $4$ moments to be recovered jointly, the minimum cyclic level for $6$ settings drops to $3$ by \cite{HM2}. For clarity, the $6$ masks of that design have the following exponents, read from left to right in site order and taken modulo $3$,
$$\begin{array}{ccc}
\mathrm{0001000100021222}&\mathrm{0011002201220122}&\mathrm{0101021201022121}\\
\mathrm{0000011100110211}&\mathrm{0011001101021202}&\mathrm{0001000201111222}
\end{array}$$
where an exponent $a$ stands for $e^{2\pi i a/3}$. After subtracting $3/16$, any $4$ readings from distinct settings determine $\theta$, whatever their known detector labels. The program \texttt{sixmasks.py} checks that the worst inverse norm of this design belongs to $[19884,19885)$. Thus exact recovery with a small phase alphabet can entail severe amplification of measurement errors.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|}\hline
\textcolor{glowblue}{Settings for $2$ losses} & \textcolor{glowblue}{Phase order} & \textcolor{glowblue}{Worst inverse norm}\\
\hline
Optimal first backup & $12$ & $[26.431251,26.431252)$\\
\hline
Joint ternary design & $3$ & $[19884,19885)$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 12.}} Both designs use $6$ settings. The worst inverse norm is about $26.4313$ for the first design and more than $750$ times as large for the second.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

These bounds concern the moment measurements. Estimating $J$ from $\theta$ requires a separate inverse susceptibility bound. Known temperature, a calibrated trace and the assumed spatial symmetry are all physical inputs. The finite masks are tested in \texttt{check\_XII.py} with the data in \texttt{profiles.log} and \texttt{mask\_gpu.jsonl}.

\section{Oriented exchange and components}\label{vector}

We return to the subgroup chains and fixed quotient basis of Section~\ref{frame}. With the local Hamiltonian and inverse temperature $\beta>0$ known, we now allow $r\ge2$ spin components. At each site take traceless self-adjoint $S^1,\ldots,S^r$ satisfying
$$\frac12(S^i S^j+S^j S^i)=\delta_{ij}I$$
The 3 Pauli matrices qualify. This is a special local algebra. In particular, generic higher-spin generators do not satisfy these equations. Use real coefficients $J^{ij}\in\mathcal{A}$ with zero diagonal and $J^{ji}=(J^{ij})^t$. The exchange term of the scalar Hamiltonian of Section~\ref{frame} becomes
$$-\frac12\sum_{x,c,i,j} J_{xc}^{ij} S_x^i S_c^j$$
For a common site quotient basis as above, let
$$C_{xc}^{ij}=\frac12\langle S_x^iS_c^j+S_c^jS_x^i\rangle, \qquad (Y_\lambda)_{ij}=q_\lambda^* C^{ij} q_\lambda$$
A component setting $v\in\mathbb{C}^r$ of norm one gives $v^*Y_\lambda v$ for every $\lambda$. Complex polarization permits sensitivity to an antisymmetric component. Aristov and Maleyev \cite{AM} discuss polarized scattering for chiral magnetic correlations. Our assumed measurements are equal-time quadratic forms and have no built-in scattering model. For erasures an orbit consists of a self-conjugate sector or $2$ conjugate character sectors.

For instance, take $v=(1,e^{\mathrm i\theta},0)/\sqrt2$. If the $12$ entry of the observed block is $x+\mathrm i y$, the part left after subtracting the mean of the first $2$ diagonal entries is
$$x\cos\theta-y\sin\theta$$
The opposite wave vector gives $x\cos\theta+y\sin\theta$. Thus, even if the sector labels are given only by the columns of the measuring basis, the conjugate column plays the role of the reversed wave vector. Averaging the readings too soon would lose $y$.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (9,0);
\node[anchor=east] at (-0.025,0) {$-0.6$};
\draw[black!17] (0,0.6) to (9,0.6);
\node[anchor=east] at (-0.025,0.6) {$-0.3$};
\draw[black!17] (0,1.2) to (9,1.2);
\node[anchor=east] at (-0.025,1.2) {$0$};
\draw[black!17] (0,1.8) to (9,1.8);
\node[anchor=east] at (-0.025,1.8) {$0.3$};
\draw[black!17] (0,2.4) to (9,2.4);
\node[anchor=east] at (-0.025,2.4) {$0.6$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.25,0) to (2.25,-0.065);
\node[anchor=north] at (2.25,-0.07) {$0.5$};
\draw[black!55] (4.5,0) to (4.5,-0.065);
\node[anchor=north] at (4.5,-0.07) {$1$};
\draw[black!55] (6.75,0) to (6.75,-0.065);
\node[anchor=north] at (6.75,-0.07) {$1.5$};
\draw[black!55] (9,0) to (9,-0.065);
\node[anchor=north] at (9,-0.07) {$2$};
\draw[black!55] (0,0) to (9,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (9.02,0) {$\theta/\pi$};
\draw[black!55] (0,1.2) to (9,1.2);
\draw[glowblue,line width=1.1pt] plot coordinates {(0,1.7) (0.09,1.6362) (0.18,1.5707) (0.27,1.5038) (0.36,1.4356) (0.45,1.3665) (0.54,1.2968) (0.63,1.2266) (0.72,1.1564) (0.81,1.0863) (0.9,1.0167) (0.99,0.9478) (1.08,0.8799) (1.17,0.8133) (1.26,0.7482) (1.35,0.6849) (1.44,0.6236) (1.53,0.5646) (1.62,0.5081) (1.71,0.4543) (1.8,0.4035) (1.89,0.3558) (1.98,0.3114) (2.07,0.2706) (2.16,0.2334) (2.25,0.2) (2.34,0.1706) (2.43,0.1452) (2.52,0.124) (2.61,0.1071) (2.7,0.0944) (2.79,0.0862) (2.88,0.0823) (2.97,0.0828) (3.06,0.0878) (3.15,0.0971) (3.24,0.1108) (3.33,0.1288) (3.42,0.151) (3.51,0.1773) (3.6,0.2077) (3.69,0.242) (3.78,0.2801) (3.87,0.3218) (3.96,0.367) (4.05,0.4155) (4.14,0.467) (4.23,0.5215) (4.32,0.5786) (4.41,0.6382) (4.5,0.7) (4.59,0.7638) (4.68,0.8293) (4.77,0.8962) (4.86,0.9644) (4.95,1.0335) (5.04,1.1032) (5.13,1.1734) (5.22,1.2436) (5.31,1.3137) (5.4,1.3833) (5.49,1.4522) (5.58,1.5201) (5.67,1.5867) (5.76,1.6518) (5.85,1.7151) (5.94,1.7764) (6.03,1.8354) (6.12,1.8919) (6.21,1.9457) (6.3,1.9965) (6.39,2.0442) (6.48,2.0886) (6.57,2.1294) (6.66,2.1666) (6.75,2.2) (6.84,2.2294) (6.93,2.2548) (7.02,2.276) (7.11,2.2929) (7.2,2.3056) (7.29,2.3138) (7.38,2.3177) (7.47,2.3172) (7.56,2.3122) (7.65,2.3029) (7.74,2.2892) (7.83,2.2712) (7.92,2.249) (8.01,2.2227) (8.1,2.1923) (8.19,2.158) (8.28,2.1199) (8.37,2.0782) (8.46,2.033) (8.55,1.9845) (8.64,1.933) (8.73,1.8785) (8.82,1.8214) (8.91,1.7618) (9,1.7)};
\draw[glowblue,line width=1.1pt] (9.65,1.59) to (10.32,1.59);
\node[anchor=west] at (10.45,1.59) {$q$};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,1.7) (0.09,1.7618) (0.18,1.8214) (0.27,1.8785) (0.36,1.933) (0.45,1.9845) (0.54,2.033) (0.63,2.0782) (0.72,2.1199) (0.81,2.158) (0.9,2.1923) (0.99,2.2227) (1.08,2.249) (1.17,2.2712) (1.26,2.2892) (1.35,2.3029) (1.44,2.3122) (1.53,2.3172) (1.62,2.3177) (1.71,2.3138) (1.8,2.3056) (1.89,2.2929) (1.98,2.276) (2.07,2.2548) (2.16,2.2294) (2.25,2.2) (2.34,2.1666) (2.43,2.1294) (2.52,2.0886) (2.61,2.0442) (2.7,1.9965) (2.79,1.9457) (2.88,1.8919) (2.97,1.8354) (3.06,1.7764) (3.15,1.7151) (3.24,1.6518) (3.33,1.5867) (3.42,1.5201) (3.51,1.4522) (3.6,1.3833) (3.69,1.3137) (3.78,1.2436) (3.87,1.1734) (3.96,1.1032) (4.05,1.0335) (4.14,0.9644) (4.23,0.8962) (4.32,0.8293) (4.41,0.7638) (4.5,0.7) (4.59,0.6382) (4.68,0.5786) (4.77,0.5215) (4.86,0.467) (4.95,0.4155) (5.04,0.367) (5.13,0.3218) (5.22,0.2801) (5.31,0.242) (5.4,0.2077) (5.49,0.1773) (5.58,0.151) (5.67,0.1288) (5.76,0.1108) (5.85,0.0971) (5.94,0.0878) (6.03,0.0828) (6.12,0.0823) (6.21,0.0862) (6.3,0.0944) (6.39,0.1071) (6.48,0.124) (6.57,0.1452) (6.66,0.1706) (6.75,0.2) (6.84,0.2334) (6.93,0.2706) (7.02,0.3114) (7.11,0.3558) (7.2,0.4035) (7.29,0.4543) (7.38,0.5081) (7.47,0.5646) (7.56,0.6236) (7.65,0.6849) (7.74,0.7482) (7.83,0.8133) (7.92,0.8799) (8.01,0.9478) (8.1,1.0167) (8.19,1.0863) (8.28,1.1564) (8.37,1.2266) (8.46,1.2968) (8.55,1.3665) (8.64,1.4356) (8.73,1.5038) (8.82,1.5707) (8.91,1.6362) (9,1.7)};
\draw[glowgold,line width=1.1pt] (9.65,1.05) to (10.32,1.05);
\node[anchor=west] at (10.45,1.05) {$\bar q$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 33.}} The interference term for $x=1/4$ and $y=1/2$. At zero phase both readings give $x$. After a quarter turn they give $-y$ and $y$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Minimal component settings]\label{d}
For this oriented exchange model with $r\ge2$ anticommuting spin components, the minimum number of common component settings in a single site quotient basis is $r(r+1)/2$. One choice consists of the coordinate vectors and $(e_i+e^{\mathrm i\pi/4}e_j)/\sqrt2$ for $i<j$. For this choice and erasures common to every setting, an orbit is incomplete if any one of its character sectors has no surviving output. Recovery holds exactly when at most one orbit is incomplete and no nonreal pair has lost both sectors.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
The same classical permutations give $C^{ij}\in\mathcal{A}$ for each $i,j$. Keep the sectors before merging conjugates in Section~\ref{frame}, now indexed by $a$ with multiplicity $n_a$. Each sector carries one self-adjoint block $Y_a$, and $Y_{\bar a}=\overline{Y_a}$, since $C$ is real symmetric as a matrix on sites and components together. The constant sector is self-conjugate. The on-site constraint gives
$$\sum_a n_a Y_a=N I_r$$
Conversely every such list of blocks is the transform of a real symmetric matrix on sites and components with entries in the color spaces and with these on-site blocks. This follows from the complex scalar dimension argument of Section~\ref{frame}, applied entrywise, and the fact that conjugation permutes the character sectors by inversion. The exchange space transforms in the same way with zero on the right.

The thermal image is relatively open in this affine space of lists. Indeed the Hessian calculation of Section~\ref{frame} applies with $B_A=\frac12\sum A_{xc}^{ij}S_x^i S_c^j$. On a fixed unordered pair the normalized trace products now use $d_0^{-1}Tr\, S^iS^j=\delta_{ij}$, giving
$$d_0^{-N}Tr\, B_A^2=\frac{\|A\|_F^2}{2}$$
The same strict monotonicity gives global injectivity and the inverse function theorem gives the asserted openness.

Write $Y_a=R_a+\mathrm i A_a$ with $R_a$ real symmetric and $A_a$ real skew. In a nonreal orbit the partner matrix reverses the sign of $A_a$. In a self-conjugate sector $A_a=0$.

For a common list of component settings write
$$P R=(v^*Rv)_v,\qquad Q A=(\mathrm i v^*A v)_v$$
The real map $P$ has to be injective. Otherwise variations in its kernel on $2$ different orbits, inversely weighted to cancel in the trace constraint, are invisible. There are always at least $2$ orbits since $N>1$. This proves the lower bound.

For the displayed settings $P$ is invertible by recovery of the diagonal followed by the off-diagonal entries. Also $Q$ is injective since each skew entry is read with a nonzero factor. Taking sums and differences between partners recovers both matrices. The proof explains why purely real settings cannot see the skew component when a nonreal orbit exists.

Suppose entire output sectors are erased in every setting. Losing both partners allows an arbitrary skew variation, conjugated on the other side, preserving the trace constraint. If all pairs retain at least one side, a fully observed orbit is recovered directly. With at most one incomplete orbit, the trace constraint supplies its real part and the remaining side, when needed, supplies the skew part.

Conversely, at an incomplete nonreal orbit with one surviving side, admissible invisible real variations span the nonzero subspace $P^{-1}\operatorname{ran} Q$. Indeed $P\Delta R=\pm Q\Delta A$ is exactly the remaining equation. At a lost self-conjugate orbit any real variation is invisible. $2$ incomplete orbits therefore allow opposite weighted variations in the same nonzero subspace, preserving the trace equation. Relative openness makes all sufficiently small such variations genuine thermal ambiguities. This completes the proof.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[sea] (0,1.15) rectangle (1.1097,2.2597);
\fill[glowblue] (1.15,1.15) rectangle (2.2597,2.2597);
\fill[glowgold] (0,0) rectangle (1.1097,1.1097);
\fill[sea] (1.15,0) rectangle (2.2597,1.1097);
\node[] at (1.15,-0.4) {$3+1=4$};
\fill[sea] (4,1.5333) rectangle (4.7398,2.2732);
\fill[glowblue] (4.7667,1.5333) rectangle (5.5065,2.2732);
\fill[glowblue] (5.5333,1.5333) rectangle (6.2732,2.2732);
\fill[glowgold] (4,0.7667) rectangle (4.7398,1.5065);
\fill[sea] (4.7667,0.7667) rectangle (5.5065,1.5065);
\fill[glowblue] (5.5333,0.7667) rectangle (6.2732,1.5065);
\fill[glowgold] (4,0) rectangle (4.7398,0.7398);
\fill[glowgold] (4.7667,0) rectangle (5.5065,0.7398);
\fill[sea] (5.5333,0) rectangle (6.2732,0.7398);
\node[] at (5.15,-0.4) {$6+3=9$};
\fill[sea] (8,1.725) rectangle (8.5549,2.2799);
\fill[glowblue] (8.575,1.725) rectangle (9.1299,2.2799);
\fill[glowblue] (9.15,1.725) rectangle (9.7049,2.2799);
\fill[glowblue] (9.725,1.725) rectangle (10.2799,2.2799);
\fill[glowgold] (8,1.15) rectangle (8.5549,1.7049);
\fill[sea] (8.575,1.15) rectangle (9.1299,1.7049);
\fill[glowblue] (9.15,1.15) rectangle (9.7049,1.7049);
\fill[glowblue] (9.725,1.15) rectangle (10.2799,1.7049);
\fill[glowgold] (8,0.575) rectangle (8.5549,1.1299);
\fill[glowgold] (8.575,0.575) rectangle (9.1299,1.1299);
\fill[sea] (9.15,0.575) rectangle (9.7049,1.1299);
\fill[glowblue] (9.725,0.575) rectangle (10.2799,1.1299);
\fill[glowgold] (8,0) rectangle (8.5549,0.5549);
\fill[glowgold] (8.575,0) rectangle (9.1299,0.5549);
\fill[glowgold] (9.15,0) rectangle (9.7049,0.5549);
\fill[sea] (9.725,0) rectangle (10.2799,0.5549);
\node[] at (9.15,-0.4) {$10+6=16$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 34.}} Independent entries in a Hermitian block. Green and blue count diagonal and real pair entries, gold counts imaginary pair entries. One complex setting on each pair tests both parts in conjugate sectors.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The coordinate and pair list has the advantage that one recovers the entries by subtraction. For $r=3$ its least eigenvalues for $P^tP$ and $Q^tQ$ in Frobenius coordinates are about $0.117218$ and $0.25$, respectively, as checked by \texttt{lists.py}. It can even lose a traceless symmetric direction after deletion of one row. Deleting the test on $e_1,e_2$ leaves the symmetric matrix $E_{12}+E_{21}$ invisible.

\section{Exchange and quadrupole recovery}\label{joint5}

The diagonal of the correlation matrix is no longer known. It is useful to retain all its independent components. Keep the site exchange and the symmetrized data of Section~\ref{vector}, replacing the Clifford relation by $\tau(S^i S^j)=\delta_{ij}$. For linearly independent traceless self-adjoint operators one may always use a real change of coordinates to achieve this normalization. Transforming a polarization changes its norm by a known factor.

We address the additional freedom of a local second moment. For spin $1$, for example, the 3 dipolar and 5 quadrupolar observables are used in generalized spin dynamics by Dahlbom and collaborators \cite{Dahlbom}. Our question concerns recovery in the presence of the 5 unknown uniform quadrupole coefficients. The site transform remains the same. The allowed component settings measure symmetrized correlations, as specified in Section~\ref{vector}.

In a single spin-one ion with energy $D_0 J_3^2$ the states with $J_3=1,0,-1$ have weights $q,1,q$ with $q=e^{-D_0/T}$. The dipole vanishes for every $D_0$ while
$$\langle J_3^2\rangle=\frac{2q}{1+2q}$$
can range from near zero to near one. With unknown anisotropy the total intensity is itself an observation. It is the same sum over modes that was used to fill in a missing intensity for an Ising spin.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.5,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,1.2) to (8.5,1.2);
\node[anchor=east] at (-0.025,1.2) {$0.5$};
\draw[black!17] (0,2.4) to (8.5,2.4);
\node[anchor=east] at (-0.025,2.4) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$-4$};
\draw[black!55] (2.125,0) to (2.125,-0.065);
\node[anchor=north] at (2.125,-0.07) {$-2$};
\draw[black!55] (4.25,0) to (4.25,-0.065);
\node[anchor=north] at (4.25,-0.07) {$0$};
\draw[black!55] (6.375,0) to (6.375,-0.065);
\node[anchor=north] at (6.375,-0.07) {$2$};
\draw[black!55] (8.5,0) to (8.5,-0.065);
\node[anchor=north] at (8.5,-0.07) {$4$};
\draw[black!55] (0,0) to (8.5,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (8.52,0) {$D_0/T$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.3782) (0.085,2.3764) (0.17,2.3745) (0.255,2.3724) (0.34,2.3701) (0.425,2.3677) (0.51,2.365) (0.595,2.3621) (0.68,2.359) (0.765,2.3557) (0.85,2.3521) (0.935,2.3482) (1.02,2.3439) (1.105,2.3394) (1.19,2.3345) (1.275,2.3292) (1.36,2.3235) (1.445,2.3173) (1.53,2.3107) (1.615,2.3035) (1.7,2.2959) (1.785,2.2876) (1.87,2.2787) (1.955,2.2692) (2.04,2.2589) (2.125,2.2479) (2.21,2.2361) (2.295,2.2234) (2.38,2.2099) (2.465,2.1954) (2.55,2.1799) (2.635,2.1634) (2.72,2.1458) (2.805,2.127) (2.89,2.1071) (2.975,2.0859) (3.06,2.0634) (3.145,2.0396) (3.23,2.0144) (3.315,1.9878) (3.4,1.9597) (3.485,1.9302) (3.57,1.8993) (3.655,1.8668) (3.74,1.8329) (3.825,1.7975) (3.91,1.7607) (3.995,1.7225) (4.08,1.6829) (4.165,1.6421) (4.25,1.6) (4.335,1.5568) (4.42,1.5125) (4.505,1.4673) (4.59,1.4213) (4.675,1.3746) (4.76,1.3274) (4.845,1.2798) (4.93,1.2319) (5.015,1.1839) (5.1,1.1359) (5.185,1.0882) (5.27,1.0408) (5.355,0.9939) (5.44,0.9477) (5.525,0.9022) (5.61,0.8577) (5.695,0.8141) (5.78,0.7716) (5.865,0.7303) (5.95,0.6903) (6.035,0.6517) (6.12,0.6144) (6.205,0.5786) (6.29,0.5442) (6.375,0.5112) (6.46,0.4798) (6.545,0.4498) (6.63,0.4213) (6.715,0.3942) (6.8,0.3686) (6.885,0.3443) (6.97,0.3214) (7.055,0.2998) (7.14,0.2794) (7.225,0.2602) (7.31,0.2422) (7.395,0.2254) (7.48,0.2096) (7.565,0.1948) (7.65,0.1809) (7.735,0.168) (7.82,0.1559) (7.905,0.1446) (7.99,0.1341) (8.075,0.1244) (8.16,0.1153) (8.245,0.1068) (8.33,0.0989) (8.415,0.0916) (8.5,0.0848)};
\draw[glowblue,line width=1.1pt] (9.15,1.59) to (9.82,1.59);
\node[anchor=west] at (9.95,1.59) {$\langle J_3^2\rangle$};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,1.2109) (0.085,1.2118) (0.17,1.2128) (0.255,1.2138) (0.34,1.2149) (0.425,1.2162) (0.51,1.2175) (0.595,1.2189) (0.68,1.2205) (0.765,1.2222) (0.85,1.224) (0.935,1.2259) (1.02,1.228) (1.105,1.2303) (1.19,1.2328) (1.275,1.2354) (1.36,1.2383) (1.445,1.2413) (1.53,1.2447) (1.615,1.2482) (1.7,1.2521) (1.785,1.2562) (1.87,1.2606) (1.955,1.2654) (2.04,1.2706) (2.125,1.2761) (2.21,1.282) (2.295,1.2883) (2.38,1.2951) (2.465,1.3023) (2.55,1.31) (2.635,1.3183) (2.72,1.3271) (2.805,1.3365) (2.89,1.3465) (2.975,1.3571) (3.06,1.3683) (3.145,1.3802) (3.23,1.3928) (3.315,1.4061) (3.4,1.4201) (3.485,1.4349) (3.57,1.4504) (3.655,1.4666) (3.74,1.4835) (3.825,1.5012) (3.91,1.5196) (3.995,1.5387) (4.08,1.5585) (4.165,1.579) (4.25,1.6) (4.335,1.6216) (4.42,1.6437) (4.505,1.6663) (4.59,1.6893) (4.675,1.7127) (4.76,1.7363) (4.845,1.7601) (4.93,1.7841) (5.015,1.8081) (5.1,1.832) (5.185,1.8559) (5.27,1.8796) (5.355,1.903) (5.44,1.9261) (5.525,1.9489) (5.61,1.9712) (5.695,1.993) (5.78,2.0142) (5.865,2.0348) (5.95,2.0548) (6.035,2.0742) (6.12,2.0928) (6.205,2.1107) (6.29,2.1279) (6.375,2.1444) (6.46,2.1601) (6.545,2.1751) (6.63,2.1894) (6.715,2.2029) (6.8,2.2157) (6.885,2.2278) (6.97,2.2393) (7.055,2.2501) (7.14,2.2603) (7.225,2.2699) (7.31,2.2789) (7.395,2.2873) (7.48,2.2952) (7.565,2.3026) (7.65,2.3095) (7.735,2.316) (7.82,2.3221) (7.905,2.3277) (7.99,2.3329) (8.075,2.3378) (8.16,2.3424) (8.245,2.3466) (8.33,2.3505) (8.415,2.3542) (8.5,2.3576)};
\draw[glowgold,line width=1.1pt] (9.15,1.05) to (9.82,1.05);
\node[anchor=west] at (9.95,1.05) {$\langle J_1^2\rangle$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 35.}} An isolated spin one. The two transverse readings coincide and the sum over all $3$ axes is always $2$ in the $J_i$ normalization.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Use $r\ge2$ traceless self-adjoint components $S^i$ orthonormal for normalized trace $\tau$. Denote real symmetric and skew matrices by $\mathcal{S}_r$ and $\mathcal K_r$, and set
$$p=\dim\mathcal{S}_r=\frac{r(r+1)}2,\qquad a=\dim\mathcal K_r=\frac{r(r-1)}2$$
On the symmetric space define
$$B(M)=\frac12\sum_{ij}M_{ij}\{S^i,S^j\}-(Tr\, M)I$$
Here $M\in\mathcal S_r$ and $\{A,B\}=AB+BA$. Write $\mathcal U=(\ker B)^\perp$ for the orthogonal complement in Frobenius norm and set $u=\dim\mathcal U$. Use the oriented real pair coefficients of Section~\ref{vector}, with unknown local term $-B(M)$, $M\in\mathcal U$, identical on all sites, in addition to a known uniform local Hamiltonian.

Count spectral sectors before merging inverse characters. An orbit is one self-conjugate sector or a pair of conjugate sectors. Count a $2$-sector orbit as one-sided if exactly one partner is completely missing.

The real on-site block $D=(\frac12\langle\{S^i,S^j\}\rangle)_{ij}$ is common to all sites by permutation symmetry. Since $Tr(M'(D-I))=\langle B(M')\rangle$ for every $M'\in\mathcal{S}_r$, we have $D-I\in \mathcal U$. For each conjugacy orbit $o$ write $Y_o=R_o+\mathrm i A_o$ for the self-adjoint block of a chosen representative, with $A_o=0$ for a singleton. Write $w_o$ for the sum of sector multiplicities in that orbit.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue!23] (0,1.36) rectangle (0.6562,2.0162);
\node[] at (0.34,1.7) {$1$};
\fill[black!6] (0.68,1.36) rectangle (1.3362,2.0162);
\node[] at (1.02,1.7) {};
\fill[black!6] (1.36,1.36) rectangle (2.0162,2.0162);
\node[] at (1.7,1.7) {};
\fill[black!6] (0,0.68) rectangle (0.6562,1.3362);
\node[] at (0.34,1.02) {};
\fill[glowgold!35] (0.68,0.68) rectangle (1.3362,1.3362);
\node[] at (1.02,1.02) {$-1$};
\fill[black!6] (1.36,0.68) rectangle (2.0162,1.3362);
\node[] at (1.7,1.02) {};
\fill[black!6] (0,0) rectangle (0.6562,0.6562);
\node[] at (0.34,0.34) {};
\fill[black!6] (0.68,0) rectangle (1.3362,0.6562);
\node[] at (1.02,0.34) {};
\fill[black!6] (1.36,0) rectangle (2.0162,0.6562);
\node[] at (1.7,0.34) {};
\fill[glowblue!23] (2.7,1.36) rectangle (3.3562,2.0162);
\node[] at (3.04,1.7) {$1$};
\fill[black!6] (3.38,1.36) rectangle (4.0362,2.0162);
\node[] at (3.72,1.7) {};
\fill[black!6] (4.06,1.36) rectangle (4.7162,2.0162);
\node[] at (4.4,1.7) {};
\fill[black!6] (2.7,0.68) rectangle (3.3562,1.3362);
\node[] at (3.04,1.02) {};
\fill[glowblue!23] (3.38,0.68) rectangle (4.0362,1.3362);
\node[] at (3.72,1.02) {$1$};
\fill[black!6] (4.06,0.68) rectangle (4.7162,1.3362);
\node[] at (4.4,1.02) {};
\fill[black!6] (2.7,0) rectangle (3.3562,0.6562);
\node[] at (3.04,0.34) {};
\fill[black!6] (3.38,0) rectangle (4.0362,0.6562);
\node[] at (3.72,0.34) {};
\fill[glowgold!35] (4.06,0) rectangle (4.7162,0.6562);
\node[] at (4.4,0.34) {$-2$};
\fill[black!6] (5.4,1.36) rectangle (6.0562,2.0162);
\node[] at (5.74,1.7) {};
\fill[glowblue!23] (6.08,1.36) rectangle (6.7362,2.0162);
\node[] at (6.42,1.7) {$1$};
\fill[black!6] (6.76,1.36) rectangle (7.4162,2.0162);
\node[] at (7.1,1.7) {};
\fill[glowblue!23] (5.4,0.68) rectangle (6.0562,1.3362);
\node[] at (5.74,1.02) {$1$};
\fill[black!6] (6.08,0.68) rectangle (6.7362,1.3362);
\node[] at (6.42,1.02) {};
\fill[black!6] (6.76,0.68) rectangle (7.4162,1.3362);
\node[] at (7.1,1.02) {};
\fill[black!6] (5.4,0) rectangle (6.0562,0.6562);
\node[] at (5.74,0.34) {};
\fill[black!6] (6.08,0) rectangle (6.7362,0.6562);
\node[] at (6.42,0.34) {};
\fill[black!6] (6.76,0) rectangle (7.4162,0.6562);
\node[] at (7.1,0.34) {};
\fill[black!6] (8.1,1.36) rectangle (8.7562,2.0162);
\node[] at (8.44,1.7) {};
\fill[black!6] (8.78,1.36) rectangle (9.4362,2.0162);
\node[] at (9.12,1.7) {};
\fill[glowblue!23] (9.46,1.36) rectangle (10.1162,2.0162);
\node[] at (9.8,1.7) {$1$};
\fill[black!6] (8.1,0.68) rectangle (8.7562,1.3362);
\node[] at (8.44,1.02) {};
\fill[black!6] (8.78,0.68) rectangle (9.4362,1.3362);
\node[] at (9.12,1.02) {};
\fill[black!6] (9.46,0.68) rectangle (10.1162,1.3362);
\node[] at (9.8,1.02) {};
\fill[glowblue!23] (8.1,0) rectangle (8.7562,0.6562);
\node[] at (8.44,0.34) {$1$};
\fill[black!6] (8.78,0) rectangle (9.4362,0.6562);
\node[] at (9.12,0.34) {};
\fill[black!6] (9.46,0) rectangle (10.1162,0.6562);
\node[] at (9.8,0.34) {};
\fill[black!6] (10.8,1.36) rectangle (11.4562,2.0162);
\node[] at (11.14,1.7) {};
\fill[black!6] (11.48,1.36) rectangle (12.1362,2.0162);
\node[] at (11.82,1.7) {};
\fill[black!6] (12.16,1.36) rectangle (12.8162,2.0162);
\node[] at (12.5,1.7) {};
\fill[black!6] (10.8,0.68) rectangle (11.4562,1.3362);
\node[] at (11.14,1.02) {};
\fill[black!6] (11.48,0.68) rectangle (12.1362,1.3362);
\node[] at (11.82,1.02) {};
\fill[glowblue!23] (12.16,0.68) rectangle (12.8162,1.3362);
\node[] at (12.5,1.02) {$1$};
\fill[black!6] (10.8,0) rectangle (11.4562,0.6562);
\node[] at (11.14,0.34) {};
\fill[glowblue!23] (11.48,0) rectangle (12.1362,0.6562);
\node[] at (11.82,0.34) {$1$};
\fill[black!6] (12.16,0) rectangle (12.8162,0.6562);
\node[] at (12.5,0.34) {};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 36.}} The $5$ traceless symmetric directions for spin one. Two redistribute the diagonal intensity and $3$ measure correlations between different axes.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{affine}
The map from the joint coefficients to the moment blocks is injective and its image is relatively open in the affine space with variation constraint
$$\sum_o w_o \Delta R_o\in \mathcal U$$
and with the stated conjugation rules.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Indeed summing all the spectral blocks with multiplicity gives $ND$, since inverse partners have the same multiplicity. Conversely the entrywise inverse character transform maps any list obeying the weighted sum constraint and the conjugation rules to a real symmetric variation with on-site block in $\mathcal U$ and arbitrary allowed off-site blocks.

This description must also hold locally for variations produced by actual thermal parameters. To see this, let $A$ be a pair direction in the oriented space, let $M'\in \mathcal U$ be a local direction and write
$$V_A=\frac12\sum_{x,c,i,j} A_{xc}^{ij}S_x^i S_c^j,\qquad V_{M'}=\sum_x B(M')_x$$
For normalized trace $\tau_N$ on the entire tensor product,
$$\tau_N((V_A+V_{M'})^2)=\frac12\|A\|_F^2+N\tau(B(M')^2)$$
The cross terms vanish by tracelessness on at least one site, and the same ordered-pair calculation as in Section~\ref{vector} gives the first term. The expression is positive for every nonzero parameter direction. The derivative of the pressure in this direction equals
$$\frac12\langle A,C_{\rm off}\rangle_F+N\langle M',D-I\rangle_F$$
where $C_{\rm off}$ deletes the on-site blocks. Thus the Hessian argument of Section~\ref{frame} gives a positive definite derivative for the gradient in independent coefficient coordinates. Integration gives global injectivity.

The gradient coordinates are precisely the off-site moments and $D-I$, up to invertible scalings. Their dimension equals that of the list variations in the weighted sum constraint, because the transform just described is invertible. The inverse function theorem now gives a relatively open image. Every nonzero invisible direction in the weighted sum constraint yields distinct, arbitrarily close thermal models. This argument is specific to the joint model with all $u$ independent coefficients allowed.
\end{proof}

For each orbit $o$ let $K_o$ be the kernel of its surviving measurements. Precisely, allow $(R,A)\in\mathcal{S}_r\oplus\mathcal K_r$, setting $A=0$ on a singleton. For each surviving output in this orbit impose
$$v^*(R+\varepsilon\,\mathrm i A)v=0$$
where $v$ is its polarization, and $\varepsilon=1$ for the representative and $-1$ for the partner. Repeated identical rows can be retained or removed.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}\label{ranktest}
The surviving measurements identify all joint coefficients if and only if the real linear map
$$\bigoplus_o K_o\to \mathcal{S}_r/\mathcal U,\qquad ((R_o,A_o))_o\longmapsto\left[\sum_o w_o R_o\right]$$
is injective.
\end{theorem}

\begin{proof}
In fact its kernel is the full space of invisible differences by the weighted sum constraint. The preceding openness argument proves necessity.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

This includes erasures depending on both detector and polarization. It also gives a finite reconstruction method. Solve the affine linear system for the sector blocks and minimize the pressure minus its measured linear term on the parameter space. The true parameter is a critical point and strict convexity gives its uniqueness. The program \texttt{crosscheck\_X.py} checks the rank conditions for partial erasures.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|}\hline
\textcolor{glowblue}{Sector} & \textcolor{glowblue}{Real contribution} & \textcolor{glowblue}{Skew contribution}\\
\hline
Self-conjugate & $v^*R v$ & $0$\\
\hline
First partner & $v^*R v$ & $\mathrm i v^* A v$\\
\hline
Second partner & $v^*R v$ & $-\mathrm i v^* A v$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 13.}} Rows in the linear system at fixed polarization. The difference of partner readings eliminates every real symmetric component.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The same argument has a Hadamard version where there need be no transitive group of sites. Let $V$ be the orthogonal matrix of column quotients of any real Hadamard matrix of order $N$. Put
$$J^{ij}=V\operatorname{diag}(a_\lambda^{ij})V^t,\qquad a_\lambda\in\mathcal S_r,\qquad\sum_\lambda a_\lambda=0$$
where the last condition gives zero site diagonal by flatness. This is the exchange space of Theorem~\ref{quot} in each component, symmetric in the site indices. Keep the same uniform local perturbation $-B(M)$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Real Hadamard measurements]\label{realH}
For the above model the map to the $N$ real symmetric blocks $Y_\lambda$ is injective with relatively open image in
$$\sum_\lambda(Y_\lambda-I)\in\mathcal U$$
and Theorem~\ref{ranktest} holds with $N$ singleton orbits of weight one.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
If $D_x$ is the on-site moment at $x$, the kernel of $B$ gives $D_x-I\in\mathcal U$ separately at every site. Orthogonality yields $\sum_\lambda Y_\lambda=\sum_x D_x$. In pair and local directions $b_\lambda,M'$ the pressure derivative is
$$\frac12\sum_\lambda\langle b_\lambda,Y_\lambda\rangle_F+ \left\langle M',\sum_\lambda(Y_\lambda-I)\right\rangle_F$$
by expansion of the diagonalized exchange. The first term determines the differences of the $Y_\lambda$ from their average, since $\sum_\lambda b_\lambda=0$. The second determines their sum. These give $(N-1)p+u$ coordinates.

The squared trace calculation in Proposition~\ref{affine} uses no site symmetry. It gives a positive definite Hessian here too. This proves injectivity and relative openness by the same dimension count. Applying the kernel argument to this affine space proves the rank test.
\end{proof}

In particular one measures the diagonal blocks after the change of basis by $V$. Off-diagonal blocks can be present in the transformed correlations. They do not enter the pressure derivative.

\smallskip
\noindent\textit{Complex Hadamard bases without a group law.} A column of a general complex Hadamard matrix need not have a conjugate partner in the same table. Conjugation can nevertheless be implemented on larger spectral subspaces. We describe the full space of real interactions diagonal in the prescribed basis, allowing oriented components.

Let $Q=(q_1,\ldots,q_N)$ be any flat unitary, in particular any fixed quotient basis. Join $j$ and $k$ when $q_j^t q_k\ne0$, retaining loops. Write $o$ for a connected component, $w_o=|o|$, and $\mathcal B$ for the bipartite components. A loop precludes bipartiteness. In a bipartite component choose signs $\varepsilon_j=\pm1$ on its $2$ parts. In every other component put $\varepsilon_j=0$.

For Fourier columns the entry $q_j^tq_k$ tests whether the frequencies add to zero. A general Hadamard column can have a nonzero overlap with several conjugated columns. This replaces a list of frequency pairs by connected components, found from the measuring basis alone.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Conjugation and pooling]\label{pooled}
The real symmetric interactions on the site and component indices, diagonal in the site basis $Q$ and with zero on-site blocks, are precisely
$$J=\sum_j q_jq_j^*\otimes (R_{o(j)}+i\varepsilon_j A_{o(j)}),\qquad \sum_o w_o R_o=0$$
where $R_o\in\mathcal S_r$, $A_o\in\mathcal K_r$ and $A_o=0$ off $\mathcal B$. The $2$ parts of each bipartite component have equal size.

Take all these parameters and the uniform term $-B(M)$ with $M\in\mathcal U$, at known temperature with any fixed known background Hamiltonian. Let $C$ denote the real full symmetrized site and component moment matrix. Put
$$Z_j=(q_j^*\otimes I)C(q_j\otimes I),\qquad Y_o=\frac1{w_o}\sum_{j\in o}(\operatorname{Re}Z_j+i\varepsilon_j\operatorname{Im}Z_j)$$
The map to the pooled $Y_o$ is injective with relatively open image in the space having these reality rules and $\sum_o w_o(\operatorname{Re}Y_o-I)\in\mathcal U$. Its dimension is
$$(\#\{o\}-1)p+|\mathcal B|a+u$$
For any linear readout of these pooled blocks, identifiability is equivalent to zero kernel on the indicated variation space. In particular Theorem~\ref{ranktest} holds for separate readouts of these blocks.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Write $J=(Q\otimes I)\operatorname{diag}(D_j)(Q^*\otimes I)$ with $D_j$ self-adjoint. Multiplying $J=\bar J$ on the left by $Q^t\otimes I$ and on the right by $Q\otimes I$ gives precisely
$$(Q^tQ)_{kj}(D_j-\bar D_k)=0$$
On a path the operations alternate between identity and conjugation. An odd closed walk forces a real block and otherwise one may choose a block and its conjugate freely. Within a bipartite component the symmetric unitary $Q^tQ$ is off-diagonal in the $2$ parts. Both off-diagonal rectangles must have full row and column rank, so they are square. The site diagonal of $J$ equals $N^{-1}\sum_jD_j$ by flatness. This proves the interaction assertion.

The $Z_j$ are self-adjoint. Orthogonality gives $\sum_jZ_j=\sum_x C_{xx}$ and the local identity gives $C_{xx}-I\in\mathcal U$ at every site. This proves the affine constraint. By unitary invariance of the real Frobenius product the pressure derivative in directions $R'_o,A'_o,M'$ equals
$$\frac12\sum_o w_o\langle R'_o+iA'_o,Y_o\rangle_F+ \left\langle M',\sum_o w_o(\operatorname{Re}Y_o-I)\right\rangle_F$$
The skew directions give the imaginary parts wherever allowed. The real directions of weighted sum zero determine all real differences, leaving a common shift. The local directions and the constraint determine this shift. Thus the derivative coordinates and the pooled data are affinely equivalent. The normalized trace identity in Proposition~\ref{affine} still applies. Every nonzero direction is nonscalar and the Gibbs Hessian is strictly positive. Integration proves injectivity, and the inverse function theorem proves relative openness in the asserted dimension. A nonzero kernel variation therefore joins $2$ attainable lists near each parameter. The converse follows by linear inversion.
\end{proof}

To measure $v^*Y_ov$, use $v$ on the positive part and $\bar v$ on the negative part, then average. On real blocks one may work with real polarizations and extend by linearity. This prescription requires access to the corresponding whole sums. Individual $Z_j$ need not coincide within a component for a nonsymmetric background. Loss of a raw detector can invalidate the averaging protocol. A rank test on pooled data alone gives no necessity assertion for extra unpooled information.

For a real orthogonal table the graph has only singleton loops. For a character table it pairs inverse characters, including singleton involutions. A dephased example between these behaviors is
$$Q=\frac12\begin{pmatrix}
1&1&1&1\\
1&z&-1&-z\\
1&-1&1&-1\\
1&-z&-1&z
\end{pmatrix},\qquad |z|=1$$
Columns $1,3$ are singleton loops. On $2,4$ the diagonal entries of $Q^tQ$ are $(1+z^2)/2$ and the off-diagonal entries are $(1-z^2)/2$. Thus this part contributes $2$ real blocks at $z^2=1$, one complex block at $z^2=-1$ and just one real block elsewhere. Its dimension depends on the actual phases. The program \texttt{pool.py} tests the formula against a direct real linear system, the pooling identity and the effect of erasing skew measurements.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.3,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,1.2) to (8.3,1.2);
\node[anchor=east] at (-0.025,1.2) {$0.5$};
\draw[black!17] (0,2.4) to (8.3,2.4);
\node[anchor=east] at (-0.025,2.4) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.075,0) to (2.075,-0.065);
\node[anchor=north] at (2.075,-0.07) {$0.25$};
\draw[black!55] (4.15,0) to (4.15,-0.065);
\node[anchor=north] at (4.15,-0.07) {$0.5$};
\draw[black!55] (6.225,0) to (6.225,-0.065);
\node[anchor=north] at (6.225,-0.07) {$0.75$};
\draw[black!55] (8.3,0) to (8.3,-0.065);
\node[anchor=north] at (8.3,-0.07) {$1$};
\draw[black!55] (0,0) to (8.3,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (8.32,0) {$\theta/\pi$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.4) (0.083,2.3976) (0.166,2.3905) (0.249,2.3787) (0.332,2.3623) (0.415,2.3413) (0.498,2.3157) (0.581,2.2858) (0.664,2.2516) (0.747,2.2132) (0.83,2.1708) (0.913,2.1246) (0.996,2.0748) (1.079,2.0215) (1.162,1.9649) (1.245,1.9053) (1.328,1.843) (1.411,1.7781) (1.494,1.7109) (1.577,1.6417) (1.66,1.5708) (1.743,1.4984) (1.826,1.4249) (1.909,1.3504) (1.992,1.2753) (2.075,1.2) (2.158,1.1247) (2.241,1.0496) (2.324,0.9751) (2.407,0.9016) (2.49,0.8292) (2.573,0.7583) (2.656,0.6891) (2.739,0.6219) (2.822,0.557) (2.905,0.4947) (2.988,0.4351) (3.071,0.3785) (3.154,0.3252) (3.237,0.2754) (3.32,0.2292) (3.403,0.1868) (3.486,0.1484) (3.569,0.1142) (3.652,0.0843) (3.735,0.0587) (3.818,0.0377) (3.901,0.0213) (3.984,0.0095) (4.067,0.0024) (4.15,0) (4.233,0.0024) (4.316,0.0095) (4.399,0.0213) (4.482,0.0377) (4.565,0.0587) (4.648,0.0843) (4.731,0.1142) (4.814,0.1484) (4.897,0.1868) (4.98,0.2292) (5.063,0.2754) (5.146,0.3252) (5.229,0.3785) (5.312,0.4351) (5.395,0.4947) (5.478,0.557) (5.561,0.6219) (5.644,0.6891) (5.727,0.7583) (5.81,0.8292) (5.893,0.9016) (5.976,0.9751) (6.059,1.0496) (6.142,1.1247) (6.225,1.2) (6.308,1.2753) (6.391,1.3504) (6.474,1.4249) (6.557,1.4984) (6.64,1.5708) (6.723,1.6417) (6.806,1.7109) (6.889,1.7781) (6.972,1.843) (7.055,1.9053) (7.138,1.9649) (7.221,2.0215) (7.304,2.0748) (7.387,2.1246) (7.47,2.1708) (7.553,2.2132) (7.636,2.2516) (7.719,2.2858) (7.802,2.3157) (7.885,2.3413) (7.968,2.3623) (8.051,2.3787) (8.134,2.3905) (8.217,2.3976) (8.3,2.4)};
\draw[glowblue,line width=1.1pt] (8.95,1.59) to (9.62,1.59);
\node[anchor=west] at (9.75,1.59) {Diagonal};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,0) (0.083,0.0024) (0.166,0.0095) (0.249,0.0213) (0.332,0.0377) (0.415,0.0587) (0.498,0.0843) (0.581,0.1142) (0.664,0.1484) (0.747,0.1868) (0.83,0.2292) (0.913,0.2754) (0.996,0.3252) (1.079,0.3785) (1.162,0.4351) (1.245,0.4947) (1.328,0.557) (1.411,0.6219) (1.494,0.6891) (1.577,0.7583) (1.66,0.8292) (1.743,0.9016) (1.826,0.9751) (1.909,1.0496) (1.992,1.1247) (2.075,1.2) (2.158,1.2753) (2.241,1.3504) (2.324,1.4249) (2.407,1.4984) (2.49,1.5708) (2.573,1.6417) (2.656,1.7109) (2.739,1.7781) (2.822,1.843) (2.905,1.9053) (2.988,1.9649) (3.071,2.0215) (3.154,2.0748) (3.237,2.1246) (3.32,2.1708) (3.403,2.2132) (3.486,2.2516) (3.569,2.2858) (3.652,2.3157) (3.735,2.3413) (3.818,2.3623) (3.901,2.3787) (3.984,2.3905) (4.067,2.3976) (4.15,2.4) (4.233,2.3976) (4.316,2.3905) (4.399,2.3787) (4.482,2.3623) (4.565,2.3413) (4.648,2.3157) (4.731,2.2858) (4.814,2.2516) (4.897,2.2132) (4.98,2.1708) (5.063,2.1246) (5.146,2.0748) (5.229,2.0215) (5.312,1.9649) (5.395,1.9053) (5.478,1.843) (5.561,1.7781) (5.644,1.7109) (5.727,1.6417) (5.81,1.5708) (5.893,1.4984) (5.976,1.4249) (6.059,1.3504) (6.142,1.2753) (6.225,1.2) (6.308,1.1247) (6.391,1.0496) (6.474,0.9751) (6.557,0.9016) (6.64,0.8292) (6.723,0.7583) (6.806,0.6891) (6.889,0.6219) (6.972,0.557) (7.055,0.4947) (7.138,0.4351) (7.221,0.3785) (7.304,0.3252) (7.387,0.2754) (7.47,0.2292) (7.553,0.1868) (7.636,0.1484) (7.719,0.1142) (7.802,0.0843) (7.885,0.0587) (7.968,0.0377) (8.051,0.0213) (8.134,0.0095) (8.217,0.0024) (8.3,0)};
\draw[glowgold,line width=1.1pt] (8.95,1.05) to (9.62,1.05);
\node[anchor=west] at (9.75,1.05) {Off diagonal};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 37.}} Squared overlaps of columns $2,4$ with their conjugates for $z=e^{\mathrm i\theta}$. Only the central zero of the blue curve leaves a free skew part.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\section{Polarization costs and individual losses}\label{costs}

Suppose the sample has $6$ sites with cyclic symmetry. Its $6$ Fourier channels are the constant and alternating modes, together with the pairs $\{1,5\}$ and $\{2,4\}$. Removing channel $5$ leaves the real and imaginary responses superposed at $1$. Removing $4$ as well does the same at $2$. We first compute the price of these losses in extra polarizations, then consider the loss of a single number at a time.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Exact polarization costs with local anisotropy]\label{e}
For joint recovery of the pair and local coefficients, suppose erasures of whole sectors are common to all component settings. Recovery is impossible if an orbit loses both partners, if $2$ self-conjugate sectors are lost or if one self-conjugate sector is lost with $u>0$. Otherwise the minimum number of common polarizations in one quotient basis is
$$\begin{array}{|c|c|c|}\hline
\text{missing self-conjugate sectors}&\text{one-sided orbits}&\text{minimum}\\
 \hline
0&0&p\\
0&1&\max(p,u+a)\\
0&\ge2&r^2\\
1\ (u=0)&0&p\\
1\ (u=0)&\ge1&r^2\\
 \hline
\end{array}$$
For the irreducible spin $s\ge1$ normalize $S^i=J_i/\sqrt{s(s+1)/3}$. Then $u=5$, and the $3$ finite costs are $6,8,9$, respectively.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Suppose the same sectors survive for each polarization. A lost $2$-sector orbit permits a skew variation. A lost singleton permits any real variation in $\mathcal U$, and $2$ lost singletons permit opposite weighted real variations. These prove the $3$ impossibility assertions.

The map $P$ on symmetric matrices defined in Section~\ref{vector} must always be injective, since otherwise $2$ orbits support opposite weighted variations. Hence at least $p$ polarizations are necessary. When all sectors survive, the list in Theorem~\ref{d} has injective $P$ and $Q$ and suffices. With one lost singleton and $\mathcal U=0$, the same argument applies if every other orbit is complete, since the weighted sum gives the missing block.

Suppose instead that one $2$-sector orbit is one-sided and all other orbits are complete. The retained member must distinguish all variations in $\mathcal U+\mathrm i\mathcal K_r$, of dimension $u+a$, by Theorem~\ref{ranktest}. Together with the $p$ bound this gives $\max(p,u+a)$. This many generic polarizations suffice.

On any real subspace of self-adjoint matrices the functionals $f_v(Y)=v^*Yv$ span the dual, since vanishing at every $v$ forces all entries to vanish by polarization. Consequently the full-rank condition on such a subspace is witnessed by a nonzero minor polynomial in the real and imaginary components of the vectors. Finitely many such nonzero polynomials have nonzero product, and one can normalize each vector afterward.

Apply this to the symmetric subspace and to $\mathcal U+\mathrm i\mathcal K_r$. Complete orbits are then determined using both signs. The remaining variation has real part in $\mathcal U$ and is killed by the second rank condition.

When $2$ or more $2$-sector orbits are one-sided, fewer than $r^2$ measurements have a common self-adjoint kernel direction $R+\mathrm i A\ne0$ on the observed side. Use this direction on one orbit and its opposite weighted multiple on another, choosing the conjugate in the representative block when its partner survives. This satisfies the weighted sum constraint.

With one lost singleton and at least one one-sided orbit, one can instead cancel the real part in the missing singleton. Full self-adjoint tomography on each surviving side suffices in both cases. For example take coordinate vectors and both $(e_i+e_j)/\sqrt2$ and $(e_i+\mathrm i e_j)/\sqrt2$ for $i<j$. This proves the table.

Let $c_s=s(s+1)$ and use the normalized generators of the irreducible spin representation of spin $s$. The quadratic Casimir identity $\sum_i J_i^2=c_s I$ gives $B(I)=0$. Commutators $[J_i,J_j]=\mathrm i\sum_k\varepsilon_{ijk}J_k$ imply covariance under rotations by differentiating conjugation by $\exp(-\mathrm i t J_i)$, which rotates the $2$ transverse generators. Thus the trace Gram matrix is scalar and the stated normalization makes it the identity.

The quadratic form $\tau(B(M)^2)$ is rotation invariant. A real symmetric matrix can be diagonalized by a proper rotation, and coordinate permutations of its diagonal can be achieved by rotations with sign changes. A symmetric quadratic form of its $3$ eigenvalues that vanishes on the identity direction is a multiple of the squared norm of the traceless part.

For $M=e_3e_3^t$ the squared norm of this part is $2/3$. Summing the fourth powers of $-s,-s+1,\ldots,s$ gives
$$\tau(J_3^4)=\frac{c_s(3c_s-1)}{15}$$
by expanding $(k-s)^4$ for $0\le k\le2s$. Therefore
$$\tau(B(M)^2)= \frac{3(4c_s-3)}{10c_s} \left\|M-\frac13(Tr\, M) I\right\|_F^2$$
The coefficient vanishes at spin $1/2$ and is positive for every $s\ge1$. Thus $\mathcal U$ is the full $5$-dimensional space of traceless real symmetric matrices for $s\ge1$.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\node[] at (0,0.6) {$0$};
\filldraw[sea] (0,0) circle (0.185);
\node[] at (1.04,0.6) {$1$};
\filldraw[glowblue] (1.04,0) circle (0.185);
\node[] at (2.08,0.6) {$2$};
\filldraw[glowgold] (2.08,0) circle (0.185);
\node[] at (3.12,0.6) {$3$};
\filldraw[sea] (3.12,0) circle (0.185);
\node[] at (4.16,0.6) {$4$};
\filldraw[glowgold] (4.16,0) circle (0.185);
\node[] at (5.2,0.6) {$5$};
\filldraw[glowblue] (5.2,0) circle (0.185);
\fill[glowblue] (6.6,-0.17) rectangle (6.99,0.17);
\fill[glowblue] (7.08,-0.17) rectangle (7.47,0.17);
\fill[glowblue] (7.56,-0.17) rectangle (7.95,0.17);
\fill[glowblue] (8.04,-0.17) rectangle (8.43,0.17);
\fill[glowblue] (8.52,-0.17) rectangle (8.91,0.17);
\fill[glowblue] (9,-0.17) rectangle (9.39,0.17);
\node[anchor=west] at (11.25,0) {$6$};
\filldraw[sea] (0,-0.57) circle (0.185);
\filldraw[glowblue] (1.04,-0.57) circle (0.185);
\filldraw[glowgold] (2.08,-0.57) circle (0.185);
\filldraw[sea] (3.12,-0.57) circle (0.185);
\filldraw[glowgold] (4.16,-0.57) circle (0.185);
\filldraw[draw=black!40,fill=white] (5.2,-0.57) circle (0.185);
\fill[glowblue] (6.6,-0.74) rectangle (6.99,-0.4);
\fill[glowblue] (7.08,-0.74) rectangle (7.47,-0.4);
\fill[glowblue] (7.56,-0.74) rectangle (7.95,-0.4);
\fill[glowblue] (8.04,-0.74) rectangle (8.43,-0.4);
\fill[glowblue] (8.52,-0.74) rectangle (8.91,-0.4);
\fill[glowblue] (9,-0.74) rectangle (9.39,-0.4);
\fill[glowgold] (9.48,-0.74) rectangle (9.87,-0.4);
\fill[glowgold] (9.96,-0.74) rectangle (10.35,-0.4);
\node[anchor=west] at (11.25,-0.57) {$8$};
\filldraw[sea] (0,-1.14) circle (0.185);
\filldraw[glowblue] (1.04,-1.14) circle (0.185);
\filldraw[glowgold] (2.08,-1.14) circle (0.185);
\filldraw[sea] (3.12,-1.14) circle (0.185);
\filldraw[draw=black!40,fill=white] (4.16,-1.14) circle (0.185);
\filldraw[draw=black!40,fill=white] (5.2,-1.14) circle (0.185);
\fill[glowblue] (6.6,-1.31) rectangle (6.99,-0.97);
\fill[glowblue] (7.08,-1.31) rectangle (7.47,-0.97);
\fill[glowblue] (7.56,-1.31) rectangle (7.95,-0.97);
\fill[glowblue] (8.04,-1.31) rectangle (8.43,-0.97);
\fill[glowblue] (8.52,-1.31) rectangle (8.91,-0.97);
\fill[glowblue] (9,-1.31) rectangle (9.39,-0.97);
\fill[glowgold] (9.48,-1.31) rectangle (9.87,-0.97);
\fill[glowgold] (9.96,-1.31) rectangle (10.35,-0.97);
\fill[glowgold] (10.44,-1.31) rectangle (10.83,-0.97);
\node[anchor=west] at (11.25,-1.14) {$9$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 38.}} Cyclic spin one. Empty circles mark missing sectors. The bars count the least number of polarizations, with the extra settings in gold.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

With 8 settings use $e_1,e_2,e_1+e_2,e_1+\mathrm i e_2$, followed by vectors $(z,w,1)^t$ with
$$(z,w)=(-\mathrm i/2,0),\ (1-\mathrm i/2,0),\ (-\mathrm i/2,1),\ (-\mathrm i/2,\mathrm i)$$
normalizing each vector. The first $4$ force the leading $2\times2$ self-adjoint block of any invisible matrix to vanish. Subtraction of the $5$th reading from each remaining one, before normalizing, forces $\operatorname{Re}Y_{13}=0$ and $Y_{23}=0$. The $5$th then gives $Y_{33}=\operatorname{Im}Y_{13}$. The kernel is the line through $E_{33}+\mathrm i(E_{13}-E_{31})$, which contains no nonzero real symmetric or traceless self-adjoint member. This verifies both required rank conditions directly. The program \texttt{check\_X.py} evaluates the spin trace coefficient and the ranks for all whole-sector masks on $6$ cyclic sites.

The program \texttt{ranks.py} compares the predicted costs with numerical ranks in $209$ cases, including different choices of the subspace $\mathcal U$.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{One-sided pairs} & \textcolor{glowblue}{Pauli, $u=0$} & \textcolor{glowblue}{Spin one, $u=5$} & \textcolor{glowblue}{Full local space, $u=6$}\\
\hline
$0$ & $6$ & $6$ & $6$\\
\hline
$1$ & $6$ & $8$ & $9$\\
\hline
$2$ & $9$ & $9$ & $9$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 14.}} Cost with all self-conjugate sectors retained and $r=3$. The dependence on the local space occurs only in the middle row.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{Individual detector losses.}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Sharp distance for individual losses]\label{f}
In the joint pair and local model take $L\ge p$ common polarizations. Let $w_o$ sum the detector multiplicities in orbit $o$, let $w_1\le w_2$ be the $2$ smallest such weights and $w_*$ the smallest weight of a $2$-sector orbit, or $+\infty$ if absent. The largest achievable minimum Hamming distance among labeled scalar observation vectors is
$$\begin{gathered}
d_{\rm opt}=\min\left\{d_{\rm loc},\ (w_1+w_2)(L-p+1),\ w_*(L-a+1)\right\}
\\
d_{\rm loc}=\begin{cases}L-u+1& u>0,\\+\infty&u=0\end{cases}
\end{gathered}$$
A generic polarization list attains this value. For every irreducible spin $s\ge1$ this gives $d_{\rm opt}=L-4$ in every site family above. In particular $L=6$ tolerates any one lost scalar, and $L=7$ corrects one scalar error of unknown location in exact arithmetic.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
A scalar output specifies both a polarization index and a labeled site detector. The distance equals the least number of erasures causing a collision, since erasing the positions of disagreement makes $2$ words equal. We can therefore use Theorem~\ref{ranktest}. Openness allows any constructed direction to be realized as the difference of $2$ thermal lists after sufficiently small rescaling.

If $u>0$ the constant sector has multiplicity one. Its real block alone may vary in $\mathcal U$. Erasing $L-u+1$ of its outputs leaves fewer than $u$ scalar constraints.

On the $2$ smallest orbits take opposite weighted real variations with zero total. Selecting a nonzero real symmetric matrix killed by any $p-1$ common polarizations, then erasing every output at the other indices on these orbits, gives the second bound.

On a smallest $2$-sector orbit a skew variation satisfies the real sum constraint with no other change. Killing $a-1$ polarizations and erasing the remainder on both partners gives the third bound whenever such an orbit exists.

Let $V\subset\mathcal{S}_r$ have dimension $v$. Consider a $2$-sector orbit with real part in $V$ and unrestricted skew part in $\mathcal K_r$. Suppose $d$ polarization indices survive on both partners and $h$ more on just one partner. For a generic list the dimension of its invisible variations is
$$\max\{0,(v-d)_++(a-d)_+-h\}, \qquad x_+=\max(x,0)$$
Indeed taking sums and differences at paired indices separates $V$ and $\mathcal K_r$. For generic choices their remaining dimensions are $(v-d)_+$ and $(a-d)_+$ by the minor argument of Section~\ref{costs}.

At each single index, either sign of the skew part permits every rank-one self-adjoint test by complex conjugation of the polarization. Such tests span the dual on the remaining subspace. Successively choose an index to reduce the dimension by one until it vanishes or indices run out. This proves attainability, and no further reduction is possible by counting equations.

A nonvanishing minor for each of the finitely many patterns, orbits and the $2$ choices $V=\mathcal{S}_r,\mathcal U$ gives simultaneous generic validity. We also impose that any $p$ indices suffice on the symmetric space and, if $u>0$, any $u$ suffice on $\mathcal U$.

For $v\ne a$ set $b_0=\max(v,a)$. If this dimension is positive, then $d<b_0$ and
$$2d+h\le\max(d,v)+\max(d,a)-1\le 2b_0-2$$
The second inequality uses that the smaller of $v,a$ is at most $b_0-1$. Each partner has $w_o/2$ copies of its output for every polarization. Eliminating an index on a partner requires losing every such copy. A nonzero invisible block thus costs at least $w_o(L-b_0+1)$ erasures.

Consider a nonzero invisible list. If at least $2$ orbits change, every changed singleton costs at least $w_o(L-p+1)$ and each changed pair costs at least as much by taking $v=p>a$ in the preceding argument. This gives the second term of the distance formula.

If only one orbit changes, its real part belongs to $\mathcal U$ by the weighted sum constraint. On a singleton this requires $u>0$ and at least $L-u+1$ losses. On a $2$-sector orbit with $u<a$, the estimate at $v=u$ gives the third term of the distance formula as a lower bound. Finally, if $u\ge a$, fewer than $L-u+1$ losses leave at least $u$ complete indices on that orbit, forcing both parts to vanish by the $2$-sector dimension formula. This also handles the boundary $u=a$ without using the unequal-dimension estimate. All cases establish the lower bound.

For $s\ge1$, the $3$ thresholds are $L-4$, at least $2(L-5)$, and at least $2(L-2)$. The first is minimal for $L\ge6$. In the Clifford case with either Walsh family we have $u=0$, $w_1=w_2=1$ and no $2$-sector orbits. Then the optimal distance is $2(L-p+1)$.
\end{proof}

For an attaining list, correction of $k$ arbitrary scalar errors and $e$ known erasures is possible whenever $2k+e<d_{\rm opt}$ by the triangle inequality in Hamming distance. A closest pair witnesses failure at the complementary threshold by erasing differences and splitting the rest between the $2$ candidate words. The program \texttt{check\_X.py} also evaluates the distance and tests the joint thermal inverse on a $3$-site spin-one model.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Settings} & \textcolor{glowblue}{Distance} & \textcolor{glowblue}{Erasures alone} & \textcolor{glowblue}{Errors alone} & \textcolor{glowblue}{Erasures with one error}\\
\hline
$6$ & $2$ & $1$ & $0$ & impossible\\
\hline
$7$ & $3$ & $2$ & $1$ & $0$\\
\hline
$8$ & $4$ & $3$ & $1$ & $1$\\
\hline
$9$ & $5$ & $4$ & $2$ & $2$\\
\hline
$10$ & $6$ & $5$ & $2$ & $3$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 15.}} Largest guaranteed losses for generic settings at spin one. Error positions are unknown, erasure positions known.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The program \texttt{ranks.py} also enumerates the losses up to the first rank defect in $14$ small examples. The exact distance leaves open how well the surviving equations determine the moments in the presence of noise.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
For a set $E$ of erased scalar outputs let $\mathcal M_E$ give the remaining readings, keeping all multiplicities. Define the squared gain
$$\kappa_E=\min_{\Delta Y\ne0} \frac{\|\mathcal M_E\Delta Y\|_2^2}{\sum_o w_o(\|\Delta R_o\|_F^2+\|\Delta A_o\|_F^2)}$$
on the variations $\Delta Y_o=\Delta R_o+\mathrm i\Delta A_o$ satisfying $\sum_o w_o\Delta R_o\in\mathcal U$ and the conjugation rules. The stable distance of a fixed list is the first number of erasures for which the infimum of $\kappa_E$ over system sizes and loss locations is zero.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

For the chains the denominator is the squared Frobenius norm of the moment variation by unitarity. For Proposition~\ref{realH} it measures the observed diagonal blocks. If $\kappa_E>0$ the linear least squares inverse has norm $\kappa_E^{-1/2}$ on the data space. The thermal inverse contributes a separate factor.

For example, when the total intensity is known, one can recover a missing constant intensity by adding all the remaining readings with a minus sign and inserting the known total. If $N-1$ errors of the same sign enter this sum, each of size $1/\sqrt{N-1}$, the error vector has norm one and the inferred intensity has error $\sqrt{N-1}$. The denominator in the definition measures the size of the original signal, before any such subtraction.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Stable distance]\label{stable}
For $L\ge p$ the largest stable distance is $L-p+1$, attained by a generic list. For every list, deleting $L-p+1$ readings at the constant detector gives
$$\kappa_E\le L/N$$
independently of the local space $\mathcal U$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
After at most $L-p$ erasures at least $p$ polarizations are intact. For a generic list every sublist of size $p$ is injective on the real symmetric and skew spaces separately, by the minor argument of Section~\ref{costs}. Take the minimum $c>0$ of the least eigenvalues of $P^tP$ and $Q^tQ$ over those finitely many sublists, using orthonormal Frobenius coordinates. The sum of squares over both partners cancels the cross terms. Thus every orbit contributes at least $c$ times its part of the denominator. This bound is independent of $N$.

Conversely, on the constant sector take a real symmetric matrix $K$ of norm one killed by the remaining $p-1$ tests. Let $K'$ be its projection on $\mathcal U^\perp$. On all other orbits take the real block $-K'/(N-1)$. The weighted sum is $K-K'\in\mathcal U$. With $t=\|K'\|_F^2$ the resulting quotient is at most
$$\frac{Lt/(N-1)}{1+t/(N-1)}=\frac{Lt}{N-1+t}\le\frac LN$$
because each polarization has norm one. Let $N$ tend to infinity, for instance through the Walsh orders.
\end{proof}

At spin $s\ge1$ this gives stable distance $L-5$, one less than the exact distance $L-4$. With $6$ polarizations the inverse norm after one loss can thus grow at least as $\sqrt{N/6}$. With $7$ generic polarizations it stays bounded after any one loss. For illustrative fixed real lists and one prescribed loss on Walsh sites, \texttt{stable.py} gives the following squared gains.
$$\begin{array}{|c|ccccc|}\hline
N&4&16&64&256&1024\\
 \hline
L=6&0.02066&0.00516&0.00129&0.00032&0.00008\\
L=7&0.22094&0.21900&0.21856&0.21845&0.21843\\
 \hline
\end{array}$$
The uniform lower bound in the proof uses the least gain over all the intact sublists.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowgold] (0,0) rectangle (0.54,-0.88);
\fill[glowblue] (0.68,0) rectangle (1.22,0.2933);
\fill[glowblue] (1.36,0) rectangle (1.9,0.2933);
\fill[glowblue] (2.04,0) rectangle (2.58,0.2933);
\draw[black!55] (0,0) to (10.8,0);
\node[anchor=east] at (-0.4,-0.23) {$N=4$};
\fill[glowgold] (0,-1.22) rectangle (0.54,-2.1);
\fill[glowblue] (0.68,-1.22) rectangle (1.22,-1.0943);
\fill[glowblue] (1.36,-1.22) rectangle (1.9,-1.0943);
\fill[glowblue] (2.04,-1.22) rectangle (2.58,-1.0943);
\fill[glowblue] (2.72,-1.22) rectangle (3.26,-1.0943);
\fill[glowblue] (3.4,-1.22) rectangle (3.94,-1.0943);
\fill[glowblue] (4.08,-1.22) rectangle (4.62,-1.0943);
\fill[glowblue] (4.76,-1.22) rectangle (5.3,-1.0943);
\draw[black!55] (0,-1.22) to (10.8,-1.22);
\node[anchor=east] at (-0.4,-1.45) {$N=8$};
\fill[glowgold] (0,-2.44) rectangle (0.54,-3.32);
\fill[glowblue] (0.68,-2.44) rectangle (1.22,-2.3813);
\fill[glowblue] (1.36,-2.44) rectangle (1.9,-2.3813);
\fill[glowblue] (2.04,-2.44) rectangle (2.58,-2.3813);
\fill[glowblue] (2.72,-2.44) rectangle (3.26,-2.3813);
\fill[glowblue] (3.4,-2.44) rectangle (3.94,-2.3813);
\fill[glowblue] (4.08,-2.44) rectangle (4.62,-2.3813);
\fill[glowblue] (4.76,-2.44) rectangle (5.3,-2.3813);
\fill[glowblue] (5.44,-2.44) rectangle (5.98,-2.3813);
\fill[glowblue] (6.12,-2.44) rectangle (6.66,-2.3813);
\fill[glowblue] (6.8,-2.44) rectangle (7.34,-2.3813);
\fill[glowblue] (7.48,-2.44) rectangle (8.02,-2.3813);
\fill[glowblue] (8.16,-2.44) rectangle (8.7,-2.3813);
\fill[glowblue] (8.84,-2.44) rectangle (9.38,-2.3813);
\fill[glowblue] (9.52,-2.44) rectangle (10.06,-2.3813);
\fill[glowblue] (10.2,-2.44) rectangle (10.74,-2.3813);
\draw[black!55] (0,-2.44) to (10.8,-2.44);
\node[anchor=east] at (-0.4,-2.67) {$N=16$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 39.}} How a mode escapes observation. The deleted gold coordinate is $-1$ and the remaining blue coordinates sum to one. The visible fraction of the squared norm is $1/N$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

For joint spin recovery we can also combine the measurement and temperature estimates. Write $\Delta J,\Delta M$ for differences of exchange and local coefficients and $\Delta y$ for the resulting difference of surviving readings.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Error in the couplings]
For spin $s\ge1$ and $\kappa_E>0$ the joint inverse satisfies
$$\left(\frac12\|\Delta J\|_F^2+N\|\Delta M\|_F^2\right)^{1/2} \le \frac{4e^{\beta R}}{3\beta\sqrt{\kappa_E}}\,\|\Delta y\|_2$$
where $R$ is the larger spectral diameter of the $2$ Hamiltonians. This holds for the chains and for the real Hadamard model of Proposition~\ref{realH}.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Denote the left side by $d$. By Theorem~\ref{e} we have $\tau(B(\Delta M)^2)\ge3\|\Delta M\|_F^2/4$, since $s(s+1)\ge2$. The trace calculation of Proposition~\ref{affine} and the thermal Hessian bound give a lower bound $3\beta e^{-\beta R}d^2/4$ for the difference of the pressure derivatives in the direction of the parameter difference.

In the quotient basis let $\Delta j_\lambda$ be the exchange blocks, with all multiplicities retained. The same derivative difference is
$$\sum_\lambda\left\langle \frac12\Delta j_\lambda+\Delta M,\Delta Y_\lambda\right\rangle_F$$
using the real Frobenius inner product. Since $\sum_\lambda\Delta j_\lambda=0$ and $\sum_\lambda\|\Delta j_\lambda\|_F^2=\|\Delta J\|_F^2$, the coefficient list has norm at most $d$. Cauchy-Schwarz bounds the sum by $d\|\Delta y\|_2/\sqrt{\kappa_E}$. Combining the bounds gives the claim.
\end{proof}

Thus even a uniform bound for the linear measurement inverse leaves the spectral diameter in the estimate of the couplings.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{$L$} & \textcolor{glowblue}{Exact distance} & \textcolor{glowblue}{Stable distance} & \textcolor{glowblue}{Deletions at the constant mode forcing $\kappa_E\le L/N$}\\
\hline
$6$ & $2$ & $1$ & $1$\\
\hline
$7$ & $3$ & $2$ & $2$\\
\hline
$8$ & $4$ & $3$ & $3$\\
\hline
$9$ & $5$ & $4$ & $4$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 16.}} Optimal distances for spin one. There is one extra loss which can be handled exactly at fixed size, at the expense of conditioning.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\section{Local response and known local terms}

Double the length of an even ring of Ising spins with identical nearest-neighbor bonds in zero field. The energy range doubles, yet a small test field at a site still acts on a spin with only $2$ neighbors. To estimate its response one can condition on its neighborhood and average over independent sets of sites. We give the operator version, including perturbations transverse to the field.

For finite-range interactions on lattices of fixed dimension, Ji and Wang \cite{JW} obtain a lower bound for the Hessian independent of volume at every positive temperature under their locality and normalization hypotheses. For commuting Hamiltonians see also Rouz\'e and Stilck Fran\c ca \cite{RS}. Here we give an explicit constant on a graph of bounded degree at a commuting background. The measured observables can fail to commute with that background. The program \texttt{thermal5.py} compares the estimate with direct differentiation.

On a finite set of sites use finite dimensional tensor factors. Choose on each an orthonormal basis of self-adjoint matrices for normalized trace starting with identity. Write $F_\alpha$ for distinct nonidentity tensor strings, $X_\alpha$ for their nonidentity sites and $A=\sum_\alpha c_\alpha F_\alpha$ with real coefficients. Let
$$K=\sum_e K_e,\qquad \rho=e^K/{Tr}\, e^K,\qquad \Phi(K)=\log{Tr}\, e^K$$
The $K_e$ are pairwise commuting self-adjoint matrices supported on $e$. Incorporate $-\beta$ into $K$. Scalar offsets may be subtracted term by term. Define
$$\omega(Y)=\sum_{e\cap Y\ne\emptyset}\|K_e\|,\quad \Lambda=\max_\alpha \omega(X_\alpha),\quad h(\Lambda)=\tanh(\Lambda)/\Lambda,\qquad h(0)=1$$
Use operator norms. Make every $e$ and $X_\alpha$ a clique in the same graph. Denote the closed neighborhood of $j$ by $N_j$. For any distribution on independent sets let $\pi_j$ be the inclusion probability.

\smallskip
\noindent\textit{One-sided projection and variance.} Use the inner product $\langle Y,X\rangle_\rho={Tr}\,\rho X^*Y$ on all matrices. Let $P_j$ be orthogonal projection onto matrices avoiding site $j$ (an identity at $j$), and $Q_j=I-P_j$. Missing identities are implicit in partial trace formulas.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (9,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,1.2) to (9,1.2);
\node[anchor=east] at (-0.025,1.2) {$0.5$};
\draw[black!17] (0,2.4) to (9,2.4);
\node[anchor=east] at (-0.025,2.4) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (1.8,0) to (1.8,-0.065);
\node[anchor=north] at (1.8,-0.07) {$1$};
\draw[black!55] (3.6,0) to (3.6,-0.065);
\node[anchor=north] at (3.6,-0.07) {$2$};
\draw[black!55] (5.4,0) to (5.4,-0.065);
\node[anchor=north] at (5.4,-0.07) {$3$};
\draw[black!55] (7.2,0) to (7.2,-0.065);
\node[anchor=north] at (7.2,-0.07) {$4$};
\draw[black!55] (9,0) to (9,-0.065);
\node[anchor=north] at (9,-0.07) {$5$};
\draw[black!55] (0,0) to (9,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (9.02,0) {$x$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.4) (0.09,2.398) (0.18,2.392) (0.27,2.3822) (0.36,2.3685) (0.45,2.3512) (0.54,2.3305) (0.63,2.3066) (0.72,2.2797) (0.81,2.2501) (0.9,2.2182) (0.99,2.1841) (1.08,2.1482) (1.17,2.1108) (1.26,2.0721) (1.35,2.0325) (1.44,1.9921) (1.53,1.9513) (1.62,1.9101) (1.71,1.8689) (1.8,1.8278) (1.89,1.787) (1.98,1.7465) (2.07,1.7066) (2.16,1.6673) (2.25,1.6287) (2.34,1.5909) (2.43,1.5539) (2.52,1.5177) (2.61,1.4825) (2.7,1.4482) (2.79,1.4149) (2.88,1.3825) (2.97,1.3511) (3.06,1.3206) (3.15,1.291) (3.24,1.2624) (3.33,1.2347) (3.42,1.2079) (3.51,1.1819) (3.6,1.1568) (3.69,1.1326) (3.78,1.1091) (3.87,1.0864) (3.96,1.0644) (4.05,1.0432) (4.14,1.0227) (4.23,1.0029) (4.32,0.9837) (4.41,0.9651) (4.5,0.9471) (4.59,0.9298) (4.68,0.9129) (4.77,0.8967) (4.86,0.8809) (4.95,0.8656) (5.04,0.8508) (5.13,0.8365) (5.22,0.8226) (5.31,0.8091) (5.4,0.796) (5.49,0.7834) (5.58,0.7711) (5.67,0.7591) (5.76,0.7475) (5.85,0.7362) (5.94,0.7253) (6.03,0.7147) (6.12,0.7043) (6.21,0.6943) (6.3,0.6845) (6.39,0.6749) (6.48,0.6657) (6.57,0.6566) (6.66,0.6479) (6.75,0.6393) (6.84,0.6309) (6.93,0.6228) (7.02,0.6149) (7.11,0.6071) (7.2,0.5996) (7.29,0.5922) (7.38,0.585) (7.47,0.578) (7.56,0.5712) (7.65,0.5645) (7.74,0.5579) (7.83,0.5515) (7.92,0.5453) (8.01,0.5392) (8.1,0.5332) (8.19,0.5274) (8.28,0.5216) (8.37,0.516) (8.46,0.5106) (8.55,0.5052) (8.64,0.4999) (8.73,0.4948) (8.82,0.4897) (8.91,0.4848) (9,0.48)};
\draw[glowblue,line width=1.1pt] (9.65,1.59) to (10.32,1.59);
\node[anchor=west] at (10.45,1.59) {$h(x)$};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,2.4) (0.09,2.1716) (0.18,1.965) (0.27,1.778) (0.36,1.6088) (0.45,1.4557) (0.54,1.3171) (0.63,1.1918) (0.72,1.0784) (0.81,0.9758) (0.9,0.8829) (0.99,0.7989) (1.08,0.7229) (1.17,0.6541) (1.26,0.5918) (1.35,0.5355) (1.44,0.4846) (1.53,0.4384) (1.62,0.3967) (1.71,0.359) (1.8,0.3248) (1.89,0.2939) (1.98,0.2659) (2.07,0.2406) (2.16,0.2177) (2.25,0.197) (2.34,0.1783) (2.43,0.1613) (2.52,0.1459) (2.61,0.1321) (2.7,0.1195) (2.79,0.1081) (2.88,0.0978) (2.97,0.0885) (3.06,0.0801) (3.15,0.0725) (3.24,0.0656) (3.33,0.0593) (3.42,0.0537) (3.51,0.0486) (3.6,0.044) (3.69,0.0398) (3.78,0.036) (3.87,0.0326) (3.96,0.0295) (4.05,0.0267) (4.14,0.0241) (4.23,0.0218) (4.32,0.0198) (4.41,0.0179) (4.5,0.0162) (4.59,0.0146) (4.68,0.0132) (4.77,0.012) (4.86,0.0108) (4.95,0.0098) (5.04,0.0089) (5.13,0.008) (5.22,0.0073) (5.31,0.0066) (5.4,0.0059) (5.49,0.0054) (5.58,0.0049) (5.67,0.0044) (5.76,0.004) (5.85,0.0036) (5.94,0.0033) (6.03,0.003) (6.12,0.0027) (6.21,0.0024) (6.3,0.0022) (6.39,0.002) (6.48,0.0018) (6.57,0.0016) (6.66,0.0015) (6.75,0.0013) (6.84,0.0012) (6.93,0.0011) (7.02,0.001) (7.11,0.0009) (7.2,0.0008) (7.29,0.0007) (7.38,0.0007) (7.47,0.0006) (7.56,0.0005) (7.65,0.0005) (7.74,0.0004) (7.83,0.0004) (7.92,0.0004) (8.01,0.0003) (8.1,0.0003) (8.19,0.0003) (8.28,0.0002) (8.37,0.0002) (8.46,0.0002) (8.55,0.0002) (8.64,0.0002) (8.73,0.0001) (8.82,0.0001) (8.91,0.0001) (9,0.0001)};
\draw[glowgold,line width=1.1pt] (9.65,1.05) to (10.32,1.05);
\node[anchor=west] at (10.45,1.05) {$e^{-2x}$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 40.}} Two costs of localization. The ratio $\tanh(x)/x$ compares response with variance. The exponential controls the smallest population on a region.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{local}
One has
$$P_j Y={Tr}_j(Y\rho)({Tr}_j\rho)^{-1} ={Tr}_j(Y e^{K^{(j)}})({Tr}_j e^{K^{(j)}})^{-1}, \qquad K^{(j)}=\sum_{e\ni j}K_e$$
Consequently $Q_j A$ is supported on $N_j$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Orthogonality to every matrix avoiding $j$ says ${Tr}_j((Y-P_jY)\rho)=0$ by cyclicity of the full trace. Faithfulness gives the inverse. Since the remaining exponential is on the right and avoids $j$, it factors out on the right of both partial traces and cancels, in the displayed order. The projection fixes strings avoiding $j$. Each remaining string and $K^{(j)}$ are supported in $N_j$. Taking partial traces and inverting there proves the claim. The projected operator need not be self-adjoint.
\end{proof}

We also need a lower bound for the reduced state on a neighborhood.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{floor}
For any set $Y$, the reduced state obeys
$$\rho_Y\succeq e^{-2\omega(Y)}I_Y/\dim\mathcal H_Y$$
where $\mathcal H_Y$ is the tensor product over $Y$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Write $K=U+V$ with $U$ the sum of touching terms and $V$ avoiding $Y$. Commutation and $\|U\|\le \omega(Y)$ give $e^{-\omega(Y)}e^V\preceq e^K\preceq e^{\omega(Y)}e^V$. Use the first inequality for the reduced numerator and the second for the denominator. On $Y$ the normalized reduction of $e^V$ is $I_Y/\dim\mathcal H_Y$.
\end{proof}

We can use the projection formula and the bound on the reduced state simultaneously at the sites of any independent set. Averaging over the choice of this set gives the following estimate.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Local response]\label{response5}
For the above data,
$$D^2\Phi(K)[A,A]\ \ge\ h(\Lambda)\sum_\alpha c_\alpha^2\sum_{j\in X_\alpha}\pi_j e^{-2 \omega(N_j)}$$
Neither mutual commutation of the $F_\alpha$ nor commutation with $K$ is required. For the ordinary variance the same lower bound holds with $h(\Lambda)$ replaced by one.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Let $A_0=A-{Tr}(\rho A)I$. For an independent set $I_0$, the vectors $Q_j A$ with $j\in I_0$ are mutually orthogonal. Indeed $Q_j A$ avoids each other selected site $i$ by Lemma~\ref{local}, so belongs to the range of $P_i$. Each has inner product with $A_0$ equal to its squared norm since $Q_j I=0$. Expanding the squared norm of $A_0-\sum_{j\in I_0} Q_j A$ gives
$$\mathrm{Var}_\rho(A)\ge\sum_{j\in I_0}\|Q_j A\|_\rho^2$$
Lemma~\ref{floor} bounds each summand below by $e^{-2\omega(N_j)}$ times its squared normalized Hilbert-Schmidt norm. In that metric all coefficients of strings hitting $j$ are unchanged by subtracting $P_j A$. Orthogonality gives at least $\sum_{\alpha:j\in X_\alpha} c_\alpha^2$ before the exponential factor. Averaging proves the variance assertion.

Differentiating the matrix exponential gives $D e^K[A]=\int_0^1e^{(1-t)K}Ae^{tK}\,dt$, as can also be seen by expanding both sides and integrating monomials. By cyclicity the first derivative of $\Phi$ is ${Tr}\,\rho A$. Differentiating this quotient yields
$$D^2\Phi(K)[A,A]=\int_0^1{Tr}(\rho^{1-t}A_0\rho^t A_0)\,dt$$
We use the spectral comparison behind the Falk-Bruch inequality \cite{FB}. Here locality bounds each contributing energy difference separately. Diagonalize all $K_e$ together and denote the resulting eigenvalues of $K$ by $\lambda_i$ and of $\rho$ by $p_i$. In the variance the coefficient of $|(A_0)_{ij}|^2$ can be symmetrized to $(p_i+p_j)/2$ since $A_0$ is self-adjoint. In the Hessian it is $(p_i-p_j)/(\log p_i-\log p_j)$ with continuous extension. The ratio is $h(|\lambda_i-\lambda_j|/2)$. This function decreases on $[0,\infty)$ since $\sinh u\cosh u\ge u$.

If an off-diagonal matrix entry survives, some $F_\alpha$ has a nonzero entry there. Every $K_e$ disjoint from $X_\alpha$ commutes with this string, so the corresponding $2$ eigenvalues of that term coincide. The others contribute at most $2\omega(X_\alpha)$ to the absolute energy difference. Thus each surviving summand has ratio at least $h(\Lambda)$. The diagonal ratio is one. Combining with the variance bound proves the Hessian estimate.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue!34] (0,0) rectangle (0.72,0.52);
\node[] at (0.36,0.26) {$0$};
\fill[black!7] (0.85,0) rectangle (1.57,0.52);
\node[] at (1.21,0.26) {};
\fill[black!7] (1.7,0) rectangle (2.42,0.52);
\node[] at (2.06,0.26) {};
\fill[glowblue!34] (2.55,0) rectangle (3.27,0.52);
\node[] at (2.91,0.26) {$3$};
\fill[black!7] (3.4,0) rectangle (4.12,0.52);
\node[] at (3.76,0.26) {};
\fill[black!7] (4.25,0) rectangle (4.97,0.52);
\node[] at (4.61,0.26) {};
\fill[glowblue!34] (5.1,0) rectangle (5.82,0.52);
\node[] at (5.46,0.26) {$6$};
\fill[black!7] (5.95,0) rectangle (6.67,0.52);
\node[] at (6.31,0.26) {};
\fill[black!7] (6.8,0) rectangle (7.52,0.52);
\node[] at (7.16,0.26) {};
\fill[glowblue!34] (7.65,0) rectangle (8.37,0.52);
\node[] at (8.01,0.26) {$9$};
\fill[black!7] (8.5,0) rectangle (9.22,0.52);
\node[] at (8.86,0.26) {};
\fill[black!7] (9.35,0) rectangle (10.07,0.52);
\node[] at (9.71,0.26) {};
\node[anchor=east] at (-0.28,0.26) {$I_0$};
\fill[black!7] (0,-0.76) rectangle (0.72,-0.24);
\node[] at (0.36,-0.5) {};
\fill[glowgold!34] (0.85,-0.76) rectangle (1.57,-0.24);
\node[] at (1.21,-0.5) {$1$};
\fill[black!7] (1.7,-0.76) rectangle (2.42,-0.24);
\node[] at (2.06,-0.5) {};
\fill[black!7] (2.55,-0.76) rectangle (3.27,-0.24);
\node[] at (2.91,-0.5) {};
\fill[glowgold!34] (3.4,-0.76) rectangle (4.12,-0.24);
\node[] at (3.76,-0.5) {$4$};
\fill[black!7] (4.25,-0.76) rectangle (4.97,-0.24);
\node[] at (4.61,-0.5) {};
\fill[black!7] (5.1,-0.76) rectangle (5.82,-0.24);
\node[] at (5.46,-0.5) {};
\fill[glowgold!34] (5.95,-0.76) rectangle (6.67,-0.24);
\node[] at (6.31,-0.5) {$7$};
\fill[black!7] (6.8,-0.76) rectangle (7.52,-0.24);
\node[] at (7.16,-0.5) {};
\fill[black!7] (7.65,-0.76) rectangle (8.37,-0.24);
\node[] at (8.01,-0.5) {};
\fill[glowgold!34] (8.5,-0.76) rectangle (9.22,-0.24);
\node[] at (8.86,-0.5) {$10$};
\fill[black!7] (9.35,-0.76) rectangle (10.07,-0.24);
\node[] at (9.71,-0.5) {};
\node[anchor=east] at (-0.28,-0.5) {$I_1$};
\fill[black!7] (0,-1.52) rectangle (0.72,-1);
\node[] at (0.36,-1.26) {};
\fill[black!7] (0.85,-1.52) rectangle (1.57,-1);
\node[] at (1.21,-1.26) {};
\fill[sea!34] (1.7,-1.52) rectangle (2.42,-1);
\node[] at (2.06,-1.26) {$2$};
\fill[black!7] (2.55,-1.52) rectangle (3.27,-1);
\node[] at (2.91,-1.26) {};
\fill[black!7] (3.4,-1.52) rectangle (4.12,-1);
\node[] at (3.76,-1.26) {};
\fill[sea!34] (4.25,-1.52) rectangle (4.97,-1);
\node[] at (4.61,-1.26) {$5$};
\fill[black!7] (5.1,-1.52) rectangle (5.82,-1);
\node[] at (5.46,-1.26) {};
\fill[black!7] (5.95,-1.52) rectangle (6.67,-1);
\node[] at (6.31,-1.26) {};
\fill[sea!34] (6.8,-1.52) rectangle (7.52,-1);
\node[] at (7.16,-1.26) {$8$};
\fill[black!7] (7.65,-1.52) rectangle (8.37,-1);
\node[] at (8.01,-1.26) {};
\fill[black!7] (8.5,-1.52) rectangle (9.22,-1);
\node[] at (8.86,-1.26) {};
\fill[sea!34] (9.35,-1.52) rectangle (10.07,-1);
\node[] at (9.71,-1.26) {$11$};
\node[anchor=east] at (-0.28,-1.26) {$I_2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 41.}} A choice of independent sites for probes supported on consecutive pairs of a chain with nearest-neighbor interactions. Sites of a given color are $3$ steps apart. Each site is selected with probability $1/3$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

By Theorem~\ref{response5}, for degree at most $\Delta$, maximum probe size $s$ and $\omega(\{j\})\le w$, the Hessian is bounded below in these coordinates by
$$\mu I,\qquad \mu=\frac{h(sw)}{\Delta+1}\exp[-2(\Delta+1)w]$$
Indeed greedily use at most $\Delta+1$ colors, sample a color uniformly including unused colors, and use $\omega(Y)\le |Y|w$. This bound permits arbitrary site dimensions with the stated normalization.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Degree $\Delta$} & \textcolor{glowblue}{$w=0.1$} & \textcolor{glowblue}{$w=0.2$} & \textcolor{glowblue}{$w=0.4$}\\
\hline
$1$ & $0.330762$ & $0.213403$ & $0.083792$\\
\hline
$2$ & $0.180536$ & $0.095365$ & $0.025100$\\
\hline
$4$ & $0.072610$ & $0.025710$ & $0.003041$\\
\hline
$6$ & $0.034766$ & $0.008252$ & $0.000438$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 17.}} Lower bound $\mu$ for probes on at most $2$ sites. The table keeps the interaction budget per site fixed as the degree increases.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Restricted inverse]\label{inv5}
Let $K(x)=K_0+\sum_\alpha (\Xi x)_\alpha F_\alpha$ with $\Xi$ real of full column rank, $m(x)=\nabla_x\Phi(K(x))$. Suppose every point of a parameter segment $[x,y]$ admits a commuting representation satisfying the degree, support and weight hypotheses above with common bounds. If a calibrated linear readout $\mathcal M$ has least gain $\sigma>0$ on a subspace containing $m(y)-m(x)$, then
$$\|\mathcal M m(y)-\mathcal M m(x)\|_2\ge \sigma\mu\,\sigma_{\min}(\Xi)^2\|y-x\|_2$$
with $\mu$ as in the degree bound above.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Integrating the Hessian on the segment gives
$$(m(y)-m(x))^t(y-x)\ge\mu\|\Xi(y-x)\|_2^2$$
For $x\ne y$ apply Cauchy-Schwarz on the left and the least singular value bound on the right, then divide by $\|y-x\|_2$. Applying the detector gain to the moment difference gives the claim. For $x=y$ both sides vanish.
\end{proof}

By Corollary~\ref{inv5} $2$ fits within tolerance $\eta$ of the same data differ by at most $2\eta/(\sigma\mu\sigma_{\min}(\Xi)^2)$. A commuting representation only at one point gives a derivative estimate there. $2$ individually commuting endpoints need not give a segment of uniformly local commuting representations. Scalar directions must be removed. With unknown temperature only the scaled exponent is inferred.

For a nearest-neighbor Ising model on a finite square torus, in independent field and edge coordinates, take $\Delta=4$, $s=2$, $w$ the maximal total absolute scaled interaction hitting a site. Here all probes commute so $h$ may be replaced by one. The lower bound $e^{-10w}/5$ does not require correlation decay. It gives no upper bound on the response or on equilibration times.

On the binary group of order $16$ with lag classes $\{1,3\}$, $\{2\}$, $\{4,5,6,7\}$ and $\{8,\ldots,15\}$ let $E_a$ consist of all unordered edges of class $a$, let $Z_i$ be the Pauli sign and take
$$K(x)=\sum_{a=1}^4 x_a |E_a|^{-1/2}\sum_{ij\in E_a} Z_i Z_j$$
The columns of $\Xi$ are orthonormal. Translation and invertible linear maps preserving the classes act transitively on each edge class. Indeed in the first $2$ bits one may add the second basis vector to the first. The third basis vector may be shifted by the lower $2$, and the fourth by the lower $3$. This gives the required orbit assertions. For the common moment $c_a$ on the edges of class $a$ this gives $m_a=\sqrt{|E_a|}\,c_a$, and the diagonal is one. A measurement matrix $\mathcal R$ on the lag values acts on $m$ by $\mathcal M=\mathcal R\operatorname{diag}(|E_a|^{-1/2})$. This example explains the normalization needed to combine the bounds. At $x=0$ the Hessian in $x$ is identity, so a singular $4$-row detector also obstructs local recovery on this genuine Gibbs model because the local image in moment coordinates is open by the inverse function theorem.

For the pooled design in Theorem~\ref{pooled} one first uses the invertible affine change of coordinates in its proof to express the readout on gradient differences. Any operations that rescale those coordinates must be included in $\mathcal M$. The bound applies along a segment only when the local hypotheses hold there. For an arbitrary flat table the associated interactions can be dense, so a uniform degree hypothesis does not follow from flatness.

\smallskip
\noindent\textit{An extension with spectral tails.} We can weaken both the orthogonality and transition energy assumptions in the proof of Theorem~\ref{response5}. For a general faithful Gibbs state retain the first formula in Lemma~\ref{local}. Suppose for the given $A$ that
$$\sum_j \pi_j\|Q_j A\|_\rho^2\ge b\|c\|_2^2,\qquad \Big\|\sum_j\pi_j Q_j A\Big\|_\rho^2 \le M\sum_j\pi_j\|Q_j A\|_\rho^2$$
with $b,M>0$. If ${Tr}\,\rho [K,A]^*[K,A]\le R^2\|c\|_2^2$, then for any $u>0$
$$D^2\Phi(K)[A,A]\ge h(u)(b/M-R^2/(4u^2))\|c\|_2^2$$
Indeed take the inner product of the weighted sum with $A_0$ and use Cauchy-Schwarz to lower bound the variance by $b\|c\|_2^2/M$. The variance carried by gaps larger than $2u$ is bounded by the commutator moment divided by $4u^2$ in a $K$-eigenbasis. On the remaining gaps use the logarithmic mean. For a general noncommuting background, uniform bounds on $b,M,R$ must be established separately.

\smallskip
\noindent\textit{Local terms and temperature.}

With all on-site coefficients fixed, the sufficiency statements remain valid. The lower bounds with unknown local coefficients need not apply.

If the local Hamiltonian is known, the on-site moment varies with exchange, but its variations are constrained by the thermal map. We give a region where the erasure tolerance of the fixed-diagonal problem persists. Write $\mathcal M$ for the linear measurement on the full block matrix, using the Euclidean norm on retained readings. Let $\delta>0$ be its smallest singular value on the real oriented off-site space with zero on-site blocks, equipped with Frobenius norm. In particular the successful patterns of Theorem~\ref{d} have $\delta>0$ by their linear proof.

Let $L$ be the number of unit polarizations, with at most one full basis per polarization, and $\gamma=\sup_{\|M\|_F=1}\tau(B(M)^2)^{1/2}$. Write $R$ for the larger spectral diameter of $2$ Hamiltonians at the same known local term and put $t=\beta R$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{ht}
For these $2$ exchanges,
$$\|y-y'\|_2\ \ge\ \beta\left[\delta e^{-t}-\gamma\sqrt{L/2}\,(e^t-1)\right]\|J-J'\|_F$$
Thus the fixed-diagonal rank criterion suffices whenever the bracket is positive, including sufficiently small $\beta$ on bounded coupling sets.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
On traceless self-adjoint observables with inner product $\tau_N(VW)$, denote by $K_\rho$ the self-adjoint operator for the real thermal covariance form given by the integral in Section~\ref{frame}, without the prefactor $\beta$. Along the segment the bounds on the extreme Gibbs eigenvalues give
$$e^{-t}I\le K_\rho\le e^t I$$
For the lower bound apply thermal centering and the minimum eigenvalue estimate. For the upper bound the covariance subtracts the square of the thermal mean from the uncentered integral, whose weights are at most $d_0^{-N}e^t$. Consequently $\|K_\rho-I\|\le e^t-1$.

Using the normalized trace identity and integrating in the pair direction $A=J'-J$ gives
$$\|\Delta C_{\rm off}\|_F\ge\beta e^{-t}\|A\|_F$$
Also $V_{M'}$ and $V_A$ are orthogonal under $\tau_N$ for every test matrix $M'$. Their cross covariance is bounded by $(e^t-1)\sqrt{N}\gamma\|M'\|_F\|A\|_F/\sqrt2$.

Differentiating the expectation of $V_{M'}$ and integrating now gives
$$\sqrt N\,\|\Delta D\|_F\le \beta(e^t-1)\gamma\|A\|_F/\sqrt2$$
A change in $D$ contributes a repeated value $v^*\Delta Dv$ at each detector of polarization $v$. Its total Euclidean norm is bounded by $\sqrt{NL}\|\Delta D\|_F$. Apply the reverse triangle inequality to the off-site and on-site contributions to obtain the claim.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (7.6,0);
\node[anchor=east] at (-0.025,0) {$-2$};
\draw[black!17] (0,0.8) to (7.6,0.8);
\node[anchor=east] at (-0.025,0.8) {$-1$};
\draw[black!17] (0,1.6) to (7.6,1.6);
\node[anchor=east] at (-0.025,1.6) {$0$};
\draw[black!17] (0,2.4) to (7.6,2.4);
\node[anchor=east] at (-0.025,2.4) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (1.9,0) to (1.9,-0.065);
\node[anchor=north] at (1.9,-0.07) {$0.2$};
\draw[black!55] (3.8,0) to (3.8,-0.065);
\node[anchor=north] at (3.8,-0.07) {$0.4$};
\draw[black!55] (5.7,0) to (5.7,-0.065);
\node[anchor=north] at (5.7,-0.07) {$0.6$};
\draw[black!55] (7.6,0) to (7.6,-0.065);
\node[anchor=north] at (7.6,-0.07) {$0.8$};
\draw[black!55] (0,0) to (7.6,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (7.62,0) {$t$};
\draw[black!55] (0,1.6) to (7.6,1.6);
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.4) (0.076,2.3904) (0.152,2.3809) (0.228,2.3713) (0.304,2.3618) (0.38,2.3523) (0.456,2.3428) (0.532,2.3334) (0.608,2.324) (0.684,2.3146) (0.76,2.3052) (0.836,2.2958) (0.912,2.2865) (0.988,2.2771) (1.064,2.2678) (1.14,2.2585) (1.216,2.2493) (1.292,2.24) (1.368,2.2308) (1.444,2.2215) (1.52,2.2123) (1.596,2.2031) (1.672,2.1939) (1.748,2.1847) (1.824,2.1756) (1.9,2.1664) (1.976,2.1573) (2.052,2.1481) (2.128,2.139) (2.204,2.1299) (2.28,2.1208) (2.356,2.1117) (2.432,2.1026) (2.508,2.0935) (2.584,2.0844) (2.66,2.0754) (2.736,2.0663) (2.812,2.0572) (2.888,2.0482) (2.964,2.0391) (3.04,2.0301) (3.116,2.021) (3.192,2.012) (3.268,2.0029) (3.344,1.9939) (3.42,1.9848) (3.496,1.9758) (3.572,1.9667) (3.648,1.9576) (3.724,1.9486) (3.8,1.9395) (3.876,1.9305) (3.952,1.9214) (4.028,1.9123) (4.104,1.9032) (4.18,1.8941) (4.256,1.8851) (4.332,1.876) (4.408,1.8668) (4.484,1.8577) (4.56,1.8486) (4.636,1.8395) (4.712,1.8303) (4.788,1.8212) (4.864,1.812) (4.94,1.8028) (5.016,1.7936) (5.092,1.7844) (5.168,1.7752) (5.244,1.7659) (5.32,1.7567) (5.396,1.7474) (5.472,1.7382) (5.548,1.7289) (5.624,1.7195) (5.7,1.7102) (5.776,1.7008) (5.852,1.6915) (5.928,1.6821) (6.004,1.6727) (6.08,1.6632) (6.156,1.6538) (6.232,1.6443) (6.308,1.6348) (6.384,1.6253) (6.46,1.6157) (6.536,1.6062) (6.612,1.5966) (6.688,1.587) (6.764,1.5773) (6.84,1.5676) (6.916,1.5579) (6.992,1.5482) (7.068,1.5384) (7.144,1.5286) (7.22,1.5188) (7.296,1.509) (7.372,1.4991) (7.448,1.4892) (7.524,1.4792) (7.6,1.4692)};
\draw[glowblue,line width=1.1pt] (8.25,1.86) to (8.92,1.86);
\node[anchor=west] at (9.05,1.86) {$\gamma\sqrt{L/2}/\delta=0.5$};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,2.4) (0.076,2.3872) (0.152,2.3744) (0.228,2.3616) (0.304,2.3488) (0.38,2.336) (0.456,2.3232) (0.532,2.3104) (0.608,2.2975) (0.684,2.2847) (0.76,2.2719) (0.836,2.259) (0.912,2.2462) (0.988,2.2333) (1.064,2.2204) (1.14,2.2075) (1.216,2.1946) (1.292,2.1817) (1.368,2.1688) (1.444,2.1559) (1.52,2.1429) (1.596,2.1299) (1.672,2.1169) (1.748,2.1039) (1.824,2.0909) (1.9,2.0779) (1.976,2.0648) (2.052,2.0517) (2.128,2.0386) (2.204,2.0255) (2.28,2.0123) (2.356,1.9991) (2.432,1.9859) (2.508,1.9727) (2.584,1.9594) (2.66,1.9461) (2.736,1.9328) (2.812,1.9195) (2.888,1.9061) (2.964,1.8927) (3.04,1.8792) (3.116,1.8657) (3.192,1.8522) (3.268,1.8387) (3.344,1.8251) (3.42,1.8115) (3.496,1.7978) (3.572,1.7841) (3.648,1.7704) (3.724,1.7566) (3.8,1.7428) (3.876,1.7289) (3.952,1.715) (4.028,1.7011) (4.104,1.6871) (4.18,1.6731) (4.256,1.659) (4.332,1.6449) (4.408,1.6307) (4.484,1.6164) (4.56,1.6022) (4.636,1.5878) (4.712,1.5735) (4.788,1.559) (4.864,1.5445) (4.94,1.53) (5.016,1.5154) (5.092,1.5007) (5.168,1.486) (5.244,1.4713) (5.32,1.4564) (5.396,1.4415) (5.472,1.4266) (5.548,1.4116) (5.624,1.3965) (5.7,1.3814) (5.776,1.3661) (5.852,1.3509) (5.928,1.3355) (6.004,1.3201) (6.08,1.3046) (6.156,1.2891) (6.232,1.2735) (6.308,1.2578) (6.384,1.242) (6.46,1.2262) (6.536,1.2103) (6.612,1.1943) (6.688,1.1782) (6.764,1.1621) (6.84,1.1459) (6.916,1.1296) (6.992,1.1132) (7.068,1.0967) (7.144,1.0801) (7.22,1.0635) (7.296,1.0468) (7.372,1.03) (7.448,1.0131) (7.524,0.9961) (7.6,0.979)};
\draw[glowgold,line width=1.1pt] (8.25,1.32) to (8.92,1.32);
\node[anchor=west] at (9.05,1.32) {$\gamma\sqrt{L/2}/\delta=1$};
\draw[sea,line width=1.1pt] plot coordinates {(0,2.4) (0.076,2.3808) (0.152,2.3615) (0.228,2.3422) (0.304,2.3228) (0.38,2.3033) (0.456,2.2838) (0.532,2.2643) (0.608,2.2447) (0.684,2.225) (0.76,2.2052) (0.836,2.1854) (0.912,2.1656) (0.988,2.1456) (1.064,2.1256) (1.14,2.1055) (1.216,2.0854) (1.292,2.0652) (1.368,2.0449) (1.444,2.0245) (1.52,2.0041) (1.596,1.9836) (1.672,1.963) (1.748,1.9423) (1.824,1.9216) (1.9,1.9007) (1.976,1.8798) (2.052,1.8588) (2.128,1.8377) (2.204,1.8166) (2.28,1.7953) (2.356,1.774) (2.432,1.7525) (2.508,1.731) (2.584,1.7093) (2.66,1.6876) (2.736,1.6658) (2.812,1.6439) (2.888,1.6219) (2.964,1.5997) (3.04,1.5775) (3.116,1.5552) (3.192,1.5328) (3.268,1.5102) (3.344,1.4876) (3.42,1.4648) (3.496,1.4419) (3.572,1.419) (3.648,1.3959) (3.724,1.3727) (3.8,1.3493) (3.876,1.3259) (3.952,1.3023) (4.028,1.2786) (4.104,1.2548) (4.18,1.2309) (4.256,1.2068) (4.332,1.1827) (4.408,1.1583) (4.484,1.1339) (4.56,1.1093) (4.636,1.0846) (4.712,1.0597) (4.788,1.0348) (4.864,1.0096) (4.94,0.9844) (5.016,0.959) (5.092,0.9334) (5.168,0.9077) (5.244,0.8819) (5.32,0.8559) (5.396,0.8298) (5.472,0.8035) (5.548,0.777) (5.624,0.7504) (5.7,0.7237) (5.776,0.6967) (5.852,0.6697) (5.928,0.6424) (6.004,0.615) (6.08,0.5875) (6.156,0.5597) (6.232,0.5318) (6.308,0.5038) (6.384,0.4755) (6.46,0.4471) (6.536,0.4185) (6.612,0.3897) (6.688,0.3608) (6.764,0.3316) (6.84,0.3023) (6.916,0.2728) (6.992,0.2431) (7.068,0.2132) (7.144,0.1832) (7.22,0.1529) (7.296,0.1224) (7.372,0.0918) (7.448,0.0609) (7.524,0.0299) (7.6,-0.0014)};
\draw[sea,line width=1.1pt] (8.25,0.78) to (8.92,0.78);
\node[anchor=west] at (9.05,0.78) {$\gamma\sqrt{L/2}/\delta=2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 42.}} The bracket in the thermal estimate in units of $\delta$. Its first zero limits the sufficient condition for the inverse.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The bound of Proposition~\ref{ht} can deteriorate with the volume. With complete blocks the pressure argument gives uniqueness for all $T>0$. With losses there is still a local result at every positive temperature.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Weak exchange]
Assume that the known single-site Gibbs state at temperature $T>0$ has zero mean for each $S^i$. If $\delta>0$, then the surviving readings determine the exchange in a neighborhood of zero with a Lipschitz inverse.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
At zero exchange the Gibbs state is a product. In the derivative of an on-site expectation against a pair direction, at least one endpoint has a single spin insertion. Cyclicity of its local trace reduces that factor to its zero mean, also in the integral formula for the derivative. The centering term vanishes for the same reason. Thus the on-site derivative is zero.

The off-site derivative is injective by strict positivity of the pair Hessian. Its image lies in the space tested by $\delta$. Hence the measured derivative has a linear left inverse. Compose with this left inverse and apply the inverse function theorem, shrinking the neighborhood to bound the derivative of the inverse.
\end{proof}

A fixed anisotropy can nevertheless destroy global identification. On $\mathbb Z_3$, keep both nonconstant Fourier sectors in full and erase the constant one. With fixed on-site moments this would determine every missing entry by summation. The program \texttt{vector.py} detects changes of sign of the Jacobian determinant in the $9$-parameter oriented spin model. A restriction to $2$ parameters allows a direct proof.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Spin one with known anisotropy]
Let $J_i$ be the spin-one generators and $S^i=\sqrt{3/2}\,J_i$. At $T=1$ take local energy $5J_3^2$ on each of $3$ sites. There exist arbitrarily close distinct exchanges of the form $\operatorname{diag}(a,a,b)$, the same on every pair in the $S^i$ coordinates, giving identical nonconstant Fourier blocks.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
In the product eigenbasis of $J_3$ put
$$U=\sum_x J_{3x}^2,\quad V=\sum_{x<y}(J_{1x}J_{1y}+J_{2x}J_{2y}),\quad W=\sum_{x<y}J_{3x}J_{3y}$$
so $H=5U-3(aV+bW)/2$. The states are indexed by $s\in\{-1,0,1\}^3$. The operators $U,W$ are diagonal, and $V_{st}$ is $1$ when $s-t$ is a permutation of $(-1,0,1)$ and zero otherwise. Indeed the raising and lowering entries are $\sqrt2$, and the transverse interaction has a factor $1/2$ in these coordinates.

Site permutations and rotations about the third axis make both nonconstant blocks equal to $\operatorname{diag}(f,f,g)$. A nonconstant character gives the difference between the on-site and off-site values. Using $\sum_iJ_i^2=2I$ and the normalization of the $S^i$ gives
$$f=\frac14\langle6I-U-V\rangle,\qquad g=\frac12\langle U-W\rangle$$
where the averages use $e^{-H}$. Write $F=(f,g)$. We claim that
$$186<10^6\det DF(0,0)<187,\qquad -1399<10^6\det DF(1,1)<-1398$$
and give the rational calculation to certify both signs.

At either point the maximum absolute row sum is at most $20$ for $H$ and $9$ for each derivative. For $E_{129}=I$ use the recursion
$$E_j=I-HE_{j+1}/j,\qquad \partial E_j=-((\partial H)E_{j+1}+H\partial E_{j+1})/j$$
down to $j=1$, starting with zero derivatives. This evaluates the Taylor polynomial of degree $128$ and its first derivatives without interchanging factors. For each of the $3$ quantities the omitted tail in row sum norm is bounded by
$$\frac{9\cdot20^{128}}{128!(1-20/129)}$$
since a differentiated power of degree $n$ has $n$ possible insertion positions. Taking traces against $I,6I-U-V,U-W$ multiplies the error by at most $27\cdot12$, leaving less than $10^{-30}$.

Denote the $3$ traces by $Z,P,Q$. Enclose the computed traces and derivatives in rational intervals of radius $10^{-30}$. With subscripts denoting derivatives, the expression evaluated is
$$\det DF=\frac{(ZP_a-PZ_a)(ZQ_b-QZ_b)-(ZP_b-PZ_b)(ZQ_a-QZ_a)}{8Z^4}$$
where both lower endpoints for $Z$ are positive. Interval multiplication by taking the extreme endpoint products gives the stated inequalities. The short program \texttt{spin\_one.py} implements this integer recursion and rational comparison.

Finally take $x$ on the segment from $(0,0)$ to $(1,1)$. For small $\varepsilon>0$ consider the closed curve
$$u\longmapsto F(x+\varepsilon u)-F(x),\qquad u\in\mathbb R^2,\quad \|u\|=1$$
at each $x$. At the endpoints its winding numbers about zero are $1$ and $-1$, since division by $\varepsilon$ gives uniform convergence there to the respective invertible linear maps on the circle. If the curves avoided zero throughout the segment the winding number would be constant. Thus some pair at distance $\varepsilon$ gives identical blocks.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (9,0);
\node[anchor=east] at (-0.025,0) {$-1500$};
\draw[black!17] (0,0.6) to (9,0.6);
\node[anchor=east] at (-0.025,0.6) {$-1000$};
\draw[black!17] (0,1.2) to (9,1.2);
\node[anchor=east] at (-0.025,1.2) {$-500$};
\draw[black!17] (0,1.8) to (9,1.8);
\node[anchor=east] at (-0.025,1.8) {$0$};
\draw[black!17] (0,2.4) to (9,2.4);
\node[anchor=east] at (-0.025,2.4) {$500$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.25,0) to (2.25,-0.065);
\node[anchor=north] at (2.25,-0.07) {$0.25$};
\draw[black!55] (4.5,0) to (4.5,-0.065);
\node[anchor=north] at (4.5,-0.07) {$0.5$};
\draw[black!55] (6.75,0) to (6.75,-0.065);
\node[anchor=north] at (6.75,-0.07) {$0.75$};
\draw[black!55] (9,0) to (9,-0.065);
\node[anchor=north] at (9,-0.07) {$1$};
\draw[black!55] (0,0) to (9,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (9.02,0) {$a=b$};
\draw[black!55] (0,1.8) to (9,1.8);
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.0232) (0.09,2.019) (0.18,2.014) (0.27,2.0082) (0.36,2.0017) (0.45,1.9943) (0.54,1.9861) (0.63,1.9771) (0.72,1.9672) (0.81,1.9564) (0.9,1.9448) (0.99,1.9322) (1.08,1.9187) (1.17,1.9042) (1.26,1.8889) (1.35,1.8725) (1.44,1.8553) (1.53,1.837) (1.62,1.8179) (1.71,1.7978) (1.8,1.7767) (1.89,1.7548) (1.98,1.7319) (2.07,1.7081) (2.16,1.6834) (2.25,1.6579) (2.34,1.6315) (2.43,1.6043) (2.52,1.5763) (2.61,1.5476) (2.7,1.5181) (2.79,1.4879) (2.88,1.4571) (2.97,1.4256) (3.06,1.3936) (3.15,1.361) (3.24,1.3279) (3.33,1.2944) (3.42,1.2605) (3.51,1.2262) (3.6,1.1916) (3.69,1.1567) (3.78,1.1216) (3.87,1.0864) (3.96,1.0511) (4.05,1.0157) (4.14,0.9803) (4.23,0.945) (4.32,0.9099) (4.41,0.8748) (4.5,0.84) (4.59,0.8055) (4.68,0.7713) (4.77,0.7375) (4.86,0.7041) (4.95,0.6711) (5.04,0.6387) (5.13,0.6069) (5.22,0.5757) (5.31,0.5451) (5.4,0.5153) (5.49,0.4862) (5.58,0.4578) (5.67,0.4303) (5.76,0.4036) (5.85,0.3778) (5.94,0.3529) (6.03,0.329) (6.12,0.306) (6.21,0.284) (6.3,0.263) (6.39,0.2431) (6.48,0.2242) (6.57,0.2063) (6.66,0.1895) (6.75,0.1738) (6.84,0.1592) (6.93,0.1457) (7.02,0.1333) (7.11,0.1219) (7.2,0.1117) (7.29,0.1026) (7.38,0.0946) (7.47,0.0876) (7.56,0.0817) (7.65,0.0769) (7.74,0.0732) (7.83,0.0705) (7.92,0.0688) (8.01,0.0681) (8.1,0.0685) (8.19,0.0698) (8.28,0.0721) (8.37,0.0753) (8.46,0.0794) (8.55,0.0844) (8.64,0.0903) (8.73,0.0971) (8.82,0.1047) (8.91,0.113) (9,0.1222)};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 43.}} The scaled determinant $10^6\det DF$ along the diagonal. The intervening curve comes from diagonalizing the $27$-state Hamiltonian. Only the signs at the endpoints are used in the proof.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

In this example the isolated site has zero spin means, so local recovery at the origin and failure of global recovery hold for the same measurement. The determinant test locates a change of orientation. It does not give a sharp temperature threshold for the quantum model.

\section{Temperature and the constant reading}

We return to scalar exchange to examine the assumption $S^2=I$. Take $X=\mathbb Z_3$, $S=\operatorname{diag}(1,0,-1)$ and a known $\Delta>0$. Use the Hamiltonian
$$H_J=\Delta\sum_x S_x^2-J\sum_{x<y}S_xS_y$$
at temperature $T=\beta^{-1}$. Denote the constant reading by $y_0$ and the common value at the other $2$ characters by $y_1$.

The distinction between the two types of detector now has a simple physical interpretation. In the configuration $(1,1,1)$ the entire intensity is in the constant mode. In $(1,0,-1)$ this mode is dark while the other $2$ have intensity one each. Occupying a spin costs energy $\Delta$, so that cooling generally changes the relative weight of these configurations even at fixed $J$.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Configuration} & \textcolor{glowblue}{Energy} & \textcolor{glowblue}{Constant intensity} & \textcolor{glowblue}{Each other intensity}\\
\hline
$(0,0,0)$ & $0$ & $0$ & $0$\\
\hline
$(1,0,0)$ & $\Delta$ & $1/3$ & $1/3$\\
\hline
$(1,0,-1)$ & $2\Delta+J$ & $0$ & $1$\\
\hline
$(1,1,0)$ & $2\Delta-J$ & $4/3$ & $1/3$\\
\hline
$(1,1,-1)$ & $3\Delta+J$ & $1/3$ & $4/3$\\
\hline
$(1,1,1)$ & $3\Delta-3J$ & $3$ & $0$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 18.}} Triangle configurations up to permutations and spin reversal. The sum of the $3$ intensities counts occupied sites.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[A temperature threshold on the triangle]
The value $y_0$ determines $J$ at every $T>0$. The value $y_1$ determines $J$ for all real couplings if and only if $T\ge T_c$, where
$$T_c=\frac{\Delta}{\log(1/q_c)},\qquad 768q_c^4+640q_c^3+96q_c^2=1$$
with $q_c>0$. Numerically $q_c\simeq0.080898$ and $T_c/\Delta\simeq0.397683$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Put $q=e^{-\Delta/T}$ and $z=e^{J/T}$. For a configuration $s$ write $m=\sum_x s_x$, $u=\sum_x s_x^2$ and $k=(m^2-u)/2$. Its weight is $q^uz^k$. The $2$ readings are the averages of $m^2/3$ and $(u-m^2/3)/2$. Grouping the $27$ configurations by $k=-1,0,1,3$ gives
$$\begin{aligned}
D&=6q^2(1+q)+(6q+1)z+6q^2z^2+2q^3z^4,\\
D y_0&=2q(q^2+z+4qz^2+3q^2z^4),\\
D y_1&=2q(4q^2+3q+z+qz^2)
\end{aligned}$$
where $D$ is $z$ times the partition function. For $y_0$ the ratios of the corresponding coefficients are
$$\frac{q}{3(1+q)},\qquad\frac{2q}{1+6q},\qquad\frac43,\qquad 3$$
in strictly increasing order. The derivative in $\log z$ is the covariance of these ratios with $k$, hence positive by pairing terms of different degrees.

For the other reading $D^2\partial_z y_1=-2q^2(2qz+1)P(q,z)$, where
$$\begin{aligned}
P(q,z)={}&3-z^2+2q(z^3-3z+8)\\
&+2q^2(z^4+6z^2-4z+9)+16q^3z^2
\end{aligned}$$
is strictly increasing in $q$ for every $z\ge0$. Indeed the cubic in parentheses has minimum $6$ there, and the quadratic part $6z^2-4z+9$ is positive. We have $P(2/25,3)=-1198/15625$. At $q=1/10$ and $x=z-2$ we have
$$250P(1/10,z)=5x^2(x+2)(x+16)+44x^2-274x+471>0$$
for $x\ge-2$, since the last quadratic has negative discriminant.

On the closed interval of these $2$ values of $q$, the minimum over $z\ge0$ is continuous, since the quartic tends uniformly to infinity. It passes through zero at a positive multiple root, as $P(q,0)>0$. Direct expansion gives the discriminant in $z$ as
$$48q^2(2q+1)^6(16q^4-24q^2+20q-3)(768q^4+640q^3+96q^2-1)$$
where the first quartic is negative throughout this interval. The last factor has exactly one positive zero. Thus below $q_c$ the derivative of $y_1$ takes both signs. At and above $q_c$ the derivative is negative except at isolated points, which proves strict decrease.
\end{proof}

The loss can give several positive exchanges with the same data. At $q=1/20$ the equation $y_1=361/4071$ reduces to
$$(z-3)(361z^3+1083z^2-56511z+79267)=0$$
with solutions in $(1,2)$, at $3$ and in $(10,11)$ by the endpoint signs. The program \texttt{triangle.py} verifies the identities and counts the roots using rational arithmetic.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0.1) to (11,0.1);
\node[anchor=east] at (-0.025,0.1) {$0.087$};
\draw[black!17] (0,1.1) to (11,1.1);
\node[anchor=east] at (-0.025,1.1) {$0.089$};
\draw[black!17] (0,2.1) to (11,2.1);
\node[anchor=east] at (-0.025,2.1) {$0.091$};
\draw[black!17] (0,3.1) to (11,3.1);
\node[anchor=east] at (-0.025,3.1) {$0.093$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$1$};
\draw[black!55] (2.2,0) to (2.2,-0.065);
\node[anchor=north] at (2.2,-0.07) {$3$};
\draw[black!55] (4.4,0) to (4.4,-0.065);
\node[anchor=north] at (4.4,-0.07) {$5$};
\draw[black!55] (6.6,0) to (6.6,-0.065);
\node[anchor=north] at (6.6,-0.07) {$7$};
\draw[black!55] (8.8,0) to (8.8,-0.065);
\node[anchor=north] at (8.8,-0.07) {$9$};
\draw[black!55] (11,0) to (11,-0.065);
\node[anchor=north] at (11,-0.07) {$11$};
\draw[black!55] (0,0) to (11,0);
\draw[black!55] (0,0) to (0,3.1);
\node[anchor=west] at (11.02,0) {$z$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.0545) (0.0615,1.8398) (0.1229,1.654) (0.1844,1.4931) (0.2458,1.3535) (0.3073,1.2325) (0.3687,1.1277) (0.4302,1.0372) (0.4916,0.9593) (0.5531,0.8924) (0.6145,0.8355) (0.676,0.7874) (0.7374,0.7473) (0.7989,0.7142) (0.8603,0.6875) (0.9218,0.6666) (0.9832,0.651) (1.0447,0.6401) (1.1061,0.6335) (1.1676,0.6308) (1.2291,0.6317) (1.2905,0.6358) (1.352,0.643) (1.4134,0.6528) (1.4749,0.6651) (1.5363,0.6797) (1.5978,0.6963) (1.6592,0.7149) (1.7207,0.7352) (1.7821,0.757) (1.8436,0.7803) (1.905,0.805) (1.9665,0.8308) (2.0279,0.8577) (2.0894,0.8856) (2.1508,0.9144) (2.2123,0.944) (2.2737,0.9743) (2.3352,1.0052) (2.3966,1.0368) (2.4581,1.0688) (2.5196,1.1013) (2.581,1.1341) (2.6425,1.1673) (2.7039,1.2007) (2.7654,1.2344) (2.8268,1.2682) (2.8883,1.3021) (2.9497,1.3361) (3.0112,1.3702) (3.0726,1.4042) (3.1341,1.4382) (3.1955,1.4722) (3.257,1.506) (3.3184,1.5397) (3.3799,1.5732) (3.4413,1.6065) (3.5028,1.6395) (3.5642,1.6723) (3.6257,1.7049) (3.6872,1.7371) (3.7486,1.7689) (3.8101,1.8004) (3.8715,1.8316) (3.933,1.8623) (3.9944,1.8926) (4.0559,1.9224) (4.1173,1.9518) (4.1788,1.9807) (4.2402,2.009) (4.3017,2.0369) (4.3631,2.0642) (4.4246,2.091) (4.486,2.1172) (4.5475,2.1428) (4.6089,2.1678) (4.6704,2.1921) (4.7318,2.2159) (4.7933,2.239) (4.8547,2.2614) (4.9162,2.2831) (4.9777,2.3042) (5.0391,2.3246) (5.1006,2.3442) (5.162,2.3632) (5.2235,2.3814) (5.2849,2.3988) (5.3464,2.4155) (5.4078,2.4314) (5.4693,2.4466) (5.5307,2.4609) (5.5922,2.4745) (5.6536,2.4873) (5.7151,2.4992) (5.7765,2.5104) (5.838,2.5206) (5.8994,2.5301) (5.9609,2.5387) (6.0223,2.5465) (6.0838,2.5534) (6.1453,2.5594) (6.2067,2.5646) (6.2682,2.5688) (6.3296,2.5722) (6.3911,2.5747) (6.4525,2.5763) (6.514,2.577) (6.5754,2.5768) (6.6369,2.5757) (6.6983,2.5736) (6.7598,2.5706) (6.8212,2.5667) (6.8827,2.5619) (6.9441,2.5561) (7.0056,2.5494) (7.067,2.5418) (7.1285,2.5332) (7.1899,2.5236) (7.2514,2.5131) (7.3128,2.5017) (7.3743,2.4892) (7.4358,2.4759) (7.4972,2.4615) (7.5587,2.4462) (7.6201,2.43) (7.6816,2.4127) (7.743,2.3945) (7.8045,2.3754) (7.8659,2.3552) (7.9274,2.3341) (7.9888,2.312) (8.0503,2.289) (8.1117,2.265) (8.1732,2.24) (8.2346,2.214) (8.2961,2.1871) (8.3575,2.1592) (8.419,2.1303) (8.4804,2.1005) (8.5419,2.0697) (8.6034,2.0379) (8.6648,2.0052) (8.7263,1.9715) (8.7877,1.9368) (8.8492,1.9012) (8.9106,1.8646) (8.9721,1.8271) (9.0335,1.7886) (9.095,1.7492) (9.1564,1.7089) (9.2179,1.6676) (9.2793,1.6253) (9.3408,1.5822) (9.4022,1.5381) (9.4637,1.493) (9.5251,1.4471) (9.5866,1.4002) (9.648,1.3524) (9.7095,1.3037) (9.7709,1.2541) (9.8324,1.2036) (9.8939,1.1522) (9.9553,1.0999) (10.0168,1.0467) (10.0782,0.9926) (10.1397,0.9376) (10.2011,0.8818) (10.2626,0.8251) (10.324,0.7676) (10.3855,0.7092) (10.4469,0.6499) (10.5084,0.5898) (10.5698,0.5289) (10.6313,0.4671) (10.6927,0.4045) (10.7542,0.3411) (10.8156,0.2769) (10.8771,0.2118) (10.9385,0.146) (11,0.0794)};
\draw[glowgold,dashed,line width=.9pt] (0,0.938) to (11,0.938);
\filldraw[glowgold] (2.2,0.938) circle (0.09);
\filldraw[glowgold] (10.1393,0.938) circle (0.09);
\filldraw[glowgold] (0.5102,0.938) circle (0.09);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 44.}} Three positive exchanges for a single intensity. At $q=1/20$ the line $y_1=361/4071$ cuts the curve near $z=1.464$, at $3$ and near $10.218$, with $z=e^{J/T}$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{The threshold in arbitrary order.} Take the same Hamiltonian on $N\ge3$ sites, with the same exchange $J$ on every pair. In any quotient basis the reading at the constant vector is $E(m^2)/N$ and the remaining readings coincide, by permutation symmetry. With $t=J/T$ and $q=e^{-\Delta/T}$ their common value is
$$y(t)=\frac12E(s_1-s_2)^2=E\frac{Nu-m^2}{N(N-1)},\qquad m=\sum_xs_x,\qquad u=\sum_xs_x^2$$
where the weight is $q^u\exp(t(m^2-u)/2)$. In particular
$$-2N(N-1)y'(t)=\operatorname{Cov}(m^2-u,m^2-Nu)$$
so recovery after losing the constant vector leads to a covariance inequality.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[black!30] (4.98,0) circle (0.055);
\filldraw[glowblue] (4.15,0.47) circle (0.0751);
\filldraw[glowblue] (5.81,0.47) circle (0.0751);
\filldraw[glowblue] (3.32,0.94) circle (0.0872);
\filldraw[glowblue] (4.98,0.94) circle (0.1033);
\filldraw[glowblue] (6.64,0.94) circle (0.0872);
\filldraw[glowblue] (2.49,1.41) circle (0.0912);
\filldraw[glowblue] (4.15,1.41) circle (0.1235);
\filldraw[glowblue] (5.81,1.41) circle (0.1235);
\filldraw[glowblue] (7.47,1.41) circle (0.0912);
\filldraw[glowblue] (1.66,1.88) circle (0.0872);
\filldraw[glowblue] (3.32,1.88) circle (0.1356);
\filldraw[glowblue] (4.98,1.88) circle (0.1517);
\filldraw[glowblue] (6.64,1.88) circle (0.1356);
\filldraw[glowblue] (8.3,1.88) circle (0.0872);
\filldraw[glowblue] (0.83,2.35) circle (0.0751);
\filldraw[glowblue] (2.49,2.35) circle (0.1396);
\filldraw[glowblue] (4.15,2.35) circle (0.1718);
\filldraw[glowblue] (5.81,2.35) circle (0.1718);
\filldraw[glowblue] (7.47,2.35) circle (0.1396);
\filldraw[glowblue] (9.13,2.35) circle (0.0751);
\filldraw[black!30] (0,2.82) circle (0.055);
\filldraw[glowblue] (1.66,2.82) circle (0.1356);
\filldraw[glowblue] (3.32,2.82) circle (0.1839);
\filldraw[glowblue] (4.98,2.82) circle (0.2);
\filldraw[glowblue] (6.64,2.82) circle (0.1839);
\filldraw[glowblue] (8.3,2.82) circle (0.1356);
\filldraw[black!30] (9.96,2.82) circle (0.055);
\node[] at (0,-0.4) {$-6$};
\node[] at (1.66,-0.4) {$-4$};
\node[] at (3.32,-0.4) {$-2$};
\node[] at (4.98,-0.4) {$0$};
\node[] at (6.64,-0.4) {$2$};
\node[] at (8.3,-0.4) {$4$};
\node[] at (9.96,-0.4) {$6$};
\node[] at (-0.48,0) {$0$};
\node[] at (-0.48,0.47) {$1$};
\node[] at (-0.48,0.94) {$2$};
\node[] at (-0.48,1.41) {$3$};
\node[] at (-0.48,1.88) {$4$};
\node[] at (-0.48,2.35) {$5$};
\node[] at (-0.48,2.82) {$6$};
\node[] at (-0.48,3.3) {$u$};
\node[] at (10.55,-0.4) {$m$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 45.}} Six sites. At fixed occupation $u$, the nonconstant intensity averaged over configurations of magnetization $m$ is largest near $m=0$. Larger dots indicate larger values. The empty and fully aligned configurations give zero.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Negative exchange]\label{trineg}
For every $q>0$ and $t\le0$ we have $y'(t)<0$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Condition on $u=k$. The sum $m$ has the law of a sum of $k$ independent fair signs tilted by $\exp(tm^2/2)$. Put $f(k)=E(m^2\mid u=k)$. We claim that
$$f(k+1)-f(k)\le1$$
for $0\le k<N$. Indeed take independent sums $a,b$ of lengths $k+1,k$ with the respective tilts. By joint sign reversal we can fix the extra sign in $a$ to be $+1$ without changing the mean of $a^2-b^2$. Pair the other signs of $a$ with those of $b$ and condition on the set of pairs that agree. Before tilting, $a+b$ and $a-b$ are now independent, each of the form $1+2Z$ with $Z$ a sum of fair signs, using the agreeing and disagreeing pairs respectively. The tilt factors as
$$\exp\left(\frac t4(a+b)^2\right)\exp\left(\frac t4(a-b)^2\right)$$
so independence persists. The tilted mean of $1+2Z$ is at most $1$ by pairing $Z=z$ with $Z=-z$. It is also at least $-1$. Indeed for any value $-v<-1$ the value $v-2$ has at least as much tilted mass. The corresponding values of $Z$ are $-(v+1)/2$ and $(v-3)/2$, of the same parity, and the latter is closer to zero. Both the binomial factor and the tilt favor the latter. Pairing about $-1$ gives the lower bound. Hence the conditional mean of $(a+b)(a-b)$ is at most $1$, proving the claim.

The conditional means $f(k)-k$ and $f(k)-Nk$ are therefore both decreasing in the weak sense. Their covariance is at least zero, by pairing $2$ independent copies of $k$. The remaining term in the covariance formula is $E\operatorname{Var}(m^2\mid u)$, strictly positive by the event $u=2$.
\end{proof}

For positive exchange write $r=qe^{-t/2}$, $a=2r$ and take
$$F(h)=1+a\cosh h,\qquad \psi_r(h)=\log F(h),\qquad G(h)=\psi_r'(h),\qquad p(h)=\psi_r''(h)$$
where primes on functions of $h$ denote field derivatives. If $\mu_t$ is the centered Gaussian law of variance $t$, the identity $\int e^{hm}d\mu_t(h)=e^{tm^2/2}$ gives a random field with law proportional to $F^N d\mu_t$. Given the field, all spins are independent with single site weights $re^{-h},1,re^h$. Thus $y(t)=E p(h)$ with expectation in this field law.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Derivative in a Gaussian field]\label{trider}
For $t>0$ we have
$$y'(t)=-E p^2+(N-1)E(Gp')+\frac{N(N-1)}2\operatorname{Cov}(p,G^2)$$
where all the functions are evaluated at the same field.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Differentiation of a Gaussian integral in $t$ acts on its integrand by $D=\partial_t+\frac12\partial_h^2$, by integration by parts. All derivatives here have at most exponential growth in $|h|$ locally in $t>0$. Since $DF=0$ we have
$$D(F^N)=\binom N2 F^N G^2,\qquad D\psi_r=-G^2/2,\qquad Dp=-p^2-Gp'$$
by the product rule and differentiation in $h$. Apply the same rule to the numerator $\int p F^N d\mu_t$ and differentiate the quotient.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (9,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,1.2) to (9,1.2);
\node[anchor=east] at (-0.025,1.2) {$0.25$};
\draw[black!17] (0,2.4) to (9,2.4);
\node[anchor=east] at (-0.025,2.4) {$0.5$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$-4$};
\draw[black!55] (2.25,0) to (2.25,-0.065);
\node[anchor=north] at (2.25,-0.07) {$-2$};
\draw[black!55] (4.5,0) to (4.5,-0.065);
\node[anchor=north] at (4.5,-0.07) {$0$};
\draw[black!55] (6.75,0) to (6.75,-0.065);
\node[anchor=north] at (6.75,-0.07) {$2$};
\draw[black!55] (9,0) to (9,-0.065);
\node[anchor=north] at (9,-0.07) {$4$};
\draw[black!55] (0,0) to (9,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (9.02,0) {$h$};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,0.6325) (0.09,0.6682) (0.18,0.7047) (0.27,0.7419) (0.36,0.7796) (0.45,0.8175) (0.54,0.8555) (0.63,0.8933) (0.72,0.9306) (0.81,0.9673) (0.9,1.0028) (0.99,1.0371) (1.08,1.0698) (1.17,1.1005) (1.26,1.129) (1.35,1.155) (1.44,1.1783) (1.53,1.1986) (1.62,1.2157) (1.71,1.2294) (1.8,1.2397) (1.89,1.2465) (1.98,1.2497) (2.07,1.2494) (2.16,1.2456) (2.25,1.2386) (2.34,1.2284) (2.43,1.2152) (2.52,1.1994) (2.61,1.1812) (2.7,1.1609) (2.79,1.1389) (2.88,1.1155) (2.97,1.091) (3.06,1.0659) (3.15,1.0403) (3.24,1.0148) (3.33,0.9896) (3.42,0.9649) (3.51,0.9412) (3.6,0.9187) (3.69,0.8976) (3.78,0.8781) (3.87,0.8605) (3.96,0.8449) (4.05,0.8314) (4.14,0.8202) (4.23,0.8114) (4.32,0.8051) (4.41,0.8013) (4.5,0.8) (4.59,0.8013) (4.68,0.8051) (4.77,0.8114) (4.86,0.8202) (4.95,0.8314) (5.04,0.8449) (5.13,0.8605) (5.22,0.8781) (5.31,0.8976) (5.4,0.9187) (5.49,0.9412) (5.58,0.9649) (5.67,0.9896) (5.76,1.0148) (5.85,1.0403) (5.94,1.0659) (6.03,1.091) (6.12,1.1155) (6.21,1.1389) (6.3,1.1609) (6.39,1.1812) (6.48,1.1994) (6.57,1.2152) (6.66,1.2284) (6.75,1.2386) (6.84,1.2456) (6.93,1.2494) (7.02,1.2497) (7.11,1.2465) (7.2,1.2397) (7.29,1.2294) (7.38,1.2157) (7.47,1.1986) (7.56,1.1783) (7.65,1.155) (7.74,1.129) (7.83,1.1005) (7.92,1.0698) (8.01,1.0371) (8.1,1.0028) (8.19,0.9673) (8.28,0.9306) (8.37,0.8933) (8.46,0.8555) (8.55,0.8175) (8.64,0.7796) (8.73,0.7419) (8.82,0.7047) (8.91,0.6682) (9,0.6325)};
\draw[glowgold,line width=1.1pt] (9.65,1.86) to (10.32,1.86);
\node[anchor=west] at (10.45,1.86) {$a=0.2$};
\draw[sea,line width=1.1pt] plot coordinates {(0,0.3108) (0.09,0.3334) (0.18,0.3573) (0.27,0.3827) (0.36,0.4094) (0.45,0.4377) (0.54,0.4675) (0.63,0.4987) (0.72,0.5315) (0.81,0.5657) (0.9,0.6014) (0.99,0.6385) (1.08,0.6769) (1.17,0.7166) (1.26,0.7575) (1.35,0.7993) (1.44,0.8421) (1.53,0.8856) (1.62,0.9295) (1.71,0.9738) (1.8,1.0182) (1.89,1.0624) (1.98,1.1062) (2.07,1.1493) (2.16,1.1914) (2.25,1.2323) (2.34,1.2718) (2.43,1.3095) (2.52,1.3452) (2.61,1.3788) (2.7,1.41) (2.79,1.4387) (2.88,1.4649) (2.97,1.4884) (3.06,1.5093) (3.15,1.5276) (3.24,1.5433) (3.33,1.5566) (3.42,1.5676) (3.51,1.5766) (3.6,1.5836) (3.69,1.589) (3.78,1.593) (3.87,1.5959) (3.96,1.5977) (4.05,1.5989) (4.14,1.5995) (4.23,1.5999) (4.32,1.6) (4.41,1.6) (4.5,1.6) (4.59,1.6) (4.68,1.6) (4.77,1.5999) (4.86,1.5995) (4.95,1.5989) (5.04,1.5977) (5.13,1.5959) (5.22,1.593) (5.31,1.589) (5.4,1.5836) (5.49,1.5766) (5.58,1.5676) (5.67,1.5566) (5.76,1.5433) (5.85,1.5276) (5.94,1.5093) (6.03,1.4884) (6.12,1.4649) (6.21,1.4387) (6.3,1.41) (6.39,1.3788) (6.48,1.3452) (6.57,1.3095) (6.66,1.2718) (6.75,1.2323) (6.84,1.1914) (6.93,1.1493) (7.02,1.1062) (7.11,1.0624) (7.2,1.0182) (7.29,0.9738) (7.38,0.9295) (7.47,0.8856) (7.56,0.8421) (7.65,0.7993) (7.74,0.7575) (7.83,0.7166) (7.92,0.6769) (8.01,0.6385) (8.1,0.6014) (8.19,0.5657) (8.28,0.5315) (8.37,0.4987) (8.46,0.4675) (8.55,0.4377) (8.64,0.4094) (8.73,0.3827) (8.82,0.3573) (8.91,0.3334) (9,0.3108)};
\draw[sea,line width=1.1pt] (9.65,1.32) to (10.32,1.32);
\node[anchor=west] at (10.45,1.32) {$a=0.5$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0.1696) (0.09,0.1831) (0.18,0.1977) (0.27,0.2135) (0.36,0.2304) (0.45,0.2485) (0.54,0.2681) (0.63,0.289) (0.72,0.3114) (0.81,0.3355) (0.9,0.3613) (0.99,0.3888) (1.08,0.4182) (1.17,0.4497) (1.26,0.4831) (1.35,0.5188) (1.44,0.5566) (1.53,0.5968) (1.62,0.6394) (1.71,0.6845) (1.8,0.732) (1.89,0.7821) (1.98,0.8348) (2.07,0.89) (2.16,0.9477) (2.25,1.0079) (2.34,1.0705) (2.43,1.1354) (2.52,1.2023) (2.61,1.2712) (2.7,1.3417) (2.79,1.4136) (2.88,1.4866) (2.97,1.5603) (3.06,1.6341) (3.15,1.7078) (3.24,1.7807) (3.33,1.8523) (3.42,1.9221) (3.51,1.9894) (3.6,2.0535) (3.69,2.114) (3.78,2.1701) (3.87,2.2213) (3.96,2.2669) (4.05,2.3065) (4.14,2.3396) (4.23,2.3658) (4.32,2.3847) (4.41,2.3962) (4.5,2.4) (4.59,2.3962) (4.68,2.3847) (4.77,2.3658) (4.86,2.3396) (4.95,2.3065) (5.04,2.2669) (5.13,2.2213) (5.22,2.1701) (5.31,2.114) (5.4,2.0535) (5.49,1.9894) (5.58,1.9221) (5.67,1.8523) (5.76,1.7807) (5.85,1.7078) (5.94,1.6341) (6.03,1.5603) (6.12,1.4866) (6.21,1.4136) (6.3,1.3417) (6.39,1.2712) (6.48,1.2023) (6.57,1.1354) (6.66,1.0705) (6.75,1.0079) (6.84,0.9477) (6.93,0.89) (7.02,0.8348) (7.11,0.7821) (7.2,0.732) (7.29,0.6845) (7.38,0.6394) (7.47,0.5968) (7.56,0.5566) (7.65,0.5188) (7.74,0.4831) (7.83,0.4497) (7.92,0.4182) (8.01,0.3888) (8.1,0.3613) (8.19,0.3355) (8.28,0.3114) (8.37,0.289) (8.46,0.2681) (8.55,0.2485) (8.64,0.2304) (8.73,0.2135) (8.82,0.1977) (8.91,0.1831) (9,0.1696)};
\draw[glowblue,line width=1.1pt] (9.65,0.78) to (10.32,0.78);
\node[anchor=west] at (10.45,0.78) {$a=1$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 46.}} Single-site variance $p(h)$ in the auxiliary field. The central maximum splits into two for $a<1/2$. This local effect competes with the averaging over fields.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

What distinguishes the value $q=1/4$ at a single site? The Griffiths-Hurst-Sherman inequality, abbreviated GHS, says in one variable that the magnetization is concave in a positive field. Equivalently, the variance decreases in the weak sense as the field increases from zero. For the even spin laws studied by Ellis, Monroe and Newman \cite{EMN,EN}, this sign condition is closely related to the response of the interacting system.

For a spin of values $-1,0,1$ and weights $q,1,q$ put $b=2q$. The third field derivative is
$$\frac{d^3}{dh^3}\log(1+b\cosh h)=\frac{b\sinh h\,(1-2b^2-b\cosh h)}{(1+b\cosh h)^3}$$
so the GHS sign holds for all $h>0$ exactly when $b\ge1/2$. Equivalently the zero state has mass at most $2/3$, or $T\ge\Delta/\log4$. The difficulty is that the Gaussian representation replaces $q$ by $qe^{-t/2}$, which eventually drops below $1/4$. We therefore have to control the signs after averaging over the field.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Uniform temperature bound]\label{trihigh}
For each $N\ge3$ the inequality
$$-y'(t)\ge y(t)^2\qquad(t\ge0)$$
holds if and only if $T\ge\Delta/\log4$. At these temperatures the nonconstant readings determine $J$ on the whole real line, with
$$|t_1-t_2|\le|1/y(t_1)-1/y(t_2)|$$
for $t_1,t_2\ge0$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Put $c=2q/(1+2q)$. For small positive $t$ we have
$$y'(t)+y(t)^2=(N-1)c^2(1-3c)t+O(t^2)$$
by Lemma~\ref{trider}. Indeed $E h^2=t+O(t^2)$ and $E h^4=O(t^2)$ by expanding $F^N$ into exponentials in the Gaussian integral. The variance of $p$ and its covariance with $G^2$ are both $O(t^2)$ by evenness and bounded second derivatives. The product $Gp'$ has leading term $c^2(1-3c)h^2$ with error $O(th^2+h^4)$ since $\psi_r^{(4)}(0)=\psi_r''(0)(1-3\psi_r''(0))$. This proves necessity.

Suppose now that $q\ge1/4$. For $N=3$ use $D,z$ from the triangle calculation. The polynomial $D^2(-y'-y^2)/(2q^2(z-1))$ in $z-1$ has degree $5$. Its coefficients of degrees $0,1,2$ are respectively
$$4(2q+1)^3(4q-1),\qquad (2q+1)^2(4q-1)(12q+5),\qquad (2q+1)(8q+1)(8q^2+6q-1)$$
and those of degrees $3,4,5$ are $4q^2(8q^2+21q+7),6q^2(4q+1),4q^3$ by expansion. All are at least zero, proving the bound.

For $N\ge4$ and $t>0$ put $x=e^t$, so $a=2q/\sqrt x\ge1/(2\sqrt x)$. With $u_1=\cosh h$ we have
$$G=\frac{a\sinh h}F,\qquad p=\frac{a(u_1+a)}{F^2},\qquad Gp'=\frac{a^2(u_1^2-1)(1-2a^2-au_1)}{F^4}$$
and the sign of $E(Gp')$ is the sign of the mean of $1-2a^2-au_1$ under $\mu_t$ weighted by $(u_1^2-1)F^{N-4}$. Dropping the increasing factor $F^{N-4}$ can only increase this mean. Under $\mu_t$ the first $3$ moments of $u_1$ are
$$m_1=\sqrt x,\qquad m_2=(x^2+1)/2,\qquad m_3=\sqrt x(x^4+3)/4$$
by Gaussian integration. Thus
$$2a^2+a\frac{m_3-m_1}{m_2-1}\ge\frac1{2x}+\frac{x^2+1}4\ge1$$
by $x^2+2/x\ge3$, proving that $E(Gp')\le0$.

For the covariance take $u_1=\cosh h_1,u_2=\cosh h_2$ with $h_1,h_2$ independent under $\mu_t$ and put $F_i=F(h_i)$. Upon taking differences of $p$ and $G^2$ at the $2$ fields, multiplying and clearing the denominators, the covariance has the sign of the mean of
$$1-2a^2-a^2u_1u_2-a^3(u_1+u_2)$$
under the weight
$$(u_1-u_2)^2L(u_1,u_2)(F_1F_2)^{N-4},\qquad L(u_1,u_2)=(1+a^2)(u_1+u_2)+2a(1+u_1u_2)$$
relative to the $2$ Gaussian laws. We can again drop the increasing factors $L(F_1F_2)^{N-4}$ for an upper bound.

Indeed order the variables so that $u_1>u_2$, and keep only the weight $(u_1-u_2)^2$ on the ordered region. Under this law increasing functions of the $2$ variables have covariance at least zero. To see this, condition on $u_2=v$. Increasing $v$ to $w$ tilts the conditional distribution of $u_1$ by the increasing function $((u_1-w)_+/(u_1-v))^2$, where $s_+=\max(s,0)$. Thus the conditional means of increasing functions increase with $v$. Apply the one-variable covariance inequality first conditionally and then to the $2$ conditional means. This proves the assertion, since all quantities used here are symmetric before ordering.

With the weight $(u_1-u_2)^2$ the means of $u_1u_2$ and $u_1+u_2$ are respectively
$$\frac{m_3m_1-m_2^2}{m_2-m_1^2}=\frac{x^3+x^2+x-1}2,\qquad \frac{m_3-m_2m_1}{m_2-m_1^2}=\frac{\sqrt x(x+1)^2}2$$
by expansion. At the smallest allowed $a=1/(2\sqrt x)$ the resulting upper bound for the mean is $-(x-1)^2(2x+7)/(16x)$. It decreases with $a$, proving the covariance estimate. Lemma~\ref{trider} now gives $-y'(t)\ge E p^2\ge y(t)^2$. Integrating the derivative of $1/y$ gives the estimate, and Lemma~\ref{trineg} completes the proof of injectivity.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (9,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.8) to (9,0.8);
\node[anchor=east] at (-0.025,0.8) {$0.1$};
\draw[black!17] (0,1.6) to (9,1.6);
\node[anchor=east] at (-0.025,1.6) {$0.2$};
\draw[black!17] (0,2.4) to (9,2.4);
\node[anchor=east] at (-0.025,2.4) {$0.3$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (3,0) to (3,-0.065);
\node[anchor=north] at (3,-0.07) {$1$};
\draw[black!55] (6,0) to (6,-0.065);
\node[anchor=north] at (6,-0.07) {$2$};
\draw[black!55] (9,0) to (9,-0.065);
\node[anchor=north] at (9,-0.07) {$3$};
\draw[black!55] (0,0) to (9,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (9.02,0) {$Nt$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,-0) (0.09,0) (0.18,0) (0.27,0) (0.36,0) (0.45,0) (0.54,0) (0.63,0) (0.72,0) (0.81,0.0001) (0.9,0.0001) (0.99,0.0001) (1.08,0.0002) (1.17,0.0003) (1.26,0.0004) (1.35,0.0005) (1.44,0.0007) (1.53,0.0008) (1.62,0.0011) (1.71,0.0013) (1.8,0.0016) (1.89,0.002) (1.98,0.0024) (2.07,0.0029) (2.16,0.0035) (2.25,0.0041) (2.34,0.0049) (2.43,0.0057) (2.52,0.0066) (2.61,0.0077) (2.7,0.0089) (2.79,0.0102) (2.88,0.0116) (2.97,0.0132) (3.06,0.015) (3.15,0.017) (3.24,0.0192) (3.33,0.0215) (3.42,0.0241) (3.51,0.0269) (3.6,0.03) (3.69,0.0333) (3.78,0.037) (3.87,0.0409) (3.96,0.0451) (4.05,0.0497) (4.14,0.0547) (4.23,0.06) (4.32,0.0657) (4.41,0.0718) (4.5,0.0784) (4.59,0.0854) (4.68,0.093) (4.77,0.101) (4.86,0.1096) (4.95,0.1187) (5.04,0.1285) (5.13,0.1388) (5.22,0.1498) (5.31,0.1615) (5.4,0.1739) (5.49,0.1871) (5.58,0.201) (5.67,0.2157) (5.76,0.2313) (5.85,0.2478) (5.94,0.2651) (6.03,0.2835) (6.12,0.3028) (6.21,0.3232) (6.3,0.3446) (6.39,0.3672) (6.48,0.391) (6.57,0.4159) (6.66,0.4422) (6.75,0.4697) (6.84,0.4986) (6.93,0.5289) (7.02,0.5606) (7.11,0.5939) (7.2,0.6287) (7.29,0.6652) (7.38,0.7034) (7.47,0.7433) (7.56,0.785) (7.65,0.8286) (7.74,0.8741) (7.83,0.9216) (7.92,0.9712) (8.01,1.0229) (8.1,1.0769) (8.19,1.1331) (8.28,1.1917) (8.37,1.2527) (8.46,1.3162) (8.55,1.3824) (8.64,1.4512) (8.73,1.5228) (8.82,1.5972) (8.91,1.6745) (9,1.7549)};
\draw[glowblue,line width=1.1pt] (9.65,1.86) to (10.32,1.86);
\node[anchor=west] at (10.45,1.86) {$N=3$};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,-0) (0.09,0) (0.18,0) (0.27,0) (0.36,0) (0.45,0) (0.54,0) (0.63,0) (0.72,0) (0.81,0) (0.9,0) (0.99,0.0001) (1.08,0.0001) (1.17,0.0001) (1.26,0.0002) (1.35,0.0002) (1.44,0.0003) (1.53,0.0004) (1.62,0.0005) (1.71,0.0006) (1.8,0.0007) (1.89,0.0009) (1.98,0.0011) (2.07,0.0013) (2.16,0.0016) (2.25,0.0019) (2.34,0.0023) (2.43,0.0027) (2.52,0.0032) (2.61,0.0037) (2.7,0.0044) (2.79,0.005) (2.88,0.0058) (2.97,0.0067) (3.06,0.0077) (3.15,0.0087) (3.24,0.0099) (3.33,0.0113) (3.42,0.0128) (3.51,0.0144) (3.6,0.0162) (3.69,0.0182) (3.78,0.0204) (3.87,0.0228) (3.96,0.0254) (4.05,0.0283) (4.14,0.0314) (4.23,0.0348) (4.32,0.0386) (4.41,0.0426) (4.5,0.0471) (4.59,0.0519) (4.68,0.0571) (4.77,0.0627) (4.86,0.0688) (4.95,0.0754) (5.04,0.0826) (5.13,0.0903) (5.22,0.0987) (5.31,0.1077) (5.4,0.1173) (5.49,0.1278) (5.58,0.139) (5.67,0.1511) (5.76,0.1641) (5.85,0.178) (5.94,0.1929) (6.03,0.209) (6.12,0.2262) (6.21,0.2446) (6.3,0.2643) (6.39,0.2855) (6.48,0.3081) (6.57,0.3322) (6.66,0.3581) (6.75,0.3857) (6.84,0.4152) (6.93,0.4466) (7.02,0.4802) (7.11,0.516) (7.2,0.5542) (7.29,0.5948) (7.38,0.6382) (7.47,0.6843) (7.56,0.7334) (7.65,0.7857) (7.74,0.8413) (7.83,0.9004) (7.92,0.9633) (8.01,1.03) (8.1,1.101) (8.19,1.1763) (8.28,1.2562) (8.37,1.3411) (8.46,1.4311) (8.55,1.5265) (8.64,1.6277) (8.73,1.7349) (8.82,1.8485) (8.91,1.9688) (9,2.0961)};
\draw[glowgold,line width=1.1pt] (9.65,1.32) to (10.32,1.32);
\node[anchor=west] at (10.45,1.32) {$N=6$};
\draw[sea,line width=1.1pt] plot coordinates {(0,-0) (0.09,0) (0.18,0) (0.27,0) (0.36,0) (0.45,0) (0.54,0) (0.63,0) (0.72,0) (0.81,0) (0.9,0) (0.99,0) (1.08,0) (1.17,0) (1.26,0) (1.35,0) (1.44,0) (1.53,0) (1.62,0) (1.71,0.0001) (1.8,0.0001) (1.89,0.0001) (1.98,0.0001) (2.07,0.0001) (2.16,0.0002) (2.25,0.0002) (2.34,0.0002) (2.43,0.0003) (2.52,0.0003) (2.61,0.0004) (2.7,0.0004) (2.79,0.0005) (2.88,0.0006) (2.97,0.0007) (3.06,0.0008) (3.15,0.0009) (3.24,0.0011) (3.33,0.0012) (3.42,0.0014) (3.51,0.0016) (3.6,0.0018) (3.69,0.0021) (3.78,0.0023) (3.87,0.0027) (3.96,0.003) (4.05,0.0034) (4.14,0.0038) (4.23,0.0043) (4.32,0.0048) (4.41,0.0054) (4.5,0.006) (4.59,0.0068) (4.68,0.0076) (4.77,0.0084) (4.86,0.0094) (4.95,0.0105) (5.04,0.0117) (5.13,0.013) (5.22,0.0145) (5.31,0.0161) (5.4,0.0179) (5.49,0.0199) (5.58,0.0221) (5.67,0.0246) (5.76,0.0273) (5.85,0.0303) (5.94,0.0337) (6.03,0.0374) (6.12,0.0415) (6.21,0.0461) (6.3,0.0511) (6.39,0.0568) (6.48,0.0631) (6.57,0.0701) (6.66,0.0779) (6.75,0.0866) (6.84,0.0963) (6.93,0.1072) (7.02,0.1193) (7.11,0.133) (7.2,0.1482) (7.29,0.1654) (7.38,0.1847) (7.47,0.2064) (7.56,0.2308) (7.65,0.2584) (7.74,0.2895) (7.83,0.3248) (7.92,0.3646) (8.01,0.4098) (8.1,0.4611) (8.19,0.5193) (8.28,0.5856) (8.37,0.6609) (8.46,0.7468) (8.55,0.8446) (8.64,0.9562) (8.73,1.0834) (8.82,1.2286) (8.91,1.3942) (9,1.583)};
\draw[sea,line width=1.1pt] (9.65,0.78) to (10.32,0.78);
\node[anchor=west] at (10.45,0.78) {$N=24$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 47.}} The reciprocal intensity minus $3+t$ at $q=1/4$. The uniform bound makes this difference increasing. Here it is evaluated by summing the spin counts.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The temperature $\Delta/\log4$ is the tricritical temperature of the mean field Blume-Capel model, see \cite{EOT}. We show that this temperature is sharp for our inverse problem. Failure can occur even for couplings of order $1/N$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Loss below the tricritical temperature]\label{trilow}
Fix $0<T<\Delta/\log4$. For every sufficiently large $N$ there exist distinct positive exchanges giving identical nonconstant readings.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Put $t=\kappa/N$ and $c=2q/(1+2q)<1/3$. For $q<1/4$ the maximum of $\psi_q''$ occurs at $\cosh h=(1-8q^2)/(2q)$ and equals
$$M(q)=\frac1{4(1-4q^2)}=\frac{(1-c)^2}{4(1-2c)}$$
by differentiation. For fixed $0<\kappa<1/M(q)$ the field density is proportional to $\exp(-NV(h))$ with
$$V(h)=\frac{h^2}{2\kappa}-\psi_r(h),\qquad r=qe^{-\kappa/(2N)}$$
and $V''\ge1/\kappa-M(q)>0$. Integration by parts gives $N E(h^j V'(h))=j E h^{j-1}$ for $j=1,3$. Since $hV'(h)\ge(1/\kappa-M(q))h^2$, we obtain $E h^2=O(N^{-1})$ and $E h^4=O(N^{-2})$. Inserting $V'(h)=(1/\kappa-c_r)h+O(h^3)$ with $c_r=2r/(1+2r)$ gives
$$N E h^2=\frac{\kappa}{1-\kappa c}+O(N^{-1}),\qquad c_r=c-\frac{\kappa c(1-c)}{2N}+O(N^{-2})$$
using the expansion of $r$. The derivatives of positive order of $\psi_r$ are bounded uniformly in $h,r$ since they are cumulants of a spin bounded by one. Taylor expansion of $p$ with $p''(0)=c_r(1-3c_r)$ gives
$$N(y(\kappa/N)-c)\to B(\kappa)=\frac{\kappa c}2\left(\frac{1-3c}{1-\kappa c}-(1-c)\right)$$
on this interval.

The derivative $B'(\kappa)=c((1-3c)/(1-\kappa c)^2-(1-c))/2$ changes from negative to positive at $\kappa_0=(1-\omega)/c$, where $\omega=\sqrt{(1-3c)/(1-c)}$. This point lies in the interval since
$$c/M(q)=1-\omega^4>1-\omega$$
for $0<\omega<1$. Take $0<\kappa_1<\kappa_0<\kappa_2<1/M(q)$. For all sufficiently large $N$ the middle reading is less than both outside readings. By continuity some value is attained twice, proving the theorem.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (9,0);
\node[anchor=east] at (-0.025,0) {$-0.12$};
\draw[black!17] (0,0.6) to (9,0.6);
\node[anchor=east] at (-0.025,0.6) {$-0.06$};
\draw[black!17] (0,1.2) to (9,1.2);
\node[anchor=east] at (-0.025,1.2) {$0$};
\draw[black!17] (0,1.8) to (9,1.8);
\node[anchor=east] at (-0.025,1.8) {$0.06$};
\draw[black!17] (0,2.4) to (9,2.4);
\node[anchor=east] at (-0.025,2.4) {$0.12$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.7692,0) to (2.7692,-0.065);
\node[anchor=north] at (2.7692,-0.07) {$1$};
\draw[black!55] (5.5385,0) to (5.5385,-0.065);
\node[anchor=north] at (5.5385,-0.07) {$2$};
\draw[black!55] (9,0) to (9,-0.065);
\node[anchor=north] at (9,-0.07) {$3.25$};
\draw[black!55] (0,0) to (9,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (9.02,0) {$\kappa$};
\draw[black!55] (0,1.2) to (9,1.2);
\draw[glowblue,line width=1.1pt] plot coordinates {(0,1.2) (0.09,1.1871) (0.18,1.1743) (0.27,1.1618) (0.36,1.1494) (0.45,1.1372) (0.54,1.1251) (0.63,1.1133) (0.72,1.1016) (0.81,1.0901) (0.9,1.0788) (0.99,1.0677) (1.08,1.0568) (1.17,1.0461) (1.26,1.0355) (1.35,1.0252) (1.44,1.0151) (1.53,1.0052) (1.62,0.9955) (1.71,0.986) (1.8,0.9767) (1.89,0.9677) (1.98,0.9589) (2.07,0.9502) (2.16,0.9419) (2.25,0.9337) (2.34,0.9258) (2.43,0.9181) (2.52,0.9107) (2.61,0.9035) (2.7,0.8966) (2.79,0.8899) (2.88,0.8835) (2.97,0.8773) (3.06,0.8714) (3.15,0.8658) (3.24,0.8604) (3.33,0.8553) (3.42,0.8505) (3.51,0.846) (3.6,0.8418) (3.69,0.8379) (3.78,0.8342) (3.87,0.8309) (3.96,0.8279) (4.05,0.8252) (4.14,0.8229) (4.23,0.8209) (4.32,0.8192) (4.41,0.8178) (4.5,0.8168) (4.59,0.8162) (4.68,0.8159) (4.77,0.816) (4.86,0.8164) (4.95,0.8173) (5.04,0.8185) (5.13,0.8202) (5.22,0.8222) (5.31,0.8246) (5.4,0.8275) (5.49,0.8308) (5.58,0.8346) (5.67,0.8388) (5.76,0.8434) (5.85,0.8485) (5.94,0.8541) (6.03,0.8602) (6.12,0.8668) (6.21,0.8739) (6.3,0.8815) (6.39,0.8896) (6.48,0.8983) (6.57,0.9076) (6.66,0.9174) (6.75,0.9277) (6.84,0.9387) (6.93,0.9503) (7.02,0.9624) (7.11,0.9753) (7.2,0.9887) (7.29,1.0028) (7.38,1.0176) (7.47,1.033) (7.56,1.0492) (7.65,1.066) (7.74,1.0836) (7.83,1.1019) (7.92,1.1209) (8.01,1.1407) (8.1,1.1612) (8.19,1.1825) (8.28,1.2046) (8.37,1.2275) (8.46,1.2512) (8.55,1.2757) (8.64,1.301) (8.73,1.327) (8.82,1.3539) (8.91,1.3815) (9,1.4099)};
\draw[glowblue,line width=1.1pt] (9.65,2.13) to (10.32,2.13);
\node[anchor=west] at (10.45,2.13) {$N=12$};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,1.2) (0.09,1.1871) (0.18,1.1743) (0.27,1.1618) (0.36,1.1494) (0.45,1.1372) (0.54,1.1252) (0.63,1.1133) (0.72,1.1017) (0.81,1.0902) (0.9,1.079) (0.99,1.0679) (1.08,1.0571) (1.17,1.0465) (1.26,1.036) (1.35,1.0258) (1.44,1.0159) (1.53,1.0061) (1.62,0.9966) (1.71,0.9873) (1.8,0.9783) (1.89,0.9695) (1.98,0.961) (2.07,0.9527) (2.16,0.9447) (2.25,0.9369) (2.34,0.9294) (2.43,0.9222) (2.52,0.9153) (2.61,0.9087) (2.7,0.9024) (2.79,0.8964) (2.88,0.8907) (2.97,0.8853) (3.06,0.8802) (3.15,0.8755) (3.24,0.8711) (3.33,0.8671) (3.42,0.8634) (3.51,0.8601) (3.6,0.8571) (3.69,0.8546) (3.78,0.8524) (3.87,0.8507) (3.96,0.8493) (4.05,0.8484) (4.14,0.8479) (4.23,0.8479) (4.32,0.8483) (4.41,0.8492) (4.5,0.8506) (4.59,0.8525) (4.68,0.8548) (4.77,0.8577) (4.86,0.8612) (4.95,0.8652) (5.04,0.8698) (5.13,0.8749) (5.22,0.8807) (5.31,0.8871) (5.4,0.8941) (5.49,0.9018) (5.58,0.9102) (5.67,0.9193) (5.76,0.929) (5.85,0.9396) (5.94,0.9509) (6.03,0.963) (6.12,0.976) (6.21,0.9898) (6.3,1.0044) (6.39,1.02) (6.48,1.0366) (6.57,1.0541) (6.66,1.0726) (6.75,1.0922) (6.84,1.1128) (6.93,1.1346) (7.02,1.1576) (7.11,1.1818) (7.2,1.2073) (7.29,1.2341) (7.38,1.2623) (7.47,1.2919) (7.56,1.323) (7.65,1.3557) (7.74,1.39) (7.83,1.426) (7.92,1.4638) (8.01,1.5035) (8.1,1.5451) (8.19,1.5888) (8.28,1.6347) (8.37,1.6828) (8.46,1.7334) (8.55,1.7864) (8.64,1.8422) (8.73,1.9007) (8.82,1.9623) (8.91,2.027) (9,2.095)};
\draw[glowgold,line width=1.1pt] (9.65,1.59) to (10.32,1.59);
\node[anchor=west] at (10.45,1.59) {$N=48$};
\draw[sea,line width=1.1pt] plot coordinates {(0,1.2) (0.09,1.1871) (0.18,1.1743) (0.27,1.1618) (0.36,1.1494) (0.45,1.1372) (0.54,1.1252) (0.63,1.1133) (0.72,1.1017) (0.81,1.0902) (0.9,1.079) (0.99,1.068) (1.08,1.0571) (1.17,1.0465) (1.26,1.0361) (1.35,1.026) (1.44,1.016) (1.53,1.0063) (1.62,0.9968) (1.71,0.9876) (1.8,0.9786) (1.89,0.9698) (1.98,0.9613) (2.07,0.9531) (2.16,0.9452) (2.25,0.9375) (2.34,0.9301) (2.43,0.923) (2.52,0.9161) (2.61,0.9096) (2.7,0.9034) (2.79,0.8975) (2.88,0.8919) (2.97,0.8867) (3.06,0.8818) (3.15,0.8772) (3.24,0.873) (3.33,0.8692) (3.42,0.8657) (3.51,0.8626) (3.6,0.8599) (3.69,0.8576) (3.78,0.8557) (3.87,0.8542) (3.96,0.8532) (4.05,0.8526) (4.14,0.8524) (4.23,0.8528) (4.32,0.8536) (4.41,0.8549) (4.5,0.8567) (4.59,0.859) (4.68,0.8619) (4.77,0.8653) (4.86,0.8693) (4.95,0.8739) (5.04,0.8791) (5.13,0.8849) (5.22,0.8914) (5.31,0.8985) (5.4,0.9063) (5.49,0.9148) (5.58,0.924) (5.67,0.934) (5.76,0.9447) (5.85,0.9562) (5.94,0.9686) (6.03,0.9818) (6.12,0.9959) (6.21,1.0109) (6.3,1.0269) (6.39,1.0438) (6.48,1.0618) (6.57,1.0808) (6.66,1.1009) (6.75,1.1221) (6.84,1.1445) (6.93,1.1681) (7.02,1.193) (7.11,1.2192) (7.2,1.2468) (7.29,1.2759) (7.38,1.3064) (7.47,1.3385) (7.56,1.3721) (7.65,1.4075) (7.74,1.4447) (7.83,1.4837) (7.92,1.5247) (8.01,1.5677) (8.1,1.6128) (8.19,1.6601) (8.28,1.7099) (8.37,1.762) (8.46,1.8168) (8.55,1.8743) (8.64,1.9347) (8.73,1.9982) (8.82,2.0649) (8.91,2.135) (9,2.2087)};
\draw[sea,line width=1.1pt] (9.65,1.05) to (10.32,1.05);
\node[anchor=west] at (10.45,1.05) {$N=96$};
\draw[violetink,dashed,line width=1.1pt] plot coordinates {(0,1.2) (0.09,1.1871) (0.18,1.1743) (0.27,1.1618) (0.36,1.1494) (0.45,1.1372) (0.54,1.1252) (0.63,1.1133) (0.72,1.1017) (0.81,1.0903) (0.9,1.079) (0.99,1.068) (1.08,1.0572) (1.17,1.0466) (1.26,1.0362) (1.35,1.0261) (1.44,1.0161) (1.53,1.0065) (1.62,0.997) (1.71,0.9878) (1.8,0.9789) (1.89,0.9702) (1.98,0.9617) (2.07,0.9536) (2.16,0.9457) (2.25,0.9381) (2.34,0.9307) (2.43,0.9237) (2.52,0.917) (2.61,0.9106) (2.7,0.9045) (2.79,0.8987) (2.88,0.8933) (2.97,0.8881) (3.06,0.8834) (3.15,0.879) (3.24,0.875) (3.33,0.8713) (3.42,0.868) (3.51,0.8652) (3.6,0.8627) (3.69,0.8607) (3.78,0.859) (3.87,0.8579) (3.96,0.8571) (4.05,0.8569) (4.14,0.8571) (4.23,0.8578) (4.32,0.859) (4.41,0.8607) (4.5,0.863) (4.59,0.8658) (4.68,0.8691) (4.77,0.8731) (4.86,0.8777) (4.95,0.8828) (5.04,0.8887) (5.13,0.8951) (5.22,0.9023) (5.31,0.9101) (5.4,0.9187) (5.49,0.928) (5.58,0.9381) (5.67,0.949) (5.76,0.9607) (5.85,0.9732) (5.94,0.9866) (6.03,1.001) (6.12,1.0162) (6.21,1.0325) (6.3,1.0497) (6.39,1.068) (6.48,1.0874) (6.57,1.1079) (6.66,1.1296) (6.75,1.1524) (6.84,1.1766) (6.93,1.202) (7.02,1.2288) (7.11,1.257) (7.2,1.2867) (7.29,1.3179) (7.38,1.3507) (7.47,1.3851) (7.56,1.4213) (7.65,1.4593) (7.74,1.4991) (7.83,1.541) (7.92,1.5849) (8.01,1.631) (8.1,1.6793) (8.19,1.73) (8.28,1.7831) (8.37,1.8389) (8.46,1.8974) (8.55,1.9588) (8.64,2.0231) (8.73,2.0907) (8.82,2.1616) (8.91,2.2361) (9,2.3143)};
\draw[violetink,dashed,line width=1.1pt] (9.65,0.51) to (10.32,0.51);
\node[anchor=west] at (10.45,0.51) {$B$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 48.}} The small rise that spoils recovery. The curves show $N(y(\kappa/N)-c)$ for $q=1/8$, with the limiting correction dashed. The limiting minimum is at $\kappa=5(1-1/\sqrt2)$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{The finite size correction.} Write $T_c(N)$ for the supremum of temperatures at which the nonconstant reading fails to determine the exchange, with value zero for an empty set. Put $q_c(N)=\exp(-\Delta/T_c(N))$, interpreted as zero in that case. No interval property of the failure set is assumed. By Lemma~\ref{trineg} and analyticity the criterion for failure is $y'(t)>0$ at some $t>0$. Indeed if the derivative is everywhere at most zero, then the function is strictly decreasing since it cannot be constant on an interval. A positive derivative gives a change of direction already on the positive half-line.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Location of a change of direction]\label{triscale}
Let $\varepsilon=N^{-1/3}$, $q=1/4-d_N\varepsilon^2$, where $d_N\ge0$ stays bounded, and $c=2q/(1+2q)$. Suppose $t=t_N>0$ and $y'(t)>0$. Then for $\kappa=Nt$ the quantity
$$\lambda_N=\frac{1-\kappa c}{\varepsilon}$$
stays bounded above and bounded away from zero on the positive side for large $N$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
First $t\to0$. Indeed for $t$ bounded below by a positive constant, both moment tests in Theorem~\ref{trihigh} remain strict as $q\to1/4$. This follows by continuity for $x=e^t$ in a compact subinterval of $(1,\infty)$. For $x\to\infty$ the terms $a(m_3-m_1)/(m_2-1)$ and $a^2(m_3m_1-m_2^2)/(m_2-m_1^2)$ both tend to infinity.

Let $\nu$ be the probability measure proportional to $F^{N-4}d\mu_t$. We claim that
$$E_\nu h^2=O(t+\varepsilon^2)$$
whenever the derivative is positive. Indeed at least one of the last $2$ terms of Lemma~\ref{trider} is then positive. In the first sign test the decreasing factor $1-2a^2-au_1$ has value $O(t+\varepsilon^2)$ at $u_1=1$ and slope bounded away from zero in absolute value. Dropping the increasing weight $u_1^2-1$ gives $E_\nu(u_1-1)=O(t+\varepsilon^2)$ if this test is positive. In the second test, for $u_1>u_2$ the decreasing factor is at most
$$1-3a^2-2a^3-a^2(u_1-1)$$
where the first $3$ terms together are $O(t+\varepsilon^2)$. Under the ordered pair of draws from $\nu$ weighted by $(u_1-u_2)^2L(u_1,u_2)$ the mean of $u_1$ is at least $E_\nu\cosh h$. Indeed its marginal is obtained by weighting the original law of $\cosh h$ by the integral of $(u_1-u_2)^2L(u_1,u_2)$ over $u_2<u_1$ against the second law, an increasing function of $u_1$. Thus the same estimate holds in this case, proving the claim by $\cosh h-1\ge h^2/2$.

In particular $\kappa$ is bounded. If it tended to infinity along a subsequence, the log density of $\nu$ divided by $N$, up to a constant, would converge uniformly on compact sets to $\psi_{1/4}(h)$. The mass on $[-1,1]$ would then be negligible compared with that on $[2,3]$, contradicting the claim. Consequently $E_\nu h^2=O(\varepsilon^2)$.

If $\liminf\lambda_N\le0$, take a subsequence on which the positive part of $\lambda_N$ tends to zero. Then $\kappa$ stays away from zero. In the coordinate $v=h/\varepsilon$ the log density of $\nu$ relative to its value at zero is
$$-\frac{\lambda_N}{2\kappa}v^2+o(1)$$
uniformly on compact sets, since $c_r-c=O(\varepsilon^3)$ and $\psi_r^{(4)}(0)=O(\varepsilon^2)$. For fixed $0<R<S$ the ratio of the mass of $[0,R]$ to that of $[R,S]$ is therefore at most $(1+o(1))R/(S-R)$. Letting $S$ increase contradicts the bounded second moment of $v$ and symmetry.

Finally suppose $\lambda_N\to+\infty$ along a subsequence. As $M(q)=c+O(\varepsilon^2)$, the potential used in Theorem~\ref{trilow} satisfies $V''\ge\lambda_N\varepsilon/(2\kappa)$. The same integration by parts gives $E h^2=o(\varepsilon^2)$ and $E h^4=o(\varepsilon^4)$ in the field law proportional to $F^N d\mu_t$. For real $h,k$ we have, with a fixed constant $C$,
$$G(h)p'(h)\le C\varepsilon^2 h^2,\qquad (p(h)-p(k))(G(h)^2-G(k)^2)\le C\varepsilon^2(h^2-k^2)^2$$
because the positive part of $dp/d(h^2)$ is $O(\varepsilon^2)$ and $d(G^2)/d(h^2)$ is bounded and positive. Indeed $p'(h)=a\sinh h(1-2a^2-a\cosh h)/F^3$ and $|G(h)|\le |h|$. In Lemma~\ref{trider} the last $2$ terms are then bounded above by $o(1)$ while the first tends to $-1/9$. This proves the lemma.
\end{proof}

The scale $N^{-2/3}$ is familiar at a mean field tricritical point. For example, it is the predicted scale of the distance of the first Fisher zero from the real temperature axis in the Blume-Capel model on a complete graph \cite{HKBHK}. Here the threshold is defined by a change of sign of the derivative of a real intensity. The limiting slope determines the coefficient of the shift.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Approach to the tricritical temperature]\label{trishift}
For the loss of the constant reading we have
$$q_c(N)=\frac14-\left(\frac34\right)^{5/3}N^{-2/3}+o(N^{-2/3})$$
and in particular $T_c(N)\to\Delta/\log4$ from below.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Take the scaling of Lemma~\ref{triscale} with $d_N\to d\ge0$ and $\lambda_N\to\lambda>0$, without any assumption on the sign of the derivative. Thus $\kappa\to3$. In the field law proportional to $F^N d\mu_t$, the variable $v=h/\varepsilon$ converges in moments to a centered Gaussian of variance $3/\lambda$. Indeed the same expansion of the log density holds as in that lemma and $V''\ge\lambda_N\varepsilon/(2\kappa)$ gives a fixed Gaussian majorant after scaling and dividing by the value at zero.

For bounded $v$ we have
$$\frac{p(\varepsilon v)-c_r}{\varepsilon^4}\to \frac{4d}9v^2-\frac{v^4}{108},\qquad \frac{G(\varepsilon v)^2}{\varepsilon^2}\to\frac{v^2}9$$
since $c_r(1-3c_r)/\varepsilon^2\to8d/9$ and $\psi_r^{(6)}(0)=c_r(1-15c_r+30c_r^2)\to-2/9$. Taylor's formula and the uniform derivative bounds give polynomial majorants in $v$. Also $|Gp'|\le C(\varepsilon^2h^2+h^4)$, so the middle term of Lemma~\ref{trider} tends to zero. Using the Gaussian variance of $v^2$ and covariance of $v^4,v^2$, respectively $18/\lambda^2$ and $324/\lambda^3$, gives
$$y'(t)\to -\frac19+\frac{4d}{9\lambda^2}-\frac1{6\lambda^3}$$
in the stated scaling.

This limit is positive precisely when $d>\lambda^2/4+3/(8\lambda)$. The right side has minimum $d_*=(3/4)^{5/3}$ at $\lambda_*=(3/4)^{1/3}$. For any fixed $d>d_*$ take $d_N=d$ and $\lambda_N=\lambda_*$. The resulting failure gives $q_c(N)\ge1/4-d\varepsilon^2$ for large $N$. Conversely, for any $0<d<d_*$ there can be no failures with $0\le d_N\le d$ for large $N$. Otherwise Lemma~\ref{triscale} gives a subsequence with convergent $d_N,\lambda_N$ and a strictly negative limiting derivative. Together with Theorem~\ref{trihigh} this proves both bounds for the supremum.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (10,0);
\node[anchor=east] at (-0.025,0) {$0.3$};
\draw[black!17] (0,0.54) to (10,0.54);
\node[anchor=east] at (-0.025,0.54) {$0.6$};
\draw[black!17] (0,1.08) to (10,1.08);
\node[anchor=east] at (-0.025,1.08) {$0.9$};
\draw[black!17] (0,1.62) to (10,1.62);
\node[anchor=east] at (-0.025,1.62) {$1.2$};
\draw[black!17] (0,2.16) to (10,2.16);
\node[anchor=east] at (-0.025,2.16) {$1.5$};
\draw[black!17] (0,2.7) to (10,2.7);
\node[anchor=east] at (-0.025,2.7) {$1.8$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0.25$};
\draw[black!55] (1.25,0) to (1.25,-0.065);
\node[anchor=north] at (1.25,-0.07) {$0.5$};
\draw[black!55] (3.75,0) to (3.75,-0.065);
\node[anchor=north] at (3.75,-0.07) {$1$};
\draw[black!55] (6.25,0) to (6.25,-0.065);
\node[anchor=north] at (6.25,-0.07) {$1.5$};
\draw[black!55] (8.75,0) to (8.75,-0.065);
\node[anchor=north] at (8.75,-0.07) {$2$};
\draw[black!55] (10,0) to (10,-0.065);
\node[anchor=north] at (10,-0.07) {$2.25$};
\draw[black!55] (0,0) to (10,0);
\draw[black!55] (0,0) to (0,2.7);
\node[anchor=west] at (10.02,0) {$\lambda$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.1881) (0.0714,2.0455) (0.1429,1.918) (0.2143,1.8035) (0.2857,1.7001) (0.3571,1.6065) (0.4286,1.5214) (0.5,1.4437) (0.5714,1.3727) (0.6429,1.3075) (0.7143,1.2476) (0.7857,1.1925) (0.8571,1.1416) (0.9286,1.0946) (1,1.0511) (1.0714,1.0108) (1.1429,0.9735) (1.2143,0.9389) (1.2857,0.9067) (1.3571,0.8769) (1.4286,0.8491) (1.5,0.8234) (1.5714,0.7995) (1.6429,0.7773) (1.7143,0.7567) (1.7857,0.7376) (1.8571,0.72) (1.9286,0.7037) (2,0.6886) (2.0714,0.6747) (2.1429,0.6619) (2.2143,0.6502) (2.2857,0.6396) (2.3571,0.6299) (2.4286,0.621) (2.5,0.6131) (2.5714,0.606) (2.6429,0.5998) (2.7143,0.5942) (2.7857,0.5894) (2.8571,0.5854) (2.9286,0.582) (3,0.5792) (3.0714,0.5771) (3.1429,0.5756) (3.2143,0.5747) (3.2857,0.5744) (3.3571,0.5746) (3.4286,0.5754) (3.5,0.5767) (3.5714,0.5784) (3.6429,0.5807) (3.7143,0.5835) (3.7857,0.5867) (3.8571,0.5903) (3.9286,0.5944) (4,0.599) (4.0714,0.6039) (4.1429,0.6093) (4.2143,0.6151) (4.2857,0.6213) (4.3571,0.6278) (4.4286,0.6348) (4.5,0.6421) (4.5714,0.6498) (4.6429,0.6578) (4.7143,0.6662) (4.7857,0.6749) (4.8571,0.684) (4.9286,0.6934) (5,0.7031) (5.0714,0.7132) (5.1429,0.7236) (5.2143,0.7343) (5.2857,0.7453) (5.3571,0.7566) (5.4286,0.7682) (5.5,0.7801) (5.5714,0.7923) (5.6429,0.8048) (5.7143,0.8176) (5.7857,0.8307) (5.8571,0.8441) (5.9286,0.8577) (6,0.8716) (6.0714,0.8858) (6.1429,0.9003) (6.2143,0.915) (6.2857,0.93) (6.3571,0.9453) (6.4286,0.9608) (6.5,0.9766) (6.5714,0.9927) (6.6429,1.009) (6.7143,1.0255) (6.7857,1.0423) (6.8571,1.0594) (6.9286,1.0767) (7,1.0942) (7.0714,1.112) (7.1429,1.13) (7.2143,1.1483) (7.2857,1.1668) (7.3571,1.1856) (7.4286,1.2046) (7.5,1.2238) (7.5714,1.2433) (7.6429,1.263) (7.7143,1.2829) (7.7857,1.3031) (7.8571,1.3235) (7.9286,1.3441) (8,1.365) (8.0714,1.3861) (8.1429,1.4074) (8.2143,1.4289) (8.2857,1.4507) (8.3571,1.4727) (8.4286,1.4949) (8.5,1.5173) (8.5714,1.5399) (8.6429,1.5628) (8.7143,1.5859) (8.7857,1.6092) (8.8571,1.6327) (8.9286,1.6564) (9,1.6804) (9.0714,1.7046) (9.1429,1.7289) (9.2143,1.7535) (9.2857,1.7784) (9.3571,1.8034) (9.4286,1.8286) (9.5,1.8541) (9.5714,1.8797) (9.6429,1.9056) (9.7143,1.9317) (9.7857,1.958) (9.8571,1.9845) (9.9286,2.0112) (10,2.0381)};
\draw[glowgold,dashed] (0,0.5744) to (10,0.5744);
\filldraw[glowgold] (3.2928,0.5744) circle (0.095);
\node[glowblue] at (3.28,1.77) {$d>\lambda^2/4+3/(8\lambda)$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 49.}} The limiting slope becomes positive above the blue curve. The height of its lowest point is $(3/4)^{5/3}$, fixing the coefficient of the shift in $q_c(N)$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The program \texttt{tricritical.py} searches for a positive derivative in the finite model. For example, it locates the change near $q=0.157937,0.216043,0.227777$ for $N=8,48,100$ respectively. These are numerical estimates from a bounded search. The proof of the limit uses neither the search nor monotonicity of the thresholds in $N$. The independent calculation in \texttt{criticalshift.py} compares the limiting derivative with field integrals. At $\lambda_*$ and $N=10^{12}$ it gives slopes $-0.19869$ and $0.09743$ for $d=1/4$ and $d=4/5$, compared with limits $-0.19873$ and $0.09739$.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Sites} & \textcolor{glowblue}{Estimated $q_c(N)$} & \textcolor{glowblue}{Estimated $T_c(N)/\Delta$} & \textcolor{glowblue}{$N^{2/3}(1/4-q_c(N))$}\\
\hline
$3$ & $0.080898$ & $0.397683$ & $0.3517$\\
\hline
$8$ & $0.157937$ & $0.541840$ & $0.3683$\\
\hline
$16$ & $0.187251$ & $0.596905$ & $0.3984$\\
\hline
$32$ & $0.207299$ & $0.635487$ & $0.4304$\\
\hline
$64$ & $0.221201$ & $0.662829$ & $0.4608$\\
\hline
$100$ & $0.227777$ & $0.675955$ & $0.4788$\\
\hline
Limit & $1/4$ & $1/\log 4$ & $0.6191\ldots$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 19.}} Finite searches compared with the asymptotic threshold. The last column uses the displayed rounded estimates.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{Other single-site laws.} For which spins can we dispense with the averaging argument in Theorem~\ref{trihigh}? Take an even probability law $\rho$ on $\mathbb R$ of positive variance, with $\int e^{k s^2}d\rho(s)<\infty$ for every $k>0$. On $N\ge2$ sites give the product law the weight
$$\exp(tB),\qquad B=\sum_{i<j}s_i s_j$$
and normalize. By permutation symmetry each unit row orthogonal to the constant vector gives the same intensity $y(t)=E_t(s_1-s_2)^2/2$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Recovery from one nonconstant reading]\label{ghs}
Suppose that for every $r\ge0$ the variance of the law proportional to
$$e^{hs-rs^2/2}d\rho(s)$$
does not increase with $|h|$. Then $-y'(t)\ge y(t)^2$ for $t\ge0$. In particular
$$|t_1-t_2|\le\left|\frac1{y(t_1)}-\frac1{y(t_2)}\right|$$
for $t_1,t_2\ge0$, so one nonconstant reading determines the ferromagnetic exchange.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Put
$$F(h,t)=\int e^{hs-ts^2/2}d\rho(s),\qquad G=\partial_h\log F,\qquad p=\partial_h G$$
so $G,p$ are the conditional mean and variance. For $t>0$ conditional independence gives $y=E p$ in the field law proportional to $F^N d\mu_t$, as in Lemma~\ref{trider}.

Locally in $t$ we have $F(h,t)\ge F(0,t)\ge c_0>0$ by symmetry. For any $\varepsilon>0$, the bound $|hs|\le\varepsilon h^2+s^2/(4\varepsilon)$ and the moment assumption bound the required derivatives of $F$ by $C_\varepsilon e^{\varepsilon h^2}$. Thus we can differentiate and integrate by parts. Since $(\partial_t+\frac12\partial_h^2)F=0$, Lemma~\ref{trider} gives
$$y'=-E p^2+(N-1)E(G\partial_h p)+\frac{N(N-1)}2\operatorname{Cov}(p,G^2)$$
where $G$ is odd and strictly increasing since $p>0$. Thus $G\partial_h p\le0$. As $|h|$ increases, $p$ decreases and $G^2$ increases. Comparing two copies gives $\operatorname{Cov}(p,G^2)\le0$. Hence $y'\le-Ep^2\le-y^2$. Integrate $(1/y)'\ge1$ up to the endpoints. At zero independence gives $y'(0)=-y(0)^2$.
\end{proof}

For signs the Gaussian factor is constant and the conditional variance is $1/\cosh^2 h$. For a density proportional to $e^{-V(s)}$, with the stated integrability, it suffices that $V$ be even and continuously differentiable, tend to infinity and have $V'$ convex on $[0,\infty)$. Indeed the added quadratic term replaces $V'(s)$ by $V'(s)+rs$, preserving convexity, so the GHS criterion of \cite{EMN} applies at every $r$. This includes $V(s)=us^4+vs^2$ for all $u>0$ and $v\in\mathbb R$, even when the potential has two wells.

There is also a necessary condition on the original law for the differential inequality itself. Write $c=E_0s_1^2$ and $\kappa_4=E_0s_1^4-3c^2$. Then
$$y'(t)+y(t)^2=(N-1)c\kappa_4 t+O(t^2)$$
so $\kappa_4\le0$ is necessary. Indeed by symmetry $y=E_t A$ for $A=s_1^2-s_1s_2$. Expanding the quotient at zero gives $y'(0)=-c^2$ and
$$y''(0)=\operatorname{Cov}_0(A,B^2)=(N-1)c(E_0s_1^4-c^2)-2(N-2)c^3$$
since the first term counts doubled bonds incident to site $1$ and the second counts paths from $1$ to $2$ through a third site, in either order. Every other term cancels by independence or vanishes by parity. For spin $1$ this recovers $c\ge1/3$, or $q\ge1/4$, even though no such spin law satisfies the hypothesis of Proposition~\ref{ghs} for all $r$.

The distinction between stability and injectivity is particularly simple for a pair of spin-one sites. Put $z=e^t$ and $D=(1+4q)z+2q^2(z^2+1)$. Summing the $9$ configurations gives
$$y=\frac{2qz+4q^2}D,\qquad -D^2y'=4q^2z(4q^2z+qz^2+3q+1)$$
so one nonconstant reading determines the exchange at every positive temperature. On the other hand
$$-D^2(y'+y^2)=4q^2(z-1)\left[4q^2(z+1)+qz(z+1)-z\right]$$
and the bracket increases with $q$. At $q=1/4$ it equals $(z-1)^2/4$. For $q<1/4$ it is negative near $z=1$. Thus the sharp temperature for the differential bound is still $\Delta/\log4$.

\section{Optimal polarization lists}

The distance counts the number of losses. Even at fixed distance the amplification of errors depends on the directions chosen. We use the squared gain of Section~\ref{costs} for both the fixed-diagonal and joint models, first keeping or deleting whole sectors.

There is another design problem here, besides choosing the signs of the couplings as in \cite{Designs}. A polarization $v$ tests a matrix against the projector $vv^*$. Repeating nearly parallel directions gives many readings of essentially the same component. We want to distribute these projectors so that even the least visible component gives a large signal.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
A list of $L$ real unit vectors is a real projective $2$-design if for every real symmetric $R$ we have
$$\frac1L\sum_v(v^tRv)^2=\frac{(Tr\, R)^2+2Tr(R^2)}{r(r+2)}$$
and a list of complex unit vectors is a complex projective $2$-design if
$$\frac1L\sum_v(v^*Yv)^2=\frac{(Tr\, Y)^2+Tr(Y^2)}{r(r+1)}$$
for every self-adjoint $Y$. Both conditions concern the lines spanned by the vectors, with repetitions counted.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

The design identities allow us to compare the least gain with its average on the space of traceless matrices.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (7.6,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.6) to (7.6,0.6);
\node[anchor=east] at (-0.025,0.6) {$0.125$};
\draw[black!17] (0,1.2) to (7.6,1.2);
\node[anchor=east] at (-0.025,1.2) {$0.25$};
\draw[black!17] (0,1.8) to (7.6,1.8);
\node[anchor=east] at (-0.025,1.8) {$0.375$};
\draw[black!17] (0,2.4) to (7.6,2.4);
\node[anchor=east] at (-0.025,2.4) {$0.5$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (1.9,0) to (1.9,-0.065);
\node[anchor=north] at (1.9,-0.07) {$0.25$};
\draw[black!55] (3.8,0) to (3.8,-0.065);
\node[anchor=north] at (3.8,-0.07) {$0.5$};
\draw[black!55] (5.7,0) to (5.7,-0.065);
\node[anchor=north] at (5.7,-0.07) {$0.75$};
\draw[black!55] (7.6,0) to (7.6,-0.065);
\node[anchor=north] at (7.6,-0.07) {$1$};
\draw[black!55] (0,0) to (7.6,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (7.62,0) {$\theta/\pi$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.4) (0.076,2.3953) (0.152,2.3811) (0.228,2.3579) (0.304,2.3258) (0.38,2.2854) (0.456,2.2374) (0.532,2.1825) (0.608,2.1215) (0.684,2.0555) (0.76,1.9854) (0.836,1.9124) (0.912,1.8377) (0.988,1.7623) (1.064,1.6876) (1.14,1.6146) (1.216,1.5445) (1.292,1.4785) (1.368,1.4175) (1.444,1.3626) (1.52,1.3146) (1.596,1.2742) (1.672,1.2421) (1.748,1.2189) (1.824,1.2047) (1.9,1.2) (1.976,1.2047) (2.052,1.2189) (2.128,1.2421) (2.204,1.2742) (2.28,1.3146) (2.356,1.3626) (2.432,1.4175) (2.508,1.4785) (2.584,1.5445) (2.66,1.6146) (2.736,1.6876) (2.812,1.7623) (2.888,1.8377) (2.964,1.9124) (3.04,1.9854) (3.116,2.0555) (3.192,2.1215) (3.268,2.1825) (3.344,2.2374) (3.42,2.2854) (3.496,2.3258) (3.572,2.3579) (3.648,2.3811) (3.724,2.3953) (3.8,2.4) (3.876,2.3953) (3.952,2.3811) (4.028,2.3579) (4.104,2.3258) (4.18,2.2854) (4.256,2.2374) (4.332,2.1825) (4.408,2.1215) (4.484,2.0555) (4.56,1.9854) (4.636,1.9124) (4.712,1.8377) (4.788,1.7623) (4.864,1.6876) (4.94,1.6146) (5.016,1.5445) (5.092,1.4785) (5.168,1.4175) (5.244,1.3626) (5.32,1.3146) (5.396,1.2742) (5.472,1.2421) (5.548,1.2189) (5.624,1.2047) (5.7,1.2) (5.776,1.2047) (5.852,1.2189) (5.928,1.2421) (6.004,1.2742) (6.08,1.3146) (6.156,1.3626) (6.232,1.4175) (6.308,1.4785) (6.384,1.5445) (6.46,1.6146) (6.536,1.6876) (6.612,1.7623) (6.688,1.8377) (6.764,1.9124) (6.84,1.9854) (6.916,2.0555) (6.992,2.1215) (7.068,2.1825) (7.144,2.2374) (7.22,2.2854) (7.296,2.3258) (7.372,2.3579) (7.448,2.3811) (7.524,2.3953) (7.6,2.4)};
\draw[glowblue,line width=1.1pt] (8.25,1.59) to (8.92,1.59);
\node[anchor=west] at (9.05,1.59) {Coordinate axes};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,1.8) (7.6,1.8)};
\draw[glowgold,line width=1.1pt] (8.25,1.05) to (8.92,1.05);
\node[anchor=west] at (9.05,1.05) {Equal spacing};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 50.}} A planar test with $R=uu^t$, where $u$ has angle $\theta$. Blue gives the mean of the squared readings on $2$ coordinate axes. Gold gives the mean on $3$ equally spaced lines. Its value $3/8$ is independent of direction.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Optimal gains]\label{designs}
For a common list of $L$ polarizations the following bounds hold.

\smallskip
\noindent $(1)$ With all sectors present and only singleton orbits, $\kappa_E\le 2L/(r(r+2))$. Equality holds precisely for real projective $2$-designs up to phases.

\smallskip
\noindent $(2)$ With all sectors present and at least one conjugate pair, $\kappa_E\le L/(r(r+1))$. Equality holds precisely when adjoining the conjugate list gives a complex projective $2$-design.

\smallskip
\noindent $(3)$ With at least $2$ one-sided orbits and the other orbits complete, $\kappa_E\le L/(2r(r+1))$. Equality holds precisely for complex projective $2$-designs.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
For a vector $v$ write $vv^*=B+\mathrm i C$ with $B$ real symmetric and $C$ real skew. Orthogonality of the $2$ parts and the inner product of $vv^*$ with its conjugate give
$$\|B\|_F^2=\frac{1+|v^tv|^2}2,\qquad \|C\|_F^2=\frac{1-|v^tv|^2}2$$
as the squared row norms in $P$ and $Q$. The scalar unit vector $e=I/\sqrt r$ always has $\|Pe\|^2=L/r$.

In (1) the gain is the least eigenvalue of $P^tP$. Indeed a minimizing real variation can be used on $2$ orbits with opposite weighted coefficients. The trace on the $p-1$ traceless coordinates is at most $L-L/r$. Dividing by $p-1$ gives the bound. Equality requires every $|v^tv|=1$, hence reality up to phase. The traceless compression must be scalar, and there is no cross term with $e$, since subtraction of the least eigenvalue leaves a positive operator vanishing on that subspace. This is precisely the real design identity.

In (2) each complete pair separates the real and skew energies. A skew variation can be supported on that pair alone. Together with the preceding real variations this gives the least eigenvalue of $P^tP\oplus Q^tQ$. Its trace off $e$ is $L-L/r$ on $r^2-1$ coordinates. The equality argument is identical, and the block diagonal quadratic form is half the sum of squares for the list and its conjugate. This proves (2).

In (3) define the operator $G$ by $G(Y)=\sum_v(v^*Yv)vv^*$. A one-sided orbit retains half its multiplicity, so its contribution is bounded below by half the least eigenvalue of $G$ times the squared block norm with multiplicity. On complete orbits the full least eigenvalue works. Use a minimizing $Y$ on one of the surviving single sides and an opposite weighted multiple on another. Conjugate the representative as necessary. The real parts cancel in the constraint, proving that half the least eigenvalue is attained. The trace on the traceless space again gives the bound and the equality condition.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Components $r$} & \textcolor{glowblue}{Real sectors} & \textcolor{glowblue}{Complete with a pair} & \textcolor{glowblue}{At least $2$ one-sided}\\
\hline
$2$ & $1/4$ & $1/6$ & $1/12$\\
\hline
$3$ & $2/15$ & $1/12$ & $1/24$\\
\hline
$4$ & $1/12$ & $1/20$ & $1/40$\\
\hline
$5$ & $2/35$ & $1/30$ & $1/60$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 20.}} Upper bounds on squared gain per polarization. The last column assumes the other orbits are complete. Attainment depends on the existence of the corresponding design.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

At length $L=r^2$ the designs in (3) are exactly the symmetric informationally complete sets of lines, usually called SICs. This is the minimal design case of Scott \cite{Scott}. Indeed the centered projectors $vv^*-I/r$ sum to zero and their frame operator is scalar on the $r^2-1$ traceless coordinates. Their Gram matrix is therefore a multiple of the projection orthogonal to the constant vector. Equivalently $|v^*w|^2=1/(r+1)$ for distinct entries. Conversely these inner products give the same projection and design identity.

For $r=3$ take $\omega=e^{2\pi\mathrm i/3}$. The $9$ vectors $(0,1,-\omega^j)/\sqrt2$ for $j=0,1,2$ and their cyclic permutations have squared overlaps $1/4$, giving gain $3/8$ in (3). For (1) take the $6$ normalized vectors
$$(0,1,\pm\varphi)\quad\text{and cyclic permutations},\qquad \varphi=(1+\sqrt5)/2$$
along the axes of an icosahedron. The squared overlaps are $1/5$. The Gram matrix of their projectors has eigenvalue $2$ on the constant vector and $4/5$ on its orthogonal complement. Since their sum is $2I$, the gain is $4/5$.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue!85,line width=.7pt] (0,0) to (-0.4616,-1.4206);
\draw[glowblue!85,line width=.7pt] (0,0) to (-0.4616,1.4206);
\draw[glowblue!85,line width=.7pt] (0,0) to (1.2084,-0.878);
\draw[glowblue!85,line width=.7pt] (0,0) to (-1.4937,0);
\draw[glowblue!85,line width=.7pt] (0,0) to (1.2084,0.878);
\draw[black!28,dashed] (1.4937,0) to (1.2084,-0.878);
\draw[black!28,dashed] (1.4937,0) to (-0,0);
\draw[black!28,dashed] (1.4937,0) to (0.4616,1.4206);
\draw[black!28,dashed] (1.4937,0) to (0.4616,-1.4206);
\draw[black!28,dashed] (1.4937,0) to (1.2084,0.878);
\draw[glowblue!85,line width=.7pt] (-0.4616,-1.4206) to (1.2084,-0.878);
\draw[black!28,dashed] (-0.4616,-1.4206) to (-1.2084,-0.878);
\draw[glowblue!85,line width=.7pt] (-0.4616,-1.4206) to (-1.4937,0);
\draw[glowblue!85,line width=.7pt] (-0.4616,-1.4206) to (0.4616,-1.4206);
\draw[glowblue!85,line width=.7pt] (-0.4616,1.4206) to (-1.4937,0);
\draw[glowblue!85,line width=.7pt] (-0.4616,1.4206) to (0.4616,1.4206);
\draw[black!28,dashed] (-0.4616,1.4206) to (-1.2084,0.878);
\draw[glowblue!85,line width=.7pt] (-0.4616,1.4206) to (1.2084,0.878);
\draw[glowblue!85,line width=.7pt] (1.2084,-0.878) to (0.4616,-1.4206);
\draw[glowblue!85,line width=.7pt] (1.2084,-0.878) to (1.2084,0.878);
\draw[black!28,dashed] (-1.2084,-0.878) to (-0,0);
\draw[glowblue!85,line width=.7pt] (-1.2084,-0.878) to (-1.4937,0);
\draw[black!28,dashed] (-1.2084,-0.878) to (0.4616,-1.4206);
\draw[black!28,dashed] (-1.2084,-0.878) to (-1.2084,0.878);
\draw[black!28,dashed] (-0,0) to (0.4616,1.4206);
\draw[black!28,dashed] (-0,0) to (0.4616,-1.4206);
\draw[black!28,dashed] (-0,0) to (-1.2084,0.878);
\draw[glowblue!85,line width=.7pt] (-1.4937,0) to (-1.2084,0.878);
\draw[black!28,dashed] (0.4616,1.4206) to (-1.2084,0.878);
\draw[glowblue!85,line width=.7pt] (0.4616,1.4206) to (1.2084,0.878);
\filldraw[glowgold] (-0,0) circle (0.08);
\filldraw[black!43] (1.4937,0) circle (0.08);
\filldraw[black!43] (-1.2084,-0.878) circle (0.08);
\filldraw[black!43] (0.4616,1.4206) circle (0.08);
\filldraw[black!43] (0.4616,-1.4206) circle (0.08);
\filldraw[black!43] (-1.2084,0.878) circle (0.08);
\filldraw[glowblue] (1.2084,-0.878) circle (0.08);
\filldraw[glowblue] (-0.4616,-1.4206) circle (0.08);
\filldraw[glowblue] (-0.4616,1.4206) circle (0.08);
\filldraw[glowblue] (1.2084,0.878) circle (0.08);
\filldraw[glowblue] (-1.4937,0) circle (0.08);
\filldraw[glowgold] (0,0) circle (0.08);
\node[] at (0,-2) {Along an axis};
\draw[glowblue!85,line width=.7pt] (5.887,0) to (4.952,-1.4206);
\draw[glowblue!85,line width=.7pt] (5.887,0) to (4.952,1.4206);
\draw[glowblue!85,line width=.7pt] (5.887,0) to (6.261,-0.878);
\draw[glowblue!85,line width=.7pt] (5.887,0) to (4.143,0);
\draw[glowblue!85,line width=.7pt] (5.887,0) to (6.261,0.878);
\draw[black!28,dashed] (5.557,0) to (6.261,-0.878);
\draw[black!28,dashed] (5.557,0) to (3.813,0);
\draw[black!28,dashed] (5.557,0) to (4.748,1.4206);
\draw[black!28,dashed] (5.557,0) to (4.748,-1.4206);
\draw[black!28,dashed] (5.557,0) to (6.261,0.878);
\draw[glowblue!85,line width=.7pt] (4.952,-1.4206) to (6.261,-0.878);
\draw[glowblue!85,line width=.7pt] (4.952,-1.4206) to (3.439,-0.878);
\draw[glowblue!85,line width=.7pt] (4.952,-1.4206) to (4.143,0);
\draw[glowblue!85,line width=.7pt] (4.952,-1.4206) to (4.748,-1.4206);
\draw[glowblue!85,line width=.7pt] (4.952,1.4206) to (4.143,0);
\draw[glowblue!85,line width=.7pt] (4.952,1.4206) to (4.748,1.4206);
\draw[glowblue!85,line width=.7pt] (4.952,1.4206) to (3.439,0.878);
\draw[glowblue!85,line width=.7pt] (4.952,1.4206) to (6.261,0.878);
\draw[black!28,dashed] (6.261,-0.878) to (4.748,-1.4206);
\draw[black!28,dashed] (6.261,-0.878) to (6.261,0.878);
\draw[black!28,dashed] (3.439,-0.878) to (3.813,0);
\draw[glowblue!85,line width=.7pt] (3.439,-0.878) to (4.143,0);
\draw[black!28,dashed] (3.439,-0.878) to (4.748,-1.4206);
\draw[glowblue!85,line width=.7pt] (3.439,-0.878) to (3.439,0.878);
\draw[black!28,dashed] (3.813,0) to (4.748,1.4206);
\draw[black!28,dashed] (3.813,0) to (4.748,-1.4206);
\draw[black!28,dashed] (3.813,0) to (3.439,0.878);
\draw[glowblue!85,line width=.7pt] (4.143,0) to (3.439,0.878);
\draw[black!28,dashed] (4.748,1.4206) to (3.439,0.878);
\draw[black!28,dashed] (4.748,1.4206) to (6.261,0.878);
\filldraw[black!43] (5.557,0) circle (0.08);
\filldraw[glowgold] (3.813,0) circle (0.08);
\filldraw[black!43] (4.748,-1.4206) circle (0.08);
\filldraw[black!43] (4.748,1.4206) circle (0.08);
\filldraw[black!43] (6.261,-0.878) circle (0.08);
\filldraw[black!43] (6.261,0.878) circle (0.08);
\filldraw[glowblue] (3.439,0.878) circle (0.08);
\filldraw[glowblue] (3.439,-0.878) circle (0.08);
\filldraw[glowblue] (4.952,1.4206) circle (0.08);
\filldraw[glowblue] (4.952,-1.4206) circle (0.08);
\filldraw[glowgold] (5.887,0) circle (0.08);
\filldraw[glowblue] (4.143,0) circle (0.08);
\node[] at (4.85,-2) {Tilted view};
\fill[glowblue] (8.15,0.95) rectangle (8.6132,1.4132);
\fill[glowgold!26] (8.63,0.95) rectangle (9.0932,1.4132);
\fill[glowgold!26] (9.11,0.95) rectangle (9.5732,1.4132);
\fill[glowgold!26] (9.59,0.95) rectangle (10.0532,1.4132);
\fill[glowgold!26] (10.07,0.95) rectangle (10.5332,1.4132);
\fill[glowgold!26] (10.55,0.95) rectangle (11.0132,1.4132);
\fill[glowgold!26] (8.15,0.47) rectangle (8.6132,0.9332);
\fill[glowblue] (8.63,0.47) rectangle (9.0932,0.9332);
\fill[glowgold!26] (9.11,0.47) rectangle (9.5732,0.9332);
\fill[glowgold!26] (9.59,0.47) rectangle (10.0532,0.9332);
\fill[glowgold!26] (10.07,0.47) rectangle (10.5332,0.9332);
\fill[glowgold!26] (10.55,0.47) rectangle (11.0132,0.9332);
\fill[glowgold!26] (8.15,-0.01) rectangle (8.6132,0.4532);
\fill[glowgold!26] (8.63,-0.01) rectangle (9.0932,0.4532);
\fill[glowblue] (9.11,-0.01) rectangle (9.5732,0.4532);
\fill[glowgold!26] (9.59,-0.01) rectangle (10.0532,0.4532);
\fill[glowgold!26] (10.07,-0.01) rectangle (10.5332,0.4532);
\fill[glowgold!26] (10.55,-0.01) rectangle (11.0132,0.4532);
\fill[glowgold!26] (8.15,-0.49) rectangle (8.6132,-0.0268);
\fill[glowgold!26] (8.63,-0.49) rectangle (9.0932,-0.0268);
\fill[glowgold!26] (9.11,-0.49) rectangle (9.5732,-0.0268);
\fill[glowblue] (9.59,-0.49) rectangle (10.0532,-0.0268);
\fill[glowgold!26] (10.07,-0.49) rectangle (10.5332,-0.0268);
\fill[glowgold!26] (10.55,-0.49) rectangle (11.0132,-0.0268);
\fill[glowgold!26] (8.15,-0.97) rectangle (8.6132,-0.5068);
\fill[glowgold!26] (8.63,-0.97) rectangle (9.0932,-0.5068);
\fill[glowgold!26] (9.11,-0.97) rectangle (9.5732,-0.5068);
\fill[glowgold!26] (9.59,-0.97) rectangle (10.0532,-0.5068);
\fill[glowblue] (10.07,-0.97) rectangle (10.5332,-0.5068);
\fill[glowgold!26] (10.55,-0.97) rectangle (11.0132,-0.5068);
\fill[glowgold!26] (8.15,-1.45) rectangle (8.6132,-0.9868);
\fill[glowgold!26] (8.63,-1.45) rectangle (9.0932,-0.9868);
\fill[glowgold!26] (9.11,-1.45) rectangle (9.5732,-0.9868);
\fill[glowgold!26] (9.59,-1.45) rectangle (10.0532,-0.9868);
\fill[glowgold!26] (10.07,-1.45) rectangle (10.5332,-0.9868);
\fill[glowblue] (10.55,-1.45) rectangle (11.0132,-0.9868);
\node[] at (9.59,-2) {Squared overlaps};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 51.}} The same icosahedron viewed from two directions. Opposite vertices give a single polarization. In the array at right the blue entries are one and every gold entry is $1/5$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[A complex list of length $6$]\label{six}
Put $x=(2-\sqrt2)/4$ and let $y,z$ be the $2$ positive roots with $y+z=1-x$ and $yz=1/8$. The $6$ vectors
$$(\sqrt x,\mathrm i\sqrt y,\pm\mathrm i\sqrt z)\quad\text{and cyclic permutations}$$
attain the gain $1/2$ in case ($2$) of Theorem~\ref{designs}. For spin $s\ge1$ they also attain the optimal distance $2$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
We have $x(y+z)=yz=1/8$. In orthonormal Frobenius coordinates the real rows have diagonal part $(x,y,z)$ and a single off-diagonal entry $\pm\sqrt{2yz}$, up to cyclic permutation. Thus the mixed terms cancel in $P^tP$. Its diagonal-coordinate block is $(I+\mathbf1\mathbf1^t)/2$ and its off-diagonal block is $4yzI=I/2$. In particular the scalar eigenvalue is $2$ and the traceless eigenvalue is $1/2$.

The skew rows have coordinates $(0,\pm\sqrt{2xz},\sqrt{2xy})$ up to signs and cyclic permutation. Consequently $Q^tQ=4x(y+z)I=I/2$. Any $3$ rows span. $2$ from a common pair span a coordinate plane and any other row leaves it. With one from each pair the determinant is a signed sum of $(2xy)^{3/2}$ and $(2xz)^{3/2}$, which cannot vanish since $y\ne z$.

The $6$ real rows restricted to the traceless space have rank $5$ with their sum as the only relation up to multiples. After one loss every other orbit is known. Since $\mathcal U$ consists of traceless matrices, the sum constraint fixes the trace of the affected block. Any $5$ intact polarizations on that orbit then recover its real part and, when needed, its skew part. The upper bound follows from Theorem~\ref{f}.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[draw=black!35,fill=white] (0,0) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (0,0) to (0.1045,0);
\filldraw[draw=black!35,fill=white] (0,0.95) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (0,0.95) to (0,1.1728);
\filldraw[draw=black!35,fill=white] (0,1.9) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (0,1.9) to (0,2.0183);
\node[] at (0,-0.55) {$1$};
\filldraw[draw=black!35,fill=white] (2.21,0) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (2.21,0) to (2.3145,0);
\filldraw[draw=black!35,fill=white] (2.21,0.95) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (2.21,0.95) to (2.21,1.1728);
\filldraw[draw=black!35,fill=white] (2.21,1.9) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (2.21,1.9) to (2.21,1.7817);
\node[] at (2.21,-0.55) {$2$};
\filldraw[draw=black!35,fill=white] (4.42,0) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (4.42,0) to (4.42,0.1183);
\filldraw[draw=black!35,fill=white] (4.42,0.95) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (4.42,0.95) to (4.5245,0.95);
\filldraw[draw=black!35,fill=white] (4.42,1.9) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (4.42,1.9) to (4.42,2.1228);
\node[] at (4.42,-0.55) {$3$};
\filldraw[draw=black!35,fill=white] (6.63,0) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (6.63,0) to (6.63,-0.1183);
\filldraw[draw=black!35,fill=white] (6.63,0.95) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (6.63,0.95) to (6.7345,0.95);
\filldraw[draw=black!35,fill=white] (6.63,1.9) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (6.63,1.9) to (6.63,2.1228);
\node[] at (6.63,-0.55) {$4$};
\filldraw[draw=black!35,fill=white] (8.84,0) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (8.84,0) to (8.84,0.2228);
\filldraw[draw=black!35,fill=white] (8.84,0.95) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (8.84,0.95) to (8.84,1.0683);
\filldraw[draw=black!35,fill=white] (8.84,1.9) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (8.84,1.9) to (8.9445,1.9);
\node[] at (8.84,-0.55) {$5$};
\filldraw[draw=black!35,fill=white] (11.05,0) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (11.05,0) to (11.05,0.2228);
\filldraw[draw=black!35,fill=white] (11.05,0.95) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (11.05,0.95) to (11.05,0.8317);
\filldraw[draw=black!35,fill=white] (11.05,1.9) circle (0.294);
\draw[glowblue,line width=.95pt,->,>=stealth] (11.05,1.9) to (11.1545,1.9);
\node[] at (11.05,-0.55) {$6$};
\node[] at (-0.98,0) {$e_1$};
\node[] at (-0.98,0.95) {$e_2$};
\node[] at (-0.98,1.9) {$e_3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 52.}} The $6$ complex polarizations by column. Each hand gives a component, with length its modulus and angle its phase. Changing the sign of the third entry reverses one hand before the cyclic permutations.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

There is also a short example in dimension $2$. Write $vv^*=(I+\sum_j n_j\sigma_j)/2$ using the Pauli matrices, with $\sigma_2$ imaginary. Use the $3$ unit vectors
$$n=\left(\sqrt{2/3}\cos t,\ 1/\sqrt3,\ \sqrt{2/3}\sin t\right),\qquad t=0,2\pi/3,4\pi/3$$
to define the projectors. Conjugation reverses the second coordinate. The doubled list has average zero and second moment $I/3$ in these coordinates, giving the complex design identity. In dimension $4$ a numerical search with $10$ vectors in \texttt{lists.py} gives a residual below $10^{-14}$. Existence of an exact list in that search and the higher-dimensional cases tested remain undecided by this computation.

Holmes and Paulsen \cite{HP} study the choice of a frame when some of its coefficients can be lost. Here the same list of polarizations is used in each orbit. We want to maximize the least gain after a single scalar loss. At spin $s\ge1$ each orbit has an unrestricted traceless real part, but the scalar coordinates must satisfy one equation across the entire sample. This accounts for a small eigenvalue even with optimal intact measurements.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[One lost reading at spin at least one]
Use the joint spin model with $s\ge1$ and $6$ polarizations. For the icosahedral list with only singleton orbits put $h=4/5$. For the list of Proposition~\ref{six} with arbitrary orbits put $h=1/2$. In each case the worst squared gain after one loss is the smaller root of
$$X^2-\left(\frac53+\frac h6+\frac1{3N}\right)X+\frac h{3N}=0$$
and is asymptotic to $2h/((10+h)N)$. With only singleton orbits the icosahedral value is optimal among all lists of $6$ complex polarizations. The maximizing lists are precisely the real projective $2$-designs up to phases. This includes every real Hadamard basis of Proposition~\ref{realH}.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
In variables multiplied by $\sqrt{w_o}$ the denominator of the gain is Euclidean. The intact Gram operator is $hI$ on traceless real and available skew coordinates and $2I$ on the scalar coordinates perpendicular to $(\sqrt{w_o})_o$. Each real measurement row has squared traceless norm $5h/6$ before weighting, by the explicit lists and cyclic symmetry. Its scalar component before weighting is $1/\sqrt3$.

Deletion of one scalar subtracts the outer product of its projected row. At the constant detector the squared norms in the $2$ eigenspaces are
$$a=5h/6,\qquad b=(1-1/N)/3$$
by projection away from the weighted trace. On their span the new Gram matrix is
$$\begin{pmatrix}h-a&-\sqrt{ab}\\
 -\sqrt{ab}&2-b\end{pmatrix}$$
with the stated characteristic polynomial. Its smaller root lies below $h$. On another singleton of weight $w$ the squared norms become $5h/(6w)$ and $(1/w-1/N)/3$. On a pair the first becomes $2/(3w)$ since a full rank-one projector has squared traceless norm $2/3$. Here $w\ge2$ and $h=1/2$, so both squared norms are again no larger. In the Rayleigh quotient one can choose signs to maximize the absolute inner product with the deleted row. Thus the constant detector gives the worst loss. The asymptotic follows from the sum and product of the roots.

To prove optimality take any list in the singleton case. First consider $N$ freely varying real symmetric blocks with only the total trace constrained to vanish. A loss at the constant detector in the original problem has gain at most the gain for that loss in this auxiliary problem. To see this, write the loss on block $1$ and put $R_j=\bar R+D_j$ for $j>1$, with $\sum_{j>1}D_j=0$. On those intact blocks we have
$$\begin{aligned}
\sum_{j>1}\|R_j\|_F^2&=(N-1)\|\bar R\|_F^2+\sum_{j>1}\|D_j\|_F^2,\\
\sum_{j>1}\|P R_j\|^2&=(N-1)\|P\bar R\|^2+\sum_{j>1}\|P D_j\|^2
\end{aligned}$$
and the trace constraint involves only $R_1$ and $\bar R$. The deviations have gain at least $\lambda_{\min}(P^tP)$. The common part already has gain at most this value by taking
$$((N-1)K,-K,\ldots,-K)$$
for a minimizing eigenmatrix $K$ of $P^tP$. The minimum is therefore attained with all other blocks equal, a choice available in the original model for any singleton multiplicities.

Let $t>0$ lie strictly below the worst gain of the given list. By the comparison and permutation of auxiliary blocks, all $6N$ possible single deletions in the auxiliary system have gain greater than $t$. Write $G=\sum_j b_jb_j^t$ for its intact Gram operator, where $b_j$ are the projected rows as column vectors. Then $G-tI>b_jb_j^t$ for every $j$. Conjugating by $(G-tI)^{-1/2}$ bounds the squared norm of $(G-tI)^{-1/2}b_j$ by $1$ strictly. Thus
$$Tr\big(G(G-tI)^{-1}\big)=\sum_j b_j^t(G-tI)^{-1}b_j<6N$$
and in dimension $6N-1$ we get
$$t Tr(G-tI)^{-1}<1$$
since $G(G-tI)^{-1}=I+t(G-tI)^{-1}$.

On the $5N$ traceless coordinates the sum of diagonal entries of $G$ is at most $4N$ by the row norm bound in Theorem~\ref{designs}. Each of the $N-1$ normalized scalar directions has diagonal entry $2$. A positive matrix has inverse diagonal entries at least the reciprocals of its diagonal entries by Cauchy-Schwarz. Averaging the reciprocals therefore gives
$$t\left(\frac{5N}{4/5-t}+\frac{N-1}{2-t}\right)<1$$
where $t<4/5$ by the trace bound. Clearing denominators bounds $t$ by the smaller root for $h=4/5$. This proves optimality, the case of zero worst gain being automatic.

For equality take $t$ equal to the smaller root and use the same inequalities with weak signs. The intact $G-tI$ is still positive definite. Indeed, a null vector would be killed by every $b_j^t$ by the deletion inequalities, contradicting $t>0$. Equality forces trace $4N$ on the traceless coordinates, so all polarizations are real up to phase. Equality in the reciprocal bounds makes every traceless coordinate an eigenvector with eigenvalue $4/5$. Restricting to traceless variations of a single block gives the real design identity as in Theorem~\ref{designs}. Conversely such a design gives exactly the intact operator and deleted row norms used in the calculation.
\end{proof}

In particular, the decay predicted by Theorem~\ref{stable} persists even for the best choice of $6$ directions. The program \texttt{stable.py} compares the icosahedral formula with direct diagonalization. For example, the real Hadamard matrix of order $12$ gives $72$ scalar readings for $6\cdot11+5=71$ independent coefficients. Any $71$ readings suffice for the icosahedral list. In the worst case the squared gain drops from $4/5$ to about $0.012240$, so the norm of the linear inverse rises from $\sqrt5/2$ to about $9.04$.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,0) rectangle (0.68,0.1863);
\fill[glowgold] (0.72,0) rectangle (1.4,0.8773);
\node[] at (0.7,-0.34) {$4$};
\fill[glowblue] (1.86,0) rectangle (2.54,0.1863);
\fill[glowgold] (2.58,0) rectangle (3.26,1.2327);
\node[] at (2.56,-0.34) {$8$};
\fill[glowblue] (3.72,0) rectangle (4.4,0.1863);
\fill[glowgold] (4.44,0) rectangle (5.12,1.5065);
\node[] at (4.42,-0.34) {$12$};
\fill[glowblue] (5.58,0) rectangle (6.26,0.1863);
\fill[glowgold] (6.3,0) rectangle (6.98,1.7376);
\node[] at (6.28,-0.34) {$16$};
\fill[glowblue] (7.44,0) rectangle (8.12,0.1863);
\fill[glowgold] (8.16,0) rectangle (8.84,2.4534);
\node[] at (8.14,-0.34) {$32$};
\fill[glowblue] (9.3,0) rectangle (9.98,0.1863);
\fill[glowgold] (10.02,0) rectangle (10.7,3.4669);
\node[] at (10,-0.34) {$64$};
\node[anchor=east] at (-0.38,0) {$0$};
\draw[black!15] (0,0) to (10.8,0);
\node[anchor=east] at (-0.38,0.8333) {$5$};
\draw[black!15] (0,0.8333) to (10.8,0.8333);
\node[anchor=east] at (-0.38,1.6667) {$10$};
\draw[black!15] (0,1.6667) to (10.8,1.6667);
\node[anchor=east] at (-0.38,2.5) {$15$};
\draw[black!15] (0,2.5) to (10.8,2.5);
\node[anchor=east] at (-0.38,3.3333) {$20$};
\draw[black!15] (0,3.3333) to (10.8,3.3333);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 53.}} Norm of the optimal linear inverse against the number of sites. Blue gives the complete icosahedral measurement, gold the worst single loss. The height ratio grows as $\sqrt N$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{The optimum with conjugate pairs.} We can solve the one-loss problem also when there is a skew part. At the optimum the constant detector and the lightest conjugate pair give the same obstruction. Giving up some sensitivity to skew matrices improves the worst measurement after a loss.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[One loss with conjugate pairs]\label{pairbest}
In the joint spin model with $s\ge1$ assume there is a conjugate pair and let $w$ be the smallest total weight of such a pair. For $1/2\le h<4/5$ put $k=(4-5h)/3$. There is a unique solution $1/2<h<4/5$, $0<t<k$ of
$$\begin{aligned}
 \left(1-\frac1N\right)\frac2{2-t}+\frac{5h}{h-t}&=6,\\
 \left(1-\frac wN\right)\frac2{2-t}+\frac{5h}{h-t}+\frac{3k}{k-t}&=6w
\end{aligned}$$
and $t$ is the largest possible worst squared gain after one lost scalar among all lists of $6$ polarizations. For an optimal list take
$$(\sqrt x,\mathrm i\sqrt y,\pm\mathrm i\sqrt z)\quad\text{and cyclic permutations}$$
where $x=(1-\sqrt{1-k})/2$ and $y,z>0$ satisfy $y+z=1-x$ and $yz=h/4$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Use coordinates multiplied by the square roots of the orbit weights. Put $R=P^tP$ and $S=Q^tQ$, with $R_0$ the compression of $R$ to the $5$ traceless coordinates. Write $5h=Tr\, R_0$ and $3k=Tr\, S$ for the moment without any ordering between $h,k$. Each of the $6$ projectors has squared norm one and squared scalar component $1/3$. Hence $5h+3k=4$. By Proposition~\ref{affine} the real blocks are free subject only to the overall trace condition, and the skew blocks on pairs are free.

Let $G$ be the intact Gram operator on this space. If the worst squared gain after one deletion is larger than $t>0$, each projected measurement row $v$ satisfies
$$v^t(G-tI)^{-1}v<1$$
by the rank one subtraction criterion. Conversely these inequalities and $G>tI$ suffice. Decompose the real orbit coordinate space along the unit vector $d=(\sqrt{w_o/N})_o$ and its orthogonal complement. On $d^\perp$ the intact operator acts by $R$ and along $d$ by $R_0$, since only the trace there is removed. On the skew part of each pair it acts by $S$. In particular $t<\min(h,k)$.

Write $F_t(M)=Tr(M(M-tI)^{-1})$. Fix one detector on an orbit of weight $m$ and sum the deletion tests for its $6$ rows. The projections of the orbit coordinate onto $d^\perp$ and $d$ have squared lengths $1-m/N$ and $m/N$. The squared row scaling is $1/m$, with a possible sign on the skew part. Consequently
$$(1-m/N)F_t(R)+(m/N)F_t(R_0)+[\,\text{pair}\,]F_t(S)<6m$$
where the bracket is one on a pair and zero otherwise. The diagonal of $(M-tI)^{-1}$ dominates the reciprocals of the diagonal entries of $M-tI$. Using $F_t(M)=\dim M+t Tr(M-tI)^{-1}$, where $\dim M$ denotes the order, convexity gives
$$F_t(R)\ge\frac2{2-t}+\frac{5h}{h-t},\qquad F_t(R_0)\ge\frac{5h}{h-t},\qquad F_t(S)\ge\frac{3k}{k-t}$$
by averaging in each traceless or skew space separately. Apply these inequalities at the constant detector and a pair of weight $w$. We get the $2$ necessary strict inequalities corresponding to the equations in the statement.

For fixed $h\ge1/2$ let $t_1(h)$ solve the first equation in $(0,h)$ and $t_2(h)$ the second in $(0,k)$. Both left sides are strictly increasing in $t$ and start below their right sides. The first root increases strictly with $h$. The second decreases strictly for $h>1/2$ since the derivative of the last $2$ terms on its left with respect to $h$ is
$$5t\left(\frac1{(k-t)^2}-\frac1{(h-t)^2}\right)>0$$
for $0<t<k<h$. At $h=k=1/2$ we have $t_1<t_2$. Indeed at $t=t_1$ the second left side is at most $6+18/5<6w$. As $h$ tends to $4/5$ we have $t_2\to0$. This proves unique crossing and optimality of the resulting upper bound, since even for $h<1/2$ the first inequality alone forces $t<t_1(1/2)$.

Finally choose the stated list at the crossing. The roots $y,z$ exist since $h=(4-12x(1-x))/5$ gives $5((1-x)^2-h)=1+2x-7x^2>0$ for $0\le x\le(2-\sqrt2)/4$. As in Proposition~\ref{six}, the real diagonal-coordinate block has scalar eigenvalue $2$ and both its remaining eigenvalues equal
$$2(1-3(xy+xz+yz))=h$$
while the real off-diagonal block is $4yzI=hI$ and the skew block is $4x(1-x)I=kI$. The traceless real and skew squared row norms are constant, respectively $5h/6$ and $3k/6$. Thus all the reciprocal bounds are equalities, and for each detector all $6$ deletion tests have the same value. This value decreases with $m$ within either orbit type. The $2$ equations therefore guarantee all the weak deletion inequalities, with equality at the indicated detectors. As $G>tI$, the claimed gain follows.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{$N$} & \textcolor{glowblue}{$w$} & \textcolor{glowblue}{Real gain $h$} & \textcolor{glowblue}{Skew gain $k$} & \textcolor{glowblue}{Worst squared gain $t$}\\
\hline
$3$ & $2$ & $0.74898887$ & $0.085018551$ & $0.044795108$\\
\hline
$4$ & $2$ & $0.76034228$ & $0.066096199$ & $0.034392213$\\
\hline
$6$ & $4$ & $0.78296908$ & $0.028384866$ & $0.023783412$\\
\hline
$12$ & $2$ & $0.785752619$ & $0.023745634$ & $0.01203643$\\
\hline
$12$ & $8$ & $0.792171605$ & $0.013047325$ & $0.012128216$\\
\hline
$16$ & $4$ & $0.793440331$ & $0.010932781$ & $0.009129521$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 21.}} The optimum with conjugate pairs, to the indicated precision. The $2$ cases at $N=12$ show the role of multiplicity.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

For example, at $N=3$ the optimal squared gain is about $0.044795$ with $h\simeq0.748989$, whereas maximizing the intact gain requires $h=1/2$. More generally the second equation minus the first gives
$$\frac{3k}{k-t}=(w-1)\left(6+\frac{2}{N(2-t)}\right)$$
so $t<k\le2t$. The first equation gives $t=O(1/N)$ and hence $h\to4/5$. Thus even with conjugate pairs the best squared gain is equivalent to $4/(27N)$. The program \texttt{pairgain.py} checks the crossing values by forming the full real measurement matrices and deleting individual rows.

A different problem is to optimize the conditioning when exactly one orbit is one-sided and the list has the minimum length of Theorem~\ref{e}.

For the switched spaces the precise optimum for one backup beyond $16$ sites also remains open.

The distinction between thermal intensities and excitation amplitudes persists with the same Hadamard measurement. For $N$ linear maps $D_j$ from a finite-dimensional space $V$ to $Y$, write $D:V\to Y^N$ for their joint map. Let $U$ have rows $q_\lambda^*$. Applying $U$ to the site index preserves $D^*D$, while retaining only a set $B$ of outputs gives the Gram matrix
$$D^*(U^*P_B U\otimes I_Y)D$$
where $P_B$ is the coordinate projection. If $\dim V>(N-1)\dim Y$, even an injective $D$ loses injectivity after any single deletion by dimension. In the involutive thermal model of Theorem~\ref{quot} every such deletion is harmless for a real Hadamard matrix.

Our data are uncentered moments at known temperature. A measured intensity requires an expectation, possibly estimated from many repetitions. In particular the complex polarizations require symmetrization on each site or independent correction of the commutator response. Access to these quantities and the symmetry of the exchange must be justified in any physical application.

\smallskip
\noindent\textit{Missing and corrupted pooled records.} A record can be an entire calibrated list of polarizations for a pooled mode. Let $V$ denote the real linear space of possible variations of the pooled blocks in Section~\ref{joint5}, and $Y(\theta)$ the moment list. Use the weighted Frobenius metric there, counting each mode with its multiplicity. Let $\Theta$ be the Euclidean parameter space in independent coupling coordinates. Write $P$ for the smooth thermal potential in these coordinates, so that $\nabla P(\theta)=\mathcal G Y(\theta)+c$ for the known linear identification $\mathcal G$ on variations. Use linear readouts $A_j$ on the moments and set
$$\gamma_r=\min_{|S|\ge m-r}\ \min_{v\in V,\ \|v\|=1} \max_{j\in S}\|A_jv\|$$
for $m$ records, with empty maximum zero. Suppose $\dim V>0$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Thermal error threshold]
Under the open-image hypotheses of Section~\ref{joint5}, with $e$ flagged erasures and $b$ arbitrarily corrupted records, all couplings are identifiable exactly if and only if $\gamma_{e+2b}>0$. If remaining records are accurate within $\eta$ and $2$ compatible parameters are joined by a segment on which $\nabla^2P\ge\lambda I$ for $\lambda>0$, then, when the threshold holds,
$$\|\theta-\theta'\|\le 2\|\mathcal G\|\eta/(\lambda\gamma_{e+2b})$$
where the norm on the parameters is Euclidean.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Off the erased records and the $2$ corruption sets the moment difference gives readings of norm at most $2\eta$. The gain bound controls the moment difference. Apply $\mathcal G$ and integrate the Hessian along the segment, pairing with the parameter difference. In the opposite direction compactness gives a nonzero variation killed on a surviving set. Relative openness realizes a sufficiently short multiple of this variation between $2$ actual moment lists. The at most $e+2b$ remaining discrepancies can be erased or divided into $2$ sets of size at most $b$. On each set report the readings from one of the $2$ lists. The same reported data then have $2$ distinct exact explanations.
\end{proof}

This lifts the grouped linear distance argument to the nonlinear inverse. A positive lower Hessian bound exists on a compact segment by strict positivity and continuity. It need not be uniform at low temperature or with growing volume. A detector erased before pooling may destroy a whole record and must be charged accordingly.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Erasures $e$} & \textcolor{glowblue}{Corruptions $b$} & \textcolor{glowblue}{Deletions in the test} & \textcolor{glowblue}{Records still compared, $m=10$}\\
\hline
$0$ & $0$ & $0$ & $10$\\
\hline
$2$ & $0$ & $2$ & $8$\\
\hline
$0$ & $1$ & $2$ & $8$\\
\hline
$2$ & $1$ & $4$ & $6$\\
\hline
$2$ & $2$ & $6$ & $4$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 22.}} Counting grouped observations. Two explanations of the data can disagree on the union of their corrupted records, which accounts for the factor $2$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The program \texttt{check5.py} tests this threshold on $3$ thermal dimers with $7$ records.

\section{Computational checks}

The programs are available on the authors' GitHub pages. Use Python $3.12$ with assertions enabled. From the directory containing the programs, install the packages with \texttt{python3 -m pip install -r requirements.txt} and run \texttt{python3 -B run.py}. The checks use NumPy, SciPy, SymPy and mpmath. The script compares $24$ CPU outputs with the corresponding logs. Counts and text must agree exactly. For decimal entries the allowed error is $10^{-10}$ in absolute value or $10^{-9}$ in relative value.

Run \texttt{python3 -B check5.py} separately for the $7$-record example. The floating-point tests illustrate the estimates. Only the finite arithmetic calculations described as exact are certificates.

The program \texttt{check\_X.py} groups the Laurent exponents of column-pair ratios to compute the averaged transfer directly for both Walsh families at $m=4$. It constructs independent layered profiles on $4$ cyclic chains and compares their entire numerical spectra with the formulas. A noncommuting local-field example on $4$ sites tests all single-output erasures.

For higher spins the same script checks the spin trace identity, all whole-sector masks on $6$ cyclic sites with $6$ to $9$ polarizations, and the distance and joint thermal inversion formulas for spin $1$ on $3$ sites. The proofs are independent of numerical rank decisions.

The script \texttt{crosscheck\_X.py} treats partial erasures and \texttt{check\_IX.py} tests finite spin models. We use \texttt{check\_XI.py} for linear sampling \cite{HM4} and \texttt{check\_XII.py} for finite masks \cite{HM2}, with \texttt{profiles.log} and \texttt{mask\_gpu.jsonl}. These tests concern the linear readout. Conditioning of the Gibbs inverse is a separate question.

The program \texttt{bonds.py} counts the distinct row products for $10$ Paley matrices through order $72$ and Walsh matrices through order $64$. The script \texttt{volume.py} checks the Hessian on the exchange hyperplane of Theorem~\ref{pauli5}. It enumerates the sign configurations in $180$ longitudinal examples of orders $4,8,12$ and diagonalizes the quantum Hamiltonian in $55$ further examples with transverse fields at orders $4,8$. It also evaluates the scaled curvature of Proposition~\ref{sharp4} at $N=400$ using the binomial weights of the magnetization.

For Theorem~\ref{axis5} the program \texttt{axial.py} checks $40$ Hessians on $2$ and $4$ sites with $3,4$ or $5$ levels. The exact perturbation directions are the contrasts of squared Walsh coordinates divided by $2$ and the sum of the normalized axial quadrupoles. In the energy basis the code computes the logarithmic mean of each pair of Gibbs probabilities, using the arithmetic mean for gaps below $10^{-8}$. It checks the matrix inequality with tolerance $10^{-10}$.

The program \texttt{heis.py} diagonalizes $16$ nested Heisenberg backgrounds on $3,4,5,6$ sites and checks both bounds of Lemma~\ref{heishessian} on the corresponding pair spaces, with Hessians of order up to $135$. In the uniform model it compares the derivative in the direction of Theorem~\ref{heisinverse} with the radial integral at $6$ values of $b$ on $4,6,8$ sites, by numerical quadrature up to radius $30$. The absolute tolerance is $10^{-10}$.

The program \texttt{backup.py} checks the ordinary and switched examples on $16$ sites and the ordinary construction on $256$ sites against Theorem~\ref{chainprice}. Its optional numerical search is separate. The program \texttt{switched.py} computes the autocorrelation by the Walsh transform for $m=8,16,\ldots,512$ doubling each time, sums over the classes by transforming all free lower bits, and compares every magnitude with the formulas of Theorem~\ref{swbackup} to within $10^{-11}$. The program \texttt{backup4.py} checks all $2557191$ pairs of sign profiles in Theorem~\ref{optbackup} and the $3840$ restrictions of Proposition~\ref{twobackup} by exact arithmetic.

For the ternary design the program \texttt{sixmasks.py} tests all $\binom64 16^4=983040$ determinants. To bound the inverse norm it keeps the shortest row on each line within each setting. Increasing a row length on its line adds a positive semidefinite matrix to the Gram matrix. For the $127840$ remaining choices let $D$ be $16$ times the matrix of the $4$ readings. All coefficients of
$$\det\left(x I_4+DD^t-\frac{256}{b^2}I_4\right)$$
are strictly positive for $b=19885$, and at least one choice fails for $b=19884$. Since the roots are real, positivity of the coefficients is equivalent to strict negativity of all the roots. This gives both endpoints by integer arithmetic after clearing denominators.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|}\hline
\textcolor{glowblue}{Quantity checked} & \textcolor{glowblue}{Cases} & \textcolor{glowblue}{Calculation}\\
\hline
Axial Hessians & $40$ & Thermal covariance\\
\hline
Heisenberg backgrounds & $16$ & Diagonalization\\
\hline
Sign profile pairs & $2557191$ & Exact enumeration\\
\hline
Restrictions & $3840$ & Exact enumeration\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 23.}} The finite checks have different units. One Hessian checks all its probe directions simultaneously.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The program \texttt{triangle.py} computes the $27$ weights, factors the derivative and discriminant and counts the positive roots in the example with $3$ exchanges. The program \texttt{vector.py} compares the full Jacobian with finite differences and samples its determinant along isotropic exchanges. At $\Delta/T=5$ its signs at exchange $0$ and $1$ are opposite for $T=1$. The proof for axial exchange uses \texttt{spin\_one.py} instead. Its rational intervals require only the Python standard library.

The program \texttt{tricritical.py} scans the correlation of the nonconstant reading with the exchange energy for $11$ orders from $3$ to $100$. It searches $-12\le t\le8$ with local refinement and $30$ bisections in $q$. This gives numerical estimates only. The program \texttt{criticalshift.py} checks $512$ consecutive differences in Lemma~\ref{trineg} by rational arithmetic. It compares Lemma~\ref{trider} with direct finite sums in $27$ examples. For Theorem~\ref{trishift} it uses Gauss-Legendre quadrature on $0\le hN^{1/3}\le32$ with $128$ and $192$ nodes at $N=10^3,10^6,10^9,10^{12}$. The nodes and weights use double precision and the integrands use $60$ decimal digits. The $2$ quadratures agree within $10^{-10}$ in these examples.

The program \texttt{pool.py} compares the dimension in Theorem~\ref{pooled} with the rank of the original reality and diagonal equations on $32$ examples. It evaluates the dual pairing on symmetric test matrices and checks that real polarizations miss the skew part. In \texttt{thermal5.py} the full response is computed using the Fr\'echet derivative of the exponential for $28,35,42$ probes, including noncommuting ones. These numerical tests supplement the proofs.

The program \texttt{ranks.py} tests the $209$ sector costs for $r=2,3$, the $14$ distances on $\mathbb Z_3,\mathbb Z_4,\mathbb Z_2^2$ and the $2$ mask examples on $16$ sites. The sampled ranks agree with the formulas. The linear tests also allow subspaces $\mathcal U$ without a specified spin realization.

The program \texttt{lists.py} checks the explicit polarization lists and searches for further designs by numerical minimization. It uses $60$ starts at each $r=2,3,4,5$ and $25$ at $r=6$, with $L=r(r+1)/2$. The best residuals at $r=5,6$ are about $6.5\cdot10^{-6}$ and $7.1\cdot10^{-5}$. A small residual supplies a candidate, while a positive residual cannot rule out a design.

The program \texttt{stable.py} imports the list routines and compares gains at $5$ Walsh orders. For $L=6,7,8,10$ it selects a list among $400$ samples at $N=4$ and holds it fixed across the orders. In the separate icosahedral test the $30$ squared gains agree with the smaller root to within $10^{-12}$. The spin examples are synthetic.

For Theorem~\ref{pairbest} the program \texttt{pairgain.py} solves the $2$ equations after eliminating the first root. It builds the real measurement matrix on the weighted trace hyperplane for $8$ choices of orbit weights and tests all $402$ scalar losses by diagonalization. The minimum agrees with the formula within $10^{-11}$. At $N=3$ it gives $h=0.74898887$ and squared gain about $0.04479511$.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\node[anchor=east] at (-0.22,0) {$3$};
\fill[glowblue] (0,-0.177) rectangle (1.288,0.177);
\node[white] at (0.657,0) {$18$};
\node[anchor=east] at (-0.22,-0.45) {$4$};
\fill[glowblue] (0,-0.627) rectangle (1.726,-0.273);
\node[white] at (0.876,-0.45) {$24$};
\node[anchor=east] at (-0.22,-0.9) {$5$};
\fill[glowblue] (0,-1.077) rectangle (2.164,-0.723);
\node[white] at (1.095,-0.9) {$30$};
\node[anchor=east] at (-0.22,-1.35) {$6$};
\fill[glowblue] (0,-1.527) rectangle (2.602,-1.173);
\node[white] at (1.314,-1.35) {$36$};
\node[anchor=east] at (-0.22,-1.8) {$9$};
\fill[glowblue] (0,-1.977) rectangle (3.916,-1.623);
\node[white] at (1.971,-1.8) {$54$};
\node[anchor=east] at (-0.22,-2.25) {$12$};
\fill[glowblue] (0,-2.427) rectangle (5.23,-2.073);
\node[white] at (2.628,-2.25) {$72$};
\fill[glowgold] (5.256,-2.427) rectangle (10.486,-2.073);
\node[white] at (7.884,-2.25) {$72$};
\node[anchor=east] at (-0.22,-2.7) {$16$};
\fill[glowblue] (0,-2.877) rectangle (6.982,-2.523);
\node[white] at (3.504,-2.7) {$96$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 54.}} Diagonalizations for the one-loss check, by order $N$. Each list contributes $6N$ losses and the two lists at order $12$ contribute $72$ each. The total is $402$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\medskip
\noindent\begin{minipage}{\linewidth}
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{minipage}
\end{document}